\documentclass[leqno]{article}

\usepackage[english]{babel}

\usepackage[utf8]{inputenc}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{enumerate}
\usepackage{vmargin}
\usepackage[all]{xy}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{lmodern}
\usepackage{slashed}
\usepackage[colorlinks=true,linkcolor=blue,pagebackref=true,hyperfootnotes=false]{hyperref}

\setmarginsrb{3cm}{3cm}{3.5cm}{3cm}{0cm}{0cm}{1.5cm}{3cm}

\usepackage{comment}

\usepackage{accents}

\newlength{\dhatheight}

\newcommand{\Cbb}{\ensuremath{\mathbb{C}}}

\newcommand{\E}{\ensuremath{\mathbb{E}}}

\newcommand{\B}{\mathrm{B}}

\let\L\relax 
\newcommand{\L}{\mathrm{L}}

\let\P\relax 

\newcommand{\P}{\mathsf{P}}

\newcommand{\M}{\mathrm{M}}

\newcommand{\diag}{\mathrm{diag}}

\let\cal\relax
\newcommand{\cal}{\mathcal}

\newcommand{\Z}{\ensuremath{\mathbb{Z}}}

\newcommand{\R}{\ensuremath{\mathbb{R}}}

\newcommand{\T}{\ensuremath{\mathbb{T}}}

\newcommand{\sgn}{\mathrm{sgn}}

\newcommand{\Id}{\mathrm{Id}}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\renewcommand{\leq}{\ensuremath{\leqslant}}
\renewcommand{\geq}{\ensuremath{\geqslant}}
\newcommand{\qed}{\hfill \vrule height6pt  width6pt depth0pt}
\newcommand{\bnorm}[1]{ \big\| #1  \big\|}
\newcommand{\Bnorm}[1]{ \Big\| #1  \Big\|}

\newcommand{\norm}[1]{\left\Vert#1\right\Vert}

\newcommand{\xra}{\xrightarrow}
\newcommand{\co}{\colon}

\newcommand{\ot}{\otimes}
\newcommand{\ovl}{\overline}
\newcommand{\otvn}{\ovl\ot}

\let\i\relax 
\newcommand{\i}{\mathrm{i}}

\newcommand{\ov}{\overset}

\newcommand{\epsi}{\varepsilon}
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}} 
\newcommand{\e}{\mathrm{e}} 
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}}

\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\Tr}{Tr} 
\let\ker\relax 
\DeclareMathOperator{\ker}{Ker} 
\DeclareMathOperator{\Ran}{Ran} 
 
\DeclareMathOperator{\rank}{rank} 
\let\Re\relax 
\DeclareMathOperator{\Re}{Re} 
\let\Im\relax 
\DeclareMathOperator{\Im}{Im} 
\DeclareMathOperator{\card}{card}

\newtheorem{thm}{Theorem}[section]
\newtheorem{defi}[thm]{Definition}
\newtheorem{prop}[thm]{Proposition}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}[thm]{Lemma}

\newtheorem{remark}[thm]{Remark}

\newenvironment{proof}[1][]{\noindent {\it Proof #1} : }{\hbox{~}\qed
\smallskip
}

\usepackage{tocloft}
\numberwithin{equation}{section}
\usepackage[nottoc,notlot,notlof]{tocbibind}

\let\OLDthebibliography\thebibliography
\renewcommand\thebibliography[1]{
  \OLDthebibliography{#1}
  \setlength{\parskip}{0pt}
  \setlength{\itemsep}{0pt plus 0.3ex}
}

\newcommand\reallywidehat[1]{\arraycolsep=0pt\relax
\begin{array}{c}
\stretchto{
  \scaleto{
    \scalerel*[\widthof{\ensuremath{#1}}]{\kern-.5pt\bigwedge\kern-.5pt}
    {\rule[-\textheight/2]{1ex}{\textheight}} 
  }{\textheight} 
}{0.5ex}\\           
#1\\                 
\rule{-1ex}{0ex}
\end{array}
}

\newcommand{\one}{\mathbf{1}}

\hypersetup{pdftitle={Optimal logarithmic stability for simultaneous quantum embezzlement},pdfauthor={C\'edric Arhancet}}

\begin{document}


\selectlanguage{english}
\title{\bfseries Optimal logarithmic stability for simultaneous quantum embezzlement}
\date{}
\author{\bfseries C\'edric Arhancet}
\maketitle
\begin{abstract}
Given a finite list of states on a finite-dimensional quantum system and a channel to another finite-dimensional system, we ask how well the action of the channel on the list can be implemented by a single unitary acting on the system and on an auxiliary state which is returned, the same unitary and the same auxiliary state being used for all the states of the list. For one state this is always possible with arbitrary precision, by the embezzlement phenomenon of van Dam and Hayden, and for several states the infimal error vanishes if and only if the channel is sufficient for the list in the sense of Petz. We determine the optimal quantitative form of this equivalence. For each fixed number of states $k \geq 2$, the worst infimal error of such a catalytic implementation under a loss of Holevo information, or under a recovery error, at most $t$ is of the order of $|\log t|^{-1}$ as $t$ tends to zero. In particular no estimate with a positive power of $t$ holds, already for two faithful states with uniformly bounded condition numbers, whereas under a Holevo-loss constraint approximate recovery and catalytic implementation on classical lists with classical outputs admit square-root bounds. The lower bound comes from an elementary construction based on perfect state transfer in a spin chain. The upper bound relies on an exact integral identity for the loss of relative entropy in terms of relative modular groups, on a filtering argument with a finite catalyst, and on a rounding to a single unitary by Gaussian random matrices. We also describe the dependence on the number of states, compare the catalytic distance with the Le Cam distance of statistical experiments, and show that the harmonic densities of van Dam and Hayden are universal catalysts. Under a recovery-error constraint at most $t$, we prove separately that, for classical lists with classical outputs, the worst infimal error is of the order of $\sqrt{t}$ for each fixed number of states $k \geq 2$. If only one of the two lists is classical, we obtain a power bound. In contrast, on the free group factor on two generators we exhibit two lists of five, and even of three, faithful normal states for which exact reversibility does not imply approximate simultaneous implementation, even with arbitrary auxiliary normal states.
\end{abstract}
\makeatletter
\renewcommand{\@makefntext}[1]{#1}
\makeatother
{\small\tableofcontents}


\section{Introduction}
\label{sec:intro}

\paragraph{Embezzlement and its simultaneous version.}
Let $\rho$ and $\rho'$ be two densities of the same size. In general there is no unitary $U$ with $U\rho U^* = \rho'$, since the spectra may differ. Van Dam and Hayden \cite{DH} discovered that this obstruction disappears in the presence of a suitable auxiliary state which is returned. The reduced densities of their embezzling states are the harmonic densities $h_l = \diag(\tfrac{1}{jH_l})_{j=1}^l$, $H_l = \sum_{j=1}^l\tfrac{1}{j}$ \cite[(2)]{DH}, and they bound the fidelity \cite[(3)--(4)]{DH}, and the trace norm distance of the reduced densities \cite[(7)]{DH}, between their embezzling state and the state obtained by local unitaries from the product of the embezzling state with the embezzled state. In the form used in this paper, for densities $\rho,\rho'$ of size $d$ there are unitaries $W$ with
\[
 \norm{W(\rho \ot h_l)W^*-\rho' \ot h_l}_1 \leq \frac{4(d-1)}{H_l}
\]
(Lemma~\ref{lem:sorting}, whose proof follows the counting argument of \cite{DH}). This phenomenon, called embezzlement, has been studied in depth. Leung and Wang \cite{LW14} gave necessary conditions and sufficient conditions for universal embezzlement by local operations without communication, which is the setting of \cite{DH}. Zanoni, Theurer and Gour \cite{ZTG24} obtained a complete characterization of universal embezzling families when local operations and classical communication are allowed. Since embezzlement by local operations is a special case, their criterion is necessary in the setting of \cite{DH,LW14}; whether it is also sufficient there is left open in \cite[Section~5]{ZTG24}. Embezzlement was used by Leung, Toner and Watrous for coherent state exchange \cite{LTW13}, and van Luijk, Stottmeister, Werner and Wilming \cite{LSWW} related it to the classification of von Neumann algebras; see also \cite{Liu25} for an exact universal protocol in the commuting operator model, and \cite{LWN24} for a survey of catalysis in quantum information theory.

In this paper we consider the simultaneous version of this problem. Let $X = (A_1,\ldots,A_k)$ be a finite list of densities on a finite-dimensional Hilbert space $H$, that is a finite quantum statistical experiment with $k$ labels, and let $\Phi$ be a quantum channel, a completely positive trace preserving map, from $\B(H)$ to $\B(K)$. We ask whether the action of $\Phi$ on the list can be implemented by one unitary acting on the system and on a catalyst which is returned, the same unitary and the same catalyst being used for all the labels. Precisely, we consider
\[
 d_{\mathrm{u}}(X,\Phi(X)) \ov{\mathrm{def}}{=} \inf_{h,U}\max_{1 \leq i \leq k}\bnorm{U(A_i \ot h)U^*-\Phi(A_i) \ot h}_1 ,
\]
where the infimum runs over all densities $h$ of all finite sizes and all unitaries $U$, the two lists being extended by zero to a common size (Definition~\ref{defi:du}). For $k = 1$ this infimum always vanishes by embezzlement, even though no finite comparison need attain it (Proposition~\ref{prop:basic}, part 3). Thus the problem lies entirely in the simultaneity: each $A_i$ can be embezzled into $\Phi(A_i)$ separately, and the question is whether this can be done coherently for all labels. A small value of $d_{\mathrm{u}}(X,\Phi(X))$ means that, on the experiment $X$, the channel acts as a reversible operation which uses, but does not consume, an auxiliary resource; in particular the information discarded by $\Phi$ about the label cannot be hidden in the catalyst.

\paragraph{Sufficiency.}
The exact case is governed by the notion of sufficiency introduced by Petz \cite{Pet86,Pet88}: $\Phi$ is sufficient for $X$ if there is a channel $\Psi$ with $\Psi(\Phi(A_i)) = A_i$ for all $i$. We prove in Proposition~\ref{prop:exact} that $d_{\mathrm{u}}(X,\Phi(X)) = 0$ if and only if $\Phi$ is sufficient for $X$, if and only if the Holevo information of the list is preserved by $\Phi$, that is
\[
 \delta(X,\Phi) \ov{\mathrm{def}}{=} \frac{1}{k}\sum_{i=1}^k\big(D(A_i\Vert B)-D(\Phi(A_i)\Vert\Phi(B))\big) = 0 ,
 \quad B \ov{\mathrm{def}}{=} \frac{1}{k}\sum_{i=1}^kA_i ,
\]
where $D$ denotes the relative entropy. The infimum defining $d_{\mathrm{u}}$ need not be attained (Proposition~\ref{prop:basic}). The structure of sufficient channels and of minimal sufficient experiments is classical, see Koashi and Imoto \cite{KI}, Jen\v{c}ov\'a and Petz \cite{JP} and Kuramochi \cite{Kur}. Our concern is the quantitative form of the equivalence. Two natural measures of the failure of sufficiency are the Holevo loss $\delta(X,\Phi)$ and the recovery error
\[
 r(X,\Phi) \ov{\mathrm{def}}{=} \min_\Psi\max_{1 \leq i \leq k}\norm{\Psi(\Phi(A_i))-A_i}_1 ,
\]
the minimum running over all channels $\Psi$ back. For fixed $k$ they control one another by power bounds near zero: by the universal recovery theorem of Junge, Renner, Sutter, Wilde and Winter \cite{JRSWW}, $r \leq 2\sqrt{k\delta}$, and by the continuity bound of Winter \cite{Win16}, $\delta \leq g_k(\tfrac{r}{2})$ with $g_k(s) = s\log k+(1+s)\log(1+s)-s\log s$ (Proposition~\ref{prop:recovery}). We always have $r(X,\Phi) \leq d_{\mathrm{u}}(X,\Phi(X)) \leq 2$. We study the two moduli
\[
 W_k(t) \ov{\mathrm{def}}{=} \sup\{d_{\mathrm{u}}(X,\Phi(X)) : \delta(X,\Phi) \leq t\} ,
 \quad
 \varpi_k(t) \ov{\mathrm{def}}{=} \sup\{d_{\mathrm{u}}(X,\Phi(X)) : r(X,\Phi) \leq t\} ,
\]
where the suprema run over all dimensions, all $k$-lists and all channels (Definition~\ref{defi:moduli}). They are the smallest nondecreasing functions controlling the catalytic unitary distance by the Holevo loss and by the recovery error, uniformly in the dimensions.

\paragraph{Main result.}
Our main theorem determines the order of both moduli for each fixed number of labels $k \geq 2$. For $k = 1$ we have $W_1(t) = \varpi_1(t) = 0$ for every $t \geq 0$.

\begin{thm}[Theorem~\ref{thm:main}]
\label{thm:intro-main}
There exist absolute constants $c,C > 0$ such that for every integer $k \geq 2$ and every $0 < t \leq \tfrac{1}{2}$
\[
 \frac{c}{1+\log\frac{1}{t}} \leq W_k(t) \leq \frac{C(1+\log k)}{1+\log\frac{1}{t}} ,
 \qquad
 \frac{c}{1+\log\frac{1}{t}} \leq \varpi_k(t) \leq \frac{C(1+\log k)}{1+\log\frac{1}{t}} ,
\]
and the factor $1+\log k$ can be omitted, with another absolute constant, when $t \leq (\e k)^{-8}$. In particular, for each fixed $k \geq 2$,
\[
 W_k(t) \asymp \varpi_k(t) \asymp \frac{1}{\log\frac{1}{t}} \quad (t \to 0^+) .
\]
\end{thm}

Thus the stability of simultaneous embezzlement is logarithmic, and this order is optimal. In particular no estimate $d_{\mathrm{u}}(X,\Phi(X)) \leq C\delta(X,\Phi)^\gamma$ or $d_{\mathrm{u}}(X,\Phi(X)) \leq Cr(X,\Phi)^\gamma$ with $\gamma > 0$ holds, even for two labels. The lower bound is witnessed by lists made of two faithful densities of dimension $4m$, all of whose eigenvalues lie in $[\tfrac{1}{8m},\tfrac{3}{8m}]$, and of copies of their mean, and by the channel which deletes the coherences between two halves of the space (Theorem~\ref{thm:lower-bound}). Thus a uniform control of the condition numbers does not restore any power. Under a Holevo-loss constraint there are two square-root bounds. The recovery error is at most $2\sqrt{k\delta}$ (Proposition~\ref{prop:recovery}). Call a list classical if its densities commute pairwise. If the list $X$ is classical and the channel $\Phi$ is such that the list $\Phi(X)$ is also classical, for instance if $\Phi$ is a stochastic channel \eqref{eq:stochastic-channel} applied to diagonal densities, then
\[
 d_{\mathrm{u}}(X,\Phi(X)) \leq \max_{1 \leq i \leq k}\big(2\delta_i(X,\Phi)\big)^{\frac{1}{2}} \leq \sqrt{2k\delta(X,\Phi)} ,
\]
where $\delta_i(X,\Phi) \ov{\mathrm{def}}{=} D(A_i\Vert B)-D(\Phi(A_i)\Vert\Phi(B))$, and the exponent $\tfrac{1}{2}$ is optimal, already for two labels, classical inputs, classical outputs and the replacement channel (Propositions~\ref{prop:classical} and \ref{prop:bernoulli}).

The upper bound holds in the following stronger, label-wise form: $d_{\mathrm{u}}(X,\Phi(X)) \leq C_*b(\max_i\delta_i)$, where $\delta_i$ is the unweighted difference $D(A_i\Vert B)-D(\Phi(A_i)\Vert\Phi(B))$ and $b(x) = (1+\log_+\tfrac{1}{x})^{-1}$ for $x > 0$, with $b(0) = 0$ (Theorem~\ref{thm:upper-bound}). For an arbitrary prior $\omega$, that is a probability vector $(\omega_1,\ldots,\omega_k)$ with $\omega_i > 0$ for any $1 \leq i \leq k$, Theorem~\ref{thm:master} gives one comparison for all the labels whose $i$th error is controlled by the individual loss $\delta_i^\omega(X,\Phi)$, and Corollary~\ref{cor:upper-prior} bounds the $\omega$-average of the errors: the infimum of $\sum_{i=1}^k\omega_i\epsi_i(h,U)$ over the comparisons $(h,U)$ of $X$ with $\Phi(X)$ is at most $C_*b(\delta^\omega(X,\Phi))$. Here $\epsi_i(h,U) \ov{\mathrm{def}}{=} \norm{U(A_i \ot h)U^*-\Phi(A_i) \ot h}_1$ is the error of a comparison $(h,U)$ at the label $i$, $\delta_i^\omega(X,\Phi)$ and $\delta^\omega(X,\Phi)$ are defined as $\delta_i(X,\Phi)$ and $\delta(X,\Phi)$ with $B$ replaced by $B_\omega \ov{\mathrm{def}}{=} \sum_{i=1}^k\omega_iA_i$ and the uniform weights $\tfrac{1}{k}$ replaced by $\omega_i$ (Definition~\ref{defi:defects}). This average bound does not control the maximal error $\max_i\epsi_i(h,U)$ when some weights are small. For instance, let $X = (e_{11},e_{22})$ on $\Cbb^2$, where $e_{11},e_{22}$ are the diagonal matrix units of $\M_2$, let $\Phi \co \M_2 \to \M_2$ be the replacement channel $\Phi(z) \ov{\mathrm{def}}{=} \Tr(z)\tfrac{1}{2}I_2$ and let $\omega = (1-\theta,\theta)$ with $0 < \theta < 1$. Then $B_\omega = \diag(1-\theta,\theta)$ and $\Phi(e_{11}) = \Phi(e_{22}) = \Phi(B_\omega) = \tfrac{1}{2}I_2$, so that
\begin{align*}
 \delta_1^\omega(X,\Phi) &= D(e_{11}\Vert B_\omega)-D\big(\tfrac{1}{2}I_2\big\Vert\tfrac{1}{2}I_2\big) = -\log(1-\theta) ,\\
 \delta_2^\omega(X,\Phi) &= D(e_{22}\Vert B_\omega)-D\big(\tfrac{1}{2}I_2\big\Vert\tfrac{1}{2}I_2\big) = -\log\theta ,
\end{align*}
and
\[
 \delta^\omega(X,\Phi) = -(1-\theta)\log(1-\theta)-\theta\log\theta = h_2(\theta) \xrightarrow[\theta \to 0^+]{} 0 ,
\]
where $h_2(x) \ov{\mathrm{def}}{=} -x\log x-(1-x)\log(1-x)$. On the other hand, for every channel $\Psi \co \M_2 \to \M_2$ the density $\sigma \ov{\mathrm{def}}{=} \Psi(\tfrac{1}{2}I_2)$ satisfies, by the triangle inequality,
\[
 \norm{\sigma-e_{11}}_1+\norm{\sigma-e_{22}}_1 \geq \norm{e_{11}-e_{22}}_1 = 2 ,
\]
so that $\max_i\norm{\Psi(\Phi(e_{ii}))-e_{ii}}_1 \geq 1$, with equality for $\sigma = \tfrac{1}{2}I_2$, for instance for $\Psi = \Id$. Hence $r(X,\Phi) = 1$ and, by Proposition~\ref{prop:basic}, part 1, $d_{\mathrm{u}}(X,\Phi(X)) \geq 1$ for every $0 < \theta < 1$. This is why the label-wise bound $d_{\mathrm{u}}(X,\Phi(X)) \leq C_*b(\max_i\delta_i(X,\Phi))$ is stated with the individual losses, and for the uniform prior $\max_i\delta_i(X,\Phi) \leq k\delta(X,\Phi)$ by \eqref{eq:delta-max}. These forms are used in Section~\ref{sec:labels} to describe the behaviour of the moduli when the number of labels varies (Theorem~\ref{thm:labels}): for $k \geq 2$, $W_k(t)$ is of order $b(kt)$ with absolute constants, $\varpi_k(t)$ is at most of order $b(g_k(\tfrac{t}{2}))$, the modulus $W^*_k$, defined as $W_k$ with $\delta(X,\Phi)$ replaced by the worst Holevo loss $\delta^*(X,\Phi) = \sup_\omega\delta^\omega(X,\Phi)$ over all priors, is of order $b(t)$ with comparison constants independent of $k \geq 2$, the joint order of $\varpi_k(t)$ in $k$ and $t$ is determined except in an intermediate regime (Corollary~\ref{cor:regimes}), and for every $t > 0$ both $W_k(t)$ and $\varpi_k(t)$ tend to the maximal value $2$ as $k \to \infty$, already for classical lists built from prefixes of words (Proposition~\ref{prop:prefix}). The catalytic unitary distance between two arbitrary lists dominates their Le Cam distance $\Delta$. In the other direction, Theorem~\ref{thm:intro-main} gives, for $k \geq 2$ and $0 < \Delta \leq \tfrac{1}{4}$, the following bound, of optimal order for fixed $k$:
\[
 \Delta \leq d_{\mathrm{u}} \leq \Delta+\frac{C(1+\log k)}{1+|\log(2\Delta)|} ,
\]
while $d_{\mathrm{u}} = 0$ if $\Delta = 0$ (Corollaries~\ref{cor:lecam} and \ref{cor:lecam-rate}).

Finally, the catalyst can be chosen in a universal sequence: for all lists $X,Y$ with the same number of labels, the infimum over unitaries with the fixed catalyst $h_N$ of van Dam and Hayden converges to $d_{\mathrm{u}}(X,Y)$ as $N \to \infty$, uniformly for bounded sizes, simultaneously over all finite numbers of labels (Proposition~\ref{prop:univcat}). The required size is large: already for one label in dimension $n$, the least $N_0$ such that $N \geq N_0$ guarantees the precision $\eta$ satisfies $\eta\log N_0 \geq 2\log n-o(1)$ as $\eta \to 0^+$ (Corollary~\ref{cor:size}).

\paragraph{Contributions.}
Our results can be summarized as follows.
\begin{enumerate}
\item For each fixed $k \geq 2$, the moduli $W_k$ and $\varpi_k$ are both of exact order $|\log t|^{-1}$ as $t \to 0^+$ (Theorem~\ref{thm:main}); in particular no power rate holds.
\item The upper bound holds label by label, with a single comparison for all the labels: for every prior $\omega$ the $i$th error is controlled by the individual loss $\delta_i^\omega$ (Theorem~\ref{thm:master}), in particular $d_{\mathrm{u}}(X,\Phi(X)) \leq C_*b(\max_i\delta_i(X,\Phi))$ (Theorem~\ref{thm:upper-bound}), and the $\omega$-average of the errors is controlled by the averaged loss $\delta^\omega$ (Corollary~\ref{cor:upper-prior}); this gives the behaviour of the moduli when the number of labels varies (Theorem~\ref{thm:labels}).
\item The lower bound is elementary and uses two faithful states with uniformly bounded condition numbers (Theorem~\ref{thm:lower-bound}), in contrast with the square-root bounds under a Holevo-loss constraint for recovery and for classical lists with classical outputs (Propositions~\ref{prop:recovery}, \ref{prop:classical} and \ref{prop:bernoulli}).
\item The catalytic unitary distance and the Le Cam distance of two arbitrary experiments are related by an optimal logarithmic modulus (Corollary~\ref{cor:lecam-rate}).
\item The harmonic densities of van Dam and Hayden are universal catalysts for any number of labels, with explicit lower bounds on their size (Proposition~\ref{prop:univcat} and Corollary~\ref{cor:size}).
\item Section~\ref{sec:further} contains three further results, proved by separate arguments. Let $\varpi^{\mathrm{cl}}_k(t)$ be defined as $\varpi_k(t)$, the supremum running only over the classical $k$-lists $X$ and the channels $\Phi$ for which $\Phi(X)$ is classical. Under a recovery constraint, the modulus $\varpi^{\mathrm{cl}}_k$ of classical lists with classical outputs is of the exact order $\sqrt{t}$ for each fixed $k \geq 2$ (Theorem~\ref{thm:classical-recovery}). If only the input list or only the output list is classical, the catalytic unitary distance is bounded by a power of the recovery error, hence by a power of the Holevo loss, with constants depending on $k$ (Theorem~\ref{thm:semiclassical}). In both cases the supremum of the admissible exponents lies in $[\tfrac{1}{12},\tfrac{1}{4}]$ for the Holevo loss and in $[\tfrac{1}{6},\tfrac{1}{3}]$ for the recovery error, so that, under a recovery constraint, the square-root rate of classical lists with classical outputs fails in both cases, already for $k = 2$ on $\Cbb^2$. On the free group factor on two generators, two lists of five faithful normal states which are carried onto each other by an automorphism admit no approximate simultaneous implementation by a single unitary, whatever the auxiliary von Neumann algebra and normal state, and three labels already suffice for this (Theorem~\ref{thm:von-neumann}).
\end{enumerate}

\paragraph{Approach of the paper.}
The lower bound is elementary. We use the tridiagonal matrix $T$ of size $n = 4m$ with the perfect state transfer property of Christandl, Datta, Ekert and Landahl \cite{CDEL}: the unitary group $\e^{\i sT}$ reverses the chain up to a scalar phase at time $\tfrac{\pi(n-1)}{2}$. The two labelled states are $B \pm \Theta$, where $B$ is an affine function of $T$ and $\Theta$ is supported on the two outer quarters of the chain with opposite signs, and the channel is the pinching onto the two halves. Since the pinching deletes only the two entries of $T$ which cross the middle, a trace containing $\Theta$ sees the pinching only through closed walks of length at least of order $m$, so that the Holevo loss and the recovery error are exponentially small in $m$. On the other hand, the transfer property yields an operator $H_0$ of norm of order $m$ with $[B,H_0] = \Theta$. For any catalyst and any unitary, testing the comparison against the sign of the two halves and using this commutator shows that the error is at least of order $\tfrac{1}{m}$. Thus the information on the label is hidden behind the cut at a distance $m$ in the chain, which costs exponentially little entropy and cannot be undone by any catalytic unitary with error better than $\tfrac{1}{m}$.

The upper bound has three steps. First, we use an exact identity for the loss of relative entropy under a channel with Kraus operators $K_\ell$ (Lemma~\ref{lem:mellin}): for faithful states,
\[
 D(A\Vert B)-D(A'\Vert B') = \frac{1}{2\pi}\int_\R\Big(\frac{\pi^2f_A(v)^2}{\sinh^2(\pi v)}+\frac{\pi^2g_A(v)^2}{\cosh^2(\pi v)}\Big)\d v ,
\]
where $f_A(v)^2 = \sum_\ell\norm{(B'^{\i v}K_\ell B^{-\i v}-A'^{\i v}K_\ell A^{-\i v})A^{\frac{1}{2}}}_2^2$ measures the defect of intertwining of the relative modular groups and $g_A$ is the analogous quantity on the line $\Re z = \tfrac{1}{2}$. This identity coincides with the boundary form of an exact identity of Yang \cite[Theorem~II.1, (II.5)]{Yan26}, who derives it from the Poisson representation of a harmonic function on the strip $0 \leq \Re z \leq \tfrac{1}{2}$ (see the remark following Lemma~\ref{lem:mellin}). We give a different proof of this identity, from a resolvent quasi-entropy in the spirit of Petz \cite{Pet88}, by an exact completion of squares and a Mellin transform; the Kraus forms of the two integrands, which also appear in \cite{Yan26}, come out of this proof directly. Since $\tfrac{\pi^2}{\sinh^2(\pi v)}$ decays like $\e^{-2\pi|v|}$, a small loss $\delta$ controls the modular frequencies up to $V \approx \tfrac{1}{4\pi}\log\tfrac{1}{\delta}$. Second, we filter the Kraus operators in the logarithmic spectral scale of the mean states, with a filter whose Fourier transform essentially lives in $[-V,V]$ (Lemma~\ref{lem:filter}), and we realize the changes of scale by a finite catalyst whose levels form a geometric progression (Lemma~\ref{lem:finite}). This gives a family of operators $F_c$ with $\sum_cF_c^*F_c = \sum_cF_cF_c^* = I$, common to all labels, which intertwines the square roots of $A_i \ot h$ and $\Phi(A_i) \ot h$ up to a quadratic error $e_i$ of order $\tfrac{1}{V^2}$. Third, we pass to a single unitary (Theorem~\ref{thm:round}): we use a direct sum of unitary extensions of the polar parts of realizations of the Gaussian random matrix $\sum_cF_c \ot H_c$, with independent GUE matrices $H_c$. Rounding to unitaries through the polar parts of random combinations of matrices also underlies the algorithmic form of the noncommutative Grothendieck inequality of Naor, Regev and Vidick \cite[Figure~1, p.~267]{NRV14}, and embezzlement states were used by Regev and Vidick \cite{RV14} in elementary proofs of Grothendieck theorems for completely bounded norms. Here the coefficients are independent GUE matrices, and the error must be controlled simultaneously for all labels. The expected joint law of two spectral variables of the selfadjoint dilation, seen through the densities, converges to a mixture of explicit laws given by the Poisson kernel of the Chebyshev polynomials of the second kind, with the diagonal and antidiagonal laws at the two endpoint parameters. This allows us to pay for the sign of the Gaussian matrix only where the two spectral variables have opposite signs, and gives a trace norm error at most $31\sqrt{e_i}+\xi$ simultaneously for all $i$, with any prescribed $\xi > 0$, hence, taking $\xi = \tfrac{1}{V}$, of order $\tfrac{1}{V}$, that is of order $|\log\delta|^{-1}$.

\paragraph{Perspective.}
Approximate recovery and approximate sufficiency have been studied intensively since the work of Fawzi and Renner \cite{FR15} on approximate quantum Markov chains; see \cite{JRSWW,CV} and the references therein. Exact representations of the loss of relative entropy by Poisson integrals over a strip have recently been obtained by Yang \cite{Yan26}; the boundary form of his identity is the identity used in Section~\ref{sec:modular}. Robustness of quantum Markov chains and of catalysis has also been examined from other points of view, see Ibinson, Linden and Winter \cite{ILW08}, Majenz, Berta, Dupuis, Renner and Christandl \cite{MBDRC17} for catalytic decoupling, and Son, Ganardi, Minagawa, Buscemi, Lie and Ng \cite{SGMBLN24} for noise-robust catalysis. The comparison of classical statistical experiments in large samples and with catalysts, that is matrix majorization of tuples of probability vectors, has been studied through multivariate extensions of the R\'enyi divergences \cite{FFHT24,VTH25}; see also \cite{BV21} for tuples of quantum states and \cite{vLW26} for the interconversion of quantum experiments by positive trace preserving maps. These works concern the existence of a single map in one direction, possibly after adjoining a catalyst or many copies, and not the implementation of a channel by one catalytic unitary or its stability. We have not found in the literature a quantitative treatment of the simultaneous catalytic implementation of a channel on a finite experiment, although our search was not exhaustive. The modulus $\varpi_k$ is used in the companion paper \cite{ArhD} in a problem of quantum compression. The present paper is independent of it, and of the other companion papers \cite{ArhA,ArhB}.

\paragraph{Structure of the paper.}
Section~\ref{sec:prelim} fixes the conventions (full trace norm, natural logarithms, powers computed on supports), defines experiments, Holevo loss, recovery error, the catalytic unitary distance and the two moduli, and proves their basic properties, the relations between the defects and the exact case. Section~\ref{sec:lower-bound} contains the elementary lower bound and a second obstruction visible in the modular group of the mean state. Section~\ref{sec:modular} proves the exact Mellin identity and constructs the filtered family and the finite catalyst. Section~\ref{sec:rounding} proves the passage to a single unitary. Section~\ref{sec:main} proves the upper bound and the main theorem. Section~\ref{sec:labels} treats classical lists and the dependence on the number of labels. Section~\ref{sec:univcat} concerns universal catalysts. Section~\ref{sec:further} treats three extensions of the main problem. Under a recovery constraint, Theorem~\ref{thm:classical-recovery} shows, by a separate argument, that the modulus $\varpi^{\mathrm{cl}}_k$ of classical lists with classical outputs is bounded below by an absolute constant times $\sqrt{t}$ and above by a constant depending on $k$ times $\sqrt{t}$, for $0 < t < 1$, so that it has the order $\sqrt{t}$ for each fixed $k \geq 2$. When only one of the two lists $X$, $\Phi(X)$ is classical, Theorem~\ref{thm:semiclassical} gives power bounds in terms of the recovery error and of the Holevo loss, whose optimal exponents are not determined; it also shows, by qubit examples, that the admissible exponents are at most $\tfrac{1}{4}$ for the Holevo loss and at most $\tfrac{1}{3}$ for the recovery error, whereas the exponent $\tfrac{1}{2}$ holds for the recovery error when both lists are classical. Finally, Theorem~\ref{thm:von-neumann} shows why the finite-dimensional assumption matters for simultaneous implementation: on the free group factor on two generators, two lists of five faithful normal states carried onto each other by an automorphism cannot be implemented simultaneously by a single unitary with an error less than an absolute positive constant, whatever the auxiliary von Neumann algebra and normal state, and the same holds, with a smaller constant, for two lists of three faithful normal states. For the automorphism used there, this may be read as a quantitative form, for finite lists of states and with auxiliary states, of the fact that an outer automorphism of a full factor is not approximately inner: the free group factor on two generators does not have property $\Gamma$ \cite{MvN43}, that is, it is full, and for a full factor the group of inner automorphisms is closed in the group of automorphisms \cite[Section~1]{HMV19}. 


\section{Preliminaries}
\label{sec:prelim}

\subsection{Conventions}
\label{subsec:conventions}

All Hilbert spaces are complex, with inner products linear in the second variable. Except in Subsection~\ref{subsec:factor}, the input and output systems, environments of the channels under consideration and catalysts are finite-dimensional. The full Fock space of Subsection~\ref{subsec:gaussian} is an auxiliary space used to compute limiting moments. For a Hilbert space $H$ we denote by $\B(H)$ the algebra of bounded linear operators on $H$ and by $I_H$ or $I$ its unit. When $H$ is finite-dimensional, which is the case for all the systems, environments and catalysts outside Subsection~\ref{subsec:factor}, $\B(H)$ is the algebra of all linear operators on $H$, and we denote by $\Tr$ the ordinary, unnormalized, trace. Outside Subsection~\ref{subsec:factor}, the trace $\Tr$, the trace norm and the Hilbert--Schmidt norm are only applied to operators between finite-dimensional spaces. We put $\M_n \ov{\mathrm{def}}{=} \B(\Cbb^n)$. For $x \in \B(H)$ we use the trace norm $\norm{x}_1 \ov{\mathrm{def}}{=} \Tr|x|$, the Hilbert--Schmidt norm $\norm{x}_2 \ov{\mathrm{def}}{=} (\Tr x^*x)^{\frac{1}{2}}$ and the operator norm $\norm{x}$. The trace norm is always the full trace norm, never half of it. The same notation is used for operators between two different spaces. The Hilbert--Schmidt inner product is $\la x,y\ra \ov{\mathrm{def}}{=} \Tr(x^*y)$. We shall use without comment the unitary invariance of these norms, the inequalities $|\Tr(xy)| \leq \norm{x}\norm{y}_1$ and $\norm{xy}_1 \leq \norm{x}_2\norm{y}_2$ (H\"older), and the identity $\norm{x \ot h}_1 = \norm{x}_1$ for a density $h$, which follows from $|x \ot h| = |x| \ot h$.

An operator $x \in \B(H)$ is positive, written $x \geq 0$, if $\la x\xi,\xi\ra \geq 0$ for any $\xi \in H$. For $x \geq 0$ we denote by $\supp x$ its support, that is the orthogonal projection onto the range of $x$, and we say that $x$ is faithful if $\supp x = I_H$, that is if $x$ is invertible. A density on $H$ is a positive operator of trace one, and we denote by $\mathcal{D}(H)$ the set of densities on $H$. For two orthogonal projections $p,q$ we write $p \leq q$ if $pq = p$. If $x \geq 0$ has the spectral decomposition $x = \sum_{\lambda} \lambda E_\lambda$, where $\lambda$ runs over the distinct eigenvalues of $x$ and $E_\lambda$ are the spectral projections, we put for $z \in \Cbb$
\begin{equation}
\label{eq:powers}
 x^z \ov{\mathrm{def}}{=} \sum_{\lambda > 0}\lambda^z E_\lambda
 \quad \text{and} \quad
 \log x \ov{\mathrm{def}}{=} \sum_{\lambda > 0}(\log\lambda) E_\lambda ,
\end{equation}
the sums running over the strictly positive eigenvalues. Thus powers and logarithms are computed on the support and vanish on the kernel. In particular $x^0 = \supp x$, the operator $x^{\i t}$ is a partial isometry with initial and final projection $\supp x$ for $t \in \R$, $x^{z}x^{w} = x^{z+w}$ for $z,w \in \Cbb$, and $\norm{x^{z}} = \norm{x}^{\Re z}$ if $\Re z \geq 0$ and $x \neq 0$. Logarithms are natural logarithms.

For a continuous function $f \co [0,\infty) \to \R$, the map
\begin{equation}
\label{eq:trace-continuity}
 x \mapsto \Tr f(x) \text{ is continuous on the set of positive operators of } \B(H).
\end{equation}
Indeed, let $M > 0$ and $\eta > 0$, and choose by the Weierstrass theorem a real polynomial $q$ with $|f-q| \leq \eta$ on $[0,M]$. For positive operators $x$ with $\norm{x} \leq M$, diagonalizing $x$ gives $|\Tr f(x)-\Tr q(x)| \leq \eta\dim H$, and $x \mapsto \Tr q(x)$ is a polynomial function of the entries of $x$, hence continuous. Thus $x \mapsto \Tr f(x)$ is a uniform limit of continuous functions on $\{x \geq 0 : \norm{x} \leq M\}$ for each $M$.

\paragraph{Channels.}
Let $H$ and $K$ be finite-dimensional Hilbert spaces. A channel $\Phi \co \B(H) \to \B(K)$ is a completely positive linear map which preserves the trace. By \cite[Corollary~2.27]{Wat}, a linear map $\Phi$ is a channel if and only if there exist an integer $N_\Phi \geq 1$ and operators $K_1,\ldots,K_{N_\Phi} \co H \to K$ (Kraus operators) with
\begin{equation}
\label{eq:kraus}
 \Phi(x) = \sum_{\ell=1}^{N_\Phi}K_\ell xK_\ell^* \quad (x \in \B(H))
 \quad \text{and} \quad
 \sum_{\ell=1}^{N_\Phi}K_\ell^*K_\ell = I_H ,
\end{equation}
and if and only if there exist a finite-dimensional Hilbert space $E$ and an isometry $V \co H \to K \ot E$ (Stinespring isometry) with $\Phi(x) = \Tr_E(VxV^*)$. Given Kraus operators one can take $E = \Cbb^{N_\Phi}$ and $V\xi \ov{\mathrm{def}}{=} \sum_{\ell=1}^{N_\Phi} K_\ell\xi \ot e_\ell$, where $(e_\ell)$ is the canonical basis of $\Cbb^{N_\Phi}$. The adjoint of $\Phi$ for the Hilbert--Schmidt inner products is the unital completely positive map
\[
 \Phi^\dagger \co \B(K) \to \B(H), \quad
 \Phi^\dagger(y) \ov{\mathrm{def}}{=} \sum_{\ell=1}^{N_\Phi} K_\ell^*yK_\ell = V^*(y \ot I_E)V ,
\]
which satisfies $\Tr(\Phi(x)y) = \Tr(x\Phi^\dagger(y))$ and $\Phi^\dagger(y^*) = \Phi^\dagger(y)^*$. For any $y \in \B(K)$, expanding the product and using $\sum_\ell K_\ell^*K_\ell = I_H$ gives the identity
\begin{equation}
\label{eq:kraus-schwarz}
 \Phi^\dagger(y^*y)-\Phi^\dagger(y)^*\Phi^\dagger(y)
 = \sum_{\ell=1}^{N_\Phi}\big(yK_\ell-K_\ell\Phi^\dagger(y)\big)^*\big(yK_\ell-K_\ell\Phi^\dagger(y)\big) \geq 0 .
\end{equation}
Indeed, the right-hand side equals
\[
 \sum_\ell K_\ell^*y^*yK_\ell-\Phi^\dagger(y^*)\Phi^\dagger(y)-\Phi^\dagger(y)^*\Phi^\dagger(y)+\Phi^\dagger(y)^*\Big(\sum_\ell K_\ell^*K_\ell\Big)\Phi^\dagger(y) ,
\]
and $\Phi^\dagger(y^*) = \Phi^\dagger(y)^*$.

A channel contracts the trace norm of selfadjoint operators: if $z = z^*$, write $z = z_+-z_-$ with $z_\pm \geq 0$ and $\norm{z}_1 = \Tr z_++\Tr z_-$. Then $\norm{\Phi(z)}_1 \leq \Tr\Phi(z_+)+\Tr\Phi(z_-) = \norm{z}_1$. The set of channels from $\B(H)$ to $\B(K)$ is compact and convex \cite[Proposition~2.28]{Wat}. If $x,y \geq 0$ and $c \geq 0$ satisfy $x \leq cy$, then $\Phi(x) \leq c\Phi(y)$, hence $\supp\Phi(x) \leq \supp\Phi(y)$.

The following lemma allows us to compress a channel to supports. It will be used repeatedly.

\begin{lemma}
\label{lem:support}
Let $\Phi \co \B(H) \to \B(K)$ be a channel with Kraus operators $K_1,\ldots,K_{N_\Phi}$. Let $B \in \B(H)$ be positive, put $B' \ov{\mathrm{def}}{=} \Phi(B)$ and let $p \ov{\mathrm{def}}{=} \supp B$ and $p' \ov{\mathrm{def}}{=} \supp B'$. Then $K_\ell p = p'K_\ell p$ for any $1 \leq \ell \leq N_\Phi$. Consequently, $\Phi(x) = p'\Phi(x)p'$ for any $x \in \B(H)$ with $x = pxp$, and the map
\[
 \Phi_0 \co \B(pH) \to \B(p'K), \quad x \mapsto \Phi(x)
\]
is a channel with Kraus operators $K_\ell|_{pH} \co pH \to p'K$. Moreover, if $x \geq 0$ satisfies $\supp x \leq p$, then $\supp\Phi(x) \leq p'$.
\end{lemma}

\begin{proof}
We have
\[
 0 = \Tr\big((I-p')B'\big) = \sum_{\ell=1}^{N_\Phi}\Tr\big((I-p')K_\ell BK_\ell^*(I-p')\big) = \sum_{\ell=1}^{N_\Phi}\bnorm{(I-p')K_\ell B^{\frac{1}{2}}}_2^2 .
\]
Hence $(I-p')K_\ell B^{\frac{1}{2}} = 0$ for any $\ell$. Since the range of $B^{\frac{1}{2}}$ is $pH$, we deduce that $(I-p')K_\ell p = 0$, that is $K_\ell p = p'K_\ell p$. If $x = pxp$, then $\Phi(x) = \sum_\ell K_\ell pxpK_\ell^* = \sum_\ell p'K_\ell pxpK_\ell^*p' = p'\Phi(x)p'$. In particular $\Phi_0$ takes values in $\B(p'K)$. It is completely positive since it has the Kraus form $x \mapsto \sum_\ell (K_\ell|_{pH})x(K_\ell|_{pH})^*$, and it preserves the trace since $\Phi$ does. Finally, if $x \geq 0$ and $\supp x \leq p$, then $x = pxp$ and $\Phi(x) = p'\Phi(x)p'$, so that $\supp\Phi(x) \leq p'$.
\end{proof}

\paragraph{Entropies and fidelity.}
We use the convention $0\log 0 = 0$. The von Neumann entropy of a density $\rho$ is $S(\rho) \ov{\mathrm{def}}{=} -\Tr\rho\log\rho$. For a density $\rho$ and a positive operator $\sigma$ on the same space, the relative entropy is
\[
 D(\rho\Vert\sigma) \ov{\mathrm{def}}{=} \Tr\rho\log\rho-\Tr\rho\log\sigma
 \quad \text{if } \supp\rho \leq \supp\sigma,
\]
and $D(\rho\Vert\sigma) \ov{\mathrm{def}}{=} +\infty$ otherwise. With the convention \eqref{eq:powers}, both traces are finite when $\supp\rho \leq \supp\sigma$, since then $\rho = q\rho q$ for $q \ov{\mathrm{def}}{=} \supp\sigma$ and $\log\sigma$ is the logarithm of the invertible operator $\sigma|_{qH}$ extended by zero. If $\Phi$ is a channel and $\supp\rho \leq \supp\sigma$, the relative entropy decreases under $\Phi$ (monotonicity, or data processing inequality, due to Lindblad and Uhlmann), see \cite[Theorem~5.35]{Wat}:
\begin{equation}
\label{eq:data-processing}
 D(\Phi(\rho)\Vert\Phi(\sigma)) \leq D(\rho\Vert\sigma) .
\end{equation}
For a fixed positive operator $\sigma$ with support $q$, the function $\rho \mapsto D(\rho\Vert\sigma)$ is continuous on the set of densities $\rho$ with $\supp\rho \leq q$. Indeed $\rho \mapsto \Tr\rho\log\rho$ is continuous by \eqref{eq:trace-continuity} applied to $f(x) = x\log x$, and $\rho \mapsto \Tr(\rho\log\sigma)$ is linear. We put $h_2(x) \ov{\mathrm{def}}{=} -x\log x-(1-x)\log(1-x)$ for $0 \leq x \leq 1$.

For a finite set $\Sigma$, a classical-quantum state on $\Cbb^{\Sigma} \ot K$ is a density of the form $P = \sum_{x \in \Sigma}p_xe_{xx} \ot \rho_x$, where $(p_x)$ is a probability vector, $e_{xx}$ are the diagonal matrix units and $\rho_x \in \mathcal{D}(K)$. We write $L$ for the classical register $\Cbb^\Sigma$, and use the conditional entropy $S(L|K)_P \ov{\mathrm{def}}{=} S(P)-S(\Tr_L P)$ and the mutual information $I(L:K)_P \ov{\mathrm{def}}{=} S(\Tr_K P)+S(\Tr_LP)-S(P)$, with the analogous notation for more registers.

The (root) fidelity of two densities $\rho,\sigma$ on the same space is $F(\rho,\sigma) \ov{\mathrm{def}}{=} \bnorm{\rho^{\frac{1}{2}}\sigma^{\frac{1}{2}}}_1 \in [0,1]$. By the Fuchs--van de Graaf inequality \cite[Theorem~3.33]{Wat}, we have
\begin{equation}
\label{eq:fvdg}
 \norm{\rho-\sigma}_1 \leq 2\sqrt{1-F(\rho,\sigma)^2} .
\end{equation}

\subsection{Finite experiments, Holevo loss and recovery error}
\label{subsec:experiments}

\begin{defi}
\label{defi:experiment}
Let $k \geq 1$ be an integer. A $k$-list, or finite quantum statistical experiment with $k$ labels, on a finite-dimensional Hilbert space $H$ is a family $X = (X_1,\ldots,X_k)$ of densities on $H$. We say that $X$ has size $n$ if $H = \Cbb^n$. When $X$ is the input of a channel we usually write $X = (A_1,\ldots,A_k)$, so that $X_i = A_i$. For a channel $\Phi \co \B(H) \to \B(K)$ we put
\[
 A'_i \ov{\mathrm{def}}{=} \Phi(A_i)
 \quad \text{and} \quad
 \Phi(X) \ov{\mathrm{def}}{=} (A'_1,\ldots,A'_k) .
\]
A prior is a probability vector $\omega = (\omega_1,\ldots,\omega_k)$ with $\omega_i > 0$ for any $1 \leq i \leq k$. We put
\[
 B_\omega \ov{\mathrm{def}}{=} \sum_{i=1}^k\omega_iA_i ,
 \quad B'_\omega \ov{\mathrm{def}}{=} \Phi(B_\omega) = \sum_{i=1}^k\omega_iA'_i ,
\]
and for the uniform prior $\omega_i = \tfrac{1}{k}$ we write $B \ov{\mathrm{def}}{=} \tfrac{1}{k}\sum_{i=1}^kA_i$ and $B' \ov{\mathrm{def}}{=} \Phi(B)$ (the mean densities). The channel $\Phi$ is sufficient for $X$ if there exists a channel $\Psi \co \B(K) \to \B(H)$ such that $\Psi(A'_i) = A_i$ for any $1 \leq i \leq k$.
\end{defi}

The notion of sufficiency is due to Petz \cite{Pet86,Pet88}; we refer to \cite{JP} for its many characterizations. Since $\omega_iA_i \leq B_\omega$, we have $A_i \leq \omega_i^{-1}B_\omega$, hence $\supp A_i \leq \supp B_\omega$ and $\supp A'_i \leq \supp B'_\omega$. Note that $\supp B_\omega = \supp B$, since a sum of positive operators has the join of their supports as support. Thus all the relative entropies in the next definition are finite. The same formulas for the averaged Holevo quantities extend to a probability vector with zero entries by first discarding the corresponding labels. Vanishing of such a loss need only give recovery on the remaining labels. For example, take two orthogonal pure states and a constant channel. The loss for the weights $(1,0)$ is zero, although the two different inputs cannot both be recovered from their common output.

\begin{defi}
\label{defi:defects}
Let $X = (A_1,\ldots,A_k)$ be a $k$-list on $H$, let $\Phi \co \B(H) \to \B(K)$ be a channel and let $\omega$ be a prior.
\begin{enumerate}
\item The Holevo quantity of $X$ for the prior $\omega$ is
\[
 \chi^\omega(X) \ov{\mathrm{def}}{=} \sum_{i=1}^k\omega_iD(A_i\Vert B_\omega) .
\]
\item The Holevo loss of $\Phi$ on $X$ for the prior $\omega$ and its components are
\[
 \delta_i^\omega(X,\Phi) \ov{\mathrm{def}}{=} D(A_i\Vert B_\omega)-D(A'_i\Vert B'_\omega) ,
 \quad
 \delta^\omega(X,\Phi) \ov{\mathrm{def}}{=} \sum_{i=1}^k\omega_i\delta_i^\omega(X,\Phi) = \chi^\omega(X)-\chi^\omega(\Phi(X)) .
\]
For the uniform prior we write $\chi(X)$, $\delta_i(X,\Phi)$ and $\delta(X,\Phi) = \tfrac{1}{k}\sum_{i=1}^k\delta_i(X,\Phi)$.
\item For two $k$-lists $X$ on $H$ and $Y$ on $K$, the deficiency of $X$ with respect to $Y$ is
\[
 \mathfrak{d}(X,Y) \ov{\mathrm{def}}{=} \min_{\Theta}\max_{1 \leq i \leq k}\norm{\Theta(X_i)-Y_i}_1 ,
\]
the minimum running over the channels $\Theta \co \B(H) \to \B(K)$. The Le Cam distance is $\Delta(X,Y) \ov{\mathrm{def}}{=} \max\{\mathfrak{d}(X,Y),\mathfrak{d}(Y,X)\}$.
\item The recovery error of $\Phi$ on $X$ and its version weighted by $\omega$ are
\begin{align*}
 r(X,\Phi) &\ov{\mathrm{def}}{=} \mathfrak{d}(\Phi(X),X) = \min_\Psi\max_{1 \leq i \leq k}\norm{\Psi(A'_i)-A_i}_1 ,\\
 r^\omega(X,\Phi) &\ov{\mathrm{def}}{=} \min_\Psi\sum_{i=1}^k\omega_i\norm{\Psi(A'_i)-A_i}_1 ,
\end{align*}
the minima running over the channels $\Psi \co \B(K) \to \B(H)$.
\end{enumerate}
When $X$ and $\Phi$ are fixed we simply write $\delta_i^\omega$, $\delta^\omega$, $\delta_i$, $\delta$, $r$ and $r^\omega$.
\end{defi}

The minima in 3.~and 4.~are attained, since the set of channels between two fixed matrix algebras is compact and the functions minimized are continuous. In particular, $r(X,\Phi) = 0$ if and only if $\Phi$ is sufficient for $X$. We have $r^\omega \leq r \leq 2$. Since $\Phi$ itself realizes $\mathfrak{d}(X,\Phi(X)) = 0$, we also have $\Delta(X,\Phi(X)) = \mathfrak{d}(\Phi(X),X) = r(X,\Phi)$. The identity $\chi^\omega(X) = S(B_\omega)-\sum_i\omega_iS(A_i)$ follows from $\Tr(A_i\log A_i) = -S(A_i)$ and $\sum_i\omega_i\Tr(A_i\log B_\omega) = \Tr(B_\omega\log B_\omega)$. By \eqref{eq:data-processing} applied to $\rho = A_i$ and $\sigma = B_\omega$, we have $\delta_i^\omega \geq 0$ for any $i$, and in particular
\begin{equation}
\label{eq:delta-max}
 \max_{1 \leq i \leq k}\delta_i(X,\Phi) \leq \sum_{i=1}^k\delta_i(X,\Phi) = k\delta(X,\Phi) .
\end{equation}
Note that $\delta^\omega(X,\Phi)$, $r(X,\Phi)$ and $r^\omega(X,\Phi)$ depend on $\Phi$ only through the output list $\Phi(X)$. An exact integral formula for $\delta_i^\omega$, which gives another proof of $\delta_i^\omega \geq 0$, is established in Lemma~\ref{lem:mellin} below when $A_i$ is faithful on the support of $B_\omega$, and for every $i$ in the paragraph following its proof, part (c) (see also \cite{Yan26}).

\subsection{The catalytic unitary distance}
\label{subsec:du}

\begin{defi}
\label{defi:du}
Let $k \geq 1$. Let $X = (X_1,\ldots,X_k)$ be a $k$-list of size $n$ and $Y = (Y_1,\ldots,Y_k)$ a $k$-list of size $n'$. Put $n_0 \ov{\mathrm{def}}{=} \max(n,n')$ and extend both lists by zero to the size $n_0$, that is replace $X_i$ by $X_i \oplus 0_{n_0-n}$ and $Y_i$ by $Y_i \oplus 0_{n_0-n'}$, keeping the same notation. A comparison of $X$ with $Y$ is a pair $(h,U)$ where $h \in \mathcal{D}(\Cbb^a)$ is a density for some integer $a \geq 1$, called the auxiliary density or catalyst, and $U$ is a unitary of $\Cbb^{n_0} \ot \Cbb^a$. Its errors are the numbers
\[
 \epsi_i(h,U) \ov{\mathrm{def}}{=} \norm{U(X_i \ot h)U^*-Y_i \ot h}_1 ,
 \quad 1 \leq i \leq k .
\]
The catalytic unitary distance of $X$ and $Y$ is
\[
 d_{\mathrm{u}}(X,Y) \ov{\mathrm{def}}{=} \inf_{(h,U)}\max_{1 \leq i \leq k}\epsi_i(h,U) ,
\]
the infimum running over all integers $a \geq 1$, all densities $h \in \mathcal{D}(\Cbb^a)$ and all unitaries $U$ of $\Cbb^{n_0} \ot \Cbb^a$. For a fixed density $h$, we denote by $d_h(X,Y)$ the same infimum over the unitaries only.
\end{defi}

Several features of this definition should be emphasized. The same auxiliary density $h$ and the same unitary $U$ are used for all the labels; this is the simultaneity in the title. The output is compared with the product of $Y_i$ and the original auxiliary density, so that the catalyst must be returned, up to the error, in the same state, jointly with the system. The trace norm tests the whole product, and no locality, purification or exactness constraint is imposed on $U$. There is no restriction on the auxiliary dimension $a$, and the infimum need not be attained (Proposition~\ref{prop:basic}). Since all the operators involved are densities, $0 \leq d_{\mathrm{u}}(X,Y) \leq 2$. If $Y$ has the same size as $X$, the comparison $(1,I)$ with $1 \in \mathcal{D}(\Cbb)$ shows that $d_{\mathrm{u}}(X,Y) \leq \max_i\norm{X_i-Y_i}_1$. For $k = 1$ the distance vanishes identically by Lemma~\ref{lem:sorting} below: this is the embezzlement phenomenon of van Dam and Hayden \cite{DH}. Thus the whole content of the distance lies in simultaneity for $k \geq 2$, and we stress that a list $X$ and its image $\Phi(X)$ may be far apart for $d_{\mathrm{u}}$ although each single density $X_i$ can be embezzled into $\Phi(X_i)$ with arbitrary precision.

The following lemma shows that the infimum does not change if the two lists are embedded isometrically into larger spaces, possibly after tensoring with the auxiliary density.

\begin{lemma}
\label{lem:qpad}
Let $X$ and $Y$ be $k$-lists of sizes $n$ and $n'$, let $h \in \mathcal{D}(\Cbb^a)$ be a density and let $\mathcal{K},\mathcal{K}'$ be finite-dimensional Hilbert spaces of the same dimension. Let $\alpha \co \Cbb^n \ot \Cbb^a \to \mathcal{K}$ and $\beta \co \Cbb^{n'} \ot \Cbb^a \to \mathcal{K}'$ be isometries and let $U \co \mathcal{K} \to \mathcal{K}'$ be a unitary. Then there exists a comparison $(h',W)$ of $X$ with $Y$ such that
\[
 \epsi_i(h',W) = \bnorm{U\alpha(X_i \ot h)\alpha^*U^*-\beta(Y_i \ot h)\beta^*}_1
 \quad (1 \leq i \leq k) .
\]
In particular $d_{\mathrm{u}}(X,Y) \leq \max_{1 \leq i \leq k}\norm{U\alpha(X_i \ot h)\alpha^*U^*-\beta(Y_i \ot h)\beta^*}_1$.
\end{lemma}

\begin{proof}
Put $n_0 \ov{\mathrm{def}}{=} \max(n,n')$ and let $\iota \co \Cbb^n \to \Cbb^{n_0}$ and $\iota' \co \Cbb^{n'} \to \Cbb^{n_0}$ be the inclusions onto the first coordinates. Choose an integer $c \geq 1$ with $n_0ac \geq \dim\mathcal{K}$, let $e_1$ be the first basis vector of $\Cbb^c$, and put $h' \ov{\mathrm{def}}{=} h \ot e_1e_1^* \in \mathcal{D}(\Cbb^a \ot \Cbb^c)$. The map $\alpha(\xi) \mapsto (\iota \ot I_{\Cbb^a})(\xi) \ot e_1$, $\xi \in \Cbb^n \ot \Cbb^a$, is an isometry from the range of $\alpha$ into $\Cbb^{n_0} \ot \Cbb^a \ot \Cbb^c$. Since $n_0ac-na \geq \dim\mathcal{K}-na$, it extends to an isometry $V \co \mathcal{K} \to \Cbb^{n_0} \ot \Cbb^a \ot \Cbb^c$. In the same way we obtain an isometry $V' \co \mathcal{K}' \to \Cbb^{n_0} \ot \Cbb^a \ot \Cbb^c$ with $V'\beta(\eta) = (\iota' \ot I_{\Cbb^a})(\eta) \ot e_1$ for $\eta \in \Cbb^{n'} \ot \Cbb^a$. The operator $V'UV^*$ restricts to a unitary from the range of $V$ onto the range of $V'$, and these ranges have the same dimension. Hence it extends to a unitary $W$ of $\Cbb^{n_0} \ot \Cbb^a \ot \Cbb^c$, which we regard as a unitary of $\Cbb^{n_0} \ot \Cbb^{ac}$. We have
\[
 W\big((\iota X_i\iota^*) \ot h'\big)W^* = WV\alpha(X_i \ot h)\alpha^*V^*W^* = V'U\alpha(X_i \ot h)\alpha^*U^*V'^*
\]
and $(\iota'Y_i\iota'^*) \ot h' = V'\beta(Y_i \ot h)\beta^*V'^*$. Since $V'$ is an isometry, the trace norm of the difference of these two operators equals $\norm{U\alpha(X_i \ot h)\alpha^*U^*-\beta(Y_i \ot h)\beta^*}_1$ for any $1 \leq i \leq k$. Thus $(h',W)$ is the required comparison of $X$ with $Y$. This proves the lemma.
\end{proof}

In particular, if $\iota_1 \co \Cbb^n \to \Cbb^{m}$ and $\iota_2 \co \Cbb^{n'} \to \Cbb^{m'}$ are isometries, then
\begin{equation}
\label{eq:du-isometric}
 d_{\mathrm{u}}\big((\iota_1X_i\iota_1^*)_{i},(\iota_2Y_i\iota_2^*)_{i}\big) = d_{\mathrm{u}}(X,Y) .
\end{equation}
Indeed, put $\tilde X_i \ov{\mathrm{def}}{=} \iota_1X_i\iota_1^*$ and $\tilde Y_i \ov{\mathrm{def}}{=} \iota_2Y_i\iota_2^*$. Let $(h,U)$ be a comparison of $\tilde X$ with $\tilde Y$ in the size $m_0 \ov{\mathrm{def}}{=} \max(m,m')$, with $h \in \mathcal{D}(\Cbb^a)$, and let $j \co \Cbb^m \to \Cbb^{m_0}$, $j' \co \Cbb^{m'} \to \Cbb^{m_0}$ be the inclusions as first coordinates. Lemma~\ref{lem:qpad} applied to $\alpha \ov{\mathrm{def}}{=} (j\iota_1) \ot I_{\Cbb^a}$, $\beta \ov{\mathrm{def}}{=} (j'\iota_2) \ot I_{\Cbb^a}$ and $U$ gives $d_{\mathrm{u}}(X,Y) \leq \max_i\epsi_i(h,U)$, hence $d_{\mathrm{u}}(X,Y) \leq d_{\mathrm{u}}(\tilde X,\tilde Y)$. Conversely, let $(h,U)$ be a comparison of $X$ with $Y$ in the size $n_0 = \max(n,n')$, with $h \in \mathcal{D}(\Cbb^a)$. Put $N \ov{\mathrm{def}}{=} \max(m,m',n_0)$ and let $j_0 \co \Cbb^{n_0} \to \Cbb^N$, $j \co \Cbb^m \to \Cbb^N$ and $j' \co \Cbb^{m'} \to \Cbb^N$ be the inclusions as first coordinates. Choose unitaries $R_1,R_2$ of $\Cbb^N$ such that $R_1j\iota_1$ and $R_2j'\iota_2$ are the inclusions of $\Cbb^n$ and $\Cbb^{n'}$ as first coordinates; they exist since partial isometries between subspaces of equal dimension extend to unitaries. Let $U_0$ be the unitary of $\Cbb^N \ot \Cbb^a$ which acts as $U$ on $j_0(\Cbb^{n_0}) \ot \Cbb^a$ and as the identity on its orthogonal complement, and put $\tilde U \ov{\mathrm{def}}{=} (R_2^* \ot I)U_0(R_1 \ot I)$. Put $\alpha \ov{\mathrm{def}}{=} j \ot I_{\Cbb^a}$ and $\beta \ov{\mathrm{def}}{=} j' \ot I_{\Cbb^a}$. Since $R_1j\iota_1 = j_0\iota$ and $R_2j'\iota_2 = j_0\iota'$, where $\iota,\iota'$ denote the inclusions of $\Cbb^n,\Cbb^{n'}$ into $\Cbb^{n_0}$ as first coordinates, and since $U_0(j_0 \ot I) = (j_0 \ot I)U$, we obtain
\[
 \tilde U\alpha(\tilde X_i \ot h)\alpha^*\tilde U^*-\beta(\tilde Y_i \ot h)\beta^* = (R_2^* \ot I)\Big(j_0 \ot I\Big)\big(U(X_i \ot h)U^*-Y_i \ot h\big)\Big(j_0 \ot I\Big)^*(R_2 \ot I) ,
\]
where $X_i,Y_i$ are extended by zero to the size $n_0$ on the right-hand side. Its trace norm is $\epsi_i(h,U)$. Lemma~\ref{lem:qpad} for the lists $\tilde X,\tilde Y$ gives $d_{\mathrm{u}}(\tilde X,\tilde Y) \leq \max_i\epsi_i(h,U)$, hence $d_{\mathrm{u}}(\tilde X,\tilde Y) \leq d_{\mathrm{u}}(X,Y)$. More precisely, the argument shows that every comparison of one of the two pairs of lists yields a comparison of the other pair with the same errors, label by label. Thus $d_{\mathrm{u}}$ depends only on the lists up to separate isometric embeddings of the input and output spaces. We may therefore define $d_{\mathrm{u}}(X,Y)$ for lists on arbitrary finite-dimensional Hilbert spaces $H$ and $K$ by choosing orthonormal bases, and Lemma~\ref{lem:qpad} holds with $\Cbb^n,\Cbb^{n'}$ replaced by $H,K$.

\begin{lemma}
\label{lem:qtriangle}
The function $d_{\mathrm{u}}$ is symmetric and satisfies the triangle inequality on $k$-lists of densities of arbitrary sizes.
\end{lemma}

\begin{proof}
Symmetry follows by replacing $U$ by $U^*$, since $\norm{U(X_i \ot h)U^*-Y_i \ot h}_1 = \norm{X_i \ot h-U^*(Y_i \ot h)U}_1$. Let $X,Y,Z$ be $k$-lists. By \eqref{eq:du-isometric} we may extend all of them by zero to a common size $n_0$. Let $h \in \mathcal{D}(\Cbb^a)$, $U$ a unitary of $\Cbb^{n_0} \ot \Cbb^a$ and $h' \in \mathcal{D}(\Cbb^{a'})$, $U'$ a unitary of $\Cbb^{n_0} \ot \Cbb^{a'}$. On $\Cbb^{n_0} \ot \Cbb^a \ot \Cbb^{a'}$ let $U_1$ act as $U$ on the first two factors and as the identity on the third, and let $U_2$ act as $U'$ on the first and the third factors and as the identity on the second. Since tensoring with a density preserves the trace norm, we obtain for $1 \leq i \leq k$
\begin{align*}
 \MoveEqLeft \bnorm{U_2U_1(X_i \ot h \ot h')U_1^*U_2^*-Z_i \ot h \ot h'}_1 \\
 &\leq \bnorm{U_2\big(U_1(X_i \ot h \ot h')U_1^*-Y_i \ot h \ot h'\big)U_2^*}_1
 +\bnorm{U_2(Y_i \ot h \ot h')U_2^*-Z_i \ot h \ot h'}_1 \\
 &= \bnorm{U(X_i \ot h)U^*-Y_i \ot h}_1+\bnorm{U'(Y_i \ot h')U'^*-Z_i \ot h'}_1 .
\end{align*}
Thus $(h \ot h',U_2U_1)$, regarded as a comparison in $\Cbb^{n_0} \ot \Cbb^{aa'}$, has errors bounded by the sums of the errors of the two comparisons. Taking infima proves $d_{\mathrm{u}}(X,Z) \leq d_{\mathrm{u}}(X,Y)+d_{\mathrm{u}}(Y,Z)$.
\end{proof}

We shall use the harmonic densities of van Dam and Hayden \cite[(2)]{DH}. For any integer $l \geq 1$ put
\begin{equation}
\label{eq:harmonic}
 H_l \ov{\mathrm{def}}{=} \sum_{j=1}^{l}\frac{1}{j}
 \quad \text{and} \quad
 h_l \ov{\mathrm{def}}{=} \diag\bigg(\frac{1}{H_l},\frac{1}{2H_l},\ldots,\frac{1}{lH_l}\bigg) \in \mathcal{D}(\Cbb^l) .
\end{equation}
(In \cite[(2)]{DH} the square roots of these numbers are the Schmidt coefficients of the embezzling state.) Note that $H_l \geq \log(l+1)$, by comparison of the sum with $\int_1^{l+1}\tfrac{\d x}{x}$.

\begin{lemma}
\label{lem:sorting}
Let $d \geq 1$ and $l \geq 1$ be integers and let $\rho,\rho' \in \mathcal{D}(\Cbb^d)$. There exists a unitary $W$ of $\Cbb^d \ot \Cbb^l$ such that
\begin{equation}
\label{eq:sorting}
 \bnorm{W(\rho \ot h_l)W^*-\rho' \ot h_l}_1 \leq \frac{4(d-1)}{H_l} .
\end{equation}
\end{lemma}

The same estimate is used in the companion paper \cite[Lemma~7.1]{ArhA}; we include the proof to keep the present paper self-contained.

\begin{proof}
We first compare $\rho \ot h_l$ with $e_{11} \ot h_l$, where $e_{11} \in \M_d$ is a rank one projection. Let $p_1,\ldots,p_d \geq 0$ be the eigenvalues of $\rho$, so that $\sum_{i=1}^{d}p_i = 1$. The eigenvalues of $\rho \ot h_l$ are the numbers $\tfrac{p_i}{jH_l}$, where $1 \leq i \leq d$ and $1 \leq j \leq l$, counted with multiplicity. For any $t > 0$ the number of these eigenvalues which are greater than or equal to $t$ is
\[
 \sum_{i=1}^{d}\card\Big\{j \in \{1,\ldots,l\} : j \leq \frac{p_i}{tH_l}\Big\}
 \leq \sum_{i=1}^{d}\frac{p_i}{tH_l}
 = \frac{1}{tH_l} .
\]
Indeed, $\tfrac{p_i}{jH_l} \geq t$ if and only if $j \leq \tfrac{p_i}{tH_l}$, and, for every real number $y \geq 0$, the set $\{j \in \{1,\ldots,l\} : j \leq y\}$ is contained in $\{1,\ldots,\lfloor y\rfloor\}$ and therefore has at most $\lfloor y\rfloor \leq y$ elements. Let $\lambda_1 \geq \lambda_2 \geq \cdots \geq \lambda_{dl}$ be these eigenvalues in decreasing order. For any $q \in \{1,\ldots,dl\}$ with $\lambda_q > 0$, at least $q$ eigenvalues, namely $\lambda_1,\ldots,\lambda_q$, are greater than or equal to $\lambda_q$, so that the previous count with $t = \lambda_q$ gives $q \leq \tfrac{1}{\lambda_q H_l}$. Consequently $\lambda_q \leq \tfrac{1}{qH_l}$ for any $q \in \{1,\ldots,dl\}$, the inequality being trivial if $\lambda_q = 0$. The eigenvalues of $e_{11} \ot h_l$ in decreasing order are $\mu_q \ov{\mathrm{def}}{=} \tfrac{1}{qH_l}$ for $1 \leq q \leq l$ and $\mu_q \ov{\mathrm{def}}{=} 0$ for $l < q \leq dl$. Let $W_0$ be a unitary which sends an orthonormal eigenbasis of $\rho \ot h_l$, ordered by decreasing eigenvalues, onto an orthonormal eigenbasis of $e_{11} \ot h_l$ ordered in the same way. In other words, there exist an orthonormal basis $(\xi_q)_{1 \leq q \leq dl}$ of $\Cbb^d \ot \Cbb^l$ with $(\rho \ot h_l)\xi_q = \lambda_q\xi_q$ and an orthonormal basis $(\zeta_q)_{1 \leq q \leq dl}$ of $\Cbb^d \ot \Cbb^l$ with $(e_{11} \ot h_l)\zeta_q = \mu_q\zeta_q$ for any $q$, such that $W_0\xi_q = \zeta_q$ for any $q$. Then
\[
 W_0(\rho \ot h_l)W_0^* = \sum_{q=1}^{dl}\lambda_q\zeta_q\zeta_q^*
 \quad\text{and}\quad
 e_{11} \ot h_l = \sum_{q=1}^{dl}\mu_q\zeta_q\zeta_q^*
\]
are diagonal in the same orthonormal basis, so that the trace norm of their difference is $\sum_{q=1}^{dl}|\mu_q-\lambda_q|$. Since $\mu_q-\lambda_q \geq 0$ for $q \leq l$ and since both sequences have sum one, so that $\sum_{q=1}^{l}(\mu_q-\lambda_q) = 1-\sum_{q=1}^{l}\lambda_q = \sum_{q=l+1}^{dl}\lambda_q$, we obtain
\[
 \bnorm{W_0(\rho \ot h_l)W_0^*-e_{11} \ot h_l}_1
 = \sum_{q=1}^{l}(\mu_q-\lambda_q)+\sum_{q=l+1}^{dl}\lambda_q
 = 2\sum_{q=l+1}^{dl}\lambda_q .
\]
We bound the last sum. Put $a \ov{\mathrm{def}}{=} \lfloor \tfrac{l}{d} \rfloor$; if $a = 0$, then $H_a = \sum_{j=1}^{a}\tfrac{1}{j}$ is the empty sum, equal to $0$. The $da \leq l$ eigenvalues $\tfrac{p_i}{jH_l}$ with $1 \leq i \leq d$ and $1 \leq j \leq a$ have total mass $\sum_{i=1}^{d}p_i\sum_{j=1}^{a}\tfrac{1}{jH_l} = \tfrac{H_a}{H_l}$. The sum of the $l$ largest eigenvalues is at least the sum of any $l$ of them, hence at least $\tfrac{H_a}{H_l}$, as we see by choosing these $da$ eigenvalues and $l-da$ further ones, which are nonnegative. Hence
\[
 \sum_{q=l+1}^{dl}\lambda_q
 = 1-\sum_{q=1}^{l}\lambda_q
 \leq 1-\frac{H_a}{H_l}
 = \frac{1}{H_l}\sum_{j=a+1}^{l}\frac{1}{j}
 \leq \frac{l-a}{(a+1)H_l} ,
\]
since the last sum has $l-a$ terms, each at most $\tfrac{1}{a+1}$. Since $l$ and $d(a+1)$ are integers with $l < d(a+1)$, which holds because $a+1 > \tfrac{l}{d}$ by definition of the integer part, we have $l \leq d(a+1)-1$, that is
\[
 l-a \leq d(a+1)-1-a = (d-1)(a+1) .
\]
Consequently
\[
 \sum_{q=l+1}^{dl}\lambda_q \leq \frac{(d-1)(a+1)}{(a+1)H_l} = \frac{d-1}{H_l} ,
\]
and we conclude that $\norm{W_0(\rho \ot h_l)W_0^*-e_{11} \ot h_l}_1 \leq \tfrac{2(d-1)}{H_l}$. The same bound holds for $\rho'$ with some unitary $W_0'$. Then $W \ov{\mathrm{def}}{=} W_0'^*W_0$ satisfies \eqref{eq:sorting} by the triangle inequality and the unitary invariance of the trace norm. Indeed, since $W(\rho \ot h_l)W^*-\rho' \ot h_l = W_0'^*\big(W_0(\rho \ot h_l)W_0^*-W_0'(\rho' \ot h_l)W_0'^*\big)W_0'$, we have
\begin{align*}
 \MoveEqLeft \bnorm{W(\rho \ot h_l)W^*-\rho' \ot h_l}_1
 = \bnorm{W_0(\rho \ot h_l)W_0^*-W_0'(\rho' \ot h_l)W_0'^*}_1 \\
 &\leq \bnorm{W_0(\rho \ot h_l)W_0^*-e_{11} \ot h_l}_1+\bnorm{e_{11} \ot h_l-W_0'(\rho' \ot h_l)W_0'^*}_1 \\
 &\leq \frac{2(d-1)}{H_l}+\frac{2(d-1)}{H_l} = \frac{4(d-1)}{H_l} .
\end{align*}
\end{proof}

The proof gives a better dependence on $d$. Assume first that $l \geq d$. Then $a = \lfloor\tfrac{l}{d}\rfloor \geq 1$. Since $\tfrac{1}{j} \leq \int_{j-1}^{j}\tfrac{\d x}{x}$ for any integer $j \geq 2$, comparing the sum with an integral gives $\sum_{j=a+1}^{l}\tfrac{1}{j} \leq \int_a^l\tfrac{\d x}{x} = \log\tfrac{l}{a}$. Since $l < d(a+1)$ and $\tfrac{a+1}{a} \leq 2$, we get $\log\tfrac{l}{a} < \log\tfrac{d(a+1)}{a} \leq \log(2d)$. Hence the estimate $\sum_{q=l+1}^{dl}\lambda_q \leq \tfrac{1}{H_l}\sum_{j=a+1}^{l}\tfrac{1}{j}$ of the proof gives $\sum_{q=l+1}^{dl}\lambda_q \leq \tfrac{\log(2d)}{H_l}$, the first step gives $\norm{W_0(\rho \ot h_l)W_0^*-e_{11} \ot h_l}_1 \leq \tfrac{2\log(2d)}{H_l}$, the same bound holds for $\rho'$ and $W_0'$, and the unitary $W = W_0'^*W_0$ of the proof satisfies \eqref{eq:sorting} with $4\log(2d)$ in place of $4(d-1)$. Now, we turn to the case $l < d$, so that $d \geq 2$. Then the left-hand side of \eqref{eq:sorting} is at most $2$ for every unitary $W$, since it is the trace norm of a difference of two densities. On the other hand, the comparison with $\int_1^l\tfrac{\d x}{x}$ gives $H_l \leq 1+\log l$, and $l < d$ and $2\log 2 > 1$ give
\[
 H_l \leq 1+\log l < 1+\log d < 2\log 2+2\log d = 2\log(2d) ,
\]
so that $\tfrac{4\log(2d)}{H_l} > 2$. Therefore, for all integers $d,l \geq 1$, the unitary $W$ constructed in the proof satisfies
\[
 \bnorm{W(\rho \ot h_l)W^*-\rho' \ot h_l}_1 \leq \frac{4\min(d-1,\log(2d))}{H_l} .
\]
This is of the order $\tfrac{\log d}{\log l}$ of the estimate \cite[(7)]{DH}.

For two densities $\rho \in \mathcal{D}(\Cbb^n)$ and $\rho' \in \mathcal{D}(\Cbb^{n'})$, extended by zero to the size $d \ov{\mathrm{def}}{=} \max(n,n')$, Lemma~\ref{lem:sorting} gives $d_{\mathrm{u}}((\rho),(\rho')) \leq \inf_l\tfrac{4(d-1)}{H_l} = 0$. This is the case $k = 1$ mentioned above.

\begin{prop}
\label{prop:basic}
Let $X$ be a $k$-list on $H$ and $Y$ a $k$-list on $K$.
\begin{enumerate}
\item For every comparison $(h,U)$ of $X$ with $Y$ there exist channels $\Theta \co \B(H) \to \B(K)$ and $\Psi \co \B(K) \to \B(H)$ such that $\norm{\Theta(X_i)-Y_i}_1 \leq \epsi_i(h,U)$ and $\norm{\Psi(Y_i)-X_i}_1 \leq \epsi_i(h,U)$ for any $1 \leq i \leq k$. Consequently
\[
 \Delta(X,Y) \leq d_{\mathrm{u}}(X,Y) \leq 2 .
\]
In particular, for a channel $\Phi \co \B(H) \to \B(K)$ we have $r(X,\Phi) \leq d_{\mathrm{u}}(X,\Phi(X))$.
\item If $\tilde X$ is a $k$-list on $H$ and $\tilde Y$ a $k$-list on $K$, then
\[
 |d_{\mathrm{u}}(X,Y)-d_{\mathrm{u}}(\tilde X,\tilde Y)| \leq \max_{1 \leq i \leq k}\norm{X_i-\tilde X_i}_1+\max_{1 \leq i \leq k}\norm{Y_i-\tilde Y_i}_1 .
\]
\item The infimum defining $d_{\mathrm{u}}$ need not be attained: for $X = (1)$ with $1 \in \mathcal{D}(\Cbb)$ and $Y = (\tfrac{1}{2}I_2)$ we have $d_{\mathrm{u}}(X,Y) = 0$, but $\epsi_1(h,U) > 0$ for every comparison $(h,U)$.
\end{enumerate}
\end{prop}

\begin{proof}
1. By \eqref{eq:du-isometric} we may assume that $H = \Cbb^n$, $K = \Cbb^{n'}$ and that $(h,U)$ is a comparison in the size $n_0 = \max(n,n')$ with $h \in \mathcal{D}(\Cbb^a)$. Let $\iota \co \Cbb^n \to \Cbb^{n_0}$ and $\iota' \co \Cbb^{n'} \to \Cbb^{n_0}$ be the inclusions as first coordinates. Fix a density $\tau \in \mathcal{D}(\Cbb^n)$ and define
\[
 \Xi \co \M_{n_0} \to \M_n , \quad \Xi(w) \ov{\mathrm{def}}{=} \iota^*w\iota+\Tr\big((I-\iota\iota^*)w\big)\tau .
\]
This map is completely positive as a sum of two completely positive maps, and it preserves the trace since $\Tr(\iota^*w\iota) = \Tr(\iota\iota^*w)$. It satisfies $\Xi(\iota x\iota^*) = x$ for any $x \in \M_n$. The map
\[
 \Psi \co \M_{n'} \to \M_n , \quad \Psi(z) \ov{\mathrm{def}}{=} \Xi\big((\Id \ot \Tr)\big(U^*(\iota'z\iota'^* \ot h)U\big)\big)
\]
is a channel as a composition of channels. Since $(\Id \ot \Tr)(\iota X_i\iota^* \ot h) = \iota X_i\iota^*$, we have
\[
 \Psi(Y_i)-X_i = \Xi\Big((\Id \ot \Tr)\big(U^*(\iota'Y_i\iota'^* \ot h)U-\iota X_i\iota^* \ot h\big)\Big) .
\]
The operator inside is selfadjoint, the partial trace and $\Xi$ are channels, and channels contract the trace norm of selfadjoint operators. Hence
\[
 \norm{\Psi(Y_i)-X_i}_1 \leq \bnorm{U^*(\iota'Y_i\iota'^* \ot h)U-\iota X_i\iota^* \ot h}_1 = \bnorm{\iota'Y_i\iota'^* \ot h-U(\iota X_i\iota^* \ot h)U^*}_1 = \epsi_i(h,U) .
\]
Interchanging the roles of $X$ and $Y$ and replacing $U$ by $U^*$ gives $\Theta$. Taking the infimum over the comparisons gives $\mathfrak{d}(X,Y) \leq d_{\mathrm{u}}(X,Y)$ and $\mathfrak{d}(Y,X) \leq d_{\mathrm{u}}(X,Y)$. For $Y = \Phi(X)$ we have $r(X,\Phi) = \mathfrak{d}(\Phi(X),X)$. The bound $d_{\mathrm{u}} \leq 2$ was observed after Definition~\ref{defi:du}.

2. We may assume that the four lists are extended by zero to a common size. For any comparison $(h,U)$ and any $i$, the triangle inequality and $\norm{z \ot h}_1 = \norm{z}_1$ give
\[
 \bnorm{U(X_i \ot h)U^*-Y_i \ot h}_1 \leq \bnorm{U(\tilde X_i \ot h)U^*-\tilde Y_i \ot h}_1+\norm{X_i-\tilde X_i}_1+\norm{Y_i-\tilde Y_i}_1 .
\]
Taking the maximum over $i$ and the infimum over $(h,U)$, and then interchanging the roles of the lists, proves the assertion.

3. By Lemma~\ref{lem:sorting} with $d = 2$, $\rho = e_{11}$ (the zero extension of $X_1$) and $\rho' = \tfrac{1}{2}I_2$, we have $d_{\mathrm{u}}(X,Y) = 0$. Let $(h,U)$ be a comparison in the size $n_0 = 2$ with $h \in \mathcal{D}(\Cbb^a)$ and let $\lambda > 0$ be the largest eigenvalue of $h$. The largest eigenvalue of $U(e_{11} \ot h)U^*$ is $\lambda$, whereas that of $\tfrac{1}{2}I_2 \ot h$ is $\tfrac{\lambda}{2}$. These two positive operators are therefore different, so that $\epsi_1(h,U) > 0$.
\end{proof}

\subsection{The two moduli of stability}
\label{subsec:moduli}

\begin{defi}
\label{defi:moduli}
Let $k \geq 1$ be an integer and $t \geq 0$. We put
\begin{align*}
 W_k(t) &\ov{\mathrm{def}}{=} \sup\big\{d_{\mathrm{u}}(X,\Phi(X)) : \delta(X,\Phi) \leq t\big\} ,\\
 \varpi_k(t) &\ov{\mathrm{def}}{=} \sup\big\{d_{\mathrm{u}}(X,\Phi(X)) : r(X,\Phi) \leq t\big\} ,
\end{align*}
where both suprema run over all integers $n,n' \geq 1$, all $k$-lists $X$ of size $n$ and all channels $\Phi \co \M_n \to \M_{n'}$ satisfying the indicated constraint.
\end{defi}

Both suprema run over nonempty sets, since the identity channel gives $\delta = r = 0$. The functions $W_k$ and $\varpi_k$ take values in $[0,2]$ and are nondecreasing. By Lemma~\ref{lem:sorting} we have $W_1 = \varpi_1 = 0$. By construction $\varpi_k$ is the smallest nondecreasing function $\varpi \co [0,\infty) \to [0,2]$ such that $d_{\mathrm{u}}(X,\Phi(X)) \leq \varpi(r(X,\Phi))$ for all data, and similarly for $W_k$ and the Holevo loss. The order of the quantifiers is the following: the moduli are suprema over all dimensions $n,n'$, all $k$-lists and all channels, of infima over all auxiliary dimensions $a$, all auxiliary densities and all unitaries. The constants in our estimates are independent of $n$ and $n'$, and their dependence on $k$ is always stated explicitly. The auxiliary dimension $a$ is not a parameter of the estimates: in the upper bounds it is chosen by the construction, depending on the data and on the tolerance, and no bound on it is claimed (see Remark~\ref{rem:main}, part 2), whereas the lower bounds hold for every $a \geq 1$. More precisely, for $t,u \geq 0$, the inequality $W_k(t) \leq u$ means that for all $n,n' \geq 1$, every $k$-list $X$ of size $n$, every channel $\Phi \co \M_n \to \M_{n'}$ with $\delta(X,\Phi) \leq t$ and every $\eta > 0$, there exist an integer $a \geq 1$, a density $h \in \M_a$ and a unitary $U$ on $\Cbb^{\max(n,n')} \ot \Cbb^a$ such that $\epsi_i(h,U) \leq u+\eta$ for all $1 \leq i \leq k$. This is precisely the defining approximation property of the infimum. For $\varpi_k(t)$ the hypothesis becomes $r(X,\Phi) \leq t$, that is, there exists a single return channel $\Psi$ with $\|\Psi(\Phi(A_i))-A_i\|_1 \leq t$ for every $i$. No tolerance is needed in this last condition, by compactness.

We shall express the estimates with the function
\begin{equation}
\label{eq:b}
 b(x) \ov{\mathrm{def}}{=} \frac{1}{1+\log_+\frac{1}{x}} \quad (x > 0) ,
 \qquad b(0) \ov{\mathrm{def}}{=} 0 ,
\end{equation}
where $\log_+y \ov{\mathrm{def}}{=} \max(0,\log y)$. It is continuous and nondecreasing on $[0,\infty)$, equal to one on $[1,\infty)$, and $b(x) = (1+\log\tfrac{1}{x})^{-1}$ for $0 < x \leq 1$. The conversion between recovery error and Holevo loss involves the function
\begin{equation}
\label{eq:gk}
 g_k(s) \ov{\mathrm{def}}{=} s\log k+(1+s)\log(1+s)-s\log s = s\log k+(1+s)h_2\Big(\frac{s}{1+s}\Big) \quad (s \geq 0) ,
\end{equation}
which is continuous, vanishes at $s = 0$ and is increasing, since $g_k'(s) = \log k+\log(1+s)-\log s > 0$ for $s > 0$. The second expression follows from $h_2(\tfrac{s}{1+s}) = \tfrac{1}{1+s}\big((1+s)\log(1+s)-s\log s\big)$.


\subsection{Holevo loss, recovery and sufficiency}
\label{subsec:recovery}

The following proposition collects the relations between the Holevo loss and the recovery error. Part 2 is a consequence of the universal recovery theorem of Junge, Renner, Sutter, Wilde and Winter \cite{JRSWW}, and part 4 of the continuity bound of Winter \cite{Win16}. The point of part 2 for us is that the recovery error is controlled by a square root of the Holevo loss, whereas Theorem~\ref{thm:main} shows that the catalytic unitary distance is only controlled by an inverse logarithm.

\begin{prop}
\label{prop:recovery}
Let $X = (A_1,\ldots,A_k)$ be a $k$-list on $H$, let $\Phi \co \B(H) \to \B(K)$ be a channel and let $\omega$ be a prior.
\begin{enumerate}
\item We have $\delta_i^\omega(X,\Phi) \geq 0$ for any $1 \leq i \leq k$.
\item There exists a channel $\mathcal{R}^\omega \co \B(K) \to \B(H)$, depending only on $B_\omega$, $\Phi$ and an arbitrarily fixed density $\tau$ on $H$, such that $\mathcal{R}^\omega(B'_\omega) = B_\omega$ and
\[
 \norm{\mathcal{R}^\omega(A'_i)-A_i}_1 \leq 2\big(\delta_i^\omega(X,\Phi)\big)^{\frac{1}{2}}
 \quad (1 \leq i \leq k) .
\]
Consequently, $r(X,\Phi) \leq 2\max_{1 \leq i \leq k}\delta_i(X,\Phi)^{\frac{1}{2}} \leq 2\big(k\delta(X,\Phi)\big)^{\frac{1}{2}}$.
\item Let $V \co H \to K \ot E$ be a Stinespring isometry of $\Phi$, let $L \ov{\mathrm{def}}{=} \Cbb^k$ with matrix units $e_{ij}$, and put
\[
 \Omega^\omega \ov{\mathrm{def}}{=} \sum_{i=1}^k\omega_ie_{ii} \ot VA_iV^* \in \mathcal{D}(L \ot K \ot E) .
\]
Then $\delta^\omega(X,\Phi) = I(L:E|K)_{\Omega^\omega}$, where $I(L:E|K) \ov{\mathrm{def}}{=} S(LK)+S(KE)-S(LKE)-S(K)$ denotes the conditional mutual information and $S(LK)$ is the entropy of the marginal of $\Omega^\omega$ on $L \ot K$, and so on.
\item We have
\[
 \delta^\omega(X,\Phi) \leq g_k\Big(\frac{r^\omega(X,\Phi)}{2}\Big) \leq g_k\Big(\frac{r(X,\Phi)}{2}\Big) .
\]
\end{enumerate}
\end{prop}

\begin{proof}
1. This was observed after Definition~\ref{defi:defects}, as a consequence of \eqref{eq:data-processing}.

2. Put $p \ov{\mathrm{def}}{=} \supp B_\omega$ and $p' \ov{\mathrm{def}}{=} \supp B'_\omega$. Let $\mathcal{R}_0$ be the recovery map of \cite[Remark~2.2, (21)]{JRSWW} for $\sigma \ov{\mathrm{def}}{=} B_\omega$ and $\mathcal{N} \ov{\mathrm{def}}{=} \Phi$, that is
\[
 \mathcal{R}_0 \ov{\mathrm{def}}{=} \int_{\R}\beta_0(t)\mathcal{R}^{\frac{t}{2}}\d t ,
 \quad \beta_0(t) \ov{\mathrm{def}}{=} \frac{\pi}{2(\cosh(\pi t)+1)} ,
\]
where, for $y \in \B(p'K)$ and $s \in \R$,
\[
 \mathcal{R}^{s}(y) \ov{\mathrm{def}}{=} B_\omega^{\frac{1}{2}-\i s}\Phi^\dagger\big(B_\omega'^{-\frac{1}{2}+\i s}yB_\omega'^{-\frac{1}{2}-\i s}\big)B_\omega^{\frac{1}{2}+\i s} ,
\]
with the convention \eqref{eq:powers} for the powers; see \cite[(5), (18), (19)]{JRSWW}. Each $\mathcal{R}^s$ is completely positive as a composition of $\Phi^\dagger$ with maps of the form $y \mapsto ZyZ^*$, and for $y \in \B(p'K)$ we have
\[
 \Tr\mathcal{R}^s(y) = \Tr\big(B_\omega\Phi^\dagger(B_\omega'^{-\frac{1}{2}+\i s}yB_\omega'^{-\frac{1}{2}-\i s})\big)
 = \Tr\big(B'_\omega B_\omega'^{-\frac{1}{2}+\i s}yB_\omega'^{-\frac{1}{2}-\i s}\big) = \Tr(p'y) = \Tr y .
\]
Since $\beta_0$ is a probability density (it is the derivative of $t \mapsto \tfrac{1}{2}\tanh(\tfrac{\pi t}{2})$) and $s \mapsto \mathcal{R}^s(y)$ is continuous and bounded, $\mathcal{R}_0$ is a completely positive trace preserving map from $\B(p'K)$ to $\B(pH)$. Moreover $\Tr(B_\omega\Phi^\dagger(I-p')) = \Tr(B'_\omega(I-p')) = 0$ and $\Phi^\dagger(I-p') \geq 0$ give $p\Phi^\dagger(I-p')p = 0$, hence $p\Phi^\dagger(p')p = p$ and $\mathcal{R}^s(B'_\omega) = B_\omega^{\frac{1}{2}-\i s}\Phi^\dagger(p')B_\omega^{\frac{1}{2}+\i s} = B_\omega$ for any $s$. Fix a density $\tau$ on $H$ and put
\[
 \mathcal{R}^\omega(y) \ov{\mathrm{def}}{=} \mathcal{R}_0(p'yp')+\Tr\big((I-p')y\big)\tau ,
 \quad y \in \B(K) .
\]
This is a channel depending only on $B_\omega$, $\Phi$ and $\tau$, and $\mathcal{R}^\omega(B'_\omega) = \mathcal{R}_0(B'_\omega) = B_\omega$. Since $\supp A_i \leq p$, \cite[Theorem~2.1 and Remark~2.2, (20)]{JRSWW}, applied to $\rho \ov{\mathrm{def}}{=} A_i$, gives
\[
 \delta_i^\omega(X,\Phi) = D(A_i\Vert B_\omega)-D(A'_i\Vert B'_\omega) \geq -2\log F\big(A_i,\mathcal{R}_0(A'_i)\big) .
\]
By Lemma~\ref{lem:support} we have $A'_i = p'A'_ip'$, hence $\mathcal{R}^\omega(A'_i) = \mathcal{R}_0(A'_i)$. Write $F_i \ov{\mathrm{def}}{=} F(A_i,\mathcal{R}^\omega(A'_i)) \in [0,1]$. The last inequality reads $F_i^2 \geq \e^{-\delta_i^\omega}$, so that $1-F_i^2 \leq 1-\e^{-\delta_i^\omega} \leq \delta_i^\omega$. By \eqref{eq:fvdg} we conclude that $\norm{\mathcal{R}^\omega(A'_i)-A_i}_1 \leq 2(1-F_i^2)^{\frac{1}{2}} \leq 2(\delta_i^\omega)^{\frac{1}{2}}$. For the uniform prior, $\mathcal{R}^\omega$ is a competitor in the definition of $r(X,\Phi)$, and \eqref{eq:delta-max} gives the last assertion.

3. If $Z_1,\ldots,Z_k$ are densities on a space $G$, the operator $\sum_i\omega_ie_{ii} \ot Z_i$ is block diagonal, so that its entropy is $\mathbf{H}(\omega)+\sum_i\omega_iS(Z_i)$, where $\mathbf{H}(\omega) \ov{\mathrm{def}}{=} -\sum_i\omega_i\log\omega_i$ is the Shannon entropy of $\omega$. Moreover $S(VZV^*) = S(Z)$ for a density $Z$ on $H$, since $VZV^*$ and $Z$ have the same nonzero eigenvalues. The marginals of $\Omega^\omega$ are
\[
 \Omega^\omega_{L} = \sum_i\omega_ie_{ii},\quad
 \Omega^\omega_{KE} = VB_\omega V^*,\quad
 \Omega^\omega_{LK} = \sum_i\omega_ie_{ii} \ot A'_i,\quad
 \Omega^\omega_{K} = B'_\omega ,
\]
by $\Tr_E(VZV^*) = \Phi(Z)$. Hence
\begin{align*}
 I(L:KE)_{\Omega^\omega} &\ov{\mathrm{def}}{=} S(L)+S(KE)-S(LKE) = \mathbf{H}(\omega)+S(B_\omega)-\mathbf{H}(\omega)-\sum_i\omega_iS(A_i) = \chi^\omega(X) ,\\
 I(L:K)_{\Omega^\omega} &\ov{\mathrm{def}}{=} S(L)+S(K)-S(LK) = S(B'_\omega)-\sum_i\omega_iS(A'_i) = \chi^\omega(\Phi(X)) ,
\end{align*}
where we used the identity $\chi^\omega(Z) = S(\sum_i\omega_iZ_i)-\sum_i\omega_iS(Z_i)$ observed after Definition~\ref{defi:defects}. Subtracting, we obtain $\delta^\omega = I(L:KE)-I(L:K) = S(KE)+S(LK)-S(LKE)-S(K) = I(L:E|K)_{\Omega^\omega}$.

4. Let $\Psi \co \B(K) \to \B(H)$ be a channel attaining the minimum defining $r^\omega(X,\Phi)$ and put $\tilde A_i \ov{\mathrm{def}}{=} \Psi(A'_i)$ and $\tilde X \ov{\mathrm{def}}{=} (\tilde A_1,\ldots,\tilde A_k)$. The $\omega$-mean of $\tilde X$ is $\Psi(B'_\omega)$. By \eqref{eq:data-processing}, $D(\tilde A_i\Vert\Psi(B'_\omega)) \leq D(A'_i\Vert B'_\omega)$ for any $i$, so that $\chi^\omega(\tilde X) \leq \chi^\omega(\Phi(X))$ and
\begin{equation}
\label{eq:chi-recovered}
 \delta^\omega(X,\Phi) = \chi^\omega(X)-\chi^\omega(\Phi(X)) \leq \chi^\omega(X)-\chi^\omega(\tilde X) .
\end{equation}
Consider the classical-quantum states $P \ov{\mathrm{def}}{=} \sum_i\omega_ie_{ii} \ot A_i$ and $Q \ov{\mathrm{def}}{=} \sum_i\omega_ie_{ii} \ot \tilde A_i$ on $L \ot H$. By the block formula of part 3, for any list $Z$ on $H$ the state $P_Z \ov{\mathrm{def}}{=} \sum_i\omega_ie_{ii} \ot Z_i$ satisfies
\[
 S(L|H)_{P_Z} = S(P_Z)-S\Big(\sum_i\omega_iZ_i\Big) = \mathbf{H}(\omega)-\chi^\omega(Z) .
\]
Hence the right-hand side of \eqref{eq:chi-recovered} equals $S(L|H)_Q-S(L|H)_P$. Since $P-Q$ is block diagonal, $\tfrac{1}{2}\norm{P-Q}_1 = \tfrac{1}{2}\sum_i\omega_i\norm{A_i-\tilde A_i}_1 = \tfrac{1}{2}r^\omega(X,\Phi) \leq 1$. The continuity bound of Winter for classical-quantum states \cite[Lemma~2]{Win16}, in which the classical register $L$ has dimension $k$, gives
\[
 S(L|H)_Q-S(L|H)_P \leq \epsi\log k+(1+\epsi)h_2\Big(\frac{\epsi}{1+\epsi}\Big) = g_k(\epsi) ,
 \quad \epsi \ov{\mathrm{def}}{=} \tfrac{1}{2}r^\omega(X,\Phi) ,
\]
the last equality by \eqref{eq:gk}. Since $g_k$ is increasing and $r^\omega \leq r$, this proves part 4.
\end{proof}

Part 3 gives the informational meaning of the Holevo loss: $\delta^\omega$ is the information about the label which, in the Stinespring dilation, is carried by the environment $E$ conditionally on the output $K$. By strong subadditivity \cite[Theorem~5.36]{Wat}, this gives another proof of nonnegativity for the averaged loss. The argument for the individual losses in part 1 uses \eqref{eq:data-processing}.

\begin{prop}
\label{prop:exact}
Let $X$ be a $k$-list on $H$ and $\Phi \co \B(H) \to \B(K)$ a channel. The following assertions are equivalent.
\begin{enumerate}[(i)]
\item $\delta(X,\Phi) = 0$.
\item $\delta^\omega(X,\Phi) = 0$ for some prior $\omega$.
\item $\delta^\omega(X,\Phi) = 0$ for every prior $\omega$.
\item $r(X,\Phi) = 0$, that is $\Phi$ is sufficient for $X$.
\item $d_{\mathrm{u}}(X,\Phi(X)) = 0$.
\item $\Delta(X,\Phi(X)) = 0$, that is there are channels carrying each of the lists $X$, $\Phi(X)$ onto the other one, label by label.
\end{enumerate}
\end{prop}

\begin{proof}
(iv) $\Rightarrow$ (iii): By Proposition~\ref{prop:recovery}, parts 1 and 4, we have $0 \leq \delta^\omega \leq g_k(0) = 0$ for every prior. (iii) $\Rightarrow$ (i) $\Rightarrow$ (ii) is clear. (ii) $\Rightarrow$ (iv): Since $\omega_i > 0$ and $\delta_i^\omega \geq 0$, the equality $\sum_i\omega_i\delta_i^\omega = 0$ forces $\delta_i^\omega = 0$ for any $i$. Proposition~\ref{prop:recovery}, part 2, gives $\mathcal{R}^\omega(A'_i) = A_i$ for any $i$, so that $r(X,\Phi) = 0$. (i) $\Rightarrow$ (v): By \eqref{eq:delta-max} and part 1 of Proposition~\ref{prop:recovery}, (i) gives $\delta_i(X,\Phi) = 0$ for any $i$, and Theorem~\ref{thm:upper-bound} below gives $d_{\mathrm{u}}(X,\Phi(X)) \leq C_*b(0) = 0$. The proof of Theorem~\ref{thm:upper-bound} does not use the present proposition. (v) $\Rightarrow$ (vi) follows from Proposition~\ref{prop:basic}, part 1. (vi) $\Rightarrow$ (iv): We have $r(X,\Phi) = \mathfrak{d}(\Phi(X),X) \leq \Delta(X,\Phi(X)) = 0$.
\end{proof}

\begin{remark}
\label{rem:exact-structure}
\normalfont
1. The infimum in (v) need not be attained, as Proposition~\ref{prop:basic}, part 3, shows already for $k = 1$. In the exact case the structure of the pair $(X,\Phi(X))$ is well understood. Exact preservation of a list by a channel is described by Koashi and Imoto \cite{KI}, and the equivalence (vi) means that $X$ and $\Phi(X)$ are equivalent statistical experiments, which by the theory of minimal sufficient experiments of Kuramochi \cite[Definition~2, Lemma~2 and Theorems~1--3]{Kur} have isomorphic minimal sufficient algebras through a label-preserving isomorphism. Our proof of (i) $\Rightarrow$ (v) does not use this structure theory: it is the case $\delta = 0$ of the quantitative estimate of Theorem~\ref{thm:upper-bound}.

2. For two arbitrary $k$-lists $X$ and $Y$, Corollary~\ref{cor:lecam} below shows that $d_{\mathrm{u}}(X,Y) = 0$ if and only if $\Delta(X,Y) = 0$.
\end{remark}

\begin{remark}
\label{rem:interpretation}
\normalfont
The four quantities $\delta$, $r$, $\Delta$ and $d_{\mathrm{u}}$ measure the failure of a channel to be reversible on a given experiment in different ways, with $\Delta(X,\Phi(X)) = r(X,\Phi)$. The Holevo loss $\delta$ is an average information-theoretic quantity: by Proposition~\ref{prop:recovery}, part 3, it is the information about the label carried by the environment conditionally on the output. The recovery error $r$ asks for one channel undoing $\Phi$ on all the states of the experiment. The distance $d_{\mathrm{u}}(X,\Phi(X))$ asks for more: the passage from $X$ to $\Phi(X)$ must be implemented, simultaneously for all labels, by a single unitary acting on the system and a catalyst, the catalyst being returned in its initial state up to a small error in trace norm. In other words, a small value of $d_{\mathrm{u}}$ means that the channel acts on the experiment as a reversible operation which uses, but does not consume, an auxiliary resource. Proposition~\ref{prop:basic} gives $r \leq d_{\mathrm{u}}$, and Proposition~\ref{prop:exact} shows that the four quantities vanish simultaneously. The main question of the paper is the quantitative relation between them near zero, and for each fixed $k \geq 2$ the answer is that $r$ and $\delta$ are polynomially related (Proposition~\ref{prop:recovery}, parts 2 and 4), whereas $d_{\mathrm{u}}$ is only logarithmically controlled.
\end{remark}

\begin{cor}
\label{cor:lecam}
For any integer $k \geq 1$ and any $k$-lists $X$ and $Y$ of densities, of any sizes, we have
\[
 \Delta(X,Y) \leq d_{\mathrm{u}}(X,Y) \leq \Delta(X,Y)+\varpi_k\big(\min(2\Delta(X,Y),2)\big) .
\]
In particular, $d_{\mathrm{u}}(X,Y) = 0$ if and only if $\Delta(X,Y) = 0$.
\end{cor}

\begin{proof}
The lower bound is part 1 of Proposition~\ref{prop:basic}. Put $t \ov{\mathrm{def}}{=} \Delta(X,Y)$ and choose channels $\Theta$ and $\Psi$, between the appropriate spaces, with $\norm{\Theta(X_i)-Y_i}_1 \leq t$ and $\norm{\Psi(Y_i)-X_i}_1 \leq t$ for any $i$. Put $Y'_i \ov{\mathrm{def}}{=} \Theta(X_i)$. Since $\Psi$ contracts the trace norm of selfadjoint operators, we have
\[
 \norm{\Psi(Y'_i)-X_i}_1 \leq \norm{\Psi(Y'_i)-\Psi(Y_i)}_1+\norm{\Psi(Y_i)-X_i}_1 \leq \norm{Y'_i-Y_i}_1+t \leq 2t ,
\]
and this error is also at most $2$, since $\Psi(Y'_i)$ and $X_i$ are densities. Hence $r(X,\Theta) \leq \min(2t,2)$ and, by Definition~\ref{defi:moduli} and monotonicity of $\varpi_k$, $d_{\mathrm{u}}(X,Y') \leq \varpi_k(\min(2t,2))$. Moreover $d_{\mathrm{u}}(Y',Y) \leq \max_i\norm{Y'_i-Y_i}_1 \leq t$, by the comparison $(1,I)$ (the lists $Y'$ and $Y$ live on the same space). The triangle inequality of Lemma~\ref{lem:qtriangle} proves the upper bound. If $\Delta(X,Y) = 0$, the upper bound gives $d_{\mathrm{u}}(X,Y) \leq \varpi_k(0)$, and $\varpi_k(0) = 0$ by Proposition~\ref{prop:exact}, since $r(X,\Phi) = 0$ implies $d_{\mathrm{u}}(X,\Phi(X)) = 0$.
\end{proof}


\section{An elementary lower bound}
\label{sec:lower-bound}

In this section we prove the lower bounds of Theorem~\ref{thm:main}. We exhibit, for every integer $m \geq 1$, two faithful densities of size $n = 4m$ whose eigenvalues all lie in $[\tfrac{1}{2n},\tfrac{3}{2n}]$, together with a channel which deletes the coherences between two halves of the space, such that the Holevo loss and the recovery error are exponentially small in $m$, whereas the simultaneous catalytic distance between the input and output lists is at least of order $\tfrac{1}{m}$. Since $\log\tfrac{1}{\delta}$ and $\log\tfrac{1}{r}$ are then at least of order $m$, the logarithmic rate cannot be improved, and in particular no estimate of the form $d_{\mathrm{u}} \leq c\delta^\alpha$ or $d_{\mathrm{u}} \leq cr^\alpha$ with $\alpha > 0$ is possible, even for two labels and uniformly well conditioned states.

The proof of the upper bounds for the defects and of the lower bound for the catalytic distance is elementary and independent of Sections~\ref{sec:modular}--\ref{sec:main}. Only the strict positivity of the two defects in this example, which is not used in this section, is deduced from Proposition~\ref{prop:exact} and therefore uses Theorem~\ref{thm:upper-bound}, see Remark~\ref{rem:lower-bound-comments}. The proof uses a tridiagonal matrix with the perfect state transfer property of Christandl, Datta, Ekert and Landahl \cite[p.~3, equations (12)--(15)]{CDEL}, the power series of $x \mapsto (1+x)\log(1+x)$ and of $x \mapsto (1+x)^{-\frac{1}{2}}$, and the duality between the trace norm and the operator norm. Of the auxiliary density $h$ only the two properties $h^* = h$ and $\Tr h = 1$ enter the proof of the lower bound; neither its positivity, nor its rank, nor the size $a$ of the auxiliary system is used. Hence the bound holds for every catalyst, including singular ones, and uniformly in $a$.

Here is the idea. The two labelled states are $B \pm \Theta$, where $B$ is a small perturbation of the normalized identity by a tridiagonal matrix $T$ and $\Theta$ is a diagonal matrix supported on the two outer quarters of the coordinates, with opposite signs on them. The channel is the pinching onto the two halves. It changes only the two entries of $T$ which connect the halves. The trace of a product of copies of $T$ and $\Theta$ containing at least one $\Theta$ can see this change only through a closed path which starts in an outer quarter and crosses the middle of the chain, which requires at least $2m+2$ steps. Consequently the Holevo loss is exponentially small in $m$. On the other hand, the evolution $\e^{\i sT}$ transports the first quarter onto the last one in a time $t_0$ of order $m$. Integrating it produces an operator $H_0$ of norm at most $\tfrac{t_0}{2}$ with $[B,H_0] = \Theta$. Any comparison with error $\epsi$ yields an operator $S$ of norm one which almost commutes with $B \ot h$, because the output mean commutes with the symmetry $J$ which is $1$ on the first half and $-1$ on the second one, and which has a large overlap with $\Theta \ot h$, because the two output states have their signed parts in different halves. Trace duality then gives $\tfrac{1}{8}-\epsi \leq t_0\epsi$.

Throughout this section, $\|\cdot\|$ denotes the operator norm, $\|\cdot\|_1$ the trace norm and $\|\cdot\|_2$ the Hilbert--Schmidt norm, all with respect to the unnormalized trace $\Tr$. We use repeatedly the inequalities $|\Tr(YW)| \leq \|Y\|\|W\|_1$, $\|YW\|_1 \leq \|Y\|\|W\|_1$, $\|WY\|_1 \leq \|W\|_1\|Y\|$ and $|\Tr W| \leq n\|W\|$ for $Y,W \in \M_n$. We also use the inequality
\[
 \|W\|_1 \leq \rank(W)\|W\| \leq n\|W\| \quad (W \in \M_n),
\]
together with $\|W^*\|_1 = \|W\|_1$ and the unitary invariance $\|V_1WV_2\|_1 = \|W\|_1$ for unitaries $V_1,V_2 \in \M_n$. The first inequality holds since $\|W\|_1$ is the sum of the nonzero singular values of $W$, which are at most $\rank(W)$ in number and each at most $\|W\|$, and the second one since $\rank(W) \leq n$. The identity $\|W^*\|_1 = \|W\|_1$ holds since $W$ and $W^*$ have the same singular values. All these facts hold verbatim in $\M_n \ot \M_a = \M_{na}$, with $n$ replaced by $na$, and they are used in this form in Step~4 of the proof of Theorem~\ref{thm:lower-bound}.

\subsection{A Jacobi matrix with perfect state transfer}
\label{subsec:chain}

Fix an integer $m \geq 1$ and put
\begin{equation}
\label{eq:chain-sizes}
 n \ov{\mathrm{def}}{=} 4m, \quad p \ov{\mathrm{def}}{=} n-1, \quad t_0 \ov{\mathrm{def}}{=} \frac{\pi p}{2} .
\end{equation}
Let $(e_j)_{1 \leq j \leq n}$ be the canonical basis of $\Cbb^n$ and let $E_{jl}$, $1 \leq j,l \leq n$, be the matrix units of $\M_n$. We consider the real symmetric tridiagonal matrix $T \in \M_n$ with zero diagonal defined by
\begin{equation}
\label{eq:def-T}
 T_{j,j+1} = T_{j+1,j} \ov{\mathrm{def}}{=} \frac{\sqrt{j(n-j)}}{p}, \quad 1 \leq j \leq n-1,
\end{equation}
all other entries being zero. We also use the reversal $R \in \M_n$, defined by $Re_j \ov{\mathrm{def}}{=} e_{n+1-j}$, the two projections
\[
 P_1 \ov{\mathrm{def}}{=} \sum_{j=1}^{2m} E_{jj}, \quad P_2 \ov{\mathrm{def}}{=} \sum_{j=2m+1}^{4m} E_{jj} = I-P_1,
\]
the symmetry $J \ov{\mathrm{def}}{=} P_1-P_2 = \diag(I_{2m},-I_{2m})$, the diagonal matrix
\begin{equation}
\label{eq:def-Z}
 Z \ov{\mathrm{def}}{=} \diag(I_m,0_{2m},-I_m)
 = \sum_{j=1}^{m}E_{jj}-\sum_{j=3m+1}^{4m}E_{jj},
\end{equation}
and the pinching
\begin{equation}
\label{eq:def-pinching}
 \Gamma \co \M_n \to \M_n, \quad \Gamma(x) \ov{\mathrm{def}}{=} P_1xP_1+P_2xP_2 = \frac{x+JxJ}{2} .
\end{equation}
We call $\mathcal{O} \ov{\mathrm{def}}{=} \{1,\ldots,m\} \cup \{3m+1,\ldots,4m\}$ the set of outer coordinates and $\{2m,2m+1\}$ the central edge. The matrix $Z$ is supported on the outer coordinates. The map $\Gamma$ is a channel, with Kraus operators $P_1,P_2$, it is unital, and it is selfadjoint for the trace pairing, that is $\Tr(y\Gamma(x)) = \Tr(\Gamma(y)x)$ for all $x,y \in \M_n$. If $y$ commutes with $J$, that is if $y$ is block diagonal for the decomposition $I = P_1+P_2$, then $\Gamma(yxy) = y\Gamma(x)y$ for all $x \in \M_n$. The only nonzero entries of $T$ which connect the two halves are $T_{2m,2m+1}$ and $T_{2m+1,2m}$, so that
\begin{equation}
\label{eq:GammaT}
 \Gamma(T) = T-T_{2m,2m+1}(E_{2m,2m+1}+E_{2m+1,2m}) .
\end{equation}
In words, $\Gamma(T)$ is obtained from $T$ by deleting the central edge.

\begin{lemma}
\label{lem:chain}
The matrix $T$ satisfies $\|T\| \leq 1$ and $\Tr T = 0$, and
\begin{equation}
\label{eq:transfer}
 \e^{\i t_0T} = \i^pR .
\end{equation}
Moreover $R = R^* = R^{-1}$, $RTR = T$, $RZR = -Z$, $RJR = -J$, $\Gamma(Z) = Z$, $\Tr\Gamma(T) = 0$ and $\|\Gamma(T)\| \leq 1$.
\end{lemma}

\begin{proof}
We realize $T$ on the symmetric subspace of $p$ qubits. Consider the Hilbert space $(\Cbb^2)^{\ot p}$ with its product basis $f_x \ov{\mathrm{def}}{=} f_{x_1} \ot \cdots \ot f_{x_p}$, $x \in \{0,1\}^p$, where $(f_0,f_1)$ is the canonical basis of $\Cbb^2$. For $x \in \{0,1\}^p$ write $|x| \ov{\mathrm{def}}{=} \sum_{\ell=1}^p x_\ell$ for the number of its coordinates equal to $1$. For $0 \leq w \leq p$ put
\[
 d_w \ov{\mathrm{def}}{=} \binom{p}{w}^{-\frac{1}{2}}\sum_{|x| = w} f_x .
\]
These $p+1 = n$ vectors are orthonormal, since they are normalized sums over pairwise disjoint sets of basis vectors. For $1 \leq \ell \leq p$ let $\sigma_\ell$ be the unitary which exchanges $f_0$ and $f_1$ in the $\ell$-th tensor factor, that is $\sigma_\ell f_x = f_{x \oplus \epsilon_\ell}$, where $\epsilon_\ell$ is the $\ell$-th unit vector of $\{0,1\}^p$ and $\oplus$ is the coordinatewise addition modulo two. The $\sigma_\ell$ are selfadjoint unitaries which commute pairwise. Put
\[
 \Sigma \ov{\mathrm{def}}{=} \sum_{\ell=1}^p\sigma_\ell, \quad \Pi \ov{\mathrm{def}}{=} \sigma_1\sigma_2\cdots\sigma_p .
\]

We claim that for $0 \leq w \leq p$
\begin{equation}
\label{eq:Sigma-dicke}
 \Sigma d_w = \sqrt{(w+1)(p-w)}d_{w+1}+\sqrt{w(p-w+1)}d_{w-1},
\end{equation}
with the conventions $d_{-1} \ov{\mathrm{def}}{=} 0$ and $d_{p+1} \ov{\mathrm{def}}{=} 0$ (the corresponding coefficients vanish anyway). Indeed
\[
 \Sigma\sum_{|x| = w}f_x = \sum_{|x| = w}\sum_{\ell=1}^p f_{x \oplus \epsilon_\ell} .
\]
A vector $y \in \{0,1\}^p$ with $|y| = w+1$ arises as $x \oplus \epsilon_\ell$ with $|x| = w$ for exactly $w+1$ pairs $(x,\ell)$, namely $\ell$ one of the $w+1$ coordinates with $y_\ell = 1$ and $x = y \oplus \epsilon_\ell$. Similarly a vector $y$ with $|y| = w-1$ arises for exactly $p-w+1$ pairs. No other vector arises. Hence the right-hand side equals $(w+1)\sum_{|y| = w+1}f_y+(p-w+1)\sum_{|y| = w-1}f_y$. With $\binom{p}{r} = 0$ for integers $r$ outside $[0,p]$, using $\binom{p}{w+1}\binom{p}{w}^{-1} = \tfrac{p-w}{w+1}$ and $\binom{p}{w-1}\binom{p}{w}^{-1} = \tfrac{w}{p-w+1}$ we obtain
\begin{align*}
 (w+1)\binom{p}{w+1}^{\frac{1}{2}}\binom{p}{w}^{-\frac{1}{2}} &= \sqrt{(w+1)(p-w)},
 \\
 (p-w+1)\binom{p}{w-1}^{\frac{1}{2}}\binom{p}{w}^{-\frac{1}{2}} &= \sqrt{w(p-w+1)},
\end{align*}
which proves \eqref{eq:Sigma-dicke}. Moreover $\Pi f_x = f_{x \oplus (1,\ldots,1)}$, and $x \mapsto x \oplus (1,\ldots,1)$ is a bijection from $\{|x| = w\}$ onto $\{|x| = p-w\}$, so that $\Pi d_w = d_{p-w}$.

Let $V_{\mathrm{s}} \co \Cbb^n \to (\Cbb^2)^{\ot p}$ be the isometry with $V_{\mathrm{s}}e_j \ov{\mathrm{def}}{=} d_{j-1}$, $1 \leq j \leq n$. With $e_0 = e_{n+1} = 0$ for the two endpoint formulas, by \eqref{eq:Sigma-dicke} with $w = j-1$, and since $p-j+1 = n-j$, we have $\Sigma V_{\mathrm{s}}e_j = \sqrt{j(n-j)}V_{\mathrm{s}}e_{j+1}+\sqrt{(j-1)(n-j+1)}V_{\mathrm{s}}e_{j-1}$, and comparison with \eqref{eq:def-T} gives
\[
 \Sigma V_{\mathrm{s}} = pV_{\mathrm{s}}T .
\]
In the same way $\Pi d_{j-1} = d_{n-j}$ gives $\Pi V_{\mathrm{s}} = V_{\mathrm{s}}R$. From the first identity we get $\Sigma^lV_{\mathrm{s}} = V_{\mathrm{s}}(pT)^l$ for every integer $l \geq 0$, hence $g(\Sigma)V_{\mathrm{s}} = V_{\mathrm{s}}g(pT)$ for every entire function $g$, by summing the power series. Since $V_{\mathrm{s}}^*V_{\mathrm{s}} = I$, we have $T = \tfrac{1}{p}V_{\mathrm{s}}^*\Sigma V_{\mathrm{s}}$, and therefore $\|T\| \leq \tfrac{1}{p}\|\Sigma\| \leq \tfrac{1}{p}\sum_{\ell}\|\sigma_\ell\| = 1$. Since the $\sigma_\ell$ commute pairwise and $\sigma_\ell^2 = I$,
\[
 \e^{\i\frac{\pi}{2}\Sigma} = \prod_{\ell=1}^p\e^{\i\frac{\pi}{2}\sigma_\ell}
 = \prod_{\ell=1}^p\Big(\cos\big(\tfrac{\pi}{2}\big)I+\i\sin\big(\tfrac{\pi}{2}\big)\sigma_\ell\Big)
 = \i^p\Pi .
\]
Applying the identity $g(\Sigma)V_{\mathrm{s}} = V_{\mathrm{s}}g(pT)$ with $g(x) = \e^{\i\frac{\pi}{2}x}$ we obtain $V_{\mathrm{s}}\e^{\i\frac{\pi}{2}pT} = \e^{\i\frac{\pi}{2}\Sigma}V_{\mathrm{s}} = \i^p\Pi V_{\mathrm{s}} = \i^pV_{\mathrm{s}}R$. Multiplying on the left by $V_{\mathrm{s}}^*$ and using $\tfrac{\pi}{2}p = t_0$ gives \eqref{eq:transfer}. Here $p = 4m-1$, so $\i^p = -\i$.

We can also read off the spectrum. In the orthonormal basis $g_\pm \ov{\mathrm{def}}{=} 2^{-\frac{1}{2}}(f_0 \pm f_1)$ the flip has eigenvalues $1,-1$, respectively. For $0 \leq r \leq p$, the normalized sum of all $\binom{p}{r}$ product vectors with exactly $r$ factors $g_-$ and $p-r$ factors $g_+$ is an eigenvector of $\Sigma$ with eigenvalue $(p-r)-r = p-2r$. It belongs to the range of $V_{\mathrm{s}}$, since it is invariant under permutations of the factors and thus has constant coefficients on each set of strings of a given weight. These $p+1$ vectors are orthonormal and exhaust that range. Consequently $T$ has the simple eigenvalues $1-\tfrac{2r}{p}$, $0 \leq r \leq p$, and $\|T\| = 1$.

The zero diagonal gives $\Tr T = 0$ and $\Tr\Gamma(T) = 0$. The matrix $R$ is a real symmetric permutation matrix of order two. We have $(RTR)_{j,j+1} = T_{n+1-j,n-j} = \tfrac{\sqrt{(n-j)j}}{p} = T_{j,j+1}$, and $R$ exchanges the coordinates $j \leq m$ with the coordinates $n+1-j \geq 3m+1$ and the coordinates $j \leq 2m$ with the coordinates $n+1-j \geq 2m+1$, which gives $RZR = -Z$ and $RJR = -J$. Since $Z$ is diagonal it commutes with $P_1$ and $P_2$, so that $\Gamma(Z) = Z$. Finally $\Gamma(T) = P_1TP_1+P_2TP_2$ is a direct sum of two compressions of $T$, so that $\|\Gamma(T)\| \leq \|T\| \leq 1$.
\end{proof}

\begin{remark}
\label{rem:chain-literature}
\normalfont
In the notation of \cite[p.~3, equations (12)--(15)]{CDEL} the matrix $T$ is the restriction of the Hamiltonian of a chain of $n$ qubits with couplings $J_j = \tfrac{\lambda}{2}\sqrt{j(n-j)}$ to the subspace spanned by the states with exactly one excitation, with $\lambda = \tfrac{2}{p}$. It coincides with $\lambda$ times the $x$-component of the angular momentum operator of a spin of size $\tfrac{p}{2}$. More precisely, a chain of $n$ qubits with couplings $J_1,\ldots,J_{n-1}$ carries the Hamiltonian $H_G = \sum_{j=1}^{n-1}\tfrac{J_j}{2}(\sigma^x_j\sigma^x_{j+1}+\sigma^y_j\sigma^y_{j+1})$ of \cite[(12)]{CDEL}, where $\sigma^x_j$ and $\sigma^y_j$ denote the Pauli matrices acting on the $j$-th qubit. Its restriction to the $n$-dimensional subspace spanned by the states with exactly one excitation, in the basis $(|j\rangle)_{1 \leq j \leq n}$ where $|j\rangle$ has its excitation at the site $j$, is the real symmetric tridiagonal matrix with zero diagonal and off-diagonal entries $J_1,\ldots,J_{n-1}$ \cite[(13)]{CDEL}. For $J_j = \tfrac{\lambda}{2}\sqrt{j(n-j)}$ this matrix equals $\lambda S_x$, where $S_x$ is the $x$-component of the angular momentum operator of a spin of size $\tfrac{p}{2}$, and with $\lambda = \tfrac{2}{p}$ its off-diagonal entries are $J_j = \tfrac{\sqrt{j(n-j)}}{p} = T_{j,j+1}$, so that it is our matrix $T$ in the basis $(e_j)$, by \eqref{eq:def-T}. The evolution $U(s) = \e^{-\i\lambda sS_x} = \e^{-\i sT}$, $s \in \R$, of \cite[(14)]{CDEL} satisfies $\langle n|U(s)|1\rangle = \big(-\i\sin\tfrac{\lambda s}{2}\big)^{n-1}$ \cite[(15)]{CDEL}, so that perfect transfer from the first to the last site occurs at the time $s = \tfrac{\pi}{\lambda} = \tfrac{\pi p}{2} = t_0$, with amplitude $(-\i)^{n-1} = (-\i)^p$. The perfect transfer from the first to the last site at time $\tfrac{\pi}{\lambda} = t_0$ stated there is the identity $|\langle e_n,\e^{-\i t_0T}e_1\rangle| = 1$, which is part of \eqref{eq:transfer}. The phase agrees as well with \eqref{eq:transfer}: since $R^* = R$ and $\overline{\i^p} = \i^{-p}$, we have $\e^{-\i t_0T} = (\e^{\i t_0T})^* = (\i^pR)^* = \i^{-p}R = (-\i)^pR$, hence $\langle e_n,\e^{-\i t_0T}e_1\rangle = (-\i)^p\langle e_n,e_n\rangle = (-\i)^p$, the inner product being linear in the second variable. For $p = 4m-1$ this amplitude is $(-\i)^{4m-1} = (-\i)^{-1} = \i$. We have included the short proof above, since we use the full reversal $\e^{\i t_0T} = \i^pR$ and not only the transfer of the first basis vector.
\end{remark}

The next lemma records which entries of powers of $T$ and which traces of words in $T$ and $Z$ are insensitive to the deletion of the central edge.

\begin{lemma}
\label{lem:walks}
\begin{enumerate}
\item For every integer $0 \leq j \leq m$ we have $T^jZ = \Gamma(T)^jZ$ and $ZT^j = Z\Gamma(T)^j$.
\item Let $j \geq 1$ and let $w = w_1w_2\cdots w_j$ be a word in two letters $\mathsf{t},\mathsf{z}$ which contains the letter $\mathsf{z}$ at least once and the letter $\mathsf{t}$ at most $2m+1$ times. For $Y \in \M_n$ denote by $w(Y,Z) \in \M_n$ the product obtained by replacing each letter $\mathsf{t}$ by $Y$ and each letter $\mathsf{z}$ by $Z$. Then
\[
 \Tr w(T,Z) = \Tr w(\Gamma(T),Z) .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Both matrices $T$ and $\Gamma(T)$ have zero diagonal and their nonzero entries are among the entries $(l,l\pm1)$. Moreover, by \eqref{eq:GammaT}, $T_{ab} = \Gamma(T)_{ab}$ unless $\{a,b\} = \{2m,2m+1\}$, in which case $\Gamma(T)_{ab} = 0$. Expanding matrix products, we obtain for $j \geq 0$ and $1 \leq a,b \leq n$
\begin{equation}
\label{eq:walk-expansion}
 (T^j)_{ab} = \sum_{(i_0,\ldots,i_j)}\prod_{s=0}^{j-1}T_{i_si_{s+1}},
\end{equation}
the sum running over all sequences with $i_0 = a$, $i_j = b$ and $|i_s-i_{s+1}| = 1$ for $0 \leq s \leq j-1$ (the other sequences contribute zero). The same formula holds for $\Gamma(T)^j$ with $\Gamma(T)$ in place of $T$, and the two products coincide for every sequence which never uses the central edge, that is, for which $\{i_s,i_{s+1}\} \neq \{2m,2m+1\}$ for all $s$.

1. The matrix $Z$ is diagonal with $Z_{bb} \neq 0$ only for $b \in \mathcal{O}$, so that $(T^jZ)_{ab} = (T^j)_{ab}Z_{bb}$ vanishes unless $b \in \mathcal{O}$, and the same holds for $\Gamma(T)$. Let $b \in \mathcal{O}$ and let $(i_0,\ldots,i_j)$ be a sequence as above with $i_j = b$. Since consecutive indices differ by one, $|i_s-b| \leq j-s \leq m$ for all $s$. If $b \leq m$, all indices are at most $2m$, and if $b \geq 3m+1$, all indices are at least $2m+1$. In both cases the sequence does not use the central edge. Hence $(T^j)_{ab} = (\Gamma(T)^j)_{ab}$ for $b \in \mathcal{O}$, and $T^jZ = \Gamma(T)^jZ$. Since $T$, $\Gamma(T)$ and $Z$ are real symmetric, transposition gives $ZT^j = Z\Gamma(T)^j$.

2. Write $X_s$ for the matrix replacing the letter $w_s$. Then
\[
 \Tr w(Y,Z) = \sum_{i_1,\ldots,i_j = 1}^n\prod_{s=1}^{j}(X_s)_{i_si_{s+1}}, \quad i_{j+1} \ov{\mathrm{def}}{=} i_1 .
\]
For $Y \in \{T,\Gamma(T)\}$ and a cyclic sequence $(i_1,\ldots,i_j)$ the product is zero unless $i_{s+1} = i_s \in \mathcal{O}$ at every position $s$ with $w_s = \mathsf{z}$, and $|i_s-i_{s+1}| = 1$ at every position with $w_s = \mathsf{t}$. The products for $Y = T$ and $Y = \Gamma(T)$ differ only if the sequence uses the central edge at a position with $w_s = \mathsf{t}$. Suppose that this happens for a sequence with nonzero product for $Y = T$. Since $w$ contains the letter $\mathsf{z}$, the sequence visits some $v \in \mathcal{O}$, and it visits both $2m$ and $2m+1$. Assume $v \leq m$, the case $v \geq 3m+1$ being symmetric with $2m$ in place of $2m+1$. Going around the cycle from a position where the index is $v$ to a position where it is $2m+1$, and then from there back to the first position, we traverse two disjoint arcs of the cycle. Along each arc the index changes by at most one at each letter $\mathsf{t}$ and does not change at the letters $\mathsf{z}$, so that each arc contains at least $2m+1-v \geq m+1$ letters $\mathsf{t}$. Hence $w$ contains at least $2m+2$ letters $\mathsf{t}$, contrary to the assumption. Therefore all cyclic sequences give the same product for $T$ and for $\Gamma(T)$, and the traces coincide.
\end{proof}

\subsection{The lower bound}
\label{subsec:lower-bound}

We keep the notation of Subsection~\ref{subsec:chain} and define
\begin{equation}
\label{eq:cut-states}
 B \ov{\mathrm{def}}{=} \frac{1}{n}\Big(I+\frac{T}{4}\Big), \quad
 \Theta \ov{\mathrm{def}}{=} \frac{1}{4n}Z, \quad
 B' \ov{\mathrm{def}}{=} \Gamma(B) = \frac{1}{n}\Big(I+\frac{\Gamma(T)}{4}\Big) .
\end{equation}
From now on $\Theta$ always denotes this matrix, except in Subsection~\ref{subsec:semi}, where $\Theta$ and $\Theta'$ denote half differences of two densities, defined where they occur (in Subsection~\ref{subsec:modular-obstruction} its exponential analogue is denoted by $\Theta_{\mathrm{e}}$, and $P_\Theta$, $Q_\Theta$ denote other matrices, defined where they occur); in Section~\ref{sec:prelim} the same letter was used for a generic channel, in the definition of the deficiency and in Proposition~\ref{prop:basic} and Corollary~\ref{cor:lecam}.

\begin{thm}
\label{thm:lower-bound}
Let $m \geq 1$ and $k \geq 2$ be integers and put $n \ov{\mathrm{def}}{=} 4m$. Consider the list $X = (A_1,\ldots,A_k)$ of densities in $\M_n$ given by
\[
 A_1 \ov{\mathrm{def}}{=} B+\Theta, \quad A_2 \ov{\mathrm{def}}{=} B-\Theta, \quad A_i \ov{\mathrm{def}}{=} B \quad (3 \leq i \leq k),
\]
and the pinching channel $\Gamma \co \M_n \to \M_n$ of \eqref{eq:def-pinching}. Then the following holds.
\begin{enumerate}
\item The matrices $A_i$ and $A'_i \ov{\mathrm{def}}{=} \Gamma(A_i)$ are densities whose eigenvalues all lie in $[\tfrac{1}{2n},\tfrac{3}{2n}]$. We have $A'_1 = B'+\Theta$, $A'_2 = B'-\Theta$ and $A'_i = B'$ for $i \geq 3$. The mean of the list is $B$, its image is $B'$, and the densities $A_1$ and $A_2$ do not commute.
\item The Holevo loss satisfies
\[
 \delta(X,\Gamma) \leq \frac{4^{-m}}{8k} .
\]
\item The recovery error satisfies $r(X,\Gamma) \leq \tfrac{1}{2}4^{-m}$. More precisely, the channel $\Psi \co \M_n \to \M_n$, $\Psi(x) \ov{\mathrm{def}}{=} M\Gamma(x)M^*$ with $M \ov{\mathrm{def}}{=} B^{\frac{1}{2}}B'^{-\frac{1}{2}}$, satisfies $\Psi(A'_i) = A_i$ for $i \geq 3$ and $\|\Psi(A'_i)-A_i\|_1 \leq \tfrac{1}{2}4^{-m}$ for $i = 1,2$.
\item For every integer $a \geq 1$, every density $h \in \M_a$ and every unitary $U \in \M_n \ot \M_a$ we have
\[
 \max_{i = 1,2}\big\|U(A_i \ot h)U^*-A'_i \ot h\big\|_1 \geq \frac{1}{8(1+t_0)} = \frac{1}{8+4\pi(n-1)} .
\]
In particular
\[
 d_{\mathrm{u}}\big(X,\Gamma(X)\big) \geq \frac{1}{8+4\pi(n-1)} .
\]
\end{enumerate}
\end{thm}

Here $\delta(X,\Gamma)$ and $r(X,\Gamma)$ are the quantities of Definition~\ref{defi:defects}, computed for the list $X$ and the channel $\Gamma$, and $\Gamma(X) \ov{\mathrm{def}}{=} (A'_1,\ldots,A'_k)$. Since input and output have the same size $n$, no extension by zero is involved in the definition of $d_{\mathrm{u}}(X,\Gamma(X))$.

\begin{proof}
\emph{Step 0: elementary properties.}
By Lemma~\ref{lem:chain} the Hermitian matrices $\tfrac{1}{4}(T \pm Z)$ and $\tfrac{1}{4}(\Gamma(T) \pm Z)$ have operator norm at most $\tfrac{1}{2}$, and $\tfrac{1}{4}T$ and $\tfrac{1}{4}\Gamma(T)$ have norm at most $\tfrac{1}{4}$. Hence $A_1,A_2$ and their images under $\Gamma$ have their eigenvalues in $[\tfrac{1}{2n},\tfrac{3}{2n}]$, and $B$ and $B'$ have their eigenvalues in $[\tfrac{3}{4n},\tfrac{5}{4n}]$. All these matrices have trace one, since $\Tr T = \Tr\Gamma(T) = \Tr Z = 0$. Since $\Gamma$ is linear with $\Gamma(Z) = Z$, we have $\Gamma(A_1) = B'+\Theta$, $\Gamma(A_2) = B'-\Theta$ and $\Gamma(B) = B'$. The mean of the list is $\tfrac{1}{k}\big((B+\Theta)+(B-\Theta)+(k-2)B\big) = B$, and its image is $B'$. Finally $[A_1,A_2] = -2[B,\Theta] = -\tfrac{1}{8n^2}[T,Z]$, and
\[
 [T,Z]_{m,m+1} = T_{m,m+1}Z_{m+1,m+1}-Z_{mm}T_{m,m+1} = -T_{m,m+1} \neq 0,
\]
so that $A_1$ and $A_2$ do not commute.

\emph{Step 1: the Holevo loss.}
All the densities involved are invertible. For $3 \leq i \leq k$ we have $D(A_i\Vert B)-D(A'_i\Vert B') = D(B\Vert B)-D(B'\Vert B') = 0$. Since $\tfrac{1}{2}(A_1+A_2) = B$, we have $\tfrac{1}{2}\sum_{i=1}^2\Tr(A_i\log B) = \Tr(B\log B)$ and therefore
\[
 \frac{1}{2}\big(D(A_1\Vert B)+D(A_2\Vert B)\big) = \frac{1}{2}\sum_{i=1}^{2}\Tr(A_i\log A_i)-\Tr(B\log B),
\]
and similarly at the output with $B'$. Thus
\begin{equation}
\label{eq:delta-two}
 \delta(X,\Gamma) = \frac{1}{k}\sum_{i=1}^k\big(D(A_i\Vert B)-D(A'_i\Vert B')\big) = \frac{2}{k}\delta^{(2)}, \quad
 \delta^{(2)} \ov{\mathrm{def}}{=} \chi_{\mathrm{in}}-\chi_{\mathrm{out}},
\end{equation}
where
\[
 \chi_{\mathrm{in}} \ov{\mathrm{def}}{=} \frac{1}{2}\sum_{\pm}\Tr\big((B \pm \Theta)\log(B \pm \Theta)\big)-\Tr(B\log B)
\]
and $\chi_{\mathrm{out}}$ is the same expression with $B'$ in place of $B$. For a Hermitian matrix $W \in \M_n$ with $\|W\| < 1$ put $f(W) \ov{\mathrm{def}}{=} (I+W)\log(I+W)$. For such $W$ with $\Tr W = 0$ we have
\[
 \Tr\Big(\frac{I+W}{n}\log\frac{I+W}{n}\Big)
 = \frac{1}{n}\Tr f(W)-\frac{\log n}{n}\Tr(I+W) = \frac{1}{n}\Tr f(W)-\log n .
\]
Applying this to $W = \tfrac{1}{4}(T \pm Z)$ and $W = \tfrac{1}{4}T$, the terms $\log n$ cancel and we obtain
\begin{equation}
\label{eq:chi-in}
 \chi_{\mathrm{in}} = \frac{1}{n}\Tr\Big(\frac{1}{2}\sum_{\pm}f\Big(\frac{T \pm Z}{4}\Big)-f\Big(\frac{T}{4}\Big)\Big),
\end{equation}
and $\chi_{\mathrm{out}}$ is given by the same formula with $\Gamma(T)$ in place of $T$, by Lemma~\ref{lem:chain}.

For real $|x| < 1$ we have $\log(1+x) = \sum_{j \geq 1}\tfrac{(-1)^{j+1}}{j}x^j$, hence
\[
 (1+x)\log(1+x) = x+\sum_{j \geq 2}\Big(\frac{(-1)^{j+1}}{j}+\frac{(-1)^{j}}{j-1}\Big)x^j
 = x+\sum_{j \geq 2}c_jx^j, \quad c_j \ov{\mathrm{def}}{=} \frac{(-1)^j}{j(j-1)} .
\]
Note that $|c_j| \leq \tfrac{1}{2}$ for $j \geq 2$. Since the series converges absolutely for $|x| < 1$, functional calculus gives $f(W) = W+\sum_{j \geq 2}c_jW^j$, with convergence in norm, for every Hermitian $W$ with $\|W\| \leq \tfrac{1}{2}$. For $Y \in \{T,\Gamma(T)\}$ and $j \geq 1$ put
\[
 \tau_j(Y) \ov{\mathrm{def}}{=} \Tr\Big(\frac{1}{2}\big((Y+Z)^j+(Y-Z)^j\big)-Y^j\Big) .
\]
We have $\tau_1(Y) = 0$. Inserting the series in \eqref{eq:chi-in} and in its analogue at the output, and using the linearity and continuity of the trace on norm convergent series, we obtain
\begin{equation}
\label{eq:delta-series}
 \delta^{(2)} = \frac{1}{n}\sum_{j \geq 2}c_j4^{-j}\big(\tau_j(T)-\tau_j(\Gamma(T))\big) .
\end{equation}
Expanding the powers as sums over words in the letters $\mathsf{t},\mathsf{z}$ as in Lemma~\ref{lem:walks}, the words with an odd number of letters $\mathsf{z}$ cancel in the half sum, and we obtain
\[
 \frac{1}{2}\big((Y+Z)^j+(Y-Z)^j\big)-Y^j = \sum_{w \in \mathcal{W}_j}w(Y,Z),
\]
where $\mathcal{W}_j$ is the set of the $2^{j-1}-1$ words of length $j$ containing a positive even number of letters $\mathsf{z}$. A word in $\mathcal{W}_j$ contains at least two letters $\mathsf{z}$, hence at most $j-2$ letters $\mathsf{t}$. For $j \leq 2m+3$ this is at most $2m+1$, so that Lemma~\ref{lem:walks}, part 2, gives $\tau_j(T) = \tau_j(\Gamma(T))$. For $j \geq 2m+4$ we use $\|T\|,\|\Gamma(T)\|,\|Z\| \leq 1$ to obtain $|\Tr w(Y,Z)| \leq n$ for every word, hence $|\tau_j(Y)| \leq n(2^{j-1}-1)$ and $|\tau_j(T)-\tau_j(\Gamma(T))| \leq |\tau_j(T)|+|\tau_j(\Gamma(T))| \leq 2n(2^{j-1}-1) \leq n2^j$. Therefore the terms with $j \leq 2m+3$ in \eqref{eq:delta-series} vanish, and, using $|c_j| \leq \tfrac{1}{2}$, \eqref{eq:delta-series} gives
\begin{align*}
 \delta^{(2)} \leq |\delta^{(2)}|
 &\leq \frac{1}{n}\sum_{j \geq 2m+4}|c_j|4^{-j}\big|\tau_j(T)-\tau_j(\Gamma(T))\big|
 \leq \frac{1}{n}\sum_{j \geq 2m+4}\frac{1}{2}4^{-j}n2^j \\
 &= \frac{1}{2}\sum_{j \geq 2m+4}2^{-j}
 = \frac{1}{2}\cdot\frac{2^{-2m-4}}{1-\frac{1}{2}} = 2^{-2m-4} ,
\end{align*}
and \eqref{eq:delta-two} gives $\delta(X,\Gamma) \leq \tfrac{2}{k}2^{-2m-4} = \tfrac{4^{-m}}{8k}$. (The threshold $2m+4$ is sharp: the term $j = 2m+4$ of \eqref{eq:delta-series} does not vanish. Indeed, a word of $\mathcal{W}_{2m+4}$ with at least four letters $\mathsf{z}$ has at most $2m$ letters $\mathsf{t}$, so that its two traces coincide by Lemma~\ref{lem:walks}, part 2. Let $w \in \mathcal{W}_{2m+4}$ have exactly two letters $\mathsf{z}$, hence $2m+2$ letters $\mathsf{t}$, and consider a cyclic sequence with nonzero product for $Y = T$ which uses the central edge. As in the proof of Lemma~\ref{lem:walks}, part 2, it visits some $v \in \mathcal{O}$ at the letters $\mathsf{z}$, and both $2m$ and $2m+1$. If $v \leq m$, each of the two arcs from $v$ to $2m+1$ contains at least $2m+1-v$ letters $\mathsf{t}$, so that $2(2m+1-v) \leq 2m+2$, that is $v \geq m$, hence $v = m$; then each arc contains exactly $m+1$ letters $\mathsf{t}$, and the sequence goes from $m$ to $2m+1$ and back to $m$ monotonically along the letters $\mathsf{t}$. In particular it only visits the vertices $m,\ldots,2m+1$, among which only $m$ lies in $\mathcal{O}$, so that both letters $\mathsf{z}$ sit at the vertex $m$. Similarly, if $v \geq 3m+1$, then $v = 3m+1$, the sequence goes from $3m+1$ to $2m$ and back monotonically, and both letters $\mathsf{z}$ sit at the vertex $3m+1$. The product along such a sequence is a product of positive entries of $T$ times $Z_{mm}^2 = 1$ (respectively $Z_{3m+1,3m+1}^2 = 1$), hence positive, and for $Y = \Gamma(T)$ it vanishes, while the sequences which do not use the central edge give the same products for $T$ and $\Gamma(T)$. Such sequences exist, for instance for the word $\mathsf{z}\mathsf{z}\mathsf{t}^{2m+2}$ and the sequence which stays at $m$ at the two letters $\mathsf{z}$, goes from $m$ to $2m+1$ along the first $m+1$ letters $\mathsf{t}$ and back to $m$ along the last $m+1$ ones. Hence $\tau_{2m+4}(T)-\tau_{2m+4}(\Gamma(T)) > 0$, and $c_{2m+4} = \tfrac{1}{(2m+4)(2m+3)} > 0$. The estimate is not affected.)

\emph{Step 2: an explicit return channel.}
The matrix $B'$ is invertible and commutes with $J$, since $\Gamma(T)$ does. Hence $B'^{-\frac{1}{2}}$ commutes with $J$, and $\Gamma(B'^{-\frac{1}{2}}yB'^{-\frac{1}{2}}) = B'^{-\frac{1}{2}}\Gamma(y)B'^{-\frac{1}{2}}$ for every $y \in \M_n$. The map $\Psi$ is the Petz recovery map of $\Gamma$ with respect to $B$, since $\Gamma$ is selfadjoint for the trace pairing and $B^{\frac{1}{2}}\Gamma(B'^{-\frac{1}{2}}xB'^{-\frac{1}{2}})B^{\frac{1}{2}} = M\Gamma(x)M^*$; see \cite{Pet88}. It is completely positive as the composition of the channel $\Gamma$ and of a conjugation. It preserves the trace, since for $x \in \M_n$
\[
 \Tr\Psi(x) = \Tr\big(M^*M\Gamma(x)\big) = \Tr\big(\Gamma(M^*M)x\big) = \Tr x,
\]
because
\[
 \Gamma(M^*M) = \Gamma\big(B'^{-\frac{1}{2}}BB'^{-\frac{1}{2}}\big) = B'^{-\frac{1}{2}}\Gamma(B)B'^{-\frac{1}{2}} = B'^{-\frac{1}{2}}B'B'^{-\frac{1}{2}} = I .
\]
Since $\Gamma(B') = B'$ and $\Gamma(\Theta) = \Theta$, we obtain $\Psi(B') = MB'M^* = B^{\frac{1}{2}}B'^{-\frac{1}{2}}B'B'^{-\frac{1}{2}}B^{\frac{1}{2}} = B$ and $\Psi(B' \pm \Theta) = B \pm M\Theta M^*$. Hence $\Psi(A'_i) = A_i$ for $i \geq 3$, and for $i = 1,2$
\[
 \|\Psi(A'_i)-A_i\|_1 = \|M\Theta M^*-\Theta\|_1 .
\]
We have $M\Theta M^*-\Theta = (M-I)\Theta M^*+\Theta(M^*-I) = (M-I)\Theta M^*+\big((M-I)\Theta\big)^*$, since $\Theta^* = \Theta$. By the inequality $\|WY\|_1 \leq \|W\|_1\|Y\|$ we have $\|(M-I)\Theta M^*\|_1 \leq \|(M-I)\Theta\|_1\|M^*\|$, and $\|M^*\| = \|M\|$. Using moreover $\|W^*\|_1 = \|W\|_1$ and $\|W\|_1 \leq n\|W\|$, we obtain
\begin{align*}
 \|M\Theta M^*-\Theta\|_1
 &\leq \|(M-I)\Theta M^*\|_1+\big\|\big((M-I)\Theta\big)^*\big\|_1
 \leq \|M\|\|(M-I)\Theta\|_1+\|(M-I)\Theta\|_1 \\
 &= (\|M\|+1)\|(M-I)\Theta\|_1 \leq (\|M\|+1)n\|(M-I)\Theta\| \\
 &= \frac{\|M\|+1}{4}\|(M-I)Z\| ,
\end{align*}
the last equality because $\Theta = \tfrac{1}{4n}Z$. Since $\rank((M-I)\Theta) \leq \rank Z = 2m = \tfrac{n}{2}$, the factor $n$ could be replaced by $\tfrac{n}{2}$ in the inequality of the second line; we do not use this improvement.
Now $B^{\frac{1}{2}} = n^{-\frac{1}{2}}(I+\tfrac{T}{4})^{\frac{1}{2}}$, $B^{-\frac{1}{2}} = n^{\frac{1}{2}}(I+\tfrac{T}{4})^{-\frac{1}{2}}$ and $B'^{-\frac{1}{2}} = n^{\frac{1}{2}}(I+\tfrac{\Gamma(T)}{4})^{-\frac{1}{2}}$. Writing $M-I = B^{\frac{1}{2}}(B'^{-\frac{1}{2}}-B^{-\frac{1}{2}})$ we get
\[
 (M-I)Z = \Big(I+\frac{T}{4}\Big)^{\frac{1}{2}}\Big(\Big(I+\frac{\Gamma(T)}{4}\Big)^{-\frac{1}{2}}-\Big(I+\frac{T}{4}\Big)^{-\frac{1}{2}}\Big)Z .
\]
For real $|x| < 1$ we have $(1+x)^{-\frac{1}{2}} = \sum_{j \geq 0}a_jx^j$ with $a_j \ov{\mathrm{def}}{=} (-1)^j\binom{2j}{j}4^{-j}$, and $|a_j| \leq 1$ since $\binom{2j}{j} \leq \sum_{l=0}^{2j}\binom{2j}{l} = 4^j$. For $Y \in \{T,\Gamma(T)\}$ functional calculus gives $(I+\tfrac{Y}{4})^{-\frac{1}{2}} = \sum_{j \geq 0}a_j4^{-j}Y^j$, with convergence in norm. By Lemma~\ref{lem:walks}, part 1, the terms with $j \leq m$ cancel after multiplication by $Z$ on the right, and the remaining terms satisfy $\|(\Gamma(T)^j-T^j)Z\| \leq 2$. Thus
\[
 \Big\|\Big(\Big(I+\frac{\Gamma(T)}{4}\Big)^{-\frac{1}{2}}-\Big(I+\frac{T}{4}\Big)^{-\frac{1}{2}}\Big)Z\Big\|
 \leq 2\sum_{j \geq m+1}4^{-j} = \frac{2}{3}4^{-m} .
\]
Since $\|(I+\tfrac{T}{4})^{\frac{1}{2}}\| \leq (\tfrac{5}{4})^{\frac{1}{2}}$ and $\|(I+\tfrac{\Gamma(T)}{4})^{-\frac{1}{2}}\| \leq (\tfrac{3}{4})^{-\frac{1}{2}}$, we have $\|M\| = \|(I+\tfrac{T}{4})^{\frac{1}{2}}(I+\tfrac{\Gamma(T)}{4})^{-\frac{1}{2}}\| \leq (\tfrac{5}{3})^{\frac{1}{2}}$ and $\|(M-I)Z\| \leq \tfrac{2}{3}(\tfrac{5}{4})^{\frac{1}{2}}4^{-m}$. Consequently
\[
 \|M\Theta M^*-\Theta\|_1 \leq \frac{1}{6}\Big(1+\Big(\frac{5}{3}\Big)^{\frac{1}{2}}\Big)\Big(\frac{5}{4}\Big)^{\frac{1}{2}}4^{-m} \leq \frac{1}{2}4^{-m},
\]
the numerical factor in front of $4^{-m}$ being less than $0.43$. This proves $r(X,\Gamma) \leq \tfrac{1}{2}4^{-m}$.

\emph{Step 3: an operator which detects the cut.}
Put
\begin{equation}
\label{eq:def-H0}
 H_0 \ov{\mathrm{def}}{=} -\frac{\i}{2}\int_0^{t_0}\e^{\i sT}Z\e^{-\i sT}\d s \in \M_n ,
\end{equation}
the integral of a continuous matrix-valued function. Then $\|H_0\| \leq \tfrac{1}{2}\int_0^{t_0}\|Z\|\d s = \tfrac{t_0}{2}$. The function $Z(s) \ov{\mathrm{def}}{=} \e^{\i sT}Z\e^{-\i sT}$ is differentiable with $Z'(s) = \i[T,Z(s)]$, that is $[T,Z(s)] = -\i Z'(s)$. Since the commutator with $T$ commutes with integration, we obtain
\[
 [T,H_0] = -\frac{\i}{2}\int_0^{t_0}(-\i)Z'(s)\d s = -\frac{1}{2}\big(Z(t_0)-Z(0)\big) .
\]
By Lemma~\ref{lem:chain}, $Z(t_0) = (\i^pR)Z(\i^pR)^* = RZR = -Z$, since $(\i^pR)^* = \i^{-p}R$. Hence
\begin{equation}
\label{eq:commutator-identity}
 [T,H_0] = Z, \quad\text{and therefore}\quad [B,H_0] = \frac{1}{4n}[T,H_0] = \Theta .
\end{equation}

\emph{Step 4: every comparison has a large error.}
Let $a \geq 1$, let $h \in \M_a$ be a density and let $U \in \M_n \ot \M_a$ be a unitary. Put $\Upsilon_i \ov{\mathrm{def}}{=} U(A_i \ot h)U^*-A'_i \ot h$ for $i = 1,2$ and $\epsi \ov{\mathrm{def}}{=} \max_{i = 1,2}\|\Upsilon_i\|_1$. Taking half sums and half differences of the identities $U((B \pm \Theta) \ot h)U^* = (B' \pm \Theta) \ot h+\Upsilon_{1,2}$ we obtain
\begin{equation}
\label{eq:half-sums}
 U(B \ot h)U^* = B' \ot h+\frac{\Upsilon_1+\Upsilon_2}{2}, \quad
 U(\Theta \ot h)U^* = \Theta \ot h+\frac{\Upsilon_1-\Upsilon_2}{2} .
\end{equation}
Define the selfadjoint unitary
\[
 S \ov{\mathrm{def}}{=} U^*(J \ot I_a)U \in \M_n \ot \M_a .
\]
The matrix $S$ is selfadjoint and unitary, since $J \ot I_a$ is and $U$ is unitary, so that $\|S\| = 1$. Since $B'$ commutes with $J$, the matrix $U^*(B' \ot h)U$ commutes with $S$. Indeed, $\Gamma(T)$ is block diagonal for $I = P_1+P_2$, so that $B' = \tfrac{1}{n}(I+\tfrac{\Gamma(T)}{4})$ commutes with $J$, hence $J \ot I_a$ commutes with $B' \ot h$, and
\begin{align*}
 SU^*(B' \ot h)U &= U^*(J \ot I_a)UU^*(B' \ot h)U = U^*(J \ot I_a)(B' \ot h)U \\
 &= U^*(B' \ot h)(J \ot I_a)U = U^*(B' \ot h)UU^*(J \ot I_a)U = U^*(B' \ot h)US .
\end{align*}
By the first identity in \eqref{eq:half-sums}, $B \ot h = U^*(B' \ot h)U+U^*\tfrac{\Upsilon_1+\Upsilon_2}{2}U = U^*(B' \ot h)U+V_+$, where
\[
 V_\pm \ov{\mathrm{def}}{=} U^*\frac{\Upsilon_1 \pm \Upsilon_2}{2}U .
\]
By unitary invariance of the trace norm and the triangle inequality,
\[
 \|V_\pm\|_1 = \Big\|\frac{\Upsilon_1 \pm \Upsilon_2}{2}\Big\|_1 \leq \frac{\|\Upsilon_1\|_1+\|\Upsilon_2\|_1}{2} \leq \epsi .
\]
Since $S$ commutes with $U^*(B' \ot h)U$, we have $[S,B \ot h] = [S,V_+]$, hence
\begin{equation}
\label{eq:almost-commute}
\begin{split}
 \|[S,B \ot h]\|_1 &= \Big\|\Big[S,U^*\frac{\Upsilon_1+\Upsilon_2}{2}U\Big]\Big\|_1 = \|[S,V_+]\|_1 \leq \|SV_+\|_1+\|V_+S\|_1 \\
 &\leq 2\|S\|\|V_+\|_1 = 2\|S\|\Big\|\frac{\Upsilon_1+\Upsilon_2}{2}\Big\|_1 \leq 2\epsi .
\end{split}
\end{equation}
By the second identity in \eqref{eq:half-sums}, multiplied by $U^*$ on the left and by $U$ on the right, $\Theta \ot h = U^*(\Theta \ot h)U+U^*\tfrac{\Upsilon_1-\Upsilon_2}{2}U = U^*(\Theta \ot h)U+V_-$, hence, using the cyclicity of the trace and $UU^* = I$,
\begin{align*}
 \Tr\big(S(\Theta \ot h)\big)
 &= \Tr\big(U^*(J \ot I_a)UU^*(\Theta \ot h)U\big)+\Tr\big(U^*(J \ot I_a)UV_-\big) \\
 &= \Tr\big((J \ot I_a)(\Theta \ot h)\big)+\Tr\Big((J \ot I_a)\frac{\Upsilon_1-\Upsilon_2}{2}\Big)
 \geq \Tr(J\Theta)\Tr(h)-\epsi .
\end{align*}
Here all the traces are real, since they are traces of products of two selfadjoint matrices: for selfadjoint matrices $Y,W$ of the same size we have $\overline{\Tr(YW)} = \Tr((YW)^*) = \Tr(WY) = \Tr(YW)$, and $S$, $\Theta \ot h$, $J \ot I_a$ and $\Upsilon_1-\Upsilon_2$ are selfadjoint (here $h^* = h$ is used). For the inequality, the first trace is $\Tr(J\Theta \ot h) = \Tr(J\Theta)\Tr(h)$, and $|\Tr(YW)| \leq \|Y\|\|W\|_1$ gives
\[
 \Big|\Tr\Big((J \ot I_a)\frac{\Upsilon_1-\Upsilon_2}{2}\Big)\Big| \leq \|J \ot I_a\|\Big\|\frac{\Upsilon_1-\Upsilon_2}{2}\Big\|_1 \leq \epsi .
\]
Since $JZ = \sum_{j \leq m}E_{jj}+\sum_{j \geq 3m+1}E_{jj}$ has trace $2m$, we have $\Tr(J\Theta) = \tfrac{2m}{4n} = \tfrac{2m}{16m} = \tfrac{1}{8}$, and $\Tr h = 1$, so that
\begin{equation}
\label{eq:overlap}
 \Tr\big(S(\Theta \ot h)\big) \geq \frac{1}{8}-\epsi .
\end{equation}
On the other hand, \eqref{eq:commutator-identity} gives $\Theta \ot h = [B,H_0] \ot h = [B \ot h,H_0 \ot I_a]$, since $(Y \ot h)(W \ot I_a) = YW \ot h$ and $(W \ot I_a)(Y \ot h) = WY \ot h$ for $Y,W \in \M_n$. For matrices $S,Y,W$ of the same size we have $\Tr(S[Y,W]) = \Tr(SYW)-\Tr(SWY) = \Tr(SYW)-\Tr(YSW) = \Tr([S,Y]W)$, by the cyclicity of the trace. We apply this with $Y = B \ot h$ and $W = H_0 \ot I_a$, and we use $\|H_0 \ot I_a\| = \|H_0\| \leq \tfrac{t_0}{2}$, by Step~3. Therefore \eqref{eq:almost-commute} gives
\begin{align*}
 \Tr\big(S(\Theta \ot h)\big) &= \Tr\big([S,B \ot h](H_0 \ot I_a)\big)
 \leq \big|\Tr\big([S,B \ot h](H_0 \ot I_a)\big)\big| \\
 &\leq \|[S,B \ot h]\|_1\|H_0 \ot I_a\| = \|[S,B \ot h]\|_1\|H_0\| \leq 2\epsi\cdot\frac{t_0}{2} = t_0\epsi .
\end{align*}
Combining with \eqref{eq:overlap} we obtain $\tfrac{1}{8}-\epsi \leq t_0\epsi$, that is $\epsi \geq \tfrac{1}{8(1+t_0)}$. Since $t_0 = \tfrac{\pi(n-1)}{2}$, we have $8(1+t_0) = 8+4\pi(n-1)$, and this is the asserted bound. The bound holds for every $a$, $h$ and $U$, and the maximum over all labels is at least the maximum over the labels $1$ and $2$, so that it also bounds $d_{\mathrm{u}}(X,\Gamma(X))$ from below. More precisely, the argument above holds for every $a \geq 1$, every $h \in \M_a$ with $h^* = h$ and $\Tr h = 1$ (in particular for every density, singular or not) and every unitary $U \in \M_n \ot \M_a$. For every comparison $(h,U)$ of $X$ with $\Gamma(X)$ in the sense of Definition~\ref{defi:du} we therefore have $\max_{1 \leq i \leq k}\epsi_i(h,U) \geq \max_{i = 1,2}\epsi_i(h,U) \geq \tfrac{1}{8+4\pi(n-1)}$, and taking the infimum over $(h,U)$ gives the lower bound for $d_{\mathrm{u}}(X,\Gamma(X))$.
\end{proof}

\begin{remark}
\label{rem:lower-bound-comments}
\normalfont
1. The proof of part 4 uses neither an inverse of $h$, nor the size $a$ of the auxiliary system, nor the labels $i \geq 3$. Only the two labels $1$ and $2$ enter, and only through the half sums and half differences \eqref{eq:half-sums}. The obstruction is therefore of a different nature from the one which prevents attainment of the infimum defining $d_{\mathrm{u}}$ for a single label: it persists for every catalyst.

2. Numerical evaluation for $1 \leq m \leq 5$, with $60$ significant digits, shows that the bounds of parts 2 and 3 are far from sharp. For instance, for $m = 1$ one finds $\delta^{(2)} \approx 4.08 \cdot 10^{-6}$ and $\|M\Theta M^*-\Theta\|_1 \approx 2.31 \cdot 10^{-3}$, and for $m = 5$ one finds $\delta^{(2)} \approx 9.5 \cdot 10^{-15}$ and $\|M\Theta M^*-\Theta\|_1 \approx 4.8 \cdot 10^{-8}$. Only the proved bounds are used below.

3. The two densities $A_1$ and $A_2$ are faithful, and the ratios of their largest and smallest eigenvalues, as well as those of their images, are at most $3$. Hence a uniform control of the conditioning does not restore any positive power in the estimates of Theorem~\ref{thm:main}, see Corollary~\ref{cor:no-power}.

4. The labels $i \geq 3$ are copies of the mean. They do not change the mean, they are recovered exactly, and their only effect is to dilute the Holevo loss by the factor $\tfrac{2}{k}$. Indeed, for any return channel the error matrix at the mean is the half sum of the two error matrices at the first two labels, and the same is true for every comparison, by linearity. In both cases its trace norm is bounded by the maximum of the first two errors. Thus neither $r$ nor $d_{\mathrm{u}}$ changes on adding copies of the mean. This dilution is the source of the dependence on $k$ of the lower bound for $W_k$ in Corollary~\ref{cor:lower-moduli} below, and it is exploited again in Section~\ref{sec:labels}.

5. Both defects are positive. Indeed $d_{\mathrm{u}}(X,\Gamma(X)) > 0$ by part 4, whereas Proposition~\ref{prop:exact} shows that $\delta(X,\Gamma) = 0$ or $r(X,\Gamma) = 0$ would imply $d_{\mathrm{u}}(X,\Gamma(X)) = 0$. Apart from the analogous remark at the end of Step~1 of the proof of Proposition~\ref{prop:modular-obstruction}, this is the only place in this section where results of Sections~\ref{sec:modular}--\ref{sec:main} enter, through the implication (i) $\Rightarrow$ (v) of Proposition~\ref{prop:exact}, which rests on Theorem~\ref{thm:upper-bound}. The equivalence of $\delta(X,\Gamma) = 0$ and $r(X,\Gamma) = 0$ alone follows from Proposition~\ref{prop:recovery}, parts 2 and 4. None of the conclusions of this section uses the positivity.

6. The channel $\Gamma$ maps $X$ exactly onto $\Gamma(X)$, and $\Psi$ maps $\Gamma(X)$ onto $X$ up to $\tfrac{1}{2}4^{-m}$. Hence the Le Cam distance $\Delta(X,\Gamma(X))$ of Definition~\ref{defi:defects} is at most $\tfrac{1}{2}4^{-m}$, while their catalytic distance is at least $\tfrac{1}{8+4\pi(n-1)}$. Thus the logarithmic order of the modulus relating the two distances, see Corollary~\ref{cor:lecam-rate}, is also attained.
\end{remark}

\begin{remark}
\label{rem:lower-bound-interpretation}
\normalfont
Let us describe the example in the language of quantum information. The label $i \in \{1,2\}$ is encoded in the sign of the perturbation $\Theta$, which lives on the two outer quarters of a chain of $n$ sites. The pinching $\Gamma$ measures in which half of the chain the system is, and destroys only the coherences between the two halves. These coherences carry very little information about the label: in the expansion of the entropies, the label and the coherences across the cut can only meet in products containing at least $2m+2$ factors of the hopping matrix $T$, which is the length of a closed path from an outer quarter to the cut and back. This is why the Holevo loss and the recovery error are exponentially small in $m$, and why the return channel $\Psi$ of Step 2 of the proof works so well.

The catalytic distance measures something else. A single unitary on the system and the catalyst has to transform both labelled states at once. Since the output mean commutes with the symmetry $J$ of the two halves, such a unitary must nearly conjugate $B \ot h$ into the commutant of $J \ot I_a$, while transporting $\Theta \ot h$ to an operator with a definite sign on each half. By \eqref{eq:def-H0} we have $H_0^* = -H_0$, so that $s \mapsto \e^{-sH_0}B\e^{sH_0}$ is a unitary orbit with derivative $-H_0B+BH_0 = [B,H_0] = \Theta$ at $s = 0$. Its generator has norm at most half the transfer time $t_0$ of the evolution $\e^{\i sT}$, and it is this upper bound $\|H_0\| \leq \tfrac{t_0}{2}$ which trace duality turns, in Step~4 of the proof of Theorem~\ref{thm:lower-bound}, into the lower bound $\epsi \geq \tfrac{1}{8(1+2\|H_0\|)} \geq \tfrac{1}{8(1+t_0)}$ for the error $\epsi$ of every comparison. There is also a lower bound of order $n$, valid for every solution of the commutator equation. Indeed $[J,T] = 2T_{2m,2m+1}(E_{2m,2m+1}-E_{2m+1,2m})$ has two nonzero singular values, both equal to $2T_{2m,2m+1} = \tfrac{4m}{p}$, so that $\|[J,T]\|_1 = \tfrac{8m}{p}$. Here the matrix $J$ is diagonal, so that $[J,T]_{ab} = (J_{aa}-J_{bb})T_{ab}$ for $1 \leq a,b \leq n$; this vanishes unless $a$ and $b$ lie in different halves, and the only such nonzero entries of $T$ are $T_{2m,2m+1} = T_{2m+1,2m} = \tfrac{\sqrt{2m(4m-2m)}}{p} = \tfrac{2m}{p}$, with $J_{2m,2m}-J_{2m+1,2m+1} = 2$. Let $H \in \M_n$ satisfy $[T,H] = Z$, for instance $H = H_0$ by \eqref{eq:commutator-identity}. By the cyclicity of the trace, $\Tr(J[T,H]) = \Tr(JTH)-\Tr(JHT) = \Tr(JTH)-\Tr(TJH) = \Tr([J,T]H)$. Hence
\[
 2m = \Tr(JZ) = \Tr\big(J[T,H]\big) = \Tr\big([J,T]H\big)
 \leq \|[J,T]\|_1\|H\| = \frac{8m}{p}\|H\| ,
\]
that is $\|H\| \geq \tfrac{p}{4}$. In particular, for $H = H_0$,
\[
 2m = \Tr(JZ) \ov{\eqref{eq:commutator-identity}}{=} \Tr([J,T]H_0)
 \leq \|[J,T]\|_1\|H_0\| = \frac{8m}{p}\|H_0\|,
\]
and $\tfrac{p}{4} \leq \|H_0\| \leq \tfrac{t_0}{2} = \tfrac{\pi p}{4}$. Since $[B,H] = \tfrac{1}{4n}[T,H]$ and $\Theta = \tfrac{1}{4n}Z$, the identity $[B,H] = \Theta$ is equivalent to $[T,H] = Z$. The argument of Step~4, run with any $H$ satisfying $[B,H] = \Theta$ in place of $H_0$, gives $\tfrac{1}{8}-\epsi \leq 2\|H\|\epsi$, that is $\epsi \geq \tfrac{1}{8(1+2\|H\|)}$, and the lower bound $\|H\| \geq \tfrac{p}{4}$ shows that it can never give more than $\epsi \geq \tfrac{1}{8+4p}$. Thus the trace duality argument gives a lower bound of order $\tfrac{1}{n}$ for the error of every comparison, and this order cannot be improved by this argument. The catalyst cannot help, because tensoring with $h$ commutes with the formation of commutators, $[B \ot h,H_0 \ot I_a] = [B,H_0] \ot h$.

The order $\tfrac{1}{n}$ is the true order of the catalytic distance in this example. Indeed, by \eqref{eq:GammaT}, $T-\Gamma(T) = T_{2m,2m+1}(E_{2m,2m+1}+E_{2m+1,2m})$ has two nonzero singular values, both equal to $T_{2m,2m+1} = \tfrac{2m}{p}$, and for every label $1 \leq i \leq k$ we have $A_i-A'_i = B-B' = \tfrac{1}{4n}(T-\Gamma(T))$, since the summands $\pm\Theta$ cancel. The comparison $(1,I)$, with $1 \in \mathcal{D}(\Cbb)$, therefore gives
\[
 d_{\mathrm{u}}\big(X,\Gamma(X)\big) \leq \max_{1 \leq i \leq k}\|A_i-A'_i\|_1 = \frac{1}{4n}\cdot 2\cdot\frac{2m}{p} = \frac{4m}{16mp} = \frac{1}{4p} ,
\]
so that, by part~4 of Theorem~\ref{thm:lower-bound},
\[
 \frac{1}{8+4\pi p} \leq d_{\mathrm{u}}\big(X,\Gamma(X)\big) \leq \frac{1}{4p} ,
 \quad p = n-1 ,
\]
and the lower bound of part~4 is sharp up to the factor $\tfrac{8+4\pi p}{4p} = \pi+\tfrac{2}{p}$.

In short, the information discarded by the channel is exponentially small, but the information which has to be moved by a common unitary is located at a distance of order $n$ from the place where the channel acts. The logarithmic modulus of Theorem~\ref{thm:main} expresses the trade-off between these two scales.
\end{remark}

\subsection{Consequences for the moduli}
\label{subsec:lower-consequences}

We use the function $b$ of \eqref{eq:b}. It is nondecreasing on $[0,\infty)$, equal to $1$ on $[1,\infty)$ and to $(1+\log\tfrac{1}{x})^{-1}$ on $(0,1]$.

\begin{cor}
\label{cor:no-power}
Let $k \geq 2$, $\alpha > 0$ and $c > 0$. There exist an integer $n \geq 4$, a list $X$ of $k$ faithful densities in $\M_n$, of which only three are distinct (two if $k = 2$) and all of whose eigenvalues lie in $[\tfrac{1}{2n},\tfrac{3}{2n}]$, and a channel $\Phi \co \M_n \to \M_n$ whose outputs have the same spectral property, such that
\[
 d_{\mathrm{u}}\big(X,\Phi(X)\big) > c\delta(X,\Phi)^\alpha \quad\text{and}\quad d_{\mathrm{u}}\big(X,\Phi(X)\big) > cr(X,\Phi)^\alpha .
\]
In other words, for every $k \geq 2$, neither $W_k$ nor $\varpi_k$ is dominated near zero by a function of the form $t \mapsto ct^\alpha$.
\end{cor}

\begin{proof}
Take the list and the channel of Theorem~\ref{thm:lower-bound}. We have $\delta(X,\Gamma) \leq 4^{-m}$ and $r(X,\Gamma) \leq 4^{-m}$, hence $c\max(\delta(X,\Gamma),r(X,\Gamma))^\alpha \leq c4^{-m\alpha}$. On the other hand $d_{\mathrm{u}}(X,\Gamma(X)) \geq (8+4\pi(4m-1))^{-1}$, and $4^{m\alpha}(8+4\pi(4m-1))^{-1} \to \infty$ as $m \to \infty$. Choosing $m$ with $(8+4\pi(4m-1))^{-1} > c4^{-m\alpha}$ gives both inequalities. Explicitly, along $t_m \ov{\mathrm{def}}{=} 4^{-m} \to 0$ the two moduli are at least $(8+4\pi(4m-1))^{-1}$, whose ratio to $t_m^\alpha$ tends to infinity. This argument does not use the positivity of the defects.
\end{proof}

For every $k \geq 2$, two distinct densities already suffice in Corollary~\ref{cor:no-power}. Let $m \geq 1$, let $A_1 = B+\Theta$ and $A_2 = B-\Theta$ be the two densities of Theorem~\ref{thm:lower-bound}, put $X_2 \ov{\mathrm{def}}{=} (A_1,A_2)$, and let $X \ov{\mathrm{def}}{=} (A_1,A_2,\ldots,A_2)$ be the $k$-list obtained by repeating the label $2$. Its densities and their images under $\Gamma$ have all their eigenvalues in $[\tfrac{1}{2n},\tfrac{3}{2n}]$, $n = 4m$, by Theorem~\ref{thm:lower-bound}, part 1; in particular they are faithful, and $A_1 \neq A_2$ since $\Theta \neq 0$. For every channel $\Psi \co \M_n \to \M_n$ (the variable of the minimum defining $r$ in Definition~\ref{defi:defects}) and every comparison $(h,U)$, the errors of $X$ at the labels $i \geq 2$ are equal to the error at the label $2$, so that the maxima over the labels are the same for $X$ and for $X_2$. Hence, by Theorem~\ref{thm:lower-bound}, parts 3 and 4, applied with $k = 2$,
\[
 r(X,\Gamma) = r(X_2,\Gamma) \leq \frac{1}{2}4^{-m} ,
 \qquad
 d_{\mathrm{u}}\big(X,\Gamma(X)\big) = d_{\mathrm{u}}\big(X_2,\Gamma(X_2)\big) \geq \frac{1}{8+4\pi(4m-1)} ,
\]
where no extension by zero is involved, since all the lists have size $n$. The uniform mean of $X$ is $\tfrac{1}{k}A_1+\tfrac{k-1}{k}A_2 = B_\omega$, the mean of $X_2$ for the prior $\omega \ov{\mathrm{def}}{=} (\tfrac{1}{k},\tfrac{k-1}{k})$ on two labels, in the notation of Section~\ref{sec:prelim}; it should not be confused with the matrix $B$ of \eqref{eq:cut-states}, and in fact $B_\omega = B-\tfrac{k-2}{k}\Theta$. Since $\Gamma$ is linear, the output mean of $X$ is $\Gamma(B_\omega) = B'_\omega$. Hence the component of the uniform Holevo loss of $X$ at the label $1$ is $D(A_1\Vert B_\omega)-D(\Gamma(A_1)\Vert B'_\omega) = \delta_1^\omega(X_2,\Gamma)$, its component at each label $i \geq 2$ is $\delta_2^\omega(X_2,\Gamma)$, and
\begin{align*}
 \delta(X,\Gamma) &= \frac{1}{k}\delta_1^\omega(X_2,\Gamma)+\frac{k-1}{k}\delta_2^\omega(X_2,\Gamma) = \delta^\omega(X_2,\Gamma) \\
 &\leq g_2\Big(\frac{r(X_2,\Gamma)}{2}\Big) \leq g_2(s) ,
 \qquad s \ov{\mathrm{def}}{=} 4^{-m-1} \leq \frac{1}{16} ,
\end{align*}
by Proposition~\ref{prop:recovery}, part 4, for the $2$-list $X_2$ and the prior $\omega$ (together with $r^\omega \leq r$), since $\tfrac{1}{2}r(X_2,\Gamma) \leq \tfrac{1}{4}4^{-m} = s$ and $g_2$ is increasing. Now $(1+s)\log(1+s) \leq (1+s)s \leq \tfrac{17}{16}s$, by $\log(1+s) \leq s$ and $s \leq \tfrac{1}{16}$, and $\log\tfrac{1}{s} = (m+1)\log 4 \leq 2(m+1) \leq 2 \cdot 2^m$, since $\log 4 < 2$ and $m+1 \leq 2^m$ for $m \geq 1$. Hence, using $\log 2+\tfrac{17}{16} < 2 \leq 2 \cdot 2^m$,
\[
 g_2(s) = s\log 2+(1+s)\log(1+s)+s\log\frac{1}{s} \leq s\Big(\log 2+\frac{17}{16}+2 \cdot 2^m\Big) \leq s\big(2+2 \cdot 2^m\big) \leq 4 \cdot 2^ms = 2^{-m} .
\]
Thus $\max(\delta(X,\Gamma),r(X,\Gamma)) \leq 2^{-m}$, whereas $d_{\mathrm{u}}(X,\Gamma(X)) \geq (8+4\pi(4m-1))^{-1}$. For $c > 0$ and $\alpha > 0$ we have $c2^{-m\alpha} < (8+4\pi(4m-1))^{-1}$ for all large $m$, since $2^{m\alpha}(8+4\pi(4m-1))^{-1} \to \infty$ as $m \to \infty$, and then $c\delta(X,\Gamma)^\alpha \leq c2^{-m\alpha}$ and $cr(X,\Gamma)^\alpha \leq c2^{-m\alpha}$. This gives both inequalities of Corollary~\ref{cor:no-power} with this list of $k$ faithful densities, of which only two are distinct. The same computation of $g_2(4^{-m-1})$ is used in the proof of Theorem~\ref{thm:labels}, part 1.

\begin{cor}
\label{cor:lower-moduli}
For every integer $k \geq 2$ and every $t > 0$ we have
\[
 W_k(t) \geq \frac{b(kt)}{8+12\pi} \quad\text{and}\quad \varpi_k(t) \geq \frac{b(t)}{8+12\pi} .
\]
In particular, for every $k \geq 2$ and $0 < t \leq 1$,
\[
 \min\big(W_k(t),\varpi_k(t)\big) \geq \frac{1}{(8+12\pi)(1+\log\frac{1}{t})} .
\]
\end{cor}

\begin{proof}
For $y > 0$ put $m_y \ov{\mathrm{def}}{=} \max(1,\lceil\tfrac{\log y}{\log 4}\rceil)$. We claim that
\begin{equation}
\label{eq:choice-m}
 4^{-m_y} \leq \frac{1}{y} \quad\text{and}\quad
 8+4\pi(4m_y-1) \leq (8+12\pi)\big(1+\log_+ y\big) .
\end{equation}
If $y \leq 4$, then $m_y = 1$, so that $4^{-m_y} = \tfrac{1}{4} \leq \tfrac{1}{y}$ and $8+4\pi(4m_y-1) = 8+12\pi$. If $y > 4$, then $m_y = \lceil\tfrac{\log y}{\log 4}\rceil \geq 2$ satisfies $4^{m_y} \geq y$ and $m_y \leq 1+\tfrac{\log y}{\log 4}$, so that $4m_y-1 \leq 3+\tfrac{2}{\log 2}\log y$ and
\[
 8+4\pi(4m_y-1) \leq 8+12\pi+\frac{8\pi}{\log 2}\log y \leq (8+12\pi)(1+\log y),
\]
since $\tfrac{8\pi}{\log 2} < 37 < 8+12\pi$. In all cases $4^{-m_y} \leq \tfrac{1}{y}$, which proves \eqref{eq:choice-m}.

For $W_k(t)$, apply Theorem~\ref{thm:lower-bound} with $m \ov{\mathrm{def}}{=} m_y$ for $y \ov{\mathrm{def}}{=} \tfrac{1}{8kt}$. Then $\delta(X,\Gamma) \leq \tfrac{4^{-m}}{8k} \leq \tfrac{1}{8ky} = t$. Hence, by part 4 of Theorem~\ref{thm:lower-bound} and \eqref{eq:choice-m},
\[
 W_k(t) \geq d_{\mathrm{u}}(X,\Gamma(X)) \geq \frac{1}{8+4\pi(4m-1)} \geq \frac{1}{8+12\pi}\Big(1+\log_+\frac{1}{8kt}\Big)^{-1} \geq \frac{b(kt)}{8+12\pi},
\]
where the last step uses $\log_+\tfrac{1}{8kt} \leq \log_+\tfrac{1}{kt}$.

For $\varpi_k(t)$, apply Theorem~\ref{thm:lower-bound} with $m \ov{\mathrm{def}}{=} m_y$ for $y \ov{\mathrm{def}}{=} \tfrac{1}{2t}$. Then $r(X,\Gamma) \leq \tfrac{1}{2}4^{-m} \leq \tfrac{1}{2y} = t$, and in the same way $\varpi_k(t) \geq \tfrac{1}{8+12\pi}(1+\log_+\tfrac{1}{2t})^{-1} \geq \tfrac{b(t)}{8+12\pi}$.

The last assertion follows from $b(kt) \geq b(t)$ for $k \geq 1$ and from $b(t) = (1+\log\tfrac{1}{t})^{-1}$ for $0 < t \leq 1$.
\end{proof}


\subsection{A second obstruction: the modular group of the mean}
\label{subsec:modular-obstruction}

The operator $H_0$ of \eqref{eq:def-H0} is built from the unitary group generated by $T$. If the mean is the Gibbs state $\e^{\beta T}/\Tr\e^{\beta T}$ for some $\beta > 0$, its group of imaginary powers, which implements its modular automorphism group by conjugation, is $s \mapsto \e^{\i\beta sT}$ up to a scalar phase, hence this unitary group after a change of time. In this subsection we replace the affine mean $\tfrac{1}{n}(I+\tfrac{T}{4})$ by the exponential $\e^{T/8}$, suitably normalized, and we show that the obstruction can then be read off from an invariant of the pair formed by the mean and the half difference of the two labelled states, without the auxiliary operator $H_0$. Besides this pair, the output pair $(B'_{\mathrm{e}},\Theta_{\mathrm{e}})$, with $B'_{\mathrm{e}} = \Gamma(B_{\mathrm{e}})$, and the data of the comparison, the proof of the lower bound only uses the operator $B_{\mathrm{e}}^{-1}\Theta_{\mathrm{e}}$, where $B_{\mathrm{e}}$ and $\Theta_{\mathrm{e}}$ are the mean and the half difference defined in \eqref{eq:exp-states} below; this operator is determined by the pair, it has norm at most $\tfrac{1}{4}\e^{\frac{1}{8}}$, uniformly in $n$, and it controls the continuity of the invariant, see Remark~\ref{rem:modular-obstruction}. The price is a worse numerical constant. The inequality of Lemma~\ref{lem:powers-stormer} below is also used in Section~\ref{sec:labels}. In this subsection the letter $t$ denotes a real time parameter, and $N$ denotes the size of the matrices in Lemmas~\ref{lem:powers-stormer}, \ref{lem:log-sandwich} and \ref{lem:phase-continuity}.

Recall that for a positive matrix $P$ and $t \in \R$, the matrix $P^{\i t}$ is computed on the support of $P$ and is zero on its kernel. Thus $P^{\i t}$ is a partial isometry with initial and final projection $\supp P$, it commutes with $P$, $P^{\i t}P^{-\i t} = \supp P$, $(P^{\i t})^* = P^{-\i t}$, and $P^{\frac{1}{2}+\i t} \ov{\mathrm{def}}{=} P^{\frac{1}{2}}P^{\i t} = P^{\i t}P^{\frac{1}{2}}$ is the image of $P$ under the continuous function $x \mapsto x^{\frac{1}{2}+\i t}$ on $[0,\infty)$, with value $0$ at $0$. We shall also use two rules for imaginary powers, which hold without any invertibility assumption.

(a) Let $d,N \geq 1$, let $W \co \Cbb^d \to \Cbb^N$ be an isometry and let $P \in \M_d$ be positive, with spectral decomposition $P = \sum_{\lambda > 0}\lambda E_\lambda+0 \cdot E_0$, where $E_0 \ov{\mathrm{def}}{=} I-\supp P$ and $\lambda$ runs over the strictly positive eigenvalues of $P$. Since $W^*W = I$, the operators $WE_\lambda W^*$, $\lambda > 0$, are pairwise orthogonal projections, and $WPW^* = \sum_{\lambda > 0}\lambda WE_\lambda W^*$ is a spectral decomposition of $WPW^*$, completed by the projection $I_N-\sum_{\lambda > 0}WE_\lambda W^*$ for the eigenvalue $0$. By \eqref{eq:powers},
\[
 (WPW^*)^{\i t} = \sum_{\lambda > 0}\lambda^{\i t}WE_\lambda W^* = WP^{\i t}W^* \quad (t \in \R) .
\]
In particular $(UPU^*)^{\i t} = UP^{\i t}U^*$ for a unitary $U \in \M_d$ and every $t \in \R$.

(b) Let $d,a \geq 1$ and let $P \in \M_d$ and $h \in \M_a$ be positive, with $P = \sum_{\lambda > 0}\lambda E_\lambda$ and $h = \sum_{\mu > 0}\mu F_\mu$ on their supports, where $\lambda$ and $\mu$ run over the strictly positive eigenvalues of $P$ and $h$ respectively. The projections $E_\lambda \ot F_\mu$ are pairwise orthogonal, $P \ot h = \sum_{\lambda,\mu > 0}\lambda\mu E_\lambda \ot F_\mu$, the spectral projection of $P \ot h$ for an eigenvalue $\nu > 0$ is $\sum_{\lambda\mu = \nu}E_\lambda \ot F_\mu$, and the kernel of $P \ot h$ is the range of $I-\supp P \ot \supp h$. Hence, by \eqref{eq:powers}, for every $t \in \R$
\[
 (P \ot h)^{\i t} = \sum_{\lambda,\mu > 0}(\lambda\mu)^{\i t}E_\lambda \ot F_\mu
 = \Big(\sum_{\lambda > 0}\lambda^{\i t}E_\lambda\Big) \ot \Big(\sum_{\mu > 0}\mu^{\i t}F_\mu\Big) = P^{\i t} \ot h^{\i t} .
\]
Since $h^{-\i t}$ commutes with $h$, we have $h^{\i t}hh^{-\i t} = h^{\i t}h^{-\i t}h = (\supp h)h = h$, and we deduce that for every $Y \in \M_d$ and every $t \in \R$
\[
 (P \ot h)^{\i t}(Y \ot h)(P \ot h)^{-\i t} = P^{\i t}YP^{-\i t} \ot h^{\i t}hh^{-\i t} = P^{\i t}YP^{-\i t} \ot h .
\]

\begin{lemma}[Powers--St{\o}rmer]
\label{lem:powers-stormer}
Let $N \geq 1$. For positive matrices $P,Q \in \M_N$ we have
\[
 \big\|P^{\frac{1}{2}}-Q^{\frac{1}{2}}\big\|_2^2 \leq \|P-Q\|_1 .
\]
In particular, if $P$ and $Q$ are densities, then $\Tr(P^{\frac{1}{2}}Q^{\frac{1}{2}})$ is a real number in $[0,1]$ and
\begin{equation}
\label{eq:affinity-bound}
 \|P-Q\|_1 \geq 2-2\Tr\big(P^{\frac{1}{2}}Q^{\frac{1}{2}}\big) .
\end{equation}
\end{lemma}

This is \cite[Lemma~4.1 p.~21]{PS}, stated there for positive operators on a Hilbert space. We include the short argument in the matrix case.

\begin{proof}
Put $W \ov{\mathrm{def}}{=} P^{\frac{1}{2}}-Q^{\frac{1}{2}}$, a selfadjoint matrix, and let $W = \sum_{l=1}^N w_l\xi_l\xi_l^*$ be a spectral decomposition with an orthonormal basis $(\xi_l)_{1 \leq l \leq N}$ of $\Cbb^N$ and real numbers $w_1,\ldots,w_N$. Put $\Sigma_W \ov{\mathrm{def}}{=} \sum_{l}\sgn(w_l)\xi_l\xi_l^*$, with $\sgn(0) \ov{\mathrm{def}}{=} 0$, so that $\|\Sigma_W\| \leq 1$, $\Sigma_W$ commutes with $W$ and $\Sigma_WW = |W|$. We have
\[
 P-Q = P^{\frac{1}{2}}W+WQ^{\frac{1}{2}},
\]
as one sees by expanding the right-hand side. By cyclicity of the trace and since $\Sigma_W$ commutes with $W$,
\begin{align*}
 \Tr\big(\Sigma_W(P-Q)\big) &= \Tr\big(W\Sigma_WP^{\frac{1}{2}}\big)+\Tr\big(\Sigma_WWQ^{\frac{1}{2}}\big)
 = \Tr\big(|W|(P^{\frac{1}{2}}+Q^{\frac{1}{2}})\big) \\
 &= \sum_{l=1}^N|w_l|\big\langle(P^{\frac{1}{2}}+Q^{\frac{1}{2}})\xi_l,\xi_l\big\rangle .
\end{align*}
Since $P^{\frac{1}{2}}$ and $Q^{\frac{1}{2}}$ are positive, $\langle(P^{\frac{1}{2}}+Q^{\frac{1}{2}})\xi_l,\xi_l\rangle \geq |\langle(P^{\frac{1}{2}}-Q^{\frac{1}{2}})\xi_l,\xi_l\rangle| = |w_l|$. Hence
\[
 \|P-Q\|_1 \geq \Tr\big(\Sigma_W(P-Q)\big) \geq \sum_{l=1}^N w_l^2 = \|W\|_2^2 .
\]
If $P$ and $Q$ are densities, then $\Tr(P^{\frac{1}{2}}Q^{\frac{1}{2}}) = \Tr(P^{\frac{1}{4}}Q^{\frac{1}{2}}P^{\frac{1}{4}}) \geq 0$, it is at most $\|P^{\frac{1}{2}}\|_2\|Q^{\frac{1}{2}}\|_2 = 1$ by the Cauchy--Schwarz inequality, and $\|W\|_2^2 = \Tr P+\Tr Q-2\Tr(P^{\frac{1}{2}}Q^{\frac{1}{2}}) = 2-2\Tr(P^{\frac{1}{2}}Q^{\frac{1}{2}})$, which gives \eqref{eq:affinity-bound}.
\end{proof}

\begin{lemma}
\label{lem:log-sandwich}
Let $N \geq 1$. For invertible positive matrices $P,Q \in \M_N$ we have
\[
 \big\|Q^{\frac{1}{2}}(\log Q-\log P)P^{\frac{1}{2}}\big\|_1 \leq \|Q-P\|_1 .
\]
\end{lemma}

\begin{proof}
For $x > 0$ we have $\log x = \int_0^\infty\big(\tfrac{1}{1+s}-\tfrac{1}{x+s}\big)\d s$. By functional calculus, applied in eigenbases of $P$ and of $Q$,
\[
 \log Q-\log P = \int_0^\infty\big((P+s)^{-1}-(Q+s)^{-1}\big)\d s = \int_0^\infty(Q+s)^{-1}(Q-P)(P+s)^{-1}\d s,
\]
where $P+s$ stands for $P+sI$. The integrand is continuous on $[0,\infty)$ and its norm is at most $\|Q-P\|(\lambda_{\min}(P)+s)^{-1}(\lambda_{\min}(Q)+s)^{-1}$, which is integrable, so that the integral converges absolutely in norm and commutes with multiplication by fixed matrices. Let $\Sigma \ov{\mathrm{def}}{=} \sgn(Q-P)$, so that $Q-P = |Q-P|^{\frac{1}{2}}\Sigma|Q-P|^{\frac{1}{2}}$, and put, for $s \geq 0$,
\[
 L_s \ov{\mathrm{def}}{=} Q^{\frac{1}{2}}(Q+s)^{-1}|Q-P|^{\frac{1}{2}}, \quad
 R_s \ov{\mathrm{def}}{=} |Q-P|^{\frac{1}{2}}(P+s)^{-1}P^{\frac{1}{2}} .
\]
Then $Q^{\frac{1}{2}}(\log Q-\log P)P^{\frac{1}{2}} = \int_0^\infty L_s\Sigma R_s\d s$. For every $C \in \M_N$ with $\|C\| \leq 1$, the Cauchy--Schwarz inequality for the Hilbert--Schmidt inner product and then for the integral give
\[
 \Big|\Tr\Big(C\int_0^\infty L_s\Sigma R_s\d s\Big)\Big| \leq \int_0^\infty\|CL_s\|_2\|\Sigma R_s\|_2\d s
 \leq \Big(\int_0^\infty\|L_s\|_2^2\d s\Big)^{\frac{1}{2}}\Big(\int_0^\infty\|R_s\|_2^2\d s\Big)^{\frac{1}{2}} ,
\]
where we also used $\|CL_s\|_2 \leq \|C\|\|L_s\|_2 \leq \|L_s\|_2$ and $\|\Sigma R_s\|_2 \leq \|\Sigma\|\|R_s\|_2 \leq \|R_s\|_2$. Now $\|R_s\|_2^2 = \Tr(R_sR_s^*) = \Tr\big(|Q-P|^{\frac{1}{2}}(P+s)^{-1}P(P+s)^{-1}|Q-P|^{\frac{1}{2}}\big)$, and $\int_0^\infty\tfrac{x}{(x+s)^2}\d s = 1$ for $x > 0$ gives $\int_0^\infty(P+s)^{-1}P(P+s)^{-1}\d s = I$, by functional calculus in an eigenbasis of the invertible matrix $P$. Hence $\int_0^\infty\|R_s\|_2^2\d s = \Tr|Q-P| = \|Q-P\|_1$, the exchange of the trace and the integral being justified by positivity and monotone convergence. In the same way $\|L_s\|_2^2 = \Tr(L_s^*L_s) = \Tr\big(|Q-P|^{\frac{1}{2}}(Q+s)^{-1}Q(Q+s)^{-1}|Q-P|^{\frac{1}{2}}\big)$ and $\int_0^\infty(Q+s)^{-1}Q(Q+s)^{-1}\d s = I$ give $\int_0^\infty\|L_s\|_2^2\d s = \|Q-P\|_1$. Taking the supremum over $C$ gives the lemma, since the trace norm is the dual norm of the operator norm.
\end{proof}

\begin{lemma}
\label{lem:phase-continuity}
Let $N \geq 1$, let $P,Q \in \M_N$ be positive matrices and put $\epsi \ov{\mathrm{def}}{=} \|P-Q\|_1$. For every $t \in \R$ we have
\[
 \big\|(Q^{\i t}-P^{\i t})P\big\|_1 \leq |t|\epsi+2(\Tr P)^{\frac{1}{2}}\sqrt{\epsi} .
\]
In particular, if $\Tr P \leq 1$, then for every $t \in \R$
\[
 \big\|(Q^{\i t}-P^{\i t})P\big\|_1 \leq |t|\epsi+2\sqrt{\epsi} .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: the sandwiched difference.} We first show
\begin{equation}
\label{eq:sandwich-phase}
 \big\|Q^{\frac{1}{2}}(Q^{\i t}-P^{\i t})P^{\frac{1}{2}}\big\|_1 \leq |t|\epsi .
\end{equation}
Assume first that $P$ and $Q$ are invertible. The function $\varphi(u) \ov{\mathrm{def}}{=} Q^{\frac{1}{2}}Q^{\i(t-u)}P^{\i u}P^{\frac{1}{2}}$, $u \in \R$, is continuously differentiable, with $\varphi(0) = Q^{\frac{1}{2}}Q^{\i t}P^{\frac{1}{2}}$ and $\varphi(t) = Q^{\frac{1}{2}}P^{\i t}P^{\frac{1}{2}}$. Since $Q^{\i(t-u)}$ commutes with $Q^{\frac{1}{2}}$ and $\log Q$, and $P^{\i u}$ commutes with $P^{\frac{1}{2}}$ and $\log P$, we have
\[
 \varphi'(u) = -\i Q^{\frac{1}{2}}Q^{\i(t-u)}(\log Q-\log P)P^{\i u}P^{\frac{1}{2}}
 = -\i Q^{\i(t-u)}\big(Q^{\frac{1}{2}}(\log Q-\log P)P^{\frac{1}{2}}\big)P^{\i u} .
\]
Since $Q^{\i(t-u)}$ and $P^{\i u}$ are unitaries, Lemma~\ref{lem:log-sandwich} gives $\|\varphi'(u)\|_1 \leq \epsi$ for every $u$. Hence $\|\varphi(t)-\varphi(0)\|_1 \leq \big|\int_0^t\|\varphi'(u)\|_1\d u\big| \leq |t|\epsi$, which is \eqref{eq:sandwich-phase}.

The preceding argument has not used the assumption on $\Tr P$ made in the second form of the lemma, nor any normalization of $P$. In general, apply this to $P+sI$ and $Q+sI$ for $s > 0$, whose difference is still $Q-P$. We obtain $\|(Q+s)^{\frac{1}{2}+\i t}(P+s)^{\frac{1}{2}}-(Q+s)^{\frac{1}{2}}(P+s)^{\frac{1}{2}+\i t}\|_1 \leq |t|\epsi$. For $x \geq 0$ and $s > 0$ we have $|(x+s)^{\frac{1}{2}}-x^{\frac{1}{2}}| \leq \sqrt{s}$ and
\[
 x^{\frac{1}{2}}\big|\e^{\i t\log(x+s)}-\e^{\i t\log x}\big| \leq |t|x^{\frac{1}{2}}\log\Big(1+\frac{s}{x}\Big) \leq |t|x^{\frac{1}{2}}\Big(\frac{s}{x}\Big)^{\frac{1}{2}} = |t|\sqrt{s}
\]
for $x > 0$, using $|\e^{\i a}-\e^{\i b}| \leq |a-b|$ for real $a,b$ and $\log(1+y) \leq \sqrt{y}$ for $y \geq 0$. For the latter inequality, $\sqrt{y}-\log(1+y)$ vanishes at zero and has derivative $\tfrac{(\sqrt{y}-1)^2}{2\sqrt{y}(1+y)} \geq 0$ for $y > 0$. Since $|(x+s)^{\frac{1}{2}+\i t}-x^{\frac{1}{2}+\i t}| \leq |(x+s)^{\frac{1}{2}}-x^{\frac{1}{2}}|+x^{\frac{1}{2}}|\e^{\i t\log(x+s)}-\e^{\i t\log x}|$ for $x > 0$, while $(x+s)^{\frac{1}{2}+\i t}$ has modulus $\sqrt{s}$ at $x = 0$, the functions $x \mapsto (x+s)^{\frac{1}{2}+\i t}$ and $x \mapsto (x+s)^{\frac{1}{2}}$ converge uniformly on $[0,\infty)$ to $x \mapsto x^{\frac{1}{2}+\i t}$ and $x \mapsto x^{\frac{1}{2}}$ as $s \to 0^+$, with errors at most $(1+|t|)\sqrt{s}$. By functional calculus the corresponding matrices converge in norm, and letting $s \to 0^+$ we obtain $\|Q^{\frac{1}{2}+\i t}P^{\frac{1}{2}}-Q^{\frac{1}{2}}P^{\frac{1}{2}+\i t}\|_1 \leq |t|\epsi$, which is \eqref{eq:sandwich-phase} with the support convention.

\emph{Step 2: removing the sandwich.} Expanding, and using $Q^{\i t}Q^{\frac{1}{2}} = Q^{\frac{1}{2}+\i t}$ and $P^{\i t}P = P^{\frac{1}{2}}P^{\i t}P^{\frac{1}{2}}$, we obtain the identity
\[
 (Q^{\i t}-P^{\i t})P-Q^{\frac{1}{2}}(Q^{\i t}-P^{\i t})P^{\frac{1}{2}}
 = Q^{\i t}\big(P^{\frac{1}{2}}-Q^{\frac{1}{2}}\big)P^{\frac{1}{2}}-\big(P^{\frac{1}{2}}-Q^{\frac{1}{2}}\big)P^{\i t}P^{\frac{1}{2}} .
\]
Indeed the right-hand side equals $Q^{\i t}P-Q^{\frac{1}{2}+\i t}P^{\frac{1}{2}}-P^{\frac{1}{2}}P^{\i t}P^{\frac{1}{2}}+Q^{\frac{1}{2}}P^{\i t}P^{\frac{1}{2}}$, which is the left-hand side. By H\"older's inequality $\|XY\|_1 \leq \|X\|_2\|Y\|_2$, and since $\|Q^{\i t}\| \leq 1$ and $\|P^{\i t}P^{\frac{1}{2}}\|_2 = \|P^{\frac{1}{2}}\|_2 = (\Tr P)^{\frac{1}{2}}$, the trace norm of the first term of the right-hand side is at most $\|Q^{\i t}\|\|P^{\frac{1}{2}}-Q^{\frac{1}{2}}\|_2\|P^{\frac{1}{2}}\|_2 \leq (\Tr P)^{\frac{1}{2}}\|P^{\frac{1}{2}}-Q^{\frac{1}{2}}\|_2$, and that of the second term is at most $\|P^{\frac{1}{2}}-Q^{\frac{1}{2}}\|_2\|P^{\i t}P^{\frac{1}{2}}\|_2 = (\Tr P)^{\frac{1}{2}}\|P^{\frac{1}{2}}-Q^{\frac{1}{2}}\|_2$. Hence the trace norm of the right-hand side is at most $2(\Tr P)^{\frac{1}{2}}\|P^{\frac{1}{2}}-Q^{\frac{1}{2}}\|_2 \leq 2(\Tr P)^{\frac{1}{2}}\sqrt{\epsi}$, by Lemma~\ref{lem:powers-stormer}. Combining with \eqref{eq:sandwich-phase} and the triangle inequality proves the first assertion. If $\Tr P \leq 1$, then $(\Tr P)^{\frac{1}{2}} \leq 1$ and the second assertion follows.
\end{proof}

Some normalization of $P$ is necessary in the second form of Lemma~\ref{lem:phase-continuity}, since the left-hand side is homogeneous of degree one under $(P,Q) \mapsto (\lambda P,\lambda Q)$, $\lambda > 0$, whereas $\sqrt{\epsi}$ is homogeneous of degree $\tfrac{1}{2}$. For instance, let $\psi,\varphi \in \Cbb^2$ be unit vectors with $|\langle\psi,\varphi\rangle| = \cos\theta$, where $0 < \theta < \tfrac{\pi}{2}$, and put $P \ov{\mathrm{def}}{=} \lambda\psi\psi^*$, $Q \ov{\mathrm{def}}{=} \lambda\varphi\varphi^*$ with $\lambda > 0$, and $t \ov{\mathrm{def}}{=} 0$. Then $P^0 = \psi\psi^*$ and $Q^0 = \varphi\varphi^*$ by \eqref{eq:powers}, and $(Q^0-P^0)P = \lambda(\varphi\varphi^*\psi-\psi)\psi^* = \lambda(\langle\varphi,\psi\rangle\varphi-\psi)\psi^*$ is a matrix of rank at most one, with trace norm $\lambda\|\langle\varphi,\psi\rangle\varphi-\psi\| = \lambda(1-|\langle\varphi,\psi\rangle|^2)^{\frac{1}{2}} = \lambda\sin\theta$. Moreover $\epsi = \|\lambda\psi\psi^*-\lambda\varphi\varphi^*\|_1 = 2\lambda(1-|\langle\psi,\varphi\rangle|^2)^{\frac{1}{2}} = 2\lambda\sin\theta$, so that the inequality $\lambda\sin\theta \leq 2\sqrt{\epsi} = 2\sqrt{2\lambda\sin\theta}$ fails as soon as $\lambda\sin\theta > 8$. The first form of the lemma gives here $\lambda\sin\theta \leq 2\lambda^{\frac{1}{2}}(2\lambda\sin\theta)^{\frac{1}{2}} = 2\sqrt{2}\lambda(\sin\theta)^{\frac{1}{2}}$, which holds since $\sin\theta \leq 1$.

Neither constant can be lowered. First, for $P \ov{\mathrm{def}}{=} 1$ and $Q \ov{\mathrm{def}}{=} 1-\eta$ in $\M_1$, with $0 < \eta < 1$, and $t \ov{\mathrm{def}}{=} \tfrac{\sigma}{\eta}$ with $\sigma > 0$, the left-hand side equals $|\e^{\i t\log(1-\eta)}-1| = 2|\sin(\tfrac{t}{2}\log(1-\eta))|$, which tends to $2\sin\tfrac{\sigma}{2}$ as $\eta \to 0^+$ for $0 < \sigma < 2\pi$, since $t\log(1-\eta) = \tfrac{\sigma}{\eta}\log(1-\eta) \to -\sigma$, whereas $|t|\epsi = \tfrac{\sigma}{\eta}\eta = \sigma$ and $2\sqrt{\epsi} = 2\sqrt{\eta} \to 0$. Since $\tfrac{2}{\sigma}\sin\tfrac{\sigma}{2} \to 1$ as $\sigma \to 0^+$, the coefficient $1$ of $|t|\epsi$ cannot be lowered. Second, for a unit vector $\psi \in \Cbb^2$, $P \ov{\mathrm{def}}{=} \psi\psi^*$, $Q \ov{\mathrm{def}}{=} \lambda\psi\psi^*$ with $0 < \lambda < 1$ and $t \ov{\mathrm{def}}{=} \tfrac{\pi}{\log(\lambda^{-1})}$, we have $P^{\i t} = \psi\psi^*$ and $Q^{\i t} = \lambda^{\i t}\psi\psi^* = \e^{-\i t\log(\lambda^{-1})}\psi\psi^* = -\psi\psi^*$, so that the left-hand side equals $\|-2\psi\psi^*\|_1 = 2$, while $\epsi = 1-\lambda$ and the right-hand side equals $\tfrac{\pi(1-\lambda)}{\log(\lambda^{-1})}+2\sqrt{1-\lambda}$, which tends to $2$ as $\lambda \to 0^+$. Hence the coefficient $2$ of $\sqrt{\epsi}$ cannot be lowered either, whatever the coefficient of $|t|\epsi$, since the term $\tfrac{\pi(1-\lambda)}{\log(\lambda^{-1})}$ tends to $0$ as $\lambda \to 0^+$.

We now define the exponential variant of the example of Theorem~\ref{thm:lower-bound}. With the notation of Subsection~\ref{subsec:chain}, put
\begin{equation}
\label{eq:exp-states}
 G \ov{\mathrm{def}}{=} \e^{\frac{T}{8}}, \quad z_0 \ov{\mathrm{def}}{=} \Tr G, \quad
 B_{\mathrm{e}} \ov{\mathrm{def}}{=} \frac{G}{z_0}, \quad \Theta_{\mathrm{e}} \ov{\mathrm{def}}{=} \frac{Z}{4z_0}, \quad
 B'_{\mathrm{e}} \ov{\mathrm{def}}{=} \Gamma(B_{\mathrm{e}}) = \frac{\Gamma(G)}{z_0} .
\end{equation}

\begin{prop}
\label{prop:modular-obstruction}
Let $m \geq 1$ and $k \geq 2$ be integers and put $n \ov{\mathrm{def}}{=} 4m$. Consider the list $X_{\mathrm{e}} = (A_1,\ldots,A_k)$ with $A_1 \ov{\mathrm{def}}{=} B_{\mathrm{e}}+\Theta_{\mathrm{e}}$, $A_2 \ov{\mathrm{def}}{=} B_{\mathrm{e}}-\Theta_{\mathrm{e}}$ and $A_i \ov{\mathrm{def}}{=} B_{\mathrm{e}}$ for $3 \leq i \leq k$, and the pinching channel $\Gamma$. Then the following holds.
\begin{enumerate}
\item The $A_i$ and the $\Gamma(A_i)$ are densities whose eigenvalues lie in $[\tfrac{1}{2n},\tfrac{3}{2n}]$. The mean of the list is $B_{\mathrm{e}}$.
\item $\delta(X_{\mathrm{e}},\Gamma) \leq \tfrac{4^{-m}}{4k}$ and $r(X_{\mathrm{e}},\Gamma) \leq 2^{-m}$.
\item For every integer $a \geq 1$, every density $h \in \M_a$ and every unitary $U \in \M_n \ot \M_a$,
\[
 \max_{i = 1,2}\big\|U(A_i \ot h)U^*-\Gamma(A_i) \ot h\big\|_1 > \frac{1}{100n} .
\]
In particular $d_{\mathrm{u}}(X_{\mathrm{e}},\Gamma(X_{\mathrm{e}})) \geq \tfrac{1}{100n}$.
\end{enumerate}
\end{prop}

\begin{proof}
\emph{Step 0: spectra.} By Lemma~\ref{lem:chain}, the spectrum of $T$ lies in $[-1,1]$, so that the spectrum of $G$ lies in $[\e^{-\frac{1}{8}},\e^{\frac{1}{8}}]$. The same holds for $\Gamma(G) = P_1GP_1+P_2GP_2$, whose restrictions to the two halves are compressions of $G$. By convexity of the exponential and $\Tr T = 0$ we have $z_0 = \sum_{\lambda}\e^{\lambda/8} \geq n\e^{\frac{1}{8n}\sum_\lambda\lambda} = n$, the sums running over the eigenvalues of $T$ with multiplicity, and $z_0 \leq n\e^{\frac{1}{8}}$. The matrices $G \pm \tfrac{Z}{4}$ and $\Gamma(G) \pm \tfrac{Z}{4}$ have their spectra in $[\e^{-\frac{1}{8}}-\tfrac{1}{4},\e^{\frac{1}{8}}+\tfrac{1}{4}]$. Hence the eigenvalues of $A_1,A_2$ and of their images lie in
\[
 \Big[\frac{\e^{-\frac{1}{8}}-\frac{1}{4}}{n\e^{\frac{1}{8}}},\frac{\e^{\frac{1}{8}}+\frac{1}{4}}{n}\Big] \subset \Big[\frac{0.55}{n},\frac{1.39}{n}\Big],
\]
and similarly for $B_{\mathrm{e}}$ and $B'_{\mathrm{e}}$. The traces are equal to one since $\Tr Z = 0$ and $\Tr\Gamma(G) = \Tr G$. The mean of the list is $B_{\mathrm{e}}$ as in Theorem~\ref{thm:lower-bound}, and $\Gamma(A_{1,2}) = B'_{\mathrm{e}} \pm \Theta_{\mathrm{e}}$ since $\Gamma(Z) = Z$.

\emph{Step 1: the Holevo loss.} As in Step 1 of the proof of Theorem~\ref{thm:lower-bound}, $\delta(X_{\mathrm{e}},\Gamma) = \tfrac{2}{k}(\chi_{\mathrm{in}}-\chi_{\mathrm{out}})$ with
\[
 \chi_{\mathrm{in}} = \frac{1}{2}\sum_\pm\Tr\big((B_{\mathrm{e}} \pm \Theta_{\mathrm{e}})\log(B_{\mathrm{e}} \pm \Theta_{\mathrm{e}})\big)-\Tr(B_{\mathrm{e}}\log B_{\mathrm{e}})
\]
and $\chi_{\mathrm{out}}$ given by the same formula with $B'_{\mathrm{e}}$ in place of $B_{\mathrm{e}}$. Put $Y \ov{\mathrm{def}}{=} G-I$ and $Y' \ov{\mathrm{def}}{=} \Gamma(G)-I = \Gamma(Y)$. Then $B_{\mathrm{e}} \pm \Theta_{\mathrm{e}} = \tfrac{1}{z_0}(I+Y \pm \tfrac{Z}{4})$, and the normalization terms $\log z_0$ cancel as before because $\Tr(I+Y \pm \tfrac{Z}{4}) = \Tr(I+Y) = z_0$. With $f(W) = (I+W)\log(I+W)$ and the coefficients $c_j$ of the proof of Theorem~\ref{thm:lower-bound}, and since $\|Y \pm \tfrac{Z}{4}\| \leq \e^{\frac{1}{8}}-1+\tfrac{1}{4} < \tfrac{1}{2}$ and similarly for $Y'$, we obtain
\begin{equation}
\label{eq:exp-delta-series}
 \chi_{\mathrm{in}}-\chi_{\mathrm{out}} = \frac{1}{z_0}\sum_{j \geq 2}c_j\sum_{w \in \mathcal{W}_j}4^{-s(w)}\big(\Tr w(Y,Z)-\Tr w(Y',Z)\big),
\end{equation}
where $\mathcal{W}_j$ is the set of words of length $j$ in the letters $\mathsf{t},\mathsf{z}$ with a positive even number $s(w)$ of letters $\mathsf{z}$, as in the proof of Theorem~\ref{thm:lower-bound}.

Fix $j \geq 2$ and $w \in \mathcal{W}_j$, with $j-s(w)$ letters $\mathsf{t}$. We have $Y = \sum_{l \geq 1}y_lT^l$ and $Y' = \sum_{l \geq 1}y_l\Gamma(T^l)$ with $y_l \ov{\mathrm{def}}{=} \tfrac{1}{8^ll!}$. In particular the power is taken before pinching. Even for $l = 2$, $\Gamma(T^2)-\Gamma(T)^2 = T_{2m,2m+1}^2(E_{2m,2m}+E_{2m+1,2m+1})$. For each of the two traces, the sum of absolute values after expansion is bounded by $n(\sum_{l\geq 1}y_l)^{j-s(w)} = n(\e^{1/8}-1)^{j-s(w)}$, since $\|T^l\|,\|\Gamma(T^l)\|,\|Z\| \leq 1$. If $j = s(w)$, the only family is the empty one, whose product is $1$. By multilinearity and absolute convergence,
\[
 \Tr w(Y,Z)-\Tr w(Y',Z) = \sum_{\boldsymbol{l}}\Big(\prod_{q}y_{l_q}\Big)\big(\Tr w_{\boldsymbol{l}}-\Tr w'_{\boldsymbol{l}}\big),
\]
where $\boldsymbol{l} = (l_q)$ runs over the families of positive integers indexed by the positions $q$ of the letters $\mathsf{t}$ in $w$, $w_{\boldsymbol{l}}$ is the product obtained by replacing the letter $\mathsf{t}$ at position $q$ by $T^{l_q}$ and each letter $\mathsf{z}$ by $Z$, and $w'_{\boldsymbol{l}}$ is obtained in the same way with $\Gamma(T^{l_q})$ in place of $T^{l_q}$. Expand both traces as sums over cyclic index sequences $(i_1,\ldots,i_j)$, as in the proof of Lemma~\ref{lem:walks}. At a position carrying $Z$, the product vanishes unless the index does not change and lies in $\mathcal{O}$. Since $\Gamma(T^l)_{ab} = (T^l)_{ab}$ when $a,b$ lie in the same half and $\Gamma(T^l)_{ab} = 0$ otherwise, the products for $w_{\boldsymbol{l}}$ and $w'_{\boldsymbol{l}}$ coincide for the sequences contained in one half, and the product for $w'_{\boldsymbol{l}}$ vanishes for the other sequences. Indeed, a cyclic sequence which meets both halves has two consecutive indices $a,b$ in different halves. If they occur at a position carrying $Z$, both products vanish, since $Z$ is diagonal and $a \neq b$. Otherwise, along such a sequence the index changes halves at some position carrying a power of $T$, and the corresponding entry $\Gamma(T^{l_q})_{ab}$ of the product for $w'_{\boldsymbol{l}}$ vanishes. Hence $\Tr w_{\boldsymbol{l}}-\Tr w'_{\boldsymbol{l}}$ is the sum of the products for $w_{\boldsymbol{l}}$ over the cyclic sequences which meet both halves. Expanding each entry of $T^{l_q}$ by \eqref{eq:walk-expansion}, each such term becomes a sum of products along closed paths of total length $\Lambda \ov{\mathrm{def}}{=} \sum_ql_q$ which visit a vertex $v \in \mathcal{O}$ (at a position carrying $Z$) and a vertex of the other half. As in the proof of Lemma~\ref{lem:walks}, this requires $\Lambda \geq 2(m+1)$. Let us check this variant of the argument, which counts steps of the expanded path instead of letters $\mathsf{t}$. Write such a closed path as a cyclic sequence of vertices $(x_0,x_1,\ldots,x_\Lambda)$ with $x_\Lambda = x_0$, where $x_{r+1}$ and $x_r$ differ by one for every $0 \leq r \leq \Lambda-1$; the positions carrying $Z$ do not move the index and are not counted in $\Lambda$. Let $v \in \mathcal{O}$ be a vertex visited at a position carrying $Z$; it exists since $s(w) \geq 2$. Assume first that $v \leq m$. Then $v$ lies in the first half, and the path visits some vertex $u \geq 2m+1$ of the second half. Going around the cycle from a visit of $v$ to a visit of $u$, and then from there back to the first visit, we traverse two disjoint arcs, and since each step changes the index by one, each arc contains at least $u-v \geq 2m+1-m = m+1$ steps. Hence $\Lambda \geq 2(m+1)$. If $v \geq 3m+1$, then the path visits some vertex $u \leq 2m$, and each of the two arcs contains at least $v-u \geq 3m+1-2m = m+1$ steps, so that again $\Lambda \geq 2(m+1)$. All entries of $T$ are nonnegative and $|Z_{vv}| \leq 1$, so that the absolute value of the product along such a path is at most the product along the same path with $|Z|$ in place of $Z$. Since $y_l = 2^{-l}\tilde y_l$ with $\tilde y_l \ov{\mathrm{def}}{=} \tfrac{1}{4^ll!}$, every family $\boldsymbol{l}$ satisfies $\prod_qy_{l_q} = 2^{-\Lambda}\prod_q\tilde y_{l_q}$, and only families with $\Lambda \geq 2m+2$ contribute to $\Tr w_{\boldsymbol{l}}-\Tr w'_{\boldsymbol{l}}$. Bounding the sum over the paths which meet both halves by the sum over all closed paths, whose products with $|Z|$ in place of $Z$ are nonnegative, we obtain
\begin{align*}
 \big|\Tr w(Y,Z)-\Tr w(Y',Z)\big| &\leq \sum_{\boldsymbol{l} \co \Lambda \geq 2m+2}2^{-\Lambda}\Big(\prod_q\tilde y_{l_q}\Big)\Tr\tilde w_{\boldsymbol{l}}
 \leq 2^{-2m-2}\sum_{\boldsymbol{l}}\Big(\prod_q\tilde y_{l_q}\Big)\Tr\tilde w_{\boldsymbol{l}} \\
 &= 2^{-2m-2}\Tr w(\widetilde{Y},|Z|),
\end{align*}
where $\tilde w_{\boldsymbol{l}}$ is $w_{\boldsymbol{l}}$ with $|Z|$ in place of $Z$, the trace being now taken over all cyclic sequences, and $\widetilde{Y} \ov{\mathrm{def}}{=} \e^{\frac{T}{4}}-I = \sum_{l \geq 1}\tilde y_lT^l$ (this matrix is used only in the present step; it is unrelated to the matrix $\widetilde{Y}_0$ of Step~3). The last equality follows, as in the expansion of $\Tr w(Y,Z)$ above, by multilinearity and absolute convergence. All entries of $\widetilde{Y}$ and $|Z|$ are nonnegative, so that the trace of every word in $\widetilde{Y}$ and $\tfrac{1}{4}|Z|$ is nonnegative. Therefore
\[
 \sum_{w \in \mathcal{W}_j}4^{-s(w)}\big|\Tr w(Y,Z)-\Tr w(Y',Z)\big|
 \leq 2^{-2m-2}\Tr\Big(\big(\widetilde{Y}+\tfrac{1}{4}|Z|\big)^j\Big)
 \leq 2^{-2m-2}nq^j,
\]
with $q \ov{\mathrm{def}}{=} \|\widetilde{Y}\|+\tfrac{1}{4} \leq \e^{\frac{1}{4}}-1+\tfrac{1}{4} < 0.535$. Inserting this in \eqref{eq:exp-delta-series} and using $|c_j| \leq \tfrac{1}{2}$ and $z_0 \geq n$, we obtain
\[
 \chi_{\mathrm{in}}-\chi_{\mathrm{out}} \leq \frac{n}{z_0}2^{-2m-3}\sum_{j \geq 2}q^j = \frac{n}{z_0}2^{-2m-3}\frac{q^2}{1-q} \leq 2^{-2m-3},
\]
since $\tfrac{q^2}{1-q} < 0.62$. Hence $\delta(X_{\mathrm{e}},\Gamma) \leq \tfrac{2}{k}2^{-2m-3} = \tfrac{4^{-m}}{4k}$. For the labels $i = 1,2$ we have $\delta_i \geq 0$ and $\delta_1+\delta_2 = k\delta(X_{\mathrm{e}},\Gamma) \leq 2^{-2m-2}$, while $\delta_i = 0$ for $i \geq 3$. Here $\delta_i \geq 0$ is part 1 of Proposition~\ref{prop:recovery}, so that $\max_i\delta_i \leq \delta_1+\delta_2 \leq 2^{-2m-2}$. Proposition~\ref{prop:recovery}, part 2, gives $r(X_{\mathrm{e}},\Gamma) \leq 2\max_i\sqrt{\delta_i} \leq 2\cdot2^{-m-1} = 2^{-m}$. Unlike Step 2 of the proof of Theorem~\ref{thm:lower-bound}, where a return channel is written explicitly, this step uses the universal recovery theorem \cite{JRSWW}, through Proposition~\ref{prop:recovery}, part 2. As in Remark~\ref{rem:lower-bound-comments}, part 5, both defects are in fact positive, by part 3 and Proposition~\ref{prop:exact}; this observation rests on Theorem~\ref{thm:upper-bound} and is not used in the rest of the proof.

\emph{Step 2: the input and output invariants.} For a positive matrix $P$, a selfadjoint matrix $Y$ of the same size (a generic matrix, not the matrix $G-I$ of Step~1) and $t \in \R$ put
\[
 \mu_t(P,Y) \ov{\mathrm{def}}{=} \big\|Y+P^{\i t}YP^{-\i t}\big\|_1 .
\]
Put $t_1 \ov{\mathrm{def}}{=} 8t_0 = 4\pi(n-1)$. Since $B_{\mathrm{e}}^{\i t} = z_0^{-\i t}\e^{\i\frac{t}{8}T}$, \eqref{eq:transfer} gives $B_{\mathrm{e}}^{\i t_1} = z_0^{-\i t_1}\i^pR$, hence $B_{\mathrm{e}}^{\i t_1}\Theta_{\mathrm{e}}B_{\mathrm{e}}^{-\i t_1} = R\Theta_{\mathrm{e}}R = -\Theta_{\mathrm{e}}$ by Lemma~\ref{lem:chain}. On the other hand, $B'_{\mathrm{e}}$ commutes with $P_1$ and $P_2$, hence so does $B'^{\i t}_{\mathrm{e}}$. Write $\Theta_{\mathrm{e}} = \Theta_+-\Theta_-$ with $\Theta_+ \ov{\mathrm{def}}{=} P_1\Theta_{\mathrm{e}}P_1 \geq 0$ and $\Theta_- \ov{\mathrm{def}}{=} -P_2\Theta_{\mathrm{e}}P_2 \geq 0$. Then
\[
 \Theta_{\mathrm{e}}+B'^{\i t}_{\mathrm{e}}\Theta_{\mathrm{e}}B'^{-\i t}_{\mathrm{e}}
 = \big(\Theta_++B'^{\i t}_{\mathrm{e}}\Theta_+B'^{-\i t}_{\mathrm{e}}\big)-\big(\Theta_-+B'^{\i t}_{\mathrm{e}}\Theta_-B'^{-\i t}_{\mathrm{e}}\big)
\]
is the difference of two positive matrices supported respectively in $P_1$ and in $P_2$. Its trace norm is therefore the sum of their traces, that is $2\Tr\Theta_++2\Tr\Theta_- = 2\|\Theta_{\mathrm{e}}\|_1 = \tfrac{2 \cdot 2m}{4z_0} = \tfrac{n}{4z_0}$, for every $t \in \R$. Using $z_0 \leq n\e^{\frac{1}{8}}$ we obtain
\begin{equation}
\label{eq:invariants}
 \mu_{t_1}(B_{\mathrm{e}},\Theta_{\mathrm{e}}) = 0, \quad
 \mu_{t_1}(B'_{\mathrm{e}},\Theta_{\mathrm{e}}) = \frac{n}{4z_0} \geq \frac{\e^{-\frac{1}{8}}}{4} > 0.22 .
\end{equation}

\emph{Step 3: invariance under comparisons.} Let $a \geq 1$, let $h \in \M_a$ be a density and let $U \in \M_n \ot \M_a$ be a unitary, and let $\epsi$ be the maximum of the errors of the labels $1$ and $2$. Put
\[
 P \ov{\mathrm{def}}{=} U(B_{\mathrm{e}} \ot h)U^*, \quad Q \ov{\mathrm{def}}{=} B'_{\mathrm{e}} \ot h, \quad
 P_\Theta \ov{\mathrm{def}}{=} U(\Theta_{\mathrm{e}} \ot h)U^*, \quad Q_\Theta \ov{\mathrm{def}}{=} \Theta_{\mathrm{e}} \ot h .
\]
Taking half sums and half differences as in \eqref{eq:half-sums} we get $\|P-Q\|_1 \leq \epsi$ and $\|P_\Theta-Q_\Theta\|_1 \leq \epsi$. By rule (b) above, $(B_{\mathrm{e}} \ot h)^{\i t} = B_{\mathrm{e}}^{\i t} \ot h^{\i t}$ with the support convention for $h$, and $h^{\i t}hh^{-\i t} = h$; by rule (a) applied to the unitary $U$, $P^{\i t} = U(B_{\mathrm{e}} \ot h)^{\i t}U^* = U(B_{\mathrm{e}}^{\i t} \ot h^{\i t})U^*$ for every $t \in \R$. This holds also when $h$, hence $P$, is singular; the invertibility of $B_{\mathrm{e}}$ is not needed here. Using $U^*U = I$ and the last identity of rule (b), we obtain
\[
 P^{\i t_1}P_\Theta P^{-\i t_1} = U\big((B_{\mathrm{e}} \ot h)^{\i t_1}(\Theta_{\mathrm{e}} \ot h)(B_{\mathrm{e}} \ot h)^{-\i t_1}\big)U^*
 = U\big(B_{\mathrm{e}}^{\i t_1}\Theta_{\mathrm{e}}B_{\mathrm{e}}^{-\i t_1} \ot h\big)U^* = -P_\Theta,
\]
by the identity $B_{\mathrm{e}}^{\i t_1}\Theta_{\mathrm{e}}B_{\mathrm{e}}^{-\i t_1} = -\Theta_{\mathrm{e}}$ of Step~2. In the same way rule (b) gives $Q^{\i t_1}Q_\Theta Q^{-\i t_1} = B'^{\i t_1}_{\mathrm{e}}\Theta_{\mathrm{e}}B'^{-\i t_1}_{\mathrm{e}} \ot h$, hence $Q_\Theta+Q^{\i t_1}Q_\Theta Q^{-\i t_1} = (\Theta_{\mathrm{e}}+B'^{\i t_1}_{\mathrm{e}}\Theta_{\mathrm{e}}B'^{-\i t_1}_{\mathrm{e}}) \ot h$, whose trace norm is $\tfrac{n}{4z_0}$ by \eqref{eq:invariants} and $\|Y \ot h\|_1 = \|Y\|_1$ for every $Y \in \M_n$. Thus $\mu_{t_1}(P,P_\Theta) = 0$ and $\mu_{t_1}(Q,Q_\Theta) = \tfrac{n}{4z_0}$.

Put $Y_0 \ov{\mathrm{def}}{=} \tfrac{1}{4}G^{-1}Z$, so that $B_{\mathrm{e}}Y_0 = \Theta_{\mathrm{e}}$ and $\|Y_0\| \leq \tfrac{1}{4}\e^{\frac{1}{8}}$, and put $\widetilde{Y}_0 \ov{\mathrm{def}}{=} U(Y_0 \ot I_a)U^*$. Then $P_\Theta = P\widetilde{Y}_0$, and since $P_\Theta$ is selfadjoint also $P_\Theta = \widetilde{Y}_0^*P$. Write $t = t_1$. We have
\begin{align*}
 \frac{n}{4z_0} = \mu_t(Q,Q_\Theta)
 &\leq \mu_t(P,P_\Theta)+\|Q_\Theta-P_\Theta\|_1+\big\|Q^{\i t}Q_\Theta Q^{-\i t}-P^{\i t}P_\Theta P^{-\i t}\big\|_1 \\
 &\leq 0+\epsi+\big\|Q^{\i t}(Q_\Theta-P_\Theta)Q^{-\i t}\big\|_1+\big\|Q^{\i t}P_\Theta Q^{-\i t}-P^{\i t}P_\Theta P^{-\i t}\big\|_1 \\
 &\leq 2\epsi+\big\|(Q^{\i t}-P^{\i t})P\widetilde{Y}_0Q^{-\i t}\big\|_1+\big\|P^{\i t}\widetilde{Y}_0^*P(Q^{-\i t}-P^{-\i t})\big\|_1 \\
 &\leq 2\epsi+2\|Y_0\|\big\|(Q^{\i t}-P^{\i t})P\big\|_1 ,
\end{align*}
where in the last step we used $\|Q^{\i t}\|,\|P^{\i t}\| \leq 1$, $\|\widetilde{Y}_0^*\| = \|\widetilde{Y}_0\| = \|U(Y_0 \ot I_a)U^*\| = \|Y_0\|$ and $\|P(Q^{-\i t}-P^{-\i t})\|_1 = \|(Q^{\i t}-P^{\i t})P\|_1$, the two matrices being adjoint to each other. Put $\epsi' \ov{\mathrm{def}}{=} \|P-Q\|_1$, so that $\epsi' \leq \epsi$ by the first estimate of this step. The matrices $P = U(B_{\mathrm{e}} \ot h)U^*$ and $Q = B'_{\mathrm{e}} \ot h$ are densities in $\M_n \ot \M_a = \M_{na}$; in particular $\Tr P = 1$. Lemma~\ref{lem:phase-continuity}, applied to $P$ and $Q$ with $N = na$, in its second form since $\Tr P = 1$, gives for every $t \in \R$
\[
 \big\|(Q^{\i t}-P^{\i t})P\big\|_1 \leq |t|\epsi'+2\sqrt{\epsi'} \leq |t|\epsi+2\sqrt{\epsi} ,
\]
the second inequality because $x \mapsto |t|x+2\sqrt{x}$ is nondecreasing on $[0,\infty)$. Inserting this with $t = t_1 = 4\pi(n-1)$ in the previous estimate and using $2\|Y_0\| \leq \tfrac{1}{2}\e^{\frac{1}{8}}$, we obtain
\[
 \frac{n}{4z_0} \leq 2\epsi+\frac{\e^{\frac{1}{8}}}{2}\big(4\pi(n-1)\epsi+2\sqrt{\epsi}\big) .
\]
Suppose that $\epsi \leq \tfrac{1}{100n}$. Since $n \geq 4$, we have $2\epsi \leq 0.005$, $4\pi(n-1)\epsi < \tfrac{4\pi}{100} < 0.126$ and $2\sqrt{\epsi} \leq \tfrac{2}{\sqrt{400}} = 0.1$, while $\tfrac{1}{2}\e^{\frac{1}{8}} < 0.567$. The right-hand side is then less than $0.005+0.567 \cdot 0.226 < 0.134$, which contradicts \eqref{eq:invariants}. Hence $\epsi > \tfrac{1}{100n}$.
\end{proof}

\begin{remark}
\label{rem:modular-obstruction}
\normalfont
1. For an isometry $W$ and a density $h$, the two replacements
\[
(P,Y) \mapsto (WPW^*,WYW^*), \quad (P,Y) \mapsto (P \ot h,Y \ot h)
\]
leave the quantity $\mu_t(P,Y)$ unchanged. Indeed, by rule (a),
\[
 (WPW^*)^{\i t}(WYW^*)(WPW^*)^{-\i t} = WP^{\i t}W^*WYW^*WP^{-\i t}W^* = WP^{\i t}YP^{-\i t}W^* ,
\]
so that $WYW^*+(WPW^*)^{\i t}WYW^*(WPW^*)^{-\i t} = W(Y+P^{\i t}YP^{-\i t})W^*$, which has the same trace norm as $Y+P^{\i t}YP^{-\i t}$, since $|WXW^*| = W|X|W^*$ for an isometry $W$ and every square matrix $X$ of the appropriate size (both sides are positive and have the same square $WX^*XW^*$), and $\Tr(W|X|W^*) = \Tr(|X|W^*W) = \Tr|X|$. By rule (b), $Y \ot h+(P \ot h)^{\i t}(Y \ot h)(P \ot h)^{-\i t} = (Y+P^{\i t}YP^{-\i t}) \ot h$, whose trace norm is that of $Y+P^{\i t}YP^{-\i t}$, since $\|X \ot h\|_1 = \|X\|_1$ for a density $h$. These two invariances hold for singular $P$ and $h$. We next spell out the continuity estimate from Step 3 of the proof of Proposition~\ref{prop:modular-obstruction} in a general form, which isolates the two properties of $\mu_t$ used there: its exact invariance under the two replacements above, and its continuity along pairs whose second entry is the product of the first one with a bounded matrix. Suppose that $P,Q$ are densities, $P_\Theta = PY_1$ is selfadjoint for some matrix $Y_1$, $Q_\Theta$ is selfadjoint, $\|P-Q\|_1 \leq \epsi$ and $\|P_\Theta-Q_\Theta\|_1 \leq \epsi$. Then for every $t \in \R$ we have, by the computation of Step 3 of the proof of Proposition~\ref{prop:modular-obstruction}, with $Y_1$ in place of $\widetilde{Y}_0$, and by Lemma~\ref{lem:phase-continuity} applied to the densities $P$ and $Q$, in its second form, whose right-hand side $|t|x+2\sqrt{x}$ is nondecreasing in $x = \|P-Q\|_1 \leq \epsi$,
\[
 \mu_t(Q,Q_\Theta) \leq \mu_t(P,P_\Theta)+2\epsi+2\|Y_1\|(|t|\epsi+2\sqrt{\epsi}).
\]
The factor $\|Y_1\|$ cannot be dispensed with: the quantity $\mu_t$ is invariant, but it is not continuous in the pair $(P,Y)$ for the trace norm. For instance, for $0 < \eta < \tfrac{1}{2}$ put $\sigma_x \ov{\mathrm{def}}{=} E_{12}+E_{21} \in \M_2$, where $E_{jl}$ now denote the matrix units of $\M_2$, and
\[
 P \ov{\mathrm{def}}{=} \diag(1-\eta,\eta), \quad Q \ov{\mathrm{def}}{=} \diag(1,0), \quad
 P_\Theta = Q_\Theta \ov{\mathrm{def}}{=} \frac{1}{4}\sigma_x, \quad t \ov{\mathrm{def}}{=} \frac{\pi}{\log\frac{1-\eta}{\eta}} .
\]
Then $P,Q$ are densities with $\|P-Q\|_1 = 2\eta$ and $P_\Theta-Q_\Theta = 0$. Since $P^{\i t} = \diag((1-\eta)^{\i t},\eta^{\i t})$, we have
\[
 P^{\i t}\sigma_xP^{-\i t} = \e^{\i t\log\frac{1-\eta}{\eta}}E_{12}+\e^{-\i t\log\frac{1-\eta}{\eta}}E_{21} = \e^{\i\pi}E_{12}+\e^{-\i\pi}E_{21} = -\sigma_x ,
\]
so that $\mu_t(P,P_\Theta) = 0$, whereas $Q^{\i t} = Q^{-\i t} = E_{11}$ by \eqref{eq:powers} gives $Q^{\i t}\sigma_xQ^{-\i t} = E_{11}\sigma_xE_{11} = 0$ and $\mu_t(Q,Q_\Theta) = \tfrac{1}{4}\|\sigma_x\|_1 = \tfrac{1}{2}$. Here $P_\Theta = PY_1$ with $Y_1 \ov{\mathrm{def}}{=} P^{-1}P_\Theta = \tfrac{1}{4}(\tfrac{1}{1-\eta}E_{12}+\tfrac{1}{\eta}E_{21})$ and $\|Y_1\| = \tfrac{1}{4}\max(\tfrac{1}{1-\eta},\tfrac{1}{\eta}) = \tfrac{1}{4\eta}$, so that the estimate above is not violated: with $\epsi = 2\eta$ its right-hand side is at least $2\|Y_1\| \cdot 2\sqrt{2\eta} = \tfrac{\sqrt{2\eta}}{\eta} = (\tfrac{2}{\eta})^{\frac{1}{2}}$. In this example $t$ depends on $\eta$, but the discontinuity also holds at every fixed time. Indeed, with $P_\eta \ov{\mathrm{def}}{=} \diag(1-\eta,\eta)$ and $\theta_\eta \ov{\mathrm{def}}{=} t\log\frac{1-\eta}{\eta}$ we have $\tfrac{1}{4}\sigma_x+P_\eta^{\i t}\tfrac{1}{4}\sigma_xP_\eta^{-\i t} = \tfrac{1}{4}\big((1+\e^{\i\theta_\eta})E_{12}+(1+\e^{-\i\theta_\eta})E_{21}\big)$, whose trace norm is $\tfrac{1}{2}|1+\e^{\i\theta_\eta}| = |\cos\tfrac{\theta_\eta}{2}|$. For fixed $t \neq 0$ and $\eta_l \ov{\mathrm{def}}{=} (1+\e^{(2l+1)\pi/|t|})^{-1}$, $l \geq 1$, we get $\theta_{\eta_l} = \pm(2l+1)\pi$, the sign being that of $t$, hence $\mu_t(P_{\eta_l},\tfrac{1}{4}\sigma_x) = 0$ for all $l$, while $\eta_l \to 0$ and $\mu_t(Q,\tfrac{1}{4}\sigma_x) = \tfrac{1}{2}$; for $t = 0$ we have $\mu_0(P_\eta,\tfrac{1}{4}\sigma_x) = 1$ for every $0 < \eta < \tfrac{1}{2}$, whereas $\mu_0(Q,\tfrac{1}{4}\sigma_x) = \tfrac{1}{2}$. In the proof of Proposition~\ref{prop:modular-obstruction}, the bound $\|Y_0\| \leq \tfrac{1}{4}\e^{\frac{1}{8}}$ is the place where the uniform conditioning of the mean $B_{\mathrm{e}}$ with respect to $\Theta_{\mathrm{e}}$ enters.
The unitary group $B_{\mathrm{e}}^{\i t}$ of the input mean reverses the chain up to a scalar phase at time $t_1 = 4\pi(n-1)$, whereas the modular group of the output mean preserves the two halves. Thus the first obstruction of Theorem~\ref{thm:lower-bound}, which uses the auxiliary operator $H_0$, is here replaced by a comparison of two modular groups at a time of order $n$.

2. Proposition~\ref{prop:modular-obstruction} gives the same qualitative conclusion as Theorem~\ref{thm:lower-bound}: the Holevo loss is at most $\tfrac{4^{-m}}{4k}$ and the recovery error at most $2^{-m}$, whereas the catalytic distance is at least $\tfrac{1}{400m}$. The constants are worse, but the mean is now the Gibbs state $\e^{T/8}/\Tr\e^{T/8}$ of the hopping matrix $T$, and the obstruction is expressed by the action of the modular groups of the two means on the common half difference $\Theta_{\mathrm{e}}$.
\end{remark}


\section{Relative modular frequencies}
\label{sec:modular}

In this section and the next one we prepare the proof of the upper bound in Theorem~\ref{thm:main}. Let us describe the strategy. A unitary $U$ with $U(A_i \ot h)U^* \approx A'_i \ot h$ for all labels yields, after taking square roots, operators which nearly intertwine $(A_i \ot h)^{\frac{1}{2}}$ and $(A'_i \ot h)^{\frac{1}{2}}$ for all labels. We go in the opposite direction. First, we express the loss of relative entropy exactly as an integral, over the imaginary axis and the line $\Re z = \tfrac{1}{2}$, of squared defects of intertwining between the relative modular groups of the input and output pairs (Lemma~\ref{lem:mellin}). The weight $\tfrac{\pi^2}{\sinh^2(\pi v)}$ on the imaginary axis decays like $\e^{-2\pi|v|}$, so that for a small positive loss $\delta$ we use a cutoff $V$ of the order of $\log\tfrac{1}{\delta}$. More precisely, \eqref{eq:mellin-inequality} gives $\int_{-V}^V f_A(v)^2\d v \leq \tfrac{2}{\pi}\sinh^2(\pi V)\delta$ for a pair with loss $\delta$. This is an integral estimate, with an exponentially growing constant. Second, we filter the Kraus operators of $\Phi$ in the logarithmic scale of the mean densities, with a filter whose Fourier transform essentially lives in $[-V,V]$ and whose width in the logarithmic scale is of order $\tfrac{1}{V}$ (Lemma~\ref{lem:filter}). The resulting family depends only on the means, the chosen Kraus representation of $\Phi$ and $V$, hence is common to all labels, and its quadratic intertwining defect for each label is $O(V^{-2})$ if the loss for that label is at most $\e^{-4\pi V}$. Indeed, $\sinh^2(\pi V)\e^{-4\pi V} \leq \tfrac{1}{4}\e^{-2\pi V}$ in \eqref{eq:dA}, and we use \eqref{eq:kappa-bound} and \eqref{eq:epsA}. Third, we discretize and realize the changes of scale by a finite auxiliary density whose eigenvalues form a finite geometric progression with multiplicities (Lemma~\ref{lem:finite}). In Section~\ref{sec:rounding} we convert a nearly intertwining family with both marginal sums equal to the identity into a single unitary, losing only a square root. Under the above bound on the individual losses we thus get an error $O(V^{-1})$, that is $O(|\log\delta|^{-1})$ for $V = \tfrac{1}{4\pi}\log\tfrac{1}{\delta}$. We keep the individual estimates in order to treat a bound on the average loss as well.

\paragraph{Standing assumptions and notation.}
Throughout this section, $H$ and $K$ are finite-dimensional Hilbert spaces and $\Phi \co \B(H) \to \B(K)$ is a channel with Kraus operators $K_1,\ldots,K_{N_\Phi} \co H \to K$ as in \eqref{eq:kraus}. We fix a faithful positive operator $B$ on $H$, not necessarily of trace one, such that $B' \ov{\mathrm{def}}{=} \Phi(B)$ is faithful on $K$. All sums over $\ell$ run from $1$ to $N_\Phi$. A density $A$ on $H$ is called admissible if it is faithful. Then $A' \ov{\mathrm{def}}{=} \Phi(A)$ is faithful too: if $a_{\min} > 0$ is the smallest eigenvalue of $A$, then $B \leq \norm{B}I_H$ gives $a_{\min}\norm{B}^{-1}B \leq a_{\min}I_H \leq A$, hence $A' \geq a_{\min}\norm{B}^{-1}B'$ by the positivity of $\Phi$, and $A'$ is faithful since $B'$ is. In the applications, $B$ will be the mean $B_\omega$ of a list, compressed to its support by Lemma~\ref{lem:support}. More precisely, $H$ and $K$ are then replaced by $pH$ and $p'K$, where $p \ov{\mathrm{def}}{=} \supp B_\omega$ and $p' \ov{\mathrm{def}}{=} \supp\Phi(B_\omega)$, and $\Phi$ by its compression $\Phi_0 \co \B(pH) \to \B(p'K)$ of Lemma~\ref{lem:support}, with Kraus operators $K_\ell|_{pH}$. Thus both $B_\omega|_{pH}$ and $\Phi_0(B_\omega|_{pH}) = \Phi(B_\omega)|_{p'K}$ are faithful. The projections $p$ and $p'$ depend only on the mean, hence the same compression serves all the labels; see also the paragraph following the proof of Lemma~\ref{lem:mellin}, part (c). We write the spectral decompositions
\[
 B = \sum_{s}b_se_se_s^* ,\quad
 B' = \sum_{p}b'_pe'_pe_p'^* ,\quad
 A = \sum_{j}a_jf_jf_j^* ,\quad
 A' = \sum_{q}a'_qf'_qf_q'^* ,
\]
where $(e_s)$ and $(f_j)$ are orthonormal bases of $H$, $(e'_p)$ and $(f'_q)$ are orthonormal bases of $K$, and all the eigenvalues are strictly positive. In these decompositions, $p$ is an index of the eigenvalues of $B'$; except in part (c) of the paragraph following the proof of Lemma~\ref{lem:mellin}, the letters $p$ and $p'$ do not denote the above support projections in the rest of this section. For an operator $x$ between two of the spaces $H,K$ and orthonormal bases of the source and of the target space, the numbers $\la e'_p,xf_j\ra$ (for instance) are the entries of $x$ between these bases, and $\norm{x}_2^2$ is the sum of the squared moduli of these entries, whatever the chosen orthonormal bases. We use the Fourier transform $\widehat g(v) \ov{\mathrm{def}}{=} \int_{\R}g(u)\e^{\i vu}\d u$ of $g \in \L^1(\R)$ and the Plancherel identity $\int_\R|g|^2\d u = \tfrac{1}{2\pi}\int_\R|\widehat g|^2\d v$ for $g \in \L^1(\R) \cap \L^2(\R)$, see \cite{Rud87}, whose normalization of the Fourier transform differs from ours by a change of variables and a constant factor. Both extend entrywise to integrable and square integrable functions with values in a space of operators between finite-dimensional Hilbert spaces, the modulus being replaced by the Hilbert--Schmidt norm.

We shall use Euler's integral
\begin{equation}
\label{eq:euler}
 \int_0^\infty\frac{t^{z-1}}{1+t}\d t = \int_\R\frac{\e^{zu}}{1+\e^u}\d u = \frac{\pi}{\sin(\pi z)} ,
 \quad 0 < \Re z < 1 ,
\end{equation}
where $t^{z-1} \ov{\mathrm{def}}{=} \e^{(z-1)\log t}$; both integrals converge absolutely and are equal by the substitution $t = \e^u$. For completeness we recall the proof of the second equality. Let $R > 0$ and integrate the meromorphic function $\zeta \mapsto \tfrac{\e^{z\zeta}}{1+\e^\zeta}$ along the boundary of the rectangle with vertices $-R$, $R$, $R+2\pi\i$, $-R+2\pi\i$. The only pole inside is $\zeta = \i\pi$, with residue $\tfrac{\e^{\i\pi z}}{\e^{\i\pi}} = -\e^{\i\pi z}$. On the upper side the integrand equals $\e^{2\pi\i z}\tfrac{\e^{zu}}{1+\e^u}$ at $\zeta = u+2\pi\i$. On the two vertical sides $\zeta = \pm R+\i y$, $0 \leq y \leq 2\pi$, we have $|\e^{z\zeta}| = \e^{\pm R\Re z-y\Im z} \leq \e^{\pm R\Re z}\e^{2\pi|\Im z|}$, so that the modulus of the integrand is at most $\e^{2\pi|\Im z|}\tfrac{\e^{R\Re z}}{\e^R-1}$ and $\e^{2\pi|\Im z|}\tfrac{\e^{-R\Re z}}{1-\e^{-R}}$ respectively; these bounds tend to zero as $R \to \infty$, since $0 < \Re z < 1$ and $z$ is fixed. Letting $R \to \infty$, the residue theorem gives $(1-\e^{2\pi\i z})\int_\R\tfrac{\e^{zu}}{1+\e^u}\d u = -2\pi\i\e^{\i\pi z}$, that is $\int_\R\tfrac{\e^{zu}}{1+\e^u}\d u = \tfrac{2\pi\i}{\e^{\i\pi z}-\e^{-\i\pi z}} = \tfrac{\pi}{\sin(\pi z)}$.

\subsection{An exact Mellin identity for the loss of relative entropy}
\label{subsec:mellin}

\begin{lemma}
\label{lem:mellin}
Let $A$ be an admissible density and put $A' \ov{\mathrm{def}}{=} \Phi(A)$. For $v \in \R$ put $s \ov{\mathrm{def}}{=} \tfrac{1}{2}+\i v$ and define $f_A(v),g_A(v) \geq 0$ by
\begin{align*}
 f_A(v)^2 &\ov{\mathrm{def}}{=} \sum_{\ell}\bnorm{\big(B'^{\i v}K_\ell B^{-\i v}-A'^{\i v}K_\ell A^{-\i v}\big)A^{\frac{1}{2}}}_2^2 ,\\
 g_A(v)^2 &\ov{\mathrm{def}}{=} \sum_{\ell}\bnorm{B^{\frac{1}{2}}\big(K_\ell^*B'^{-s}A'^{s}-B^{-s}A^{s}K_\ell^*\big)}_2^2 .
\end{align*}
Then $f_A$ and $g_A$ are continuous, $f_A(0) = 0$, $f_A(v) \leq 2$ for any $v \in \R$, and
\begin{equation}
\label{eq:mellin-identity}
 D(A\Vert B)-D(A'\Vert B') = \frac{1}{2\pi}\int_{\R}\bigg(\frac{\pi^2f_A(v)^2}{\sinh^2(\pi v)}+\frac{\pi^2g_A(v)^2}{\cosh^2(\pi v)}\bigg)\d v ,
\end{equation}
where the integrand, defined for $v \neq 0$, is nonnegative. In particular
\begin{equation}
\label{eq:mellin-inequality}
 \frac{1}{2\pi}\int_{\R}\frac{\pi^2}{\sinh^2(\pi v)}f_A(v)^2\d v \leq D(A\Vert B)-D(A'\Vert B') .
\end{equation}
\end{lemma}

Thus the loss of relative entropy is the sum of two integrals of squared intertwining defects, on the line $\Re z = 0$ for the pairs of imaginary powers and on the line $\Re z = \tfrac{1}{2}$ for the complex powers $B^{-s}A^s$.

For the comparison with the formula for states, put $c \ov{\mathrm{def}}{=} \Tr B = \Tr B' > 0$, $\widetilde B \ov{\mathrm{def}}{=} c^{-1}B$ and $\widetilde B' \ov{\mathrm{def}}{=} c^{-1}B' = \Phi(\widetilde B)$. Both are faithful densities. Indeed $\widetilde B$ is faithful with $\Tr\widetilde B = 1$, and $\Tr B' = \Tr\Phi(B) = \Tr B = c$ since $\Phi$ preserves the trace, so that $\widetilde B' = \Phi(\widetilde B)$ is faithful on $K$ with $\Tr\widetilde B' = 1$. If $B = \sum_\lambda\lambda E_\lambda$ is the spectral decomposition of $B$, then $\widetilde B = \sum_\lambda(c^{-1}\lambda)E_\lambda$, and \eqref{eq:powers} gives, for every $z \in \Cbb$,
\[
 \widetilde B^{z} = \sum_\lambda(c^{-1}\lambda)^{z}E_\lambda = \sum_\lambda\e^{z(\log\lambda-\log c)}E_\lambda = c^{-z}B^{z},
 \qquad c^{-z} \ov{\mathrm{def}}{=} \e^{-z\log c},
\]
and in the same way $(\widetilde B')^{z} = c^{-z}B'^{z}$ and $\log\widetilde B = \log B-(\log c)I_H$, $\log\widetilde B' = \log B'-(\log c)I_K$. We use these identities for $z = \i v$, $z = -\i v$, $z = \tfrac{1}{2}$ and $z = -s = -\tfrac{1}{2}-\i v$. Since $\log\widetilde B = \log B-(\log c)I_H$ and $\Tr A = 1$, we have
\[
 D(A\Vert\widetilde B) = D(A\Vert B)+(\log c)\Tr A = D(A\Vert B)+\log c .
\]
Likewise $\log\widetilde B' = \log B'-(\log c)I_K$ and $D(A'\Vert\widetilde B') = D(A'\Vert B')+(\log c)\Tr A' = D(A'\Vert B')+\log c$. Thus the difference is unchanged. For the first integrand,
\[
 (\widetilde B')^{\i v}K_\ell\widetilde B^{-\i v}
 = c^{-\i v}c^{\i v}B'^{\i v}K_\ell B^{-\i v}
 = B'^{\i v}K_\ell B^{-\i v} .
\]
Hence each term of $f_A(v)^2$, and therefore $f_A(v)$ itself, is the same for $(B,B')$ and for $(\widetilde B,\widetilde B')$. For the second one we have
\begin{align*}
 &\widetilde B^{\frac{1}{2}}\big(K_\ell^*(\widetilde B')^{-s}A'^s-\widetilde B^{-s}A^sK_\ell^*\big)\\
 &\quad = c^{-\frac{1}{2}}c^sB^{\frac{1}{2}}\big(K_\ell^*B'^{-s}A'^s-B^{-s}A^sK_\ell^*\big)
\end{align*}
where we used $\widetilde B^{\frac{1}{2}} = c^{-\frac{1}{2}}B^{\frac{1}{2}}$, $(\widetilde B')^{-s} = c^{s}B'^{-s}$ and $\widetilde B^{-s} = c^{s}B^{-s}$, so that both terms inside the parentheses acquire the same factor $c^{s}$, and $c^{s-\frac{1}{2}} = c^{\i v}$ has modulus one, since $c^{s-\frac{1}{2}} = \e^{\i v\log c}$ with $v \in \R$. Hence
\[
 \bnorm{\widetilde B^{\frac{1}{2}}\big(K_\ell^*(\widetilde B')^{-s}A'^s-\widetilde B^{-s}A^sK_\ell^*\big)}_2
 = \bnorm{B^{\frac{1}{2}}\big(K_\ell^*B'^{-s}A'^s-B^{-s}A^sK_\ell^*\big)}_2
 \quad (1 \leq \ell \leq N_\Phi) .
\]
Thus both functions $f_A$ and $g_A$ are unchanged. In the following comparison we therefore take $\Tr B = 1$. The proof of the lemma itself applies to the original $B$.

The identity \eqref{eq:mellin-identity} is not new: it coincides with the boundary form of the exact identity obtained by Yang \cite[Theorem~II.1, (II.5)]{Yan26} for faithful states in finite dimensions. We use the numbering of the second version of \cite{Yan26}, in which the defects $\epsi_0$ and $\epsi_1$ are defined in (II.3), their expression as Schwarz defects of $\Phi^\dagger$ is (A.2), the boundary formula is (II.5) and the surface formula is (II.7); in the first version of \cite{Yan26} these four formulas are numbered (II.3), (II.5), (II.8) and (II.9), respectively. With the above normalization, put $\rho \ov{\mathrm{def}}{=} A$ and $\sigma \ov{\mathrm{def}}{=} B$, now of trace one, so that $\Phi(\rho) = A'$ and $\Phi(\sigma) = B'$. Then $\rho$ and $\sigma$ are faithful states on the finite-dimensional space $H$, and $\Phi(\rho)$ and $\Phi(\sigma)$ are faithful states on the finite-dimensional space $K$: $B'$ is faithful by the standing assumptions, and $A' \geq a_{\min}\norm{B}^{-1}B'$, where $a_{\min} > 0$ is the smallest eigenvalue of $A$, as shown at the beginning of this section. This is the setting of \cite[Section~II.A]{Yan26}, where $\rho,\sigma > 0$ and all complex powers are defined by $a^z = \e^{z\log a}$. The first version of \cite{Yan26} also restricts the output algebra to the common support of $\Phi(\rho)$ and $\Phi(\sigma)$; here this support is $I_K$, so that no restriction is needed. In the applications, the compression of the mean to its support is made beforehand by Lemma~\ref{lem:support}. By \cite[(IV.18)--(IV.19)]{Yan26}, the numerator of the first integrand of \cite[(II.5)]{Yan26} at the parameter $s' \in \R$ equals $\sum_\ell\norm{(B'^{-\i s'}K_\ell B^{\i s'}-A'^{-\i s'}K_\ell A^{\i s'})A^{\frac{1}{2}}}_2^2 = f_A(-s')^2$. By \cite[(IV.16)--(IV.17)]{Yan26}, the numerator of the second integrand equals $\sum_\ell\norm{A'^{\i s'}K_\ell A^{\frac{1}{2}-\i s'}-A'^{\frac{1}{2}}B'^{-\frac{1}{2}+\i s'}K_\ell B^{\frac{1}{2}-\i s'}}_2^2 = g_A(s')^2$; for the last equality, note that with $s = \tfrac{1}{2}+\i s'$ the operator $A'^{\i s'}(B^{\frac{1}{2}}(K_\ell^*B'^{-s}A'^{s}-B^{-s}A^{s}K_\ell^*))^*B^{-\i s'}$ equals $A'^{\frac{1}{2}}B'^{-\frac{1}{2}+\i s'}K_\ell B^{\frac{1}{2}-\i s'}-A'^{\i s'}K_\ell A^{\frac{1}{2}-\i s'}$, and that multiplication by the unitaries $A'^{\i s'}$ and $B^{-\i s'}$ and passage to the adjoint preserve the Hilbert--Schmidt norm. Finally $\tfrac{1}{2\pi}\tfrac{\pi^2}{\sinh^2(\pi v)} = \tfrac{\pi}{\cosh(2\pi v)-1}$ and $\tfrac{1}{2\pi}\tfrac{\pi^2}{\cosh^2(\pi v)} = \tfrac{\pi}{\cosh(2\pi v)+1}$, which are the weights of \cite[(II.5)]{Yan26}, and both weights are even functions. Thus the two identities are the same statement. Yang obtains it from the Poisson representation of a bounded harmonic function on the strip $0 \leq \Re z \leq \tfrac{1}{2}$. Only the method of the proof below is different: it uses a resolvent functional, an exact completion of squares and a Mellin transform, and the Kraus forms of both integrands, which also appear in \cite[(IV.16)--(IV.19)]{Yan26}, come out of it directly.

If the loss vanishes, then $B'^{\i v}K_\ell B^{-\i v}A^{\frac{1}{2}} = A'^{\i v}K_\ell A^{-\i v}A^{\frac{1}{2}}$ for all $v$ and $\ell$. Indeed, the first integrand in \eqref{eq:mellin-identity} has integral zero and is continuous and nonnegative away from zero, and $f_A(0) = 0$. Cancelling $A^{\frac{1}{2}}$ on the right, multiplying on the left by $B'^{-\i v}$ and on the right by $A^{\i v}$ gives $B'^{-\i v}A'^{\i v}K_\ell = K_\ell B^{-\i v}A^{\i v}$. Multiplying on the left by $K_\ell^*$ and summing yields $\Phi^\dagger(B'^{-\i v}A'^{\i v}) = B^{-\i v}A^{\i v}$. Conversely, if this last equality holds then both sides are unitary and \eqref{eq:kraus-schwarz} applied to $B'^{-\i v}A'^{\i v}$ gives the intertwining identity for each $\ell$. If the equality of the cocycles holds for every $v \in \R$, differentiation at $v = 0$ gives, after division by $\i$,
\[
\Phi^\dagger(\log A'-\log B') = \log A-\log B .
\]
Thus $D(A\Vert B) = \Tr(A\Phi^\dagger(\log A'-\log B')) = \Tr(A'(\log A'-\log B')) = D(A'\Vert B')$. This is a Kraus form of Petz's characterization of sufficiency by Connes cocycles \cite[Theorem~3]{Pet88}, see also \cite[Theorem~3, (iv), p.~267]{JP}. The method of the proof, namely a resolvent quasi-entropy and its monotonicity under channels, follows Petz \cite{Pet88}. For the restriction to a subalgebra, an exact resolvent remainder appears in the work of Carlen and Vershynina \cite[Lemma~2.1, (2.6)--(2.7), and (2.8)--(2.9) in the proof of Theorem~1.5]{CV}.

\begin{proof}
In Steps 1--5 the letters $s$ and $p$ are indices of the eigenvalues of $B$ and of $B'$; the complex number $s = \tfrac{1}{2}+\i v$ of the statement appears only in Steps 6 and 7, where the index of the eigenvalues of $B$ is renamed $r$.

\emph{Step 1: a resolvent functional.} For $\lambda > 0$ and $x,z \in \B(H)$ put
\[
 J_\lambda(x) \ov{\mathrm{def}}{=} \bnorm{(I-x)A^{\frac{1}{2}}}_2^2+\lambda\bnorm{B^{\frac{1}{2}}x}_2^2
 \quad \text{and} \quad
 Q_\lambda(z) \ov{\mathrm{def}}{=} \bnorm{zA^{\frac{1}{2}}}_2^2+\lambda\bnorm{B^{\frac{1}{2}}z}_2^2 .
\]
Write $x_{sj} \ov{\mathrm{def}}{=} \la e_s,xf_j\ra$ and $\mathcal{W}_{sj} \ov{\mathrm{def}}{=} \la e_s,f_j\ra$, so that $(\mathcal{W}_{sj})$ is a unitary matrix. The entries of $(I-x)A^{\frac{1}{2}}$ and $B^{\frac{1}{2}}x$ between the bases $(f_j)$ and $(e_s)$ are $a_j^{\frac{1}{2}}(\mathcal{W}_{sj}-x_{sj})$ and $b_s^{\frac{1}{2}}x_{sj}$. Hence
\[
 J_\lambda(x) = \sum_{s,j}\big(a_j|\mathcal{W}_{sj}-x_{sj}|^2+\lambda b_s|x_{sj}|^2\big) .
\]
For $a,\beta > 0$ and $\gamma,\xi \in \Cbb$, completing the square gives
\[
 a|\gamma-\xi|^2+\lambda\beta|\xi|^2 = (a+\lambda\beta)\Big|\xi-\frac{a\gamma}{a+\lambda\beta}\Big|^2+\frac{\lambda a\beta|\gamma|^2}{a+\lambda\beta} .
\]
Consequently $J_\lambda$ has a unique minimizer $x_\lambda$, given by $(x_\lambda)_{sj} = \tfrac{a_j\mathcal{W}_{sj}}{a_j+\lambda b_s}$, its minimum is
\begin{equation}
\label{eq:jlambda}
 j_\lambda \ov{\mathrm{def}}{=} J_\lambda(x_\lambda) = \sum_{s,j}\frac{\lambda b_sa_j|\mathcal{W}_{sj}|^2}{a_j+\lambda b_s} ,
\end{equation}
and, since $Q_\lambda(z) = \sum_{s,j}(a_j+\lambda b_s)|z_{sj}|^2$, we have
\begin{equation}
\label{eq:quadratic-expansion}
 J_\lambda(y) = j_\lambda+Q_\lambda(y-x_\lambda) \quad (y \in \B(H)) .
\end{equation}
We denote by $J'_\lambda$, $Q'_\lambda$, $x'_\lambda$ and $j'_\lambda$ the same objects for the pair $(A',B')$ on $K$. Equivalently, $x_\lambda$ solves $\lambda Bx_\lambda+x_\lambda A = A$, since the $(s,j)$ entry of the left-hand side is $(\lambda b_s+a_j)(x_\lambda)_{sj} = a_j\mathcal{W}_{sj}$. In particular no commutation of $A$ and $B$ is used.

\emph{Step 2: the integral of $j_\lambda$.} Let $R > 0$. Since $\int_0^R\tfrac{b_s}{a_j+\lambda b_s}\d\lambda = \log(1+\tfrac{Rb_s}{a_j})$, \eqref{eq:jlambda} gives
\begin{align*}
 \int_0^Rj_\lambda\frac{\d\lambda}{\lambda} &= \sum_{s,j}a_j|\mathcal{W}_{sj}|^2\log\Big(1+\frac{Rb_s}{a_j}\Big) \\
 &= \sum_{s,j}a_j|\mathcal{W}_{sj}|^2\Big(\log R+\log b_s-\log a_j+\log\Big(1+\frac{a_j}{Rb_s}\Big)\Big) .
\end{align*}
For each column and for the trace, respectively, we have $\sum_s|\mathcal{W}_{sj}|^2 = \norm{f_j}^2 = 1$, $\sum_ja_j = \Tr A = 1$. For the logarithms we obtain
\[
\sum_{s,j}a_j|\mathcal{W}_{sj}|^2\log b_s = \sum_ja_j\la(\log B)f_j,f_j\ra = \Tr(A\log B), \quad \sum_ja_j\log a_j = \Tr(A\log A).
\]
Moreover $0 \leq \log(1+\tfrac{a_j}{Rb_s}) \leq \tfrac{a_j}{Rb_s}$. Thus the contribution of the last logarithm is bounded by $\tfrac{1}{R\min_s b_s}\sum_j a_j^2\sum_s|\mathcal{W}_{sj}|^2 = \tfrac{\Tr A^2}{R\min_s b_s} \leq \tfrac{1}{R\min_s b_s}$, since $0 < a_j \leq 1$. Hence
\begin{equation}
\label{eq:jlambda-integral}
 \int_0^Rj_\lambda\frac{\d\lambda}{\lambda} = \log R-D(A\Vert B)+\epsi(R) ,
 \quad 0 \leq \epsi(R) \leq \frac{1}{R\min_sb_s} .
\end{equation}
The same holds for the pair $(A',B')$, since $\Tr A' = 1$, with an error term $\epsi'(R) \to 0$. More precisely, the same computation applies to the pair $(A',B')$ on $K$, with the eigenvalues $a'_q$ and $b'_p$ and the unitary matrix $\mathcal{W}'_{pq} \ov{\mathrm{def}}{=} \la e'_p,f'_q\ra$, since $\Tr A' = \Tr A = 1$, $0 < a'_q \leq 1$ and $B'$ is faithful. It gives
\[
 \int_0^Rj'_\lambda\frac{\d\lambda}{\lambda} = \log R-D(A'\Vert B')+\epsi'(R) ,
 \quad 0 \leq \epsi'(R) \leq \frac{\Tr A'^2}{R\min_pb'_p} \leq \frac{1}{R\min_pb'_p} .
\]

\emph{Step 3: the exact gap.} Fix $\lambda > 0$, write $x \ov{\mathrm{def}}{=} x_\lambda$, $x' \ov{\mathrm{def}}{=} x'_\lambda$ and put $y \ov{\mathrm{def}}{=} \Phi^\dagger(x') \in \B(H)$. We claim that
\begin{equation}
\label{eq:exact-gap}
 j'_\lambda-j_\lambda = \sum_\ell\bnorm{(x'K_\ell-K_\ell x)A^{\frac{1}{2}}}_2^2+\lambda\sum_\ell\bnorm{B^{\frac{1}{2}}(K_\ell^*x'-xK_\ell^*)}_2^2 .
\end{equation}
First, $\norm{(I-x')A'^{\frac{1}{2}}}_2^2 = \Tr((I-x')A'(I-x')^*) = \sum_\ell\norm{(I-x')K_\ell A^{\frac{1}{2}}}_2^2$ by \eqref{eq:kraus}. Writing $(I-x')K_\ell = K_\ell(I-y)-(x'K_\ell-K_\ell y)$, the cross terms vanish, since
\[
 \sum_\ell\Tr\Big(A^{\frac{1}{2}}(I-y)^*K_\ell^*(x'K_\ell-K_\ell y)A^{\frac{1}{2}}\Big) = \Tr\Big(A^{\frac{1}{2}}(I-y)^*\big(\Phi^\dagger(x')-y\big)A^{\frac{1}{2}}\Big) = 0 ,
\]
and $\sum_\ell\norm{K_\ell(I-y)A^{\frac{1}{2}}}_2^2 = \norm{(I-y)A^{\frac{1}{2}}}_2^2$ since $\sum_\ell K_\ell^*K_\ell = I$. Thus
\[
 \bnorm{(I-x')A'^{\frac{1}{2}}}_2^2 = \bnorm{(I-y)A^{\frac{1}{2}}}_2^2+\sum_\ell\bnorm{(x'K_\ell-K_\ell y)A^{\frac{1}{2}}}_2^2 .
\]
Second, $\norm{B'^{\frac{1}{2}}x'}_2^2 = \Tr(B'x'x'^*) = \Tr(B\Phi^\dagger(x'x'^*))$. Applying \eqref{eq:kraus-schwarz} to $x'^*$, and using $\Phi^\dagger(x'^*) = y^*$ and $(x'^*K_\ell-K_\ell y^*)^* = K_\ell^*x'-yK_\ell^*$, we obtain
\[
 \Phi^\dagger(x'x'^*) = yy^*+\sum_\ell(K_\ell^*x'-yK_\ell^*)(K_\ell^*x'-yK_\ell^*)^* ,
\]
hence
\[
 \bnorm{B'^{\frac{1}{2}}x'}_2^2 = \bnorm{B^{\frac{1}{2}}y}_2^2+\sum_\ell\bnorm{B^{\frac{1}{2}}(K_\ell^*x'-yK_\ell^*)}_2^2 .
\]
Adding the first identity and $\lambda$ times the second one, we obtain
\[
 j'_\lambda = J'_\lambda(x') = J_\lambda(y)+\sum_\ell\bnorm{(x'K_\ell-K_\ell y)A^{\frac{1}{2}}}_2^2+\lambda\sum_\ell\bnorm{B^{\frac{1}{2}}(K_\ell^*x'-yK_\ell^*)}_2^2 .
\]
In particular the map $x' \mapsto y$ is contractive for the two weighted Hilbert--Schmidt norms. Indeed, the first decomposition with $I_K-x'$ in place of $x'$ gives $\norm{yA^{\frac{1}{2}}}_2^2 \leq \norm{x'A'^{\frac{1}{2}}}_2^2$, since $\Phi^\dagger(I_K-x') = I_H-y$, and the second one gives $\norm{B^{\frac{1}{2}}y}_2^2 \leq \norm{B'^{\frac{1}{2}}x'}_2^2$. Both decompositions hold for every $x' \in \B(K)$.

By \eqref{eq:quadratic-expansion}, $J_\lambda(y) = j_\lambda+\norm{(y-x)A^{\frac{1}{2}}}_2^2+\lambda\norm{B^{\frac{1}{2}}(y-x)}_2^2$. Now $x'K_\ell-K_\ell x = (x'K_\ell-K_\ell y)+K_\ell(y-x)$, the sum over $\ell$ of the squared Hilbert--Schmidt norms of the operators $K_\ell(y-x)A^{\frac{1}{2}}$ is $\norm{(y-x)A^{\frac{1}{2}}}_2^2$, and the cross terms vanish because $\sum_\ell(x'K_\ell-K_\ell y)^*K_\ell = \Phi^\dagger(x'^*)-y^* = 0$. Hence
\[
 \sum_\ell\bnorm{(x'K_\ell-K_\ell y)A^{\frac{1}{2}}}_2^2+\bnorm{(y-x)A^{\frac{1}{2}}}_2^2 = \sum_\ell\bnorm{(x'K_\ell-K_\ell x)A^{\frac{1}{2}}}_2^2 .
\]
In the same way $K_\ell^*x'-xK_\ell^* = (K_\ell^*x'-yK_\ell^*)+(y-x)K_\ell^*$, we have $\sum_\ell\norm{B^{\frac{1}{2}}(y-x)K_\ell^*}_2^2 = \norm{B^{\frac{1}{2}}(y-x)}_2^2$, and the cross terms vanish because $\sum_\ell(K_\ell^*x'-yK_\ell^*)K_\ell = \Phi^\dagger(x')-y = 0$. Hence
\[
 \sum_\ell\bnorm{B^{\frac{1}{2}}(K_\ell^*x'-yK_\ell^*)}_2^2+\bnorm{B^{\frac{1}{2}}(y-x)}_2^2 = \sum_\ell\bnorm{B^{\frac{1}{2}}(K_\ell^*x'-xK_\ell^*)}_2^2 .
\]
Combining the formula for $j'_\lambda$ with the expansion of $J_\lambda(y)$ and the two preceding identities proves \eqref{eq:exact-gap}. In particular $j'_\lambda \geq j_\lambda$.

\emph{Step 4: integration in $\lambda$.} By \eqref{eq:jlambda-integral} for both pairs,
\[
 \int_0^R(j'_\lambda-j_\lambda)\frac{\d\lambda}{\lambda} = D(A\Vert B)-D(A'\Vert B')+\epsi'(R)-\epsi(R) \xra[R \to \infty]{} D(A\Vert B)-D(A'\Vert B') .
\]
The integrand is nonnegative by Step 3, and the integrals over $(0,R)$ converge since $0 \leq j_\lambda \leq J_\lambda(I) = \lambda\Tr B$ and similarly for $j'_\lambda$. By monotone convergence,
\begin{equation}
\label{eq:gap-integral}
 D(A\Vert B)-D(A'\Vert B') = \int_0^\infty(j'_\lambda-j_\lambda)\frac{\d\lambda}{\lambda} .
\end{equation}

\emph{Step 5: Mellin transform of the first term.} For $\rho > 0$ and $u \in \R$ put
\[
 \varphi_\rho(u) \ov{\mathrm{def}}{=} \frac{\rho}{\rho+\e^u}-\frac{1}{1+\e^u} = \frac{(\rho-1)\e^u}{(\rho+\e^u)(1+\e^u)} .
\]
Then $|\varphi_\rho(u)| \leq |\rho-1|\min(\rho^{-1}\e^u,\e^{-u})$, so that $\varphi_\rho \in \L^1(\R) \cap \L^2(\R)$. We claim that
\begin{equation}
\label{eq:mellin-sinh}
 \widehat{\varphi_\rho}(v) = \frac{\pi(\rho^{\i v}-1)}{\i\sinh(\pi v)} \quad (v \neq 0) .
\end{equation}
Indeed, for $0 < c < 1$ (an auxiliary abscissa, unrelated to the number $c = \Tr B$ of the remark preceding the proof), the substitutions $\lambda = \e^u$ and then $\lambda = \rho t$ in the first term, together with \eqref{eq:euler}, give
\[
 \int_\R\varphi_\rho(u)\e^{(c+\i v)u}\d u = \int_0^\infty\Big(\frac{\rho}{\rho+\lambda}-\frac{1}{1+\lambda}\Big)\lambda^{c+\i v-1}\d\lambda = \frac{\pi(\rho^{c+\i v}-1)}{\sin(\pi(c+\i v))} .
\]
Here the integral of the difference is the difference of the two integrals, which both converge absolutely since $0 < c < 1$, and the first one equals $\rho^{c+\i v}\int_0^\infty\tfrac{t^{c+\i v-1}}{1+t}\d t$ after the substitution $\lambda = \rho t$, since $\tfrac{\rho}{\rho+\rho t}(\rho t)^{c+\i v-1}\rho = \rho^{c+\i v}\tfrac{t^{c+\i v-1}}{1+t}$ for $t > 0$.
As $c \to 0^+$ the left-hand side tends to $\widehat{\varphi_\rho}(v)$ by dominated convergence, with the dominating function $|\varphi_\rho(u)|\max(1,\e^{\frac{u}{2}})$ for $0 < c \leq \tfrac{1}{2}$, which is integrable by the bound on $|\varphi_\rho|$. For $v \neq 0$ the right-hand side tends to $\tfrac{\pi(\rho^{\i v}-1)}{\sin(\i\pi v)}$, and $\sin(\i\pi v) = \i\sinh(\pi v) \neq 0$. This proves \eqref{eq:mellin-sinh}. At $v = 0$ the same argument gives $\widehat{\varphi_\rho}(0) = \lim_{c \to 0^+}\pi(\rho^c-1)/\sin(\pi c) = \log\rho$.

For $u \in \R$ put $X(u) \ov{\mathrm{def}}{=} x_{\e^u}-(1+\e^u)^{-1}I_H$ and $X'(u) \ov{\mathrm{def}}{=} x'_{\e^u}-(1+\e^u)^{-1}I_K$. The scalar terms cancel in $x'_{\e^u}K_\ell-K_\ell x_{\e^u} = X'(u)K_\ell-K_\ell X(u)$. By Step 1, the entries of $X(u)$ between $(f_j)$ and $(e_s)$ are $\varphi_{\frac{a_j}{b_s}}(u)\mathcal{W}_{sj}$. Since $(\tfrac{a_j}{b_s})^{\i v}\mathcal{W}_{sj} = b_s^{-\i v}a_j^{\i v}\mathcal{W}_{sj}$ is the corresponding entry of $B^{-\i v}A^{\i v}$, \eqref{eq:mellin-sinh} gives
\[
 \widehat{X}(v) = \frac{\pi}{\i\sinh(\pi v)}\big(B^{-\i v}A^{\i v}-I_H\big) ,
 \quad
 \widehat{X'}(v) = \frac{\pi}{\i\sinh(\pi v)}\big(B'^{-\i v}A'^{\i v}-I_K\big)
 \quad (v \neq 0) .
\]
For each $\ell$ the function $F_\ell(u) \ov{\mathrm{def}}{=} (X'(u)K_\ell-K_\ell X(u))A^{\frac{1}{2}}$ is integrable and square integrable, with, for $v \neq 0$,
\[
 \widehat{F_\ell}(v) = \frac{\pi}{\i\sinh(\pi v)}\big(B'^{-\i v}A'^{\i v}K_\ell-K_\ell B^{-\i v}A^{\i v}\big)A^{\frac{1}{2}} .
\]
Multiplying on the left by the unitary $B'^{\i v}$ and on the right by the unitary $A^{-\i v}$, which commutes with $A^{\frac{1}{2}}$, does not change the Hilbert--Schmidt norm and gives the operator $\tfrac{\pi}{\i\sinh(\pi v)}(A'^{\i v}K_\ell A^{-\i v}-B'^{\i v}K_\ell B^{-\i v})A^{\frac{1}{2}}$. To see explicitly what happens at zero, put $T \ov{\mathrm{def}}{=} \log A-\log B$ and $T' \ov{\mathrm{def}}{=} \log A'-\log B'$. Since $\log(\tfrac{a_j}{b_s})\mathcal{W}_{sj}$ is the $(s,j)$ entry of $T$, we have $\widehat X(0) = T$ and similarly $\widehat{X'}(0) = T'$. By continuity of the Fourier transforms of the $F_\ell$,
\[
 \lim_{v \to 0}\frac{\pi^2 f_A(v)^2}{\sinh^2(\pi v)}
 = \sum_\ell\norm{\widehat{F_\ell}(0)}_2^2
 = \sum_\ell\bnorm{(T'K_\ell-K_\ell T)A^{\frac{1}{2}}}_2^2 .
\]
By Plancherel and the substitution $\lambda = \e^u$,
\begin{equation}
\label{eq:first-line}
 \int_0^\infty\sum_\ell\bnorm{(x'_\lambda K_\ell-K_\ell x_\lambda)A^{\frac{1}{2}}}_2^2\frac{\d\lambda}{\lambda} = \sum_\ell\int_\R\norm{F_\ell(u)}_2^2\d u = \frac{1}{2\pi}\int_\R\frac{\pi^2f_A(v)^2}{\sinh^2(\pi v)}\d v .
\end{equation}

\emph{Step 6: Mellin transform of the second term.} For $\rho,\beta > 0$ put $\theta_{\rho,\beta}(u) \ov{\mathrm{def}}{=} \tfrac{\rho\e^{\frac{u}{2}}}{\rho+\beta\e^u}$. Then $0 < \theta_{\rho,\beta}(u) \leq \min(\e^{\frac{u}{2}},\tfrac{\rho}{\beta}\e^{-\frac{u}{2}})$, so that $\theta_{\rho,\beta} \in \L^1(\R) \cap \L^2(\R)$. With $s = \tfrac{1}{2}+\i v$, the substitutions $\lambda = \e^u$ and $\lambda = \tfrac{\rho}{\beta}t$ and \eqref{eq:euler} give
\[
 \widehat{\theta_{\rho,\beta}}(v) = \int_0^\infty\frac{\rho}{\rho+\beta\lambda}\lambda^{s-1}\d\lambda = \Big(\frac{\rho}{\beta}\Big)^{s}\frac{\pi}{\sin(\pi s)} = \Big(\frac{\rho}{\beta}\Big)^{s}\frac{\pi}{\cosh(\pi v)} ,
\]
since $\sin(\tfrac{\pi}{2}+\i\pi v) = \cos(\i\pi v) = \cosh(\pi v)$. The entries of $\e^{\frac{u}{2}}x_{\e^u}$ between $(f_j)$ and $(e_r)$, using $r$ for the index of the eigenvalues of $B$, are $\theta_{a_j,b_r}(u)\mathcal{W}_{rj}$, and $(\tfrac{a_j}{b_r})^s\mathcal{W}_{rj}$ is the corresponding entry of $B^{-s}A^s$. Thus the Fourier transform of $u \mapsto \e^{\frac{u}{2}}x_{\e^u}$ is $v \mapsto \tfrac{\pi}{\cosh(\pi v)}B^{-s}A^s$, and similarly for the primed objects. Hence the integrable and square integrable function $G_\ell(u) \ov{\mathrm{def}}{=} \e^{\frac{u}{2}}B^{\frac{1}{2}}(K_\ell^*x'_{\e^u}-x_{\e^u}K_\ell^*)$ has Fourier transform $\tfrac{\pi}{\cosh(\pi v)}B^{\frac{1}{2}}(K_\ell^*B'^{-s}A'^s-B^{-s}A^sK_\ell^*)$, and Plancherel gives
\begin{equation}
\label{eq:second-line}
 \int_0^\infty\lambda\sum_\ell\bnorm{B^{\frac{1}{2}}(K_\ell^*x'_\lambda-x_\lambda K_\ell^*)}_2^2\frac{\d\lambda}{\lambda} = \sum_\ell\int_\R\norm{G_\ell(u)}_2^2\d u = \frac{1}{2\pi}\int_\R\frac{\pi^2g_A(v)^2}{\cosh^2(\pi v)}\d v .
\end{equation}

\emph{Step 7: conclusion.} Integrating \eqref{eq:exact-gap} against $\tfrac{\d\lambda}{\lambda}$ and using \eqref{eq:gap-integral}, \eqref{eq:first-line} and \eqref{eq:second-line} proves \eqref{eq:mellin-identity}, and \eqref{eq:mellin-inequality} follows by dropping the second term. The functions $f_A$ and $g_A$ are continuous since $v \mapsto x^{\i v}$ and $v \mapsto x^{s}$ are continuous for faithful positive $x$, and $f_A(0) = 0$. Finally,
\[
 \sum_\ell\bnorm{B'^{\i v}K_\ell B^{-\i v}A^{\frac{1}{2}}}_2^2 = \sum_\ell\Tr\big(A^{\frac{1}{2}}B^{\i v}K_\ell^*K_\ell B^{-\i v}A^{\frac{1}{2}}\big) = \Tr A = 1 ,
\]
and in the same way the family $(A'^{\i v}K_\ell A^{-\i v}A^{\frac{1}{2}})_\ell$ has squared norm $1$ in the orthogonal direct sum of $N_\Phi$ copies of the Hilbert--Schmidt space. The triangle inequality in this direct sum gives $f_A(v) \leq 2$.

We record also the bound $g_A(v) \leq 2$. Writing $\bar s = \tfrac{1}{2}-\i v$ and using $s+\bar s = 1$, we have
\begin{align*}
 \sum_\ell\bnorm{B^{\frac{1}{2}}K_\ell^*B'^{-s}A'^s}_2^2
 &= \Tr\Big(A'^{\bar s}B'^{-\bar s}\Big(\sum_\ell K_\ell BK_\ell^*\Big)B'^{-s}A'^s\Big)\\
 &= \Tr(A'^{\bar s}B'^{1-\bar s-s}A'^s) = \Tr A' = 1 ,\\
 \sum_\ell\bnorm{B^{\frac{1}{2}}B^{-s}A^sK_\ell^*}_2^2
 &= \sum_\ell\bnorm{A^sK_\ell^*}_2^2
 = \Tr\Big(A^s\Big(\sum_\ell K_\ell^*K_\ell\Big)A^{\bar s}\Big) = 1 ,
\end{align*}
since $B^{\frac{1}{2}}B^{-s} = B^{-\i v}$ is unitary. The triangle inequality gives the assertion. Consequently, for $V > 0$ the contribution of $|v| > V$ to \eqref{eq:mellin-identity}, including the factor $\tfrac{1}{2\pi}$, is at most
\[
 4\pi\int_V^\infty\Big(\frac{1}{\sinh^2(\pi v)}+\frac{1}{\cosh^2(\pi v)}\Big)\d v
 = 4\Big(\frac{\cosh(\pi V)}{\sinh(\pi V)}-\frac{\sinh(\pi V)}{\cosh(\pi V)}\Big)
 = \frac{8}{\sinh(2\pi V)} .
\]
\end{proof}

\paragraph{Faithfulness and compression in Lemma~\ref{lem:mellin}.}
\emph{(a) Use of the hypotheses.} In the proof of Lemma~\ref{lem:mellin}, Step~1 uses $a_j+\lambda b_s > 0$ for all $j,s$, which holds as soon as $A$ or $B$ is faithful. The faithfulness of $B$ is used in Step~2 (the logarithms $\log b_s$ and the bound $\epsi(R) \leq \tfrac{1}{R\min_sb_s}$), in Steps~5 and~6 (the functions $\varphi_{\frac{a_j}{b_s}}$ and $\theta_{a_j,b_r}$ require $b_s,b_r > 0$) and in the unitarity of $B^{\i v}$; the faithfulness of $B'$ is used in the same places for the primed objects, in the unitarity of $B'^{\i v}$, and in $B'^{1-\bar s-s} = I_K$ for the bound $g_A \leq 2$. Step~3 uses no faithfulness at all. In Step~2 the logarithms $\log a_j$ are written for $a_j > 0$; the terms with $a_j = 0$ vanish in \eqref{eq:jlambda}, see (b) below, so that this is not a genuine use of the faithfulness of $A$. The faithfulness of $A$ (and of $A'$) is used only to make $X(u)$ and $X'(u)$ integrable in Step~5, in the unitarity of $A^{-\i v}$ and $A'^{\i v}$ (in particular in $A^0 = I_H$ and $A'^0 = I_K$, which give $f_A(0) = 0$ in Step~7), in the explicit computation of the limit of the first integrand at $v = 0$ in Step~5, through $\widehat X(0) = \log A-\log B$ and $\widehat{X'}(0) = \log A'-\log B'$, which is not needed for \eqref{eq:mellin-identity} since it concerns a single point of the line of integration, and, in the discussion of the vanishing loss after the lemma, to cancel $A^{\frac{1}{2}}$.

\emph{(b) Non-faithful $A$.} Assume that $B$ and $B'$ are faithful and let $A$ be any density on $H$, with powers computed on the supports by \eqref{eq:powers}. We use the spectral decompositions of the standing assumptions, where now $a_j \geq 0$ and $a'_q \geq 0$. Then the conclusions of Lemma~\ref{lem:mellin} hold, with the same definitions of $f_A$ and $g_A$, and $g_A \leq 2$. Indeed, put $P \ov{\mathrm{def}}{=} \supp A$ and $P' \ov{\mathrm{def}}{=} \supp A'$. Lemma~\ref{lem:support}, applied to $\Phi$ and to the positive operator $A$, gives $K_\ell P = P'K_\ell P$ for any $\ell$. Since $A^{\frac{1}{2}} = PA^{\frac{1}{2}}$, we deduce
\[
 P'K_\ell A^{\frac{1}{2}} = K_\ell A^{\frac{1}{2}} = K_\ell PA^{\frac{1}{2}} \quad (1 \leq \ell \leq N_\Phi) .
\]
\emph{Steps 1--4.} In Step~1 we have $a_j \geq 0$ and $b_s > 0$, hence $a_j+\lambda b_s > 0$. The completion of squares holds for $a \geq 0$: for $a = 0$ both sides equal $\lambda\beta|\xi|^2$. Thus $x_\lambda$, \eqref{eq:jlambda} and \eqref{eq:quadratic-expansion} are unchanged, and $(x_\lambda)_{sj} = 0$ if $a_j = 0$, that is $x_\lambda(I_H-P) = 0$. In Step~2 the terms with $a_j = 0$ vanish in \eqref{eq:jlambda}, hence in $\int_0^Rj_\lambda\tfrac{\d\lambda}{\lambda}$, so that all the sums run over the indices $j$ with $a_j > 0$. With the convention $0\log 0 = 0$ we have $\sum_{a_j > 0}a_j = 1$, $\sum_{s}\sum_{a_j > 0}a_j|\mathcal{W}_{sj}|^2\log b_s = \sum_ja_j\la(\log B)f_j,f_j\ra = \Tr(A\log B)$ and $\sum_{a_j > 0}a_j\log a_j = \Tr(A\log A)$. Hence \eqref{eq:jlambda-integral} holds with the same bound on $\epsi(R)$. The same applies to $(A',B')$, and $x'_\lambda(I_K-P') = 0$. Step~3 uses only \eqref{eq:kraus}, \eqref{eq:kraus-schwarz} and \eqref{eq:quadratic-expansion}, and Step~4 only Steps~2 and~3.

\emph{Step 5.} Put $X(u) \ov{\mathrm{def}}{=} x_{\e^u}-(1+\e^u)^{-1}P$ and $X'(u) \ov{\mathrm{def}}{=} x'_{\e^u}-(1+\e^u)^{-1}P'$. By the support identity above, $(1+\e^u)^{-1}(P'K_\ell-K_\ell P)A^{\frac{1}{2}} = 0$, hence $(x'_{\e^u}K_\ell-K_\ell x_{\e^u})A^{\frac{1}{2}} = (X'(u)K_\ell-K_\ell X(u))A^{\frac{1}{2}}$. The $(s,j)$ entry of $P$ between $(f_j)$ and $(e_s)$ is $\mathcal{W}_{sj}$ if $a_j > 0$ and $0$ if $a_j = 0$. Hence the $(s,j)$ entry of $X(u)$ is $\varphi_{\frac{a_j}{b_s}}(u)\mathcal{W}_{sj}$ if $a_j > 0$ and $0$ if $a_j = 0$, so that $X$ is integrable and square integrable. By \eqref{eq:powers}, the $(s,j)$ entry of $B^{-\i v}A^{\i v}$ is $b_s^{-\i v}a_j^{\i v}\mathcal{W}_{sj}$ if $a_j > 0$ and $0$ if $a_j = 0$. Thus \eqref{eq:mellin-sinh} gives, for $v \neq 0$,
\[
 \widehat X(v) = \frac{\pi}{\i\sinh(\pi v)}\big(B^{-\i v}A^{\i v}-P\big) ,
 \quad
 \widehat{X'}(v) = \frac{\pi}{\i\sinh(\pi v)}\big(B'^{-\i v}A'^{\i v}-P'\big) ,
\]
and, using the support identity once more,
\begin{align*}
 \widehat{F_\ell}(v) &= \frac{\pi}{\i\sinh(\pi v)}\big(B'^{-\i v}A'^{\i v}K_\ell-P'K_\ell-K_\ell B^{-\i v}A^{\i v}+K_\ell P\big)A^{\frac{1}{2}}\\
 &= \frac{\pi}{\i\sinh(\pi v)}\big(B'^{-\i v}A'^{\i v}K_\ell-K_\ell B^{-\i v}A^{\i v}\big)A^{\frac{1}{2}} .
\end{align*}
The operator $B'^{\i v}$ is unitary. The operator $A^{-\i v}$ is only a partial isometry, with $A^{-\i v}A^{\i v} = P$, but for any operator $Y$ with source $H$,
\[
 \bnorm{YA^{\frac{1}{2}}A^{-\i v}}_2^2 = \Tr\big(A^{\i v}A^{\frac{1}{2}}Y^*YA^{\frac{1}{2}}A^{-\i v}\big) = \Tr\big(Y^*YA^{\frac{1}{2}}PA^{\frac{1}{2}}\big) = \Tr(Y^*YA) = \bnorm{YA^{\frac{1}{2}}}_2^2 .
\]
We apply this to $Y \ov{\mathrm{def}}{=} B'^{\i v}(B'^{-\i v}A'^{\i v}K_\ell-K_\ell B^{-\i v}A^{\i v}) = A'^{\i v}K_\ell-B'^{\i v}K_\ell B^{-\i v}A^{\i v}$. Since $A^{\i v}A^{\frac{1}{2}}A^{-\i v} = A^{\frac{1}{2}}P = A^{\frac{1}{2}}$ and $A^{\frac{1}{2}}A^{-\i v} = A^{-\i v}A^{\frac{1}{2}}$, we get $YA^{\frac{1}{2}}A^{-\i v} = (A'^{\i v}K_\ell A^{-\i v}-B'^{\i v}K_\ell B^{-\i v})A^{\frac{1}{2}}$. Hence $\sum_\ell\norm{\widehat{F_\ell}(v)}_2^2 = \tfrac{\pi^2f_A(v)^2}{\sinh^2(\pi v)}$ for $v \neq 0$, and \eqref{eq:first-line} follows from Plancherel as before.

\emph{Step 6.} If $a_j = 0$, then the $(r,j)$ entry of $\e^{\frac{u}{2}}x_{\e^u}$ is $0$, and so is the $(r,j)$ entry of $B^{-s}A^s$ by \eqref{eq:powers}. For $a_j > 0$ nothing changes. Hence the Fourier transform of $u \mapsto \e^{\frac{u}{2}}x_{\e^u}$ is still $v \mapsto \tfrac{\pi}{\cosh(\pi v)}B^{-s}A^s$, similarly for the primed objects, and \eqref{eq:second-line} holds.

\emph{Step 7.} Integrating \eqref{eq:exact-gap} as before gives \eqref{eq:mellin-identity}. The maps $v \mapsto x^{\i v}$ and $v \mapsto x^s$ are continuous for every positive $x$, since by \eqref{eq:powers} they are finite sums of continuous scalar functions times fixed projections; hence $f_A$ and $g_A$ are continuous. Since $A^0 = P$, $A'^0 = P'$ and $B^0 = I_H$, $B'^0 = I_K$, and since $P'K_\ell PA^{\frac{1}{2}} = K_\ell PA^{\frac{1}{2}} = K_\ell A^{\frac{1}{2}}$ by the support identity, we get
\[
 f_A(0)^2 = \sum_\ell\bnorm{(K_\ell-P'K_\ell P)A^{\frac{1}{2}}}_2^2 = \sum_\ell\bnorm{K_\ell A^{\frac{1}{2}}-K_\ell A^{\frac{1}{2}}}_2^2 = 0 .
\]
For the bound $f_A \leq 2$, the computation for $B'^{\i v}K_\ell B^{-\i v}A^{\frac{1}{2}}$ is unchanged, and
\begin{align*}
 \sum_\ell\bnorm{A'^{\i v}K_\ell A^{-\i v}A^{\frac{1}{2}}}_2^2
 &= \sum_\ell\Tr\big(A^{\frac{1}{2}}A^{\i v}K_\ell^*P'K_\ell A^{-\i v}A^{\frac{1}{2}}\big)\\
 &= \sum_\ell\Tr\big(A^{\frac{1}{2}}A^{\i v}K_\ell^*K_\ell A^{-\i v}A^{\frac{1}{2}}\big) = \Tr(A^{\frac{1}{2}}PA^{\frac{1}{2}}) = 1 ,
\end{align*}
where we used $A'^{-\i v}A'^{\i v} = P'$, $P'K_\ell A^{-\i v}A^{\frac{1}{2}} = P'K_\ell PA^{-\i v}A^{\frac{1}{2}} = K_\ell PA^{-\i v}A^{\frac{1}{2}} = K_\ell A^{-\i v}A^{\frac{1}{2}}$, $\sum_\ell K_\ell^*K_\ell = I_H$ and $A^{\i v}A^{-\i v} = P$. For $g_A \leq 2$, the two computations at the end of the proof of Lemma~\ref{lem:mellin} give $\Tr(A'^{\bar s}A'^s) = \Tr(A'^{1}) = 1$ and $\Tr(A^sA^{\bar s}) = 1$, by $x^zx^w = x^{z+w}$ in \eqref{eq:powers}.

\emph{(c) Compression.} Let $B \neq 0$ be any positive operator on $H$, not necessarily faithful, put $B' \ov{\mathrm{def}}{=} \Phi(B)$, $p \ov{\mathrm{def}}{=} \supp B$, $p' \ov{\mathrm{def}}{=} \supp B'$, and let $A$ be a density with $\supp A \leq p$. Then \eqref{eq:mellin-identity} holds, with $f_A$ and $g_A$ defined on $H$ and $K$ by the formulas of Lemma~\ref{lem:mellin} and \eqref{eq:powers}. The projections $p$ and $p'$ depend only on $B$. If $B = B_\omega$ is the mean of a list $(A_1,\ldots,A_k)$ with weights $\omega_i > 0$, then $\omega_iA_i \leq B_\omega$ gives $\supp A_i \leq p$ for every $i$, so that one compression serves all the labels simultaneously. Indeed, by Lemma~\ref{lem:support}, $K_\ell p = p'K_\ell p$ for any $\ell$, the map $\Phi_0 \co \B(pH) \to \B(p'K)$, $x \mapsto \Phi(x)$, is a channel with Kraus operators $K_\ell^0 \ov{\mathrm{def}}{=} K_\ell|_{pH} \co pH \to p'K$ (some of them may vanish), and $\supp A' \leq p'$. The operators $B_0 \ov{\mathrm{def}}{=} B|_{pH}$ and $\Phi_0(B_0) = B'|_{p'K}$ are faithful, and $A_0 \ov{\mathrm{def}}{=} A|_{pH}$ is a density on $pH$ with $\Phi_0(A_0) = A'|_{p'K}$. Since $A = pAp$, $A' = p'A'p'$ and the logarithms are computed on the supports, $D(A\Vert B) = D(A_0\Vert B_0)$ and $D(A'\Vert B') = D(\Phi_0(A_0)\Vert\Phi_0(B_0))$. By \eqref{eq:powers} we have $B^z = pB^zp$, $A^z = pA^zp$, $B'^z = p'B'^zp'$ and $A'^z = p'A'^zp'$ for $z \in \Cbb$. Therefore
\[
 \big(B'^{\i v}K_\ell B^{-\i v}-A'^{\i v}K_\ell A^{-\i v}\big)A^{\frac{1}{2}}
 = \big(B'^{\i v}(p'K_\ell p)B^{-\i v}-A'^{\i v}(p'K_\ell p)A^{-\i v}\big)A^{\frac{1}{2}} ,
\]
which is the corresponding operator of the compressed problem, composed on the right with the orthogonal projection $H \to pH$ and on the left with the inclusion $p'K \subset K$; in particular it has the same Hilbert--Schmidt norm. Similarly $B^{\frac{1}{2}}K_\ell^*B'^{-s}A'^s = B^{\frac{1}{2}}(pK_\ell^*p')B'^{-s}A'^s$, and $B^{\frac{1}{2}}B^{-s}A^sK_\ell^* = B^{\frac{1}{2}}B^{-s}A^s(pK_\ell^*p')$, because $A^s = A^sp$ and $pK_\ell^*(I_K-p') = ((I_K-p')K_\ell p)^* = 0$. Thus $f_A$ and $g_A$ computed on $H$ and $K$ coincide with the functions of the compressed problem, and (b) applied to $(\Phi_0,A_0,B_0)$ gives \eqref{eq:mellin-identity}.

\subsection{A common filter}
\label{subsec:filter}

We fix once and for all the function $w_\star$ defined by
\begin{equation}
\label{eq:chi}
 w_\star(x) \ov{\mathrm{def}}{=} c_\star\Big(\frac{4}{x}\sin\frac{x}{4}\Big)^4 \quad (x \neq 0) ,
 \qquad w_\star(0) \ov{\mathrm{def}}{=} c_\star ,
\end{equation}
where $c_\star > 0$ is chosen such that $\norm{w_\star}_{\L^2(\R)} = 1$. The function $w_\star$ is real, even, continuous, and $0 \leq w_\star(x) \leq c_\star\min(1,(\tfrac{4}{|x|})^4)$ for $x \neq 0$, with the bound $c_\star$ at zero. Put $M_2 \ov{\mathrm{def}}{=} \int_\R x^2w_\star(x)^2\d x$, which is finite by the last bound. The Fourier transform of $w_\star$ is supported in $[-1,1]$. Indeed, let $\psi$ be the indicator function of $[-\tfrac{1}{4},\tfrac{1}{4}]$. Then $\widehat\psi(x) = \int_{-\frac{1}{4}}^{\frac{1}{4}}\e^{\i xu}\d u = \tfrac{2}{x}\sin\tfrac{x}{4}$ for $x \neq 0$, so that $w_\star = 16c_\star\widehat{\psi_4}$, where $\psi_4 \ov{\mathrm{def}}{=} \psi*\psi*\psi*\psi$ is a continuous function supported in $[-1,1]$. Since $\psi_4 \in \L^1(\R)$ and $\widehat{\psi_4} \in \L^1(\R)$, the Fourier inversion theorem (see \cite{Rud87}) gives $\psi_4(u) = \tfrac{1}{2\pi}\int_\R\widehat{\psi_4}(x)\e^{-\i xu}\d x$ for almost every $u$, hence for every $u$, both sides being continuous functions of $u$, hence $\widehat{w_\star}(v) = 32\pi c_\star\psi_4(-v)$, which vanishes for $|v| > 1$. We also have $|\widehat{w_\star}| \leq \norm{w_\star}_1$.

For $V \geq 1$ we define the filter $w_V$ as follows. Put $w_0(y) \ov{\mathrm{def}}{=} V^{\frac{1}{2}}w_\star(Vy)$, let $\vartheta(y) \ov{\mathrm{def}}{=} \min(1,\max(0,2-2|y|))$, which equals $1$ on $[-\tfrac{1}{2},\tfrac{1}{2}]$, vanishes outside $(-1,1)$ and takes values in $[0,1]$, and put $\widetilde w \ov{\mathrm{def}}{=} \vartheta w_0$ and $w_V \ov{\mathrm{def}}{=} \norm{\widetilde w}_2^{-1}\widetilde w$. Here $w_0$ and $\widetilde w$ both depend on $V$, and $\widetilde w(0) = V^{\frac{1}{2}}c_\star > 0$ ensures $\norm{\widetilde w}_2 > 0$ by continuity. We have $\norm{w_0}_2 = 1$, and $\widehat{w_0}(v) = V^{-\frac{1}{2}}\widehat{w_\star}(\tfrac{v}{V})$ vanishes for $|v| > V$ and is bounded by $V^{-\frac{1}{2}}\norm{w_\star}_1$. Moreover
\begin{equation}
\label{eq:tail}
 \norm{w_0-\widetilde w}_2^2 \leq \int_{|y| > \frac{1}{2}}w_0(y)^2\d y = \int_{|x| > \frac{V}{2}}w_\star(x)^2\d x \leq 2c_\star^2\int_{V/2}^\infty\Big(\frac{4}{x}\Big)^8\d x = \frac{2^{24}c_\star^2}{7V^7} \ov{\mathrm{def}}{=} \tau(V) .
\end{equation}
We put $V_0 \ov{\mathrm{def}}{=} \max\big(1,(\tfrac{2^{26}c_\star^2}{7})^{\frac{1}{7}}\big)$, an absolute constant such that $\tau(V) \leq \tfrac{1}{4}$ for $V \geq V_0$. For the numerical value, let $\mathsf{p}$ be the indicator function of $[-1,1]$ and let $\mathsf{p}_n$ denote its $n$-fold convolution. For $n \geq 2$,
\[
 \mathsf{p}_n(x) = \frac{1}{(n-1)!}\sum_{j=0}^n(-1)^j\binom{n}{j}(x+n-2j)_+^{n-1} ,
 \quad a_+ \ov{\mathrm{def}}{=} \max(a,0) .
\]
Indeed, for $n = 2$ this gives $(x+2)_+-2x_++(x-2)_+ = (2-|x|)_+$. For the induction step, integrating $\mathsf{p}_n$ on $[x-1,x+1]$ replaces each power by $\tfrac{1}{n}\big((x+n+1-2j)_+^n-(x+n+1-2(j+1))_+^n\big)$, and Pascal's identity gives the formula at $n+1$. As $\widehat{\mathsf{p}}(y) = 2\tfrac{\sin y}{y}$ for $y \neq 0$, Fourier inversion at zero gives
\[
 \int_\R\Big(\frac{\sin y}{y}\Big)^8\d y
 = \frac{2\pi}{2^8}\mathsf{p}_8(0)
 = \frac{\pi}{7!}\big(4^7-8\cdot 3^7+28\cdot 2^7-56\big)
 = \frac{151\pi}{315} .
\]
Thus $1 = \int_\R w_\star(x)^2\d x = 4c_\star^2\int_\R(\tfrac{\sin y}{y})^8\d y$ by $x = 4y$. (Numerically, $\int_\R(\tfrac{\sin y}{y})^8\d y = \tfrac{151\pi}{315}$ gives $c_\star = (\tfrac{4\cdot151\pi}{315})^{-\frac{1}{2}} \approx 0.407$ and $V_0 \approx 7.69$.) For $V \geq V_0$ we then have $\norm{\widetilde w}_2 \geq 1-\norm{w_0-\widetilde w}_2 \geq \tfrac{1}{2}$ and
\begin{equation}
\label{eq:filter-distance}
 \norm{w_V-w_0}_2 \leq \norm{w_V-\widetilde w}_2+\norm{\widetilde w-w_0}_2 = \big|1-\norm{\widetilde w}_2\big|+\norm{\widetilde w-w_0}_2 \leq 2\norm{\widetilde w-w_0}_2 \leq 2\tau(V)^{\frac{1}{2}} ,
\end{equation}
since $|1-\norm{\widetilde w}_2| = |\norm{w_0}_2-\norm{\widetilde w}_2| \leq \norm{w_0-\widetilde w}_2$. The function $w_V$ is real, even, continuous, supported in $[-1,1]$, and $\norm{w_V}_2 = 1$. We put
\begin{equation}
\label{eq:kappa}
 \kappa_V \ov{\mathrm{def}}{=} \int_\R\e^{y}w_V(y)^2\d y = \int_\R\cosh(y)w_V(y)^2\d y ,
\end{equation}
the second expression by evenness. For $|y| \leq 1$ we have $1 \leq \cosh y = 1+\sum_{n \geq 1}\tfrac{y^{2n}}{(2n)!} \leq 1+y^2(\cosh 1-1) \leq 1+y^2$. Since $w_V$ is supported in $[-1,1]$, we obtain
\begin{equation}
\label{eq:kappa-bound}
 1 \leq \kappa_V \leq 1+\int_\R y^2w_V(y)^2\d y \leq 1+\frac{1}{\norm{\widetilde w}_2^2}\int_\R y^2w_0(y)^2\d y \leq 1+\frac{4M_2}{V^2} \ov{\mathrm{def}}{=} 1+\frac{C_0}{V^2} ,
\end{equation}
where we used $w_V^2 \leq \norm{\widetilde w}_2^{-2}w_0^2$ and $\int y^2w_0(y)^2\d y = V^{-2}M_2$.

\begin{lemma}
\label{lem:filter}
Let $V \geq V_0$ and put $w \ov{\mathrm{def}}{=} w_V$ and $\kappa \ov{\mathrm{def}}{=} \kappa_V$. For $u \in \R$ and $1 \leq \ell \leq N_\Phi$ define $L_\ell(u) \co H \to K$ by its entries between the eigenbases of $B$ and $B'$:
\begin{equation}
\label{eq:Lell}
 \la e'_p,L_\ell(u)e_s\ra \ov{\mathrm{def}}{=} w\big(\log b'_p-\log b_s-u\big)\la e'_p,K_\ell e_s\ra .
\end{equation}
This family depends only on $B$, $B'$, the Kraus operators of $\Phi$ and $V$, not on the choice of the eigenbases, and $u \mapsto L_\ell(u)$ is continuous with compact support. Moreover
\begin{equation}
\label{eq:marginals}
 \int_\R\sum_\ell L_\ell(u)^*L_\ell(u)\d u = I_H ,
 \qquad
 \int_\R\e^{-u}\sum_\ell L_\ell(u)L_\ell(u)^*\d u = \kappa I_K .
\end{equation}
Let $A$ be an admissible density, $A' = \Phi(A)$, and put $\delta_A \ov{\mathrm{def}}{=} D(A\Vert B)-D(A'\Vert B')$, which is nonnegative by Lemma~\ref{lem:mellin}. Define $R_\ell(u) \co H \to K$ as in \eqref{eq:Lell} with the eigenbases of $A$ and $A'$ instead of those of $B$ and $B'$, that is $\la f'_q,R_\ell(u)f_j\ra \ov{\mathrm{def}}{=} w(\log a'_q-\log a_j-u)\la f'_q,K_\ell f_j\ra$, and put
\[
 d_A \ov{\mathrm{def}}{=} \bigg(\int_\R\sum_\ell\bnorm{\big(L_\ell(u)-R_\ell(u)\big)A^{\frac{1}{2}}}_2^2\d u\bigg)^{\frac{1}{2}} ,
 \quad
 \epsi_A \ov{\mathrm{def}}{=} \int_\R\sum_\ell\bnorm{\e^{-\frac{u}{2}}A'^{\frac{1}{2}}L_\ell(u)-L_\ell(u)A^{\frac{1}{2}}}_2^2\d u .
\]
Then, with the absolute constants $C_2 \ov{\mathrm{def}}{=} \tfrac{2^{29}c_\star^2}{7}$ and $C_3 \ov{\mathrm{def}}{=} \tfrac{2\norm{w_\star}_1^2}{\pi^2}$,
\begin{equation}
\label{eq:dA}
 d_A^2 \leq \frac{C_2}{V^{7}}+\frac{C_3\sinh^2(\pi V)}{V}\delta_A
\end{equation}
and
\begin{equation}
\label{eq:epsA}
 \epsi_A \leq \kappa-1+6d_A .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Independence of the bases.} If $E'_\beta$ and $E_\gamma$ denote the spectral projections of $B'$ and $B$ for the eigenvalues $\beta$ and $\gamma$, then \eqref{eq:Lell} says that $L_\ell(u) = \sum_{\beta,\gamma}w(\log\beta-\log\gamma-u)E'_\beta K_\ell E_\gamma$, which does not involve the bases. Since $w$ is continuous with support in $[-1,1]$, each $L_\ell$ is continuous and vanishes outside the bounded set of the $u$ with $\min_{p,s}|\log b'_p-\log b_s-u| \leq 1$. In the same way, if $F'_{\beta}$ and $F_{\gamma}$ denote the spectral projections of $A'$ and $A$ for the eigenvalues $\beta$ and $\gamma$, the definition of $R_\ell(u)$ in the statement says that
\[
 R_\ell(u) = \sum_{\beta,\gamma}w(\log\beta-\log\gamma-u)F'_\beta K_\ell F_\gamma ,
\]
since $\la f'_q,F'_\beta K_\ell F_\gamma f_j\ra$ equals $\la f'_q,K_\ell f_j\ra$ if $a'_q = \beta$ and $a_j = \gamma$, and vanishes otherwise. Thus $R_\ell(u)$, hence $d_A$, does not depend on the choice of the eigenbases of $A$ and $A'$, and $u \mapsto R_\ell(u)$ is continuous and vanishes outside the bounded set of the $u$ with $\min_{q,j}|\log a'_q-\log a_j-u| \leq 1$. In particular the integral defining $d_A$ is the integral of a continuous function with compact support. The same applies to $\epsi_A$, which involves only the family $(L_\ell)$ and the operators $A^{\frac{1}{2}}$ and $A'^{\frac{1}{2}}$.

\emph{The input marginal.} For basis vectors $e_s,e_t$ of $H$, the entry $\la e_s,(\int\sum_\ell L_\ell^*L_\ell)e_t\ra$ equals
\[
 \sum_{\ell,p}\overline{\la e'_p,K_\ell e_s\ra}\la e'_p,K_\ell e_t\ra\int_\R w(\log b'_p-\log b_s-u)w(\log b'_p-\log b_t-u)\d u .
\]
The substitution $y = \log b'_p-\log b_s-u$ shows that the integral equals $\rho_w(\log b_s-\log b_t)$, where $\rho_w(c) \ov{\mathrm{def}}{=} \int_\R w(y)w(y+c)\d y$ does not depend on $p$. Hence the entry equals $\rho_w(\log b_s-\log b_t)\la e_s,(\sum_\ell K_\ell^*K_\ell)e_t\ra = \rho_w(\log b_s-\log b_t)\delta_{st} = \rho_w(0)\delta_{st} = \delta_{st}$, since $\rho_w(0) = \norm{w}_2^2 = 1$. This proves the first identity in \eqref{eq:marginals}.

\emph{The output marginal.} For basis vectors $e'_p,e'_r$ of $K$, the entry $\la e'_p,(\int\e^{-u}\sum_\ell L_\ell L_\ell^*)e'_r\ra$ equals
\[
 \sum_{\ell,s}\la e'_p,K_\ell e_s\ra\overline{\la e'_r,K_\ell e_s\ra}
 \int_\R\e^{-u}w(\log b'_p-\log b_s-u)w(\log b'_r-\log b_s-u)\d u .
\]
With $x = u+\log b_s$ we have $\e^{-u} = b_s\e^{-x}$, and the integral equals $b_s\theta_{pr}$, where $\theta_{pr} \ov{\mathrm{def}}{=} \int_\R\e^{-x}w(\log b'_p-x)w(\log b'_r-x)\d x$ does not depend on $s$. Hence the entry equals
\[
 \theta_{pr}\Big\la e'_p,\Big(\sum_\ell K_\ell BK_\ell^*\Big)e'_r\Big\ra = \theta_{pr}\la e'_p,B'e'_r\ra = \theta_{pr}b'_p\delta_{pr} .
\]
Finally $\theta_{pp}b'_p = \int_\R\e^{\log b'_p-x}w(\log b'_p-x)^2\d x = \int_\R\e^{y}w(y)^2\d y = \kappa$. This proves the second identity in \eqref{eq:marginals}.

\emph{The bound on $d_A$.} The Fourier transform of $u \mapsto w(c-u)$ is $v \mapsto \e^{\i vc}\widehat w(-v) = \e^{\i vc}\widehat w(v)$, since $w$ is real and even. Applied entrywise with $c = \log b'_p-\log b_s$, this shows that the Fourier transform of $L_\ell$ is $v \mapsto \widehat w(v)B'^{\i v}K_\ell B^{-\i v}$, and in the same way that of $R_\ell$ is $v \mapsto \widehat w(v)A'^{\i v}K_\ell A^{-\i v}$. By Plancherel,
\[
 d_A^2 = \frac{1}{2\pi}\int_\R|\widehat w(v)|^2f_A(v)^2\d v ,
\]
with $f_A$ as in Lemma~\ref{lem:mellin}. Since $|\widehat w|^2 \leq 2|\widehat{w_0}|^2+2|\widehat w-\widehat{w_0}|^2$ and $f_A^2 \leq 4$ by Lemma~\ref{lem:mellin}, Plancherel and \eqref{eq:filter-distance} give
\[
 d_A^2 \leq \frac{2}{2\pi}\int_\R|\widehat{w_0}(v)|^2f_A(v)^2\d v+8\norm{w-w_0}_2^2
 \leq \frac{2}{2\pi}\int_{-V}^{V}|\widehat{w_0}(v)|^2f_A(v)^2\d v+32\tau(V) .
\]
For $|v| \leq V$ we have $|\widehat{w_0}(v)|^2 \leq \tfrac{\norm{w_\star}_1^2}{V}$ and $\sinh^2(\pi v) \leq \sinh^2(\pi V)$, so that
\[
 \frac{2}{2\pi}\int_{-V}^{V}|\widehat{w_0}(v)|^2f_A(v)^2\d v
 \leq \frac{2\norm{w_\star}_1^2\sinh^2(\pi V)}{\pi^2V}\cdot\frac{1}{2\pi}\int_\R\frac{\pi^2f_A(v)^2}{\sinh^2(\pi v)}\d v
 \ov{\eqref{eq:mellin-inequality}}{\leq} \frac{C_3\sinh^2(\pi V)}{V}\delta_A .
\]
Since $32\tau(V) = \tfrac{C_2}{V^7}$, this proves \eqref{eq:dA}.

\emph{The bound on $\epsi_A$.} Consider the measure space $\Gamma$ of the quadruples $(\ell,q,j,u)$, with counting measure on the indices and Lebesgue measure on $u \in \R$, and the functions
\begin{gather*}
 \phi_L(\ell,q,j,u) \ov{\mathrm{def}}{=} a_j^{\frac{1}{2}}\la f'_q,L_\ell(u)f_j\ra ,
 \quad
 \phi_R(\ell,q,j,u) \ov{\mathrm{def}}{=} a_j^{\frac{1}{2}}\la f'_q,R_\ell(u)f_j\ra ,\\
 z(q,j,u) \ov{\mathrm{def}}{=} \log a'_q-\log a_j-u .
\end{gather*}
The functions $\phi_L$ and $\phi_R$ are bounded and vanish for $|u|$ large, and $z$ is bounded on the set where they do not vanish, so that every integral below is finite. The entries of $\e^{-\frac{u}{2}}A'^{\frac{1}{2}}L_\ell(u)-L_\ell(u)A^{\frac{1}{2}}$ between $(f_j)$ and $(f'_q)$ are $(\e^{-\frac{u}{2}}a_q'^{\frac{1}{2}}-a_j^{\frac{1}{2}})\la f'_q,L_\ell(u)f_j\ra = (\e^{\frac{z}{2}}-1)\phi_L$, since $\e^{\frac{z}{2}} = \e^{-\frac{u}{2}}(a'_q/a_j)^{\frac{1}{2}}$. Hence
\[
 \epsi_A = \int_\Gamma(\e^{\frac{z}{2}}-1)^2|\phi_L|^2 = \int_\Gamma\e^{z}|\phi_L|^2-2\int_\Gamma\e^{\frac{z}{2}}|\phi_L|^2+\int_\Gamma|\phi_L|^2 .
\]
We compute or estimate the three integrals. First, $\int_\Gamma|\phi_L|^2 = \int_\R\sum_\ell\norm{L_\ell(u)A^{\frac{1}{2}}}_2^2\d u = \Tr\big(A^{\frac{1}{2}}(\int\sum_\ell L_\ell^*L_\ell)A^{\frac{1}{2}}\big) = \Tr A = 1$ by \eqref{eq:marginals}. Second, since $\e^{z}a_j = \e^{-u}a'_q$ and, for each $\ell$ and each $u \in \R$,
\[
 \sum_{q,j}a'_q|\la f'_q,L_\ell(u)f_j\ra|^2 = \sum_q a'_q\la f'_q,L_\ell(u)L_\ell(u)^*f'_q\ra = \Tr\big(A'L_\ell(u)L_\ell(u)^*\big) ,
\]
we have
\begin{align*}
 \int_\Gamma\e^{z}|\phi_L|^2
 &= \int_\R\e^{-u}\sum_\ell\sum_{q,j}a'_q|\la f'_q,L_\ell(u)f_j\ra|^2\d u \\
 &= \Tr\Big(A'\int_\R\e^{-u}\sum_\ell L_\ell(u)L_\ell(u)^*\d u\Big) \ov{\eqref{eq:marginals}}{=} \kappa\Tr A' = \kappa .
\end{align*}
Third, we bound $\int_\Gamma\e^{\frac{z}{2}}|\phi_L|^2$ from below by comparison with $\phi_R$. We have $\norm{\phi_L-\phi_R}_{\L^2(\Gamma)}^2 = \int_\R\sum_\ell\sum_{q,j}a_j|\la f'_q,(L_\ell(u)-R_\ell(u))f_j\ra|^2\d u = \int_\R\sum_\ell\norm{(L_\ell(u)-R_\ell(u))A^{\frac{1}{2}}}_2^2\d u = d_A^2$. Moreover $|\phi_R|^2 = a_j|\la f'_q,K_\ell f_j\ra|^2w(z)^2$, so that $\phi_R$ vanishes where $|z| > 1$, and integrating in $u$ first (the substitution $y = z(q,j,u)$ has $|\d y| = \d u$) we get
\begin{align*}
 \int_\Gamma|\phi_R|^2 &= \sum_{\ell,q,j}a_j|\la f'_q,K_\ell f_j\ra|^2\int_\R w(y)^2\d y = \Tr\Big(\sum_\ell K_\ell AK_\ell^*\Big) = 1 ,\\
 \int_\Gamma z|\phi_R|^2 &= \sum_{\ell,q,j}a_j|\la f'_q,K_\ell f_j\ra|^2\int_\R yw(y)^2\d y = 0 ,
\end{align*}
the last integral vanishing since $w$ is even. Since $\e^{x} \geq 1+x$ for real $x$, $\e^{\frac{z}{2}}|\phi_L|^2 \geq 0$ on $\{|z| > 1\}$, and $1+\tfrac{z}{2} \in [\tfrac{1}{2},\tfrac{3}{2}]$ when $|z| \leq 1$, we obtain
\begin{align*}
 \int_\Gamma\e^{\frac{z}{2}}|\phi_L|^2
 &\geq \int_{\{|z| \leq 1\}}\Big(1+\frac{z}{2}\Big)|\phi_L|^2
 = \int_\Gamma\Big(1+\frac{z}{2}\Big)|\phi_R|^2+\int_{\{|z| \leq 1\}}\Big(1+\frac{z}{2}\Big)\big(|\phi_L|^2-|\phi_R|^2\big)\\
 &\geq 1-\frac{3}{2}\int_\Gamma\big||\phi_L|^2-|\phi_R|^2\big|
 \geq 1-\frac{3}{2}\norm{\phi_L-\phi_R}_2\big(\norm{\phi_L}_2+\norm{\phi_R}_2\big) = 1-3d_A ,
\end{align*}
where we used $\int_{\{|z| \leq 1\}}(1+\tfrac{z}{2})|\phi_R|^2 = \int_\Gamma(1+\tfrac{z}{2})|\phi_R|^2 = 1$, $||\phi_L|^2-|\phi_R|^2| \leq |\phi_L-\phi_R|(|\phi_L|+|\phi_R|)$, the Cauchy--Schwarz inequality and $\norm{\phi_L}_2 = \norm{\phi_R}_2 = 1$. Therefore $\epsi_A \leq \kappa-2(1-3d_A)+1 = \kappa-1+6d_A$.
\end{proof}

\subsection{A finite catalyst}
\label{subsec:finite}

We now replace the continuous parameter $u$ by integer multiples of the logarithm of a rational number and realize the changes of scale $\e^{-u}$ by the ratios of the eigenvalues of a finite auxiliary density.

\begin{lemma}
\label{lem:finite}
Let $V \geq V_0$, let $A_1,\ldots,A_k$ be admissible densities on $H$, put $A'_i \ov{\mathrm{def}}{=} \Phi(A_i)$ and let $\epsi_{A_i}$ and $\kappa = \kappa_V$ be as in Lemma~\ref{lem:filter}. For every $\xi > 0$ there exist an integer $a \geq 1$, a density $h \in \mathcal{D}(\Cbb^a)$, an integer $m \geq 1$, isometries $\alpha \co H \ot \Cbb^a \to \Cbb^m$ and $\beta \co K \ot \Cbb^a \to \Cbb^m$ and a finite family $(F_c)_{c \in \mathcal{C}}$ of operators on $\Cbb^m$ such that
\[
 \sum_{c \in \mathcal{C}}F_c^*F_c = \sum_{c \in \mathcal{C}}F_cF_c^* = I_{\Cbb^m}
\]
and, putting $P_i \ov{\mathrm{def}}{=} \alpha(A_i \ot h)^{\frac{1}{2}}\alpha^*$ and $Q_i \ov{\mathrm{def}}{=} \beta(A'_i \ot h)^{\frac{1}{2}}\beta^*$,
\begin{equation}
\label{eq:ei}
 e_i \ov{\mathrm{def}}{=} \sum_{c \in \mathcal{C}}\norm{Q_iF_c-F_cP_i}_2^2 \leq \epsi_{A_i}+2(1-\kappa^{-1})+\xi
 \quad (1 \leq i \leq k) .
\end{equation}
\end{lemma}

Note that $P_i$ and $Q_i$ are positive with $\Tr P_i^2 = \Tr Q_i^2 = 1$, and that $P_i^2 = \alpha(A_i \ot h)\alpha^*$ and $Q_i^2 = \beta(A'_i \ot h)\beta^*$.

\begin{proof}
\emph{Step 1: Riemann sums.} Let $L_\ell$ be the family of Lemma~\ref{lem:filter} and let $\eta \in (0,1)$. The functions
\[
 u \mapsto \sum_\ell L_\ell(u)^*L_\ell(u),\quad u \mapsto \e^{-u}\sum_\ell L_\ell(u)L_\ell(u)^*,\quad u \mapsto \sum_\ell\bnorm{\e^{-\frac{u}{2}}A_i'^{\frac{1}{2}}L_\ell(u)-L_\ell(u)A_i^{\frac{1}{2}}}_2^2 ,
\]
where $1 \leq i \leq k$,
are continuous with compact support. For a continuous compactly supported function $\Upsilon$ with values in a finite-dimensional normed space, the Riemann sums $\theta\sum_{z \in \Z}\Upsilon(z\theta)$ converge to $\int_\R\Upsilon$ as $\theta \to 0^+$, by uniform continuity. To make the simultaneous choice explicit, take $T > 0$ such that all $k+2$ functions vanish outside $[-T,T]$. We choose
\[
 T \ov{\mathrm{def}}{=} 1+\max_{p,s}\big|\log b'_p-\log b_s\big| .
\]
Since $w$ vanishes outside $[-1,1]$, \eqref{eq:Lell} shows that $L_\ell(u) = 0$ for $|u| > T$ and every $\ell$. Each of the $k+2$ functions above vanishes at every $u$ at which all the operators $L_\ell(u)$ vanish, since each of its terms contains a factor $L_\ell(u)$ or $L_\ell(u)^*$; so all of them vanish outside $[-T,T]$, as required. Thus $T$ depends only on the spectra of $B$ and $B'$, and not on the labels. For $\theta > 0$ let $\omega(\theta)$, a modulus of continuity unrelated to the priors, be the maximum, over these functions $\Upsilon$, of $\sup_{|u-v| \leq \theta}\norm{\Upsilon(u)-\Upsilon(v)}$, using the operator norm for the first two functions and the absolute value otherwise. On each interval $[z\theta,(z+1)\theta)$ the difference from the value at $z\theta$ is at most $\omega(\theta)$, and this difference vanishes outside $[-T-\theta,T+\theta]$. Thus each error is at most $(2T+2\theta)\omega(\theta)$, which tends to zero as $\theta \to 0^+$ since the family is finite. Since $\omega$ is nondecreasing and $(2T+2\theta)\omega(\theta) \to 0$ as $\theta \to 0^+$, there is $\theta_1 > 0$ such that $(2T+2\theta)\omega(\theta) \leq \eta$ for every $0 < \theta \leq \theta_1$. Since the logarithms of rational numbers $q > 1$ accumulate at $0$, we may choose a rational number $q = \tfrac{q_1}{q_2} > 1$, with positive integers $q_1,q_2$, such that the mesh $\log q$ lies in $(0,\theta_1]$, that is $1 < q \leq \e^{\theta_1}$, so that it satisfies simultaneously for the $k+2$ functions
\begin{gather*}
 \Bnorm{(\log q)\sum_{z \in \Z}\sum_\ell L_\ell(z\log q)^*L_\ell(z\log q)-I_H} \leq \eta ,\\
 \Bnorm{(\log q)\sum_{z \in \Z}q^{-z}\sum_\ell L_\ell(z\log q)L_\ell(z\log q)^*-\kappa I_K} \leq \eta ,\\
 (\log q)\sum_{z \in \Z}\sum_\ell\bnorm{q^{-\frac{z}{2}}A_i'^{\frac{1}{2}}L_\ell(z\log q)-L_\ell(z\log q)A_i^{\frac{1}{2}}}_2^2 \leq \epsi_{A_i}+\eta ,
\end{gather*}
for $1 \leq i \leq k$, where we used $\e^{-z\log q} = q^{-z}$ and \eqref{eq:marginals}. Put $M_{\ell z} \ov{\mathrm{def}}{=} (\tfrac{\log q}{\kappa+\eta})^{\frac{1}{2}}L_\ell(z\log q)$. Only finitely many $M_{\ell z}$ are nonzero; let $z_0$ be the largest $|z|$ such that $M_{\ell z} \neq 0$ for some $\ell$. There is at least one such sample, since the first Riemann sum is bounded below by $(1-\eta)I_H > 0$. The first two estimates are in operator norm for selfadjoint operators. Dividing by $\kappa+\eta$ and using $\tfrac{1+\eta}{\kappa+\eta} \leq 1$ since $\kappa \geq 1$, we obtain
\begin{equation}
\label{eq:discrete-marginals}
 \frac{1-\eta}{\kappa+\eta}I_H \leq \sum_{\ell,z}M_{\ell z}^*M_{\ell z} \leq I_H ,
 \qquad
 \frac{\kappa-\eta}{\kappa+\eta}I_K \leq \sum_{\ell,z}q^{-z}M_{\ell z}M_{\ell z}^* \leq I_K ,
\end{equation}
and
\begin{equation}
\label{eq:discrete-error}
 \sum_{\ell,z}\bnorm{q^{-\frac{z}{2}}A_i'^{\frac{1}{2}}M_{\ell z}-M_{\ell z}A_i^{\frac{1}{2}}}_2^2 \leq \frac{\epsi_{A_i}+\eta}{\kappa+\eta} \leq \epsi_{A_i}+\eta .
\end{equation}

\emph{Step 2: the auxiliary density.} Let $N > z_0$ be an integer and put $n_j \ov{\mathrm{def}}{=} q_2^Nq^j = q_1^jq_2^{N-j}$ for $0 \leq j \leq N$, a positive integer. Let $a \ov{\mathrm{def}}{=} \sum_{j=0}^Nn_j$ and let $\{g_{j,\gamma} : 0 \leq j \leq N, 1 \leq \gamma \leq n_j\}$ be an orthonormal basis of $\Cbb^a$; we call $g_{j,\gamma}$ the copy $\gamma$ at level $j$. Define the density
\[
 h \ov{\mathrm{def}}{=} \sum_{j=0}^N\sum_{\gamma=1}^{n_j}\frac{1}{(N+1)n_j}g_{j,\gamma}g_{j,\gamma}^* .
\]
Its trace is $\sum_j\tfrac{n_j}{(N+1)n_j} = 1$. Each level carries the total weight $\tfrac{1}{N+1}$, and the eigenvalues $\tfrac{1}{(N+1)n_j}$ and $\tfrac{1}{(N+1)n_{j+z}}$ of the levels $j$ and $j+z$ have the ratio $\tfrac{n_{j+z}}{n_j} = q^{z}$.

\emph{Step 3: the family of operators.} Let $\mathcal{C}_0$ be the set of tuples $c = (\ell,z,j,\gamma,\gamma')$ with $M_{\ell z} \neq 0$, $0 \leq j \leq N$, $0 \leq j+z \leq N$, $1 \leq \gamma \leq n_j$ and $1 \leq \gamma' \leq n_{j+z}$. For such $c$ define $F^0_c \co H \ot \Cbb^a \to K \ot \Cbb^a$ by
\[
 F^0_c \ov{\mathrm{def}}{=} n_{j+z}^{-\frac{1}{2}}M_{\ell z} \ot g_{j+z,\gamma'}g_{j,\gamma}^* .
\]
Then $F_c^{0*}F^0_c = n_{j+z}^{-1}M_{\ell z}^*M_{\ell z} \ot g_{j,\gamma}g_{j,\gamma}^*$. Summing over the $n_{j+z}$ values of $\gamma'$, we see that $\sum_{c \in \mathcal{C}_0}F_c^{0*}F^0_c$ leaves each subspace $H \ot g_{j,\gamma}$ invariant, acts there as $\sum_{\ell,z : 0 \leq j+z \leq N}M_{\ell z}^*M_{\ell z}$, and is therefore at most the identity by \eqref{eq:discrete-marginals}. Similarly $F^0_cF_c^{0*} = n_{j+z}^{-1}M_{\ell z}M_{\ell z}^* \ot g_{j+z,\gamma'}g_{j+z,\gamma'}^*$, and for an output copy $g_{j',\gamma'}$, summing over the $n_{j'-z}$ values of $\gamma$ and using $\tfrac{n_{j'-z}}{n_{j'}} = q^{-z}$, we see that $\sum_{c \in \mathcal{C}_0}F^0_cF_c^{0*}$ acts on $K \ot g_{j',\gamma'}$ as $\sum_{\ell,z : 0 \leq j'-z \leq N}q^{-z}M_{\ell z}M_{\ell z}^*$, which is at most $I_K$. Put
\[
 \Xi^0_{\mathrm{in}} \ov{\mathrm{def}}{=} I_{H \ot \Cbb^a}-\sum_{c \in \mathcal{C}_0}F_c^{0*}F^0_c \geq 0 ,
 \quad
 \Xi^0_{\mathrm{out}} \ov{\mathrm{def}}{=} I_{K \ot \Cbb^a}-\sum_{c \in \mathcal{C}_0}F^0_cF_c^{0*} \geq 0 .
\]

\emph{Step 4: the errors of this family.} Fix $i$ and put $P^0 \ov{\mathrm{def}}{=} (A_i \ot h)^{\frac{1}{2}}$ and $Q^0 \ov{\mathrm{def}}{=} (A'_i \ot h)^{\frac{1}{2}}$. Since $h^{\frac{1}{2}}g_{j,\gamma} = ((N+1)n_j)^{-\frac{1}{2}}g_{j,\gamma}$, we have for $c = (\ell,z,j,\gamma,\gamma') \in \mathcal{C}_0$
\[
 Q^0F^0_c-F^0_cP^0 = \frac{1}{\big((N+1)n_jn_{j+z}\big)^{\frac{1}{2}}}\Big(\Big(\frac{n_j}{n_{j+z}}\Big)^{\frac{1}{2}}A_i'^{\frac{1}{2}}M_{\ell z}-M_{\ell z}A_i^{\frac{1}{2}}\Big) \ot g_{j+z,\gamma'}g_{j,\gamma}^* ,
\]
and $(\tfrac{n_j}{n_{j+z}})^{\frac{1}{2}} = q^{-\frac{z}{2}}$. Summing the squared Hilbert--Schmidt norms over the $n_jn_{j+z}$ pairs $(\gamma,\gamma')$, and then over the $N+1-|z|$ levels $j$ with $0 \leq j,j+z \leq N$ (recall $|z| \leq z_0 < N$), we obtain
\[
 \sum_{c \in \mathcal{C}_0}\norm{Q^0F^0_c-F^0_cP^0}_2^2 = \sum_{\ell,z}\frac{N+1-|z|}{N+1}\bnorm{q^{-\frac{z}{2}}A_i'^{\frac{1}{2}}M_{\ell z}-M_{\ell z}A_i^{\frac{1}{2}}}_2^2 \ov{\eqref{eq:discrete-error}}{\leq} \epsi_{A_i}+\eta .
\]
Next we bound the weighted traces of the defects. On an input copy $H \ot g_{j,\gamma}$ with $z_0 \leq j \leq N-z_0$, every index $z$ with $M_{\ell z} \neq 0$ for some $\ell$ satisfies $|z| \leq z_0$, hence $0 \leq j+z \leq N$, so that all the samples contribute and $\Xi^0_{\mathrm{in}}$ acts there as $I_H-\sum_{\ell,z}M_{\ell z}^*M_{\ell z} \leq (1-\tfrac{1-\eta}{\kappa+\eta})I_H$ by \eqref{eq:discrete-marginals}. The other levels lie in $\{0,\ldots,z_0-1\} \cup \{N-z_0+1,\ldots,N\}$, whose cardinality is at most $2z_0$ even when the two sets overlap, with both sets empty if $z_0 = 0$. On the copies of the at most $2z_0$ remaining levels, $\Xi^0_{\mathrm{in}}$ acts as an operator between $0$ and $I_H$. Since $(P^0)^2 = A_i \ot h$ gives the weight $\tfrac{\Tr A_i}{(N+1)n_j} = \tfrac{1}{(N+1)n_j}$ to each copy at level $j$, hence the weight $\tfrac{1}{N+1}$ to each level, we obtain
\[
 \Tr\big((P^0)^2\Xi^0_{\mathrm{in}}\big) \leq 1-\frac{1-\eta}{\kappa+\eta}+\frac{2z_0}{N+1} ,
 \qquad
 \Tr\big((Q^0)^2\Xi^0_{\mathrm{out}}\big) \leq 1-\frac{\kappa-\eta}{\kappa+\eta}+\frac{2z_0}{N+1} ,
\]
the second bound being proved in the same way with the output copies, the second inequality of \eqref{eq:discrete-marginals} and $\Tr A'_i = 1$.

\emph{Step 5: equal dimensions and completion.} Put $m \ov{\mathrm{def}}{=} a\max(\dim H,\dim K)$ and choose isometries $\alpha \co H \ot \Cbb^a \to \Cbb^m$ and $\beta \co K \ot \Cbb^a \to \Cbb^m$. For $c \in \mathcal{C}_0$ put $F_c \ov{\mathrm{def}}{=} \beta F^0_c\alpha^*$, and let
\[
 \Xi_{\mathrm{in}} \ov{\mathrm{def}}{=} I-\sum_{c \in \mathcal{C}_0}F_c^*F_c = \alpha\Xi^0_{\mathrm{in}}\alpha^*+(I-\alpha\alpha^*) ,
 \quad
 \Xi_{\mathrm{out}} \ov{\mathrm{def}}{=} I-\sum_{c \in \mathcal{C}_0}F_cF_c^* = \beta\Xi^0_{\mathrm{out}}\beta^*+(I-\beta\beta^*) .
\]
These are positive operators on $\Cbb^m$, and since $\Tr(F_c^*F_c) = \Tr(F_cF_c^*)$, they have the same trace $t \ov{\mathrm{def}}{=} \Tr\Xi_{\mathrm{in}} = \Tr\Xi_{\mathrm{out}}$. Since $P_i = \alpha P^0\alpha^*$ and $Q_i = \beta Q^0\beta^*$, we have $Q_iF_c-F_cP_i = \beta(Q^0F^0_c-F^0_cP^0)\alpha^*$, and $\norm{\beta Z\alpha^*}_2^2 = \Tr(\alpha Z^*\beta^*\beta Z\alpha^*) = \Tr(Z^*Z\alpha^*\alpha) = \norm{Z}_2^2$ for every $Z \co H \ot \Cbb^a \to K \ot \Cbb^a$. Moreover $\alpha^*(I-\alpha\alpha^*) = 0$, $\beta^*(I-\beta\beta^*) = 0$ give
\[
 \Tr(P_i^2\Xi_{\mathrm{in}}) = \Tr\big((P^0)^2\Xi^0_{\mathrm{in}}\big) ,
 \qquad
 \Tr(Q_i^2\Xi_{\mathrm{out}}) = \Tr\big((Q^0)^2\Xi^0_{\mathrm{out}}\big) .
\]
If $t = 0$, then both defects vanish and we put $\mathcal{C} \ov{\mathrm{def}}{=} \mathcal{C}_0$. If $t > 0$, let $\Xi_{\mathrm{in}} = \sum_{\mu}\lambda^{\mathrm{in}}_\mu u_\mu u_\mu^*$ and $\Xi_{\mathrm{out}} = \sum_{\nu}\lambda^{\mathrm{out}}_\nu v_\nu v_\nu^*$ be spectral decompositions with orthonormal bases $(u_\mu)$, $(v_\nu)$ of $\Cbb^m$ and eigenvalues $\lambda^{\mathrm{in}}_\mu,\lambda^{\mathrm{out}}_\nu \geq 0$, and adjoin to the family the operators $G_{\mu\nu} \ov{\mathrm{def}}{=} (\tfrac{\lambda^{\mathrm{in}}_\mu\lambda^{\mathrm{out}}_\nu}{t})^{\frac{1}{2}}v_\nu u_\mu^*$. Then, since $\sum_\mu\lambda^{\mathrm{in}}_\mu = \Tr\Xi_{\mathrm{in}} = t$ and $\sum_\nu\lambda^{\mathrm{out}}_\nu = \Tr\Xi_{\mathrm{out}} = t$,
\[
 \sum_{\mu,\nu}G_{\mu\nu}^*G_{\mu\nu} = \sum_{\mu}\lambda^{\mathrm{in}}_\mu u_\mu u_\mu^*\cdot\frac{\sum_\nu\lambda^{\mathrm{out}}_\nu}{t} = \Xi_{\mathrm{in}} ,
 \qquad
 \sum_{\mu,\nu}G_{\mu\nu}G_{\mu\nu}^* = \sum_{\nu}\lambda^{\mathrm{out}}_\nu v_\nu v_\nu^*\cdot\frac{\sum_\mu\lambda^{\mathrm{in}}_\mu}{t} = \Xi_{\mathrm{out}} ,
\]
so that the enlarged family, indexed by a finite set $\mathcal{C}$, satisfies both identities of the lemma. By $\norm{x-y}_2^2 \leq 2\norm{x}_2^2+2\norm{y}_2^2$, the added errors are at most
\begin{align*}
 \sum_{\mu,\nu}\big(2\norm{Q_iG_{\mu\nu}}_2^2+2\norm{G_{\mu\nu}P_i}_2^2\big)
 &= 2\Tr\Big(Q_i^2\sum_{\mu,\nu}G_{\mu\nu}G_{\mu\nu}^*\Big)+2\Tr\Big(P_i^2\sum_{\mu,\nu}G_{\mu\nu}^*G_{\mu\nu}\Big) \\
 &= 2\Tr(Q_i^2\Xi_{\mathrm{out}})+2\Tr(P_i^2\Xi_{\mathrm{in}}) .
\end{align*}
The added errors can also be computed exactly. For unit vectors $u,v \in \Cbb^m$ and positive operators $P,Q$ on $\Cbb^m$, expanding the square and using $\Tr(uv^*Qvu^*P) = \la v,Qv\ra\la u,Pu\ra \in \R$ gives
\[
 \norm{Qvu^*-vu^*P}_2^2 = \la v,Q^2v\ra+\la u,P^2u\ra-2\la v,Qv\ra\la u,Pu\ra .
\]
Applying this to $u = u_\mu$, $v = v_\nu$, $P = P_i$, $Q = Q_i$, multiplying by $\tfrac{\lambda^{\mathrm{in}}_\mu\lambda^{\mathrm{out}}_\nu}{t}$ and summing, with $\sum_\mu\lambda^{\mathrm{in}}_\mu = \sum_\nu\lambda^{\mathrm{out}}_\nu = t$, $\sum_\nu\lambda^{\mathrm{out}}_\nu\la v_\nu,Yv_\nu\ra = \Tr(Y\Xi_{\mathrm{out}})$ and $\sum_\mu\lambda^{\mathrm{in}}_\mu\la u_\mu,Yu_\mu\ra = \Tr(Y\Xi_{\mathrm{in}})$ for every operator $Y$ on $\Cbb^m$, we obtain
\begin{align*}
 \sum_{\mu,\nu}\norm{Q_iG_{\mu\nu}-G_{\mu\nu}P_i}_2^2
 &= \Tr(Q_i^2\Xi_{\mathrm{out}})+\Tr(P_i^2\Xi_{\mathrm{in}})-\frac{2}{t}\Tr(Q_i\Xi_{\mathrm{out}})\Tr(P_i\Xi_{\mathrm{in}})\\
 &\leq \Tr(Q_i^2\Xi_{\mathrm{out}})+\Tr(P_i^2\Xi_{\mathrm{in}}) ,
\end{align*}
the last inequality because $\Tr(Q_i\Xi_{\mathrm{out}}) = \Tr(\Xi_{\mathrm{out}}^{\frac{1}{2}}Q_i\Xi_{\mathrm{out}}^{\frac{1}{2}}) \geq 0$ and similarly $\Tr(P_i\Xi_{\mathrm{in}}) \geq 0$. With this bound the factors $2$ in front of the two defects in the next display become $1$, the term $\tfrac{8z_0}{N+1}$ becomes $\tfrac{4z_0}{N+1}$, and the argument of Step~6, where now $\eta+\tfrac{\eta(1+\kappa)}{\kappa(\kappa+\eta)}+\tfrac{2\eta}{\kappa+\eta} \leq 5\eta$, gives \eqref{eq:ei} with $1-\kappa^{-1}$ in place of $2(1-\kappa^{-1})$. We do not need this improvement, which would only change the absolute constant $C_4$ of Theorem~\ref{thm:master}.

Collecting the estimates of Steps 4 and 5, we obtain for each $i$
\[
 e_i \leq \epsi_{A_i}+\eta+2\Big(1-\frac{1-\eta}{\kappa+\eta}\Big)+2\Big(1-\frac{\kappa-\eta}{\kappa+\eta}\Big)+\frac{8z_0}{N+1} .
\]

\emph{Step 6: choice of the parameters.} As $\eta \to 0^+$, the quantity $\eta+2(1-\tfrac{1-\eta}{\kappa+\eta})+2(1-\tfrac{\kappa-\eta}{\kappa+\eta})$ tends to $2(1-\kappa^{-1})$. Indeed, subtracting $2(1-\kappa^{-1})$ leaves
\[
 \eta+2\Big(\frac{1}{\kappa}-\frac{1-\eta}{\kappa+\eta}\Big)+\frac{4\eta}{\kappa+\eta}
 = \eta+\frac{2\eta(1+\kappa)}{\kappa(\kappa+\eta)}+\frac{4\eta}{\kappa+\eta}
 \leq 9\eta
\]
since $\kappa \geq 1$. Choose first $\eta = \min(\tfrac{1}{2},\tfrac{\xi}{18})$ so that the original quantity is at most $2(1-\kappa^{-1})+\tfrac{\xi}{2}$, then $q$ and the samples as in Step 1, which fixes $z_0$, and finally an integer $N > z_0$ with $\tfrac{8z_0}{N+1} \leq \tfrac{\xi}{2}$. The mesh may depend on the whole list. Once chosen, the levels, the embeddings and the completion are the same for every $i$. This proves \eqref{eq:ei} simultaneously for $1 \leq i \leq k$.
\end{proof}


\section{One unitary for a whole experiment}
\label{sec:rounding}

In this section we prove that a finite family of operators with both marginal sums equal to the identity, which nearly intertwines the square roots of two lists of densities, can be replaced by a single unitary, at the price of a square root and of an auxiliary maximally mixed register. We form a block diagonal unitary from unitary extensions of the polar factors of finitely many realizations of a Gaussian random matrix. Away from zero, the sign of its selfadjoint dilation is paid for only on the part of the spectrum where the two spectral variables attached to the densities have opposite signs. More precisely, for each label $i$, the expected joint spectral measure $\mu_{r,i}$ of the dilation seen through the block diagonal operator $D_i$ formed by the square roots $P_i$ and $Q_i$ of the $i$th densities (see Subsections~\ref{subsec:Lambda} and \ref{subsec:joint}) converges weakly, as the size $r$ of the Gaussian matrices tends to infinity, to a measure $\mu_i$ of total mass $2$ which is a combination with nonnegative coefficients of probability measures $\rho_\lambda$ on $[-2,2]^2$, indexed by the eigenvalues $\lambda$ of a selfadjoint channel. For $|\lambda| < 1$ the density of $\rho_\lambda$ with respect to the product of two semicircle laws is the Poisson kernel of the Chebyshev polynomials of the second kind, and at the endpoints $\lambda = \pm1$ of the parameter interval $\rho_\lambda$ is carried by the diagonal and by the antidiagonal.

\begin{thm}
\label{thm:round}
Let $d,k \geq 1$ be integers, let $P_1,\ldots,P_k$ and $Q_1,\ldots,Q_k$ be positive operators on $\Cbb^d$ with $\Tr P_i^2 = \Tr Q_i^2 = 1$, and let $(F_c)_{c \in \mathcal{C}}$ be a finite family of operators on $\Cbb^d$ with
\[
 \sum_{c \in \mathcal{C}}F_c^*F_c = \sum_{c \in \mathcal{C}}F_cF_c^* = I_{\Cbb^d} .
\]
Put $e_i \ov{\mathrm{def}}{=} \sum_{c \in \mathcal{C}}\norm{Q_iF_c-F_cP_i}_2^2$. For every $\xi > 0$ there exist an integer $r_0 \geq 1$ and a unitary $U$ of $\Cbb^d \ot \Cbb^{r_0}$ such that
\[
 \Bnorm{U\Big(P_i^2 \ot \frac{I_{r_0}}{r_0}\Big)U^*-Q_i^2 \ot \frac{I_{r_0}}{r_0}}_1 \leq C_{\mathrm{r}}\sqrt{e_i}+\xi
 \quad (1 \leq i \leq k),
 \qquad C_{\mathrm{r}} \ov{\mathrm{def}}{=} \frac{16}{\sqrt\pi(1-2^{-\frac{1}{2}})} < 31 .
\]
\end{thm}

Our proof does not give an explicit bound on $r_0$ in terms of the data and $\xi$. It occupies the rest of this section.

\subsection{A selfadjoint symmetric channel}
\label{subsec:Lambda}

We keep the notation of Theorem~\ref{thm:round}. For iterates and polynomial moments, the zeroth power always denotes the identity, so $\Lambda^0 = \mathrm{Id}$ and $\lambda^0 = 1$ even at $\lambda = 0$. The support convention in \eqref{eq:powers} concerns complex powers of positive operators. On $\Cbb^{2d} = \Cbb^d \oplus \Cbb^d$ put, for $c \in \mathcal{C}$ and $1 \leq i \leq k$,
\[
 T_c \ov{\mathrm{def}}{=} \begin{bmatrix} 0 & F_c^* \\ F_c & 0 \end{bmatrix} ,
 \qquad
 D_i \ov{\mathrm{def}}{=} \begin{bmatrix} P_i & 0 \\ 0 & Q_i \end{bmatrix} ,
 \qquad
 \Lambda(Z) \ov{\mathrm{def}}{=} \sum_{c \in \mathcal{C}}T_cZT_c \quad (Z \in \M_{2d}) .
\]
The operators $T_c$ are selfadjoint, $\sum_cT_c^2 = \diag(\sum_cF_c^*F_c,\sum_cF_cF_c^*) = I_{2d}$, and $D_i \geq 0$ with $\Tr D_i^2 = 2$.

\begin{lemma}
\label{lem:Lambda}
The map $\Lambda$ is unital, completely positive and trace preserving. It is selfadjoint for the Hilbert--Schmidt inner product, and $\norm{\Lambda(Z)}_2 \leq \norm{Z}_2$ for any $Z \in \M_{2d}$. Let $\Lambda = \sum_{\lambda}\lambda\Pi_\lambda$ be its spectral decomposition on the Hilbert space $(\M_{2d},\la\cdot,\cdot\ra)$, where $\lambda$ runs over the eigenvalues of $\Lambda$, which belong to $[-1,1]$, and $\Pi_\lambda$ are the orthogonal spectral projections. Put $w_{i,\lambda} \ov{\mathrm{def}}{=} \norm{\Pi_\lambda(D_i)}_2^2 \geq 0$. Then for any $i$ and any integer $j \geq 0$
\begin{equation}
\label{eq:weights}
 \sum_\lambda w_{i,\lambda} = 2 ,
 \qquad
 \sum_\lambda(1-\lambda)w_{i,\lambda} = e_i ,
 \qquad
 \Tr\big(D_i\Lambda^j(D_i)\big) = \sum_\lambda\lambda^jw_{i,\lambda} .
\end{equation}
\end{lemma}

\begin{proof}
The map $\Lambda$ is completely positive as a sum of maps $Z \mapsto T_cZT_c^*$, and unital since $\sum_cT_c^2 = I$. Trace preservation follows from $\Tr(T_cZT_c) = \Tr(T_c^2Z)$. For $Z,Z' \in \M_{2d}$ we have $\la\Lambda(Z),Z'\ra = \sum_c\Tr(T_cZ^*T_cZ') = \sum_c\Tr(Z^*T_cZ'T_c) = \la Z,\Lambda(Z')\ra$. Since $\Lambda = \Phi_T^\dagger$ for the channel $\Phi_T(Z) \ov{\mathrm{def}}{=} \sum_cT_cZT_c^*$, the identity \eqref{eq:kraus-schwarz} gives $\Lambda(Z)^*\Lambda(Z) \leq \Lambda(Z^*Z)$, and taking traces gives $\norm{\Lambda(Z)}_2^2 \leq \Tr\Lambda(Z^*Z) = \norm{Z}_2^2$. Hence $\Lambda$ is a selfadjoint contraction and its eigenvalues lie in $[-1,1]$.

Since $D_i$ is selfadjoint, $\Tr(D_iY) = \la D_i,Y\ra$ for any $Y$, so that $\Tr(D_i\Lambda^j(D_i)) = \la D_i,\Lambda^jD_i\ra = \sum_\lambda\lambda^jw_{i,\lambda}$. The case $j = 0$ gives $\sum_\lambda w_{i,\lambda} = \Tr D_i^2 = 2$. Finally, a block computation gives $T_cD_iT_c = \diag(F_c^*Q_iF_c,F_cP_iF_c^*)$, hence $\Tr(D_i\Lambda(D_i)) = \sum_c\big(\Tr(P_iF_c^*Q_iF_c)+\Tr(Q_iF_cP_iF_c^*)\big) = 2\sum_c\Tr(Q_iF_cP_iF_c^*)$, where $\Tr(Q_iF_cP_iF_c^*) = \norm{Q_i^{\frac{1}{2}}F_cP_i^{\frac{1}{2}}}_2^2$ is real and nonnegative. On the other hand
\begin{align*}
 e_i &= \sum_c\big(\Tr(F_c^*Q_i^2F_c)+\Tr(P_iF_c^*F_cP_i)-2\Re\Tr(F_c^*Q_iF_cP_i)\big) \\
 &= \Tr Q_i^2+\Tr P_i^2-2\sum_c\Tr(Q_iF_cP_iF_c^*) ,
\end{align*}
using $\sum_cF_cF_c^* = \sum_cF_c^*F_c = I$. Thus $e_i = 2-\Tr(D_i\Lambda(D_i)) = \sum_\lambda(1-\lambda)w_{i,\lambda}$.
\end{proof}

\subsection{Gaussian matrices, free semicircular systems and Chebyshev polynomials}
\label{subsec:gaussian}

For a word $\mathbf{c} = (c_1,\ldots,c_m) \in \mathcal{C}^m$ we denote by $\mathrm{NC}_2(\mathbf{c})$ the set of noncrossing pairings $\pi$ of $\{1,\ldots,m\}$ which respect $\mathbf{c}$, that is $c_a = c_b$ for each pair $\{a,b\} \in \pi$. Recall that a pairing is noncrossing if there are no pairs $\{a,b\},\{a',b'\}$ with $a < a' < b < b'$. If $m$ is odd, $\mathrm{NC}_2(\mathbf{c})$ is empty. For the empty word there is exactly one pairing, the empty pairing.

Let $\mathcal{F}$ be the full Fock space over $\ell^2(\mathcal{C})$, that is the Hilbert space with orthonormal basis $(\epsilon_w)$ indexed by the finite words $w$ in the alphabet $\mathcal{C}$, including the empty word whose basis vector is the vacuum $\Omega$. For $c \in \mathcal{C}$ let $\ell_c$ be the isometry with $\ell_c\epsilon_w = \epsilon_{cw}$, where $cw$ is the word obtained by putting the letter $c$ in front of $w$. Its adjoint satisfies $\ell_c^*\Omega = 0$ and $\ell_c^*\epsilon_{c'w} = \delta_{cc'}\epsilon_w$. Put $s_c \ov{\mathrm{def}}{=} \ell_c+\ell_c^*$, a bounded selfadjoint operator. We use inner products linear in the second variable, so that the vacuum state is $Y \mapsto \la\Omega,Y\Omega\ra$.

\begin{lemma}
\label{lem:fock}
For any integer $m \geq 0$ and any word $\mathbf{c} = (c_1,\ldots,c_m) \in \mathcal{C}^m$ we have $\la\Omega,s_{c_1}\cdots s_{c_m}\Omega\ra = \card\mathrm{NC}_2(\mathbf{c})$.
\end{lemma}

\begin{proof}
Expanding the product, $\la\Omega,s_{c_1}\cdots s_{c_m}\Omega\ra$ is the sum over $\varepsilon \in \{1,*\}^m$ of $\la\Omega,\ell_{c_1}^{\varepsilon_1}\cdots\ell_{c_m}^{\varepsilon_m}\Omega\ra$, where $\ell^1 \ov{\mathrm{def}}{=} \ell$. Each operator $\ell_c^{\varepsilon}$ maps every basis vector either to a basis vector or to zero. Hence each term is $1$ if the vector $\ell_{c_1}^{\varepsilon_1}\cdots\ell_{c_m}^{\varepsilon_m}\Omega$ is $\Omega$, and $0$ otherwise. We apply the factors to $\Omega$ in the order of the positions $m,m-1,\ldots,1$; the current vector is a basis vector $\epsilon_w$, the word $w$ being a stack: a creation $\ell_c$ puts $c$ on top of the stack, and an annihilation $\ell_c^*$ removes the top letter if it equals $c$ and gives zero otherwise (in particular if the stack is empty). A term equals $1$ if and only if every annihilation finds its letter on top and the stack is empty at the end. To such a term we associate the pairing $\pi$ which pairs each annihilation position $a$ with the position $b > a$ of the creation which put on the stack the letter removed at time $a$. Since the last letter put on the stack is the first one removed, two pairs $\{a,b\}$ and $\{a',b'\}$ are either nested or disjoint, so that $\pi$ is noncrossing, and $\pi$ respects $\mathbf{c}$ since the letter put at time $b$ is $c_b$ and the letter removed at time $a$ is $c_a$.

Conversely, let $\pi \in \mathrm{NC}_2(\mathbf{c})$ and let $\varepsilon_b \ov{\mathrm{def}}{=} 1$ for the larger element $b$ and $\varepsilon_a \ov{\mathrm{def}}{=} *$ for the smaller element $a$ of each pair $\{a,b\}$ of $\pi$. We first note that, for each pair $\{a,b\}$ of $\pi$ with $a < b$, if one element of a pair $\{a',b'\} \neq \{a,b\}$ of $\pi$ lies strictly between $a$ and $b$, then so does the other one. Indeed, the two pairs are disjoint, and otherwise we would have $a' < a < b' < b$ or $a < a' < b < b'$ (with $a' < b'$), so that the pairs $\{a',b'\}$ and $\{a,b\}$ would cross. In particular, if $\{a',b'\}$ is a pair with $a < a' < b$, then $a < b' < b$, since $\pi$ is noncrossing. We now show by induction on $b-a$ the following assertion, for each pair $\{a,b\}$ of $\pi$ with $a < b$: if the stack is $w$ just before the position $b$ is processed, then, after the positions $b,b-1,\ldots,s$ have been processed, for any $a < s \leq b$, the stack is of the form $u_sc_bw$ for some word $u_s$, where the displayed letter $c_b$ is the letter put on the stack at time $b$; moreover $u_{a+1}$ is the empty word, and the stack is $w$ again after the position $a$ has been processed.

If $b = a+1$, the two operations cancel immediately: the position $b$ puts $c_b$ on top of $w$, and the position $a$ removes it, since $c_a = c_b$. Otherwise, by the preliminary remark, the set of positions strictly between $a$ and $b$ is the disjoint union of the integer intervals $[a_q,b_q]$, $1 \leq q \leq p$, where $\{a_1,b_1\},\ldots,\{a_p,b_p\}$ are the pairs of $\pi$ contained in $\{a+1,\ldots,b-1\}$ which are maximal for the inclusion of the intervals $[a_q,b_q]$, that is the maximal inner pairs, ordered so that
\[
 b-1 = b_1 > a_1 = b_2+1 > b_2 > \cdots > a_{p-1} = b_p+1 > b_p > a_p = a+1 .
\]
Indeed, two maximal inner pairs are neither nested nor crossing, hence their intervals are disjoint, and every position of $\{a+1,\ldots,b-1\}$ belongs to a pair contained in this set, hence to the interval of a maximal inner pair. When $p = 1$ the chain above reads $b-1 = b_1 > a_1 = a+1$. After the position $b$ has been processed the stack is $c_bw$. Since $b_q-a_q < b-a$, the induction hypothesis, applied successively for $q = 1,\ldots,p$ to the pair $\{a_q,b_q\}$ and to the initial stack $c_bw$, shows that during the processing of the block $b_q,b_q-1,\ldots,a_q$ the stack is of the form $u'c_{b_q}c_bw$ or $c_bw$, where the displayed letter $c_{b_q}$ is the letter put at time $b_q$; since a letter can be removed only when it is on top of the stack, the letter $c_b$ below it is still the letter put at time $b$, and the stack is again $c_bw$ at the end of the block. Hence the stack is of the form $u_sc_bw$ as asserted for $a < s \leq b$, and it equals $c_bw$ after the position $a+1 = a_p$ has been processed. At time $a$ the top letter is therefore the letter $c_b$ put at time $b$. Since $\pi$ respects $\mathbf{c}$, we have $c_a = c_b$, and $\ell_{c_a}^*$ removes this letter, which leaves the stack $w$. This proves the assertion.

Applying the assertion successively to the maximal pairs of $\pi$, which decompose $\{1,\ldots,m\}$ into consecutive integer intervals in the same way, processed from the right to the left and starting from the empty stack, we see that every annihilation finds its letter on top of the stack and that the stack is empty at the end, so that the term associated with $\varepsilon$ equals $1$. Moreover, by the assertion, for each pair $\{a,b\}$ of $\pi$ with $a < b$ the letter removed at time $a$ is the letter put at time $b$. Hence the pairing associated with this term in the first part of the proof is $\pi$ itself. Finally, the two constructions are inverse to each other. Let $\varepsilon$ be a sign vector whose term equals $1$, and let $\pi$ be the associated pairing. In each pair $\{a,b\}$ of $\pi$ with $a < b$, the position $b$ is a creation and $a$ is an annihilation, so that the sign vector constructed from $\pi$ is $\varepsilon$. Conversely, we have just seen that the pairing associated with the sign vector constructed from $\pi \in \mathrm{NC}_2(\mathbf{c})$ is $\pi$. Thus the terms equal to $1$ are in bijection with $\mathrm{NC}_2(\mathbf{c})$, all the other terms vanish, and $\la\Omega,s_{c_1}\cdots s_{c_m}\Omega\ra = \card\mathrm{NC}_2(\mathbf{c})$. For $m = 0$ both sides are equal to $1$, the empty product being the identity and the empty pairing being the unique element of $\mathrm{NC}_2(\emptyset)$. This proves the lemma.
\end{proof}

Let $r \geq 1$ be an integer. A GUE matrix of size $r$ is a random selfadjoint matrix $H = (h_{pq})$ of size $r$ whose diagonal entries and the real and imaginary parts of its entries above the diagonal are independent centered real Gaussian variables, of variance $\tfrac{1}{r}$ on the diagonal and $\tfrac{1}{2r}$ for the real and imaginary parts above the diagonal, so that $\E(h_{pq}h_{p'q'}) = \tfrac{1}{r}\delta_{pq'}\delta_{qp'}$. Let $(H_c)_{c \in \mathcal{C}}$ be independent GUE matrices of size $r$, and write $\mathrm{tr}_r \ov{\mathrm{def}}{=} \tfrac{1}{r}\Tr$. With the normalization $\E(|h_{pq}|^2) = \tfrac{1}{r}$ of \cite[Section~1.6, p.~19]{MS17}, we have by \cite[Section~1.10, Lemma~9, pp.~24--25]{MS17} for any fixed word $\mathbf{c} = (c_1,\ldots,c_m)$
\begin{equation}
\label{eq:gue-moments}
 \E\mathrm{tr}_r(H_{c_1}\cdots H_{c_m}) = \card\mathrm{NC}_2(\mathbf{c})+O(r^{-2}) \quad (r \to \infty) .
\end{equation}

To see the power of $r$ in \eqref{eq:gue-moments}, the empty word gives $1$ and the odd moments vanish by symmetry. For $m = 2h > 0$ put $\sigma \ov{\mathrm{def}}{=} (1\ 2\ \cdots\ m)$. Expanding the normalized trace gives $r^{-1}\sum_{p_1,\ldots,p_m}\E\prod_{a=1}^m(H_{c_a})_{p_a p_{\sigma(a)}}$. By the Gaussian pairing formula \cite[Corollary~2 and (1.8), pp.~18--19]{MS17}, only pairings respecting $\mathbf{c}$ contribute. Viewing a pairing $\pi$ as a product of disjoint transpositions, the covariance formula gives the factor $r^{-h}$ and the constraints $p_a = p_{\sigma\pi(a)}$ for all $a$. Thus the contribution is $r^{N(\sigma\pi)-h-1}$, where $N$ counts cycles, including fixed points.

Multiplication on the right by a transposition splits one cycle into two if its endpoints lie in the same cycle, and joins two cycles otherwise. Indeed, let $\alpha$ be a permutation and $x \neq y$. The permutation $\alpha(x\ y)$ maps $x$ to $\alpha(y)$, $y$ to $\alpha(x)$, and agrees with $\alpha$ elsewhere: it exchanges the two successors. If $x$ and $y$ lie in the same cycle $(x\ x_1\ \cdots\ x_{s-1}\ y\ y_1\ \cdots\ y_{t-1})$ of $\alpha$, this cycle is replaced by the two cycles $(x\ y_1\ \cdots\ y_{t-1})$ and $(y\ x_1\ \cdots\ x_{s-1})$. If they lie in two different cycles $(x\ x_1\ \cdots\ x_{s-1})$ and $(y\ y_1\ \cdots\ y_{t-1})$, these are replaced by the single cycle $(x\ y_1\ \cdots\ y_{t-1}\ y\ x_1\ \cdots\ x_{s-1})$. In both cases the other cycles are unchanged, and the number of cycles changes by $\pm1$.

Let $\pi$ be a pairing of $\{1,\ldots,m\}$, viewed as the product $t_1\cdots t_h$ of its $h$ disjoint transpositions, which commute. Call two disjoint pairs of a cyclically ordered set crossing if their four elements alternate in the cyclic order; for the cyclic order of $\sigma$ this is exactly the definition of a crossing given above, and the notion is invariant under rotations. We claim: if $\mathsf{C}$ is a cycle of a permutation $\alpha$ and $t_1,\ldots,t_q$ are pairwise disjoint and pairwise noncrossing transpositions with endpoints in $\mathsf{C}$ (for the cyclic order of $\mathsf{C}$ given by $\alpha$), then $\alpha t_1\cdots t_q$ has, on the elements of $\mathsf{C}$, exactly $q+1$ cycles, each of which carries the cyclic order induced by $\mathsf{C}$, and agrees with $\alpha$ outside $\mathsf{C}$. We argue by induction on $q$, the case $q = 0$ being trivial. Write $\mathsf{C} = (x_1\ x_2\ \cdots\ x_n)$ and $t_1 = (x_u\ x_v)$ with $u < v$. By the previous paragraph, $\alpha t_1$ has on $\mathsf{C}$ the two cycles $\mathsf{C}_1 \ov{\mathrm{def}}{=} (x_{u+1}\ \cdots\ x_v)$ and $\mathsf{C}_2 \ov{\mathrm{def}}{=} (x_{v+1}\ \cdots\ x_n\ x_1\ \cdots\ x_u)$, which are arcs of $\mathsf{C}$ with the induced cyclic order. Each $t_j$, $j \geq 2$, is disjoint from $t_1$ and does not cross it, hence has both endpoints in $\{x_{u+1},\ldots,x_{v-1}\} \subset \mathsf{C}_1$ or both in $\{x_{v+1},\ldots,x_n,x_1,\ldots,x_{u-1}\} \subset \mathsf{C}_2$, and these transpositions are pairwise disjoint and pairwise noncrossing for the induced cyclic orders. Let $q_1$ of them lie in $\mathsf{C}_1$ and $q_2$ in $\mathsf{C}_2$, with $q_1+q_2 = q-1$. Since they commute, we may apply first those lying in $\mathsf{C}_1$: by the induction hypothesis for the cycle $\mathsf{C}_1$ of $\alpha t_1$, the resulting permutation has $q_1+1$ cycles on $\mathsf{C}_1$ and agrees with $\alpha t_1$ outside $\mathsf{C}_1$, so that $\mathsf{C}_2$ is still one of its cycles, with the same cyclic order. The induction hypothesis for $\mathsf{C}_2$ then gives $q_2+1$ cycles on $\mathsf{C}_2$, without changing the permutation outside $\mathsf{C}_2$. In total we obtain $(q_1+1)+(q_2+1) = q+1$ cycles on $\mathsf{C}$. Applied to $\alpha = \sigma$, whose only cycle is $(1\ 2\ \cdots\ m)$, and to a noncrossing pairing $\pi$, the claim gives $N(\sigma\pi) = h+1$.

If two pairs $\{a,b\}$ and $\{a',b'\}$ of $\pi$ cross, say $a < a' < b < b'$, we may write $\pi = (a\ b)(a'\ b')t_3\cdots t_h$, since the transpositions commute. The first factor splits $\sigma$ into the cycles $(a+1\ \cdots\ b)$ and $(b+1\ \cdots\ m\ 1\ \cdots\ a)$. The first one contains $a'$ and the second one contains $b'$, so that the second factor joins them, and $\sigma(a\ b)(a'\ b')$ has one cycle. Each of the remaining $h-2$ transpositions changes the number of cycles by $\pm1$, hence $N(\sigma\pi) \leq 1+(h-2) = h-1$. Consequently
\[
 \E\mathrm{tr}_r(H_{c_1}\cdots H_{c_m}) = \sum_{\pi}r^{N(\sigma\pi)-h-1}
 = \card\mathrm{NC}_2(\mathbf{c})+\sum_{\pi \text{ crossing}}r^{N(\sigma\pi)-h-1} ,
\]
the sums running over the pairings respecting $\mathbf{c}$, and each term of the last sum is at most $r^{-2}$. Since there are at most $(m-1)!! = 1 \cdot 3 \cdots (m-1)$ pairings, independently of $r$, this proves \eqref{eq:gue-moments}, with an error at most $r^{-2}(m-1)!!$.

We now introduce the random matrix and its limiting model. Put
\[
 G \ov{\mathrm{def}}{=} \sum_{c \in \mathcal{C}}T_c \ot H_c \in \M_{2d} \ot \M_r ,
 \qquad
 S \ov{\mathrm{def}}{=} \sum_{c \in \mathcal{C}}T_c \ot s_c \in \B(\Cbb^{2d} \ot \mathcal{F}) .
\]
Both are selfadjoint. In this section the letter $r$ denotes the size of the Gaussian matrices; the recovery error does not appear here. On $\M_{2d} \ot \M_r$ we use the trace $\tau_r \ov{\mathrm{def}}{=} \Tr \ot \mathrm{tr}_r$, and on $\B(\Cbb^{2d} \ot \mathcal{F})$ the positive linear functional $\tau_0(Y) \ov{\mathrm{def}}{=} \sum_{e}\la e \ot \Omega,Y(e \ot \Omega)\ra$, the sum running over an orthonormal basis of $\Cbb^{2d}$. We identify $Z \in \M_{2d}$ with $Z \ot I$ in both algebras. Here $\B(\Cbb^{2d} \ot \mathcal{F})$ is the algebra of bounded operators on the infinite-dimensional space $\Cbb^{2d} \ot \mathcal{F}$; the operators $\ell_c$, $\ell_c^*$ and $s_c$ are bounded, with $\norm{\ell_c} = \norm{\ell_c^*} = 1$ and $\norm{s_c} \leq 2$, so that $S$ and all polynomials in $S$ with coefficients in $\M_{2d}$ belong to it. The space $\mathcal{F}$ is only used to compute limits of moments. It enters through the values on such polynomials of $\tau_0$ and of the map which applies the vacuum state $Y \mapsto \la\Omega,Y\Omega\ra$ to the second tensor factor (see Remark~\ref{rem:round}, part 1), which by Lemma~\ref{lem:fock} reduce to finite sums of products of matrices of size $2d$, or of traces of such products, weighted by numbers of noncrossing pairings, and through the vectors $p_j(S)(v \ot \Omega)$ of Lemma~\ref{lem:chebyshev}, part 3, which are finite sums of elementary tensors. For instance, for integers $\mathsf{a},\mathsf{b} \geq 0$ and $Z_1,Z_2 \in \M_{2d}$, expanding the powers of $S$ and using $\tau_0(Y_1 \ot Y_3) = \Tr(Y_1)\la\Omega,Y_3\Omega\ra$ for $Y_1 \in \M_{2d}$ and $Y_3 \in \B(\mathcal{F})$, together with Lemma~\ref{lem:fock}, we obtain
\[
 \tau_0(S^{\mathsf{a}}Z_1S^{\mathsf{b}}Z_2) = \sum_{\mathbf{c},\mathbf{c}'}\Tr(T_{c_1}\cdots T_{c_{\mathsf{a}}}Z_1T_{c'_1}\cdots T_{c'_{\mathsf{b}}}Z_2)\card\mathrm{NC}_2(\mathbf{c}\mathbf{c}') ,
\]
the sum running over $\mathbf{c} \in \mathcal{C}^{\mathsf{a}}$ and $\mathbf{c}' \in \mathcal{C}^{\mathsf{b}}$, where $\mathbf{c}\mathbf{c}'$ denotes the concatenated word. No trace, trace norm, relative entropy or channel on $\mathcal{F}$ is used.

\begin{lemma}
\label{lem:moments}
For any integers $\mathsf{a},\mathsf{b} \geq 0$ and any $Z_1,Z_2 \in \M_{2d}$, we have
\[
 \lim_{r \to \infty}\E\tau_r(G^{\mathsf{a}}Z_1G^{\mathsf{b}}Z_2) = \tau_0(S^{\mathsf{a}}Z_1S^{\mathsf{b}}Z_2) .
\]
\end{lemma}

\begin{proof}
Expanding the products, we obtain
\[
 G^{\mathsf{a}}Z_1G^{\mathsf{b}}Z_2 = \sum_{\mathbf{c},\mathbf{c}'}T_{c_1}\cdots T_{c_{\mathsf{a}}}Z_1T_{c'_1}\cdots T_{c'_{\mathsf{b}}}Z_2 \ot H_{c_1}\cdots H_{c_{\mathsf{a}}}H_{c'_1}\cdots H_{c'_{\mathsf{b}}} ,
\]
the sum running over $\mathbf{c} \in \mathcal{C}^{\mathsf{a}}$ and $\mathbf{c}' \in \mathcal{C}^{\mathsf{b}}$, and the same formula with $s$ instead of $H$ for $S$. Since $\tau_r(Y_1 \ot Y_2) = \Tr(Y_1)\mathrm{tr}_r(Y_2)$ and $\tau_0(Y_1 \ot Y_3) = \Tr(Y_1)\la\Omega,Y_3\Omega\ra$, the assertion follows from \eqref{eq:gue-moments} and Lemma~\ref{lem:fock}, the sums being finite. All the expectations are finite, since the entries of $G^{\mathsf{a}}$ are polynomials in Gaussian variables.
\end{proof}

Let $p_0 \ov{\mathrm{def}}{=} 1$, $p_1(x) \ov{\mathrm{def}}{=} x$ and $p_{j+1}(x) \ov{\mathrm{def}}{=} xp_j(x)-p_{j-1}(x)$ for $j \geq 1$ (Chebyshev polynomials of the second kind, adapted to $[-2,2]$), and let
\[
 \nu(\d x) \ov{\mathrm{def}}{=} \frac{1}{2\pi}\sqrt{4-x^2}\one_{[-2,2]}(x)\d x
\]
be the semicircle law of variance one. Its density is bounded by $\tfrac{1}{\pi}$. For a word $w = (w_1,\ldots,w_j)$ we put $T_w \ov{\mathrm{def}}{=} T_{w_1}\cdots T_{w_j}$, with $T_\emptyset \ov{\mathrm{def}}{=} I$.

\begin{lemma}
\label{lem:chebyshev}
\begin{enumerate}
\item For $\theta \in (0,\pi)$ and $j \geq 0$ we have $p_j(2\cos\theta) = \tfrac{\sin((j+1)\theta)}{\sin\theta}$, and $|p_j(x)| \leq j+1$ for $x \in [-2,2]$.
\item $\int_\R p_jp_l\d\nu = \delta_{jl}$ for $j,l \geq 0$.
\item For $v \in \Cbb^{2d}$ and $j \geq 0$ we have $p_j(S)(v \ot \Omega) = \sum_{|w| = j}T_wv \ot \epsilon_w$, the sum running over the words of length $j$.
\item For $Z \in \M_{2d}$ selfadjoint and $j,l \geq 0$ we have $\tau_0\big(p_j(S)Zp_l(S)Z\big) = \delta_{jl}\Tr\big(Z\Lambda^j(Z)\big)$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. The formula holds for $j = 0$ and $j = 1$ (since $\sin 2\theta = 2\sin\theta\cos\theta$), and the recursion follows from $\sin((j+2)\theta)+\sin(j\theta) = 2\cos\theta\sin((j+1)\theta)$. The bound $|\sin((j+1)\theta)| \leq (j+1)|\sin\theta|$ follows by induction from $\sin((j+1)\theta) = \sin(j\theta)\cos\theta+\cos(j\theta)\sin\theta$. By continuity, $|p_j| \leq j+1$ on $[-2,2]$.

2. With $x = 2\cos\theta$, $\theta \in [0,\pi]$, we have $\nu(\d x) = \tfrac{2}{\pi}\sin^2\theta\d\theta$, so that $\int p_jp_l\d\nu = \tfrac{2}{\pi}\int_0^\pi\sin((j+1)\theta)\sin((l+1)\theta)\d\theta = \delta_{jl}$.

3. The cases $j = 0,1$ follow from $\ell_c^*\Omega = 0$. Assume the formula for $j-1$ and $j$, with $j \geq 1$. Then
\[
 Sp_j(S)(v \ot \Omega) = \sum_{c}\sum_{|w| = j}T_cT_wv \ot (\ell_c+\ell_c^*)\epsilon_w = \sum_{|w'| = j+1}T_{w'}v \ot \epsilon_{w'}+\sum_{c}\sum_{|w''| = j-1}T_cT_cT_{w''}v \ot \epsilon_{w''} ,
\]
where in the second sum we wrote $w = cw''$, since $\ell_c^*\epsilon_w$ vanishes unless the first letter of $w$ is $c$. By $\sum_cT_c^2 = I$, the second sum is $p_{j-1}(S)(v \ot \Omega)$. Hence $p_{j+1}(S)(v \ot \Omega) = (Sp_j(S)-p_{j-1}(S))(v \ot \Omega) = \sum_{|w'| = j+1}T_{w'}v \ot \epsilon_{w'}$.

4. Since $p_j(S)$ is selfadjoint and $Z$ acts on the first factor, part 3 gives, for an orthonormal basis $(e)$ of $\Cbb^{2d}$,
\[
\begin{aligned}
 \tau_0\big(p_j(S)Zp_l(S)Z\big)
 &= \sum_e\big\la p_j(S)(e \ot \Omega),Zp_l(S)(Ze \ot \Omega)\big\ra \\
 &= \sum_e\sum_{|w| = l}\sum_{|w'| = j}\la T_{w'}e,ZT_wZe\ra\la\epsilon_{w'},\epsilon_w\ra .
\end{aligned}
\]
By orthonormality this vanishes unless $j = l$, in which case it equals $\sum_{|w| = j}\Tr(T_w^*ZT_wZ)$. Since $T_w^* = T_{w_j}\cdots T_{w_1}$, writing $w = uc$ gives $\sum_{|w| = j}T_w^*ZT_w = \sum_c T_c(\sum_{|u| = j-1}T_u^*ZT_u)T_c$ for $j \geq 1$. The sum for $j = 0$ equals $Z$, so induction gives $\sum_{|w| = j}T_w^*ZT_w = \Lambda^j(Z)$, which proves part 4. The selfadjointness of $Z$ has not been used: only that of $p_j(S)$, which follows from the selfadjointness of $S$ and the reality of the coefficients of $p_j$, enters the first equality. Thus part 4 holds for every $Z \in \M_{2d}$. We shall only use it for $Z = D_i$.
\end{proof}

\subsection{The joint law of two spectral variables}
\label{subsec:joint}

For $\lambda \in [-1,1]$ we define a probability measure $\rho_\lambda$ on $[-2,2]^2$ as follows. For $\lambda = 1$ (resp. $\lambda = -1$), $\rho_\lambda$ is the law of $(x,x)$ (resp. $(x,-x)$) when $x$ has law $\nu$. For $|\lambda| < 1$, $\rho_\lambda$ has the density
\begin{equation}
\label{eq:mehler}
 k_\lambda(x,y) \ov{\mathrm{def}}{=} \sum_{j=0}^\infty\lambda^jp_j(x)p_j(y)
\end{equation}
with respect to $\nu \ot \nu$; the series converges uniformly on $[-2,2]^2$ by Lemma~\ref{lem:chebyshev}, part 1.

\begin{lemma}
\label{lem:kernel}
\begin{enumerate}
\item For $|\lambda| < 1$ and $x = 2\cos\theta$, $y = 2\cos\phi$ with $\theta,\phi \in [0,\pi]$, we have
\[
 k_\lambda(x,y) = \frac{1-\lambda^2}{(1-2\lambda\cos(\theta-\phi)+\lambda^2)(1-2\lambda\cos(\theta+\phi)+\lambda^2)} > 0 ,
\]
and the denominator equals $(1-\lambda^2)^2+\lambda^2(x-y)^2-\lambda(1-\lambda)^2xy$.
\item For every $\lambda \in [-1,1]$, $\rho_\lambda$ is a probability measure with both marginals equal to $\nu$, and $\int p_j(x)p_l(y)\d\rho_\lambda(x,y) = \delta_{jl}\lambda^j$ for $j,l \geq 0$.
\item For every $\lambda \in [-1,1]$ and $0 < a \leq 1$,
\[
 \rho_\lambda\big([a,2a] \times [-2,0]\big) \leq 8(1-\lambda)
 \quad \text{and} \quad
 \rho_\lambda\big([-2a,-a] \times [0,2]\big) \leq 8(1-\lambda) .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
1. By Lemma~\ref{lem:chebyshev}, part 1, and $2\sin\alpha\sin\beta = \cos(\alpha-\beta)-\cos(\alpha+\beta)$, for $\theta,\phi \in (0,\pi)$ we have
\[
 k_\lambda(x,y) = \frac{1}{2\sin\theta\sin\phi}\sum_{j=0}^\infty\lambda^j\big(\cos((j+1)(\theta-\phi))-\cos((j+1)(\theta+\phi))\big) .
\]
For real $\gamma$, $\sum_{j \geq 0}\lambda^j\cos((j+1)\gamma) = \Re\tfrac{\e^{\i\gamma}}{1-\lambda\e^{\i\gamma}} = \tfrac{\cos\gamma-\lambda}{1-2\lambda\cos\gamma+\lambda^2}$. With $c_\mp \ov{\mathrm{def}}{=} \cos(\theta\mp\phi)$, we have
\[
 \frac{c_--\lambda}{1-2\lambda c_-+\lambda^2}-\frac{c_+-\lambda}{1-2\lambda c_++\lambda^2} = \frac{(c_--c_+)(1-\lambda^2)}{(1-2\lambda c_-+\lambda^2)(1-2\lambda c_++\lambda^2)} ,
\]
since, after reduction to the same denominator, the numerator equals
\[
 (c_--\lambda)(1-2\lambda c_++\lambda^2)-(c_+-\lambda)(1-2\lambda c_-+\lambda^2) = (c_--c_+)(1+\lambda^2)-2\lambda^2(c_--c_+) ,
\]
the terms $-2\lambda c_-c_+$, $-\lambda$ and $-\lambda^3$ cancelling,
and $c_--c_+ = 2\sin\theta\sin\phi$. This proves the formula for $\theta,\phi \in (0,\pi)$, and by continuity of both sides on $[-2,2]^2$ (the series converges uniformly) for all $x,y \in [-2,2]$. Each factor of the denominator is at least $(1-|\lambda|)^2 > 0$. Finally, $c_\mp = \cos\theta\cos\phi \pm \sin\theta\sin\phi$, $\cos\theta\cos\phi = \tfrac{xy}{4}$ and $\sin^2\theta\sin^2\phi = (1-\tfrac{x^2}{4})(1-\tfrac{y^2}{4})$ give
\begin{align*}
 (1+\lambda^2-2\lambda c_-)(1+\lambda^2-2\lambda c_+)
 &= \Big(1+\lambda^2-\frac{\lambda xy}{2}\Big)^2-4\lambda^2\Big(1-\frac{x^2}{4}\Big)\Big(1-\frac{y^2}{4}\Big) \\
 &= (1-\lambda^2)^2+\lambda^2(x^2+y^2)-\lambda(1+\lambda^2)xy \\
 &= (1-\lambda^2)^2+\lambda^2(x-y)^2-\lambda(1-\lambda)^2xy .
\end{align*}

2. For $\lambda = \pm1$ the marginals are $\nu$ since $\nu$ is symmetric, and $\int p_j(x)p_l(\pm x)\d\nu = (\pm1)^l\delta_{jl}$ since $p_l(-x) = (-1)^lp_l(x)$. For $|\lambda| < 1$, the density is positive by part 1, and the uniform convergence of \eqref{eq:mehler} allows termwise integration. Thus $\int k_\lambda(x,y)\d\nu(y) = \sum_j\lambda^jp_j(x)\int p_j\d\nu = p_0(x) = 1$ by Lemma~\ref{lem:chebyshev}, part 2, so that both marginals are $\nu$ and $\rho_\lambda$ is a probability measure. In the same way $\int p_j(x)p_l(y)k_\lambda(x,y)\d\nu(x)\d\nu(y) = \delta_{jl}\lambda^j$.

3. The second inequality follows from the first one, since $\rho_\lambda$ is invariant under $(x,y) \mapsto (-x,-y)$. This holds for $\lambda = \pm1$ because $\nu$ is symmetric, and for $|\lambda| < 1$ because $p_j(-x)p_j(-y) = p_j(x)p_j(y)$. If $\lambda = 1$, $\rho_1$ is carried by the diagonal, which does not meet $[a,2a] \times [-2,0]$. If $\lambda < \tfrac{1}{2}$, the left-hand side is at most $1 < 8(1-\lambda)$. Let $\tfrac{1}{2} \leq \lambda < 1$. On $[a,2a] \times [-2,0]$ we have $xy \leq 0$ and $x-y \geq x > 0$, so that, by part 1, $k_\lambda(x,y) \leq \tfrac{1-\lambda^2}{\lambda^2(x-y)^2} \leq \tfrac{8(1-\lambda)}{(x-y)^2}$, using $1-\lambda^2 \leq 2(1-\lambda)$ and $\lambda^{-2} \leq 4$. Since the density of $\nu$ is at most $\tfrac{1}{\pi} \leq 1$, we obtain
\[
 \rho_\lambda\big([a,2a] \times [-2,0]\big) \leq 8(1-\lambda)\int_a^{2a}\int_0^\infty\frac{\d t\d x}{(x+t)^2} = 8(1-\lambda)\log 2 \leq 8(1-\lambda) .
\]
\end{proof}

For a realization of the random selfadjoint matrix $G$, with spectral decomposition $G = \sum_\gamma\gamma E_\gamma$, and for $1 \leq i \leq k$, consider the finite positive measure on $\R^2$
\[
 \nu_{G,i} \ov{\mathrm{def}}{=} \sum_{\gamma,\gamma'}\tau_r\big(E_\gamma D_iE_{\gamma'}D_i\big)\delta_{(\gamma,\gamma')} .
\]
Its weights are nonnegative, since $\tau_r(E_\gamma D_iE_{\gamma'}D_i) = \tau_r(E_\gamma D_iE_{\gamma'}D_iE_\gamma) = \norm{E_{\gamma'}D_iE_\gamma}_{2,\tau_r}^2$, where $\norm{X}_{2,\tau_r} \ov{\mathrm{def}}{=} \tau_r(X^*X)^{\frac{1}{2}}$. Its total mass is $\tau_r(D_i^2) = \Tr D_i^2 = 2$, and for Borel sets $B_1,B_2 \subset \R$ we have $\nu_{G,i}(B_1 \times B_2) = \tau_r\big(E_G(B_1)D_iE_G(B_2)D_i\big)$, where $E_G(B_1)$ denotes the spectral projection of $G$ associated with the Borel set $B_1$. For bounded continuous $\varphi_1,\varphi_2$ on $\R$ we have $\int\varphi_1(x)\varphi_2(y)\d\nu_{G,i} = \tau_r(\varphi_1(G)D_i\varphi_2(G)D_i)$, which is a continuous function of $G$. Indeed, on a bounded spectral interval each $\varphi_j$ can be uniformly approximated by polynomials, whose evaluations on matrices are continuous. On each set $\{\norm{G} \leq R\}$ the measures $\nu_{G,i}$ are carried by $[-R,R]^2$, where every continuous function is a uniform limit of finite sums of products $\varphi_1(x)\varphi_2(y)$ by the Stone--Weierstrass theorem. Consequently $G \mapsto \int\varphi\d\nu_{G,i}$ is a Borel function for every bounded continuous $\varphi$ on $\R^2$, hence, by monotone limits and a monotone class argument, $G \mapsto \nu_{G,i}(\mathcal{S})$ is a Borel function for every Borel set $\mathcal{S} \subset \R^2$. We define the positive Borel measure $\mu_{r,i}$ of mass $2$ on $\R^2$ by $\mu_{r,i}(\mathcal{S}) \ov{\mathrm{def}}{=} \E\nu_{G,i}(\mathcal{S})$; countable additivity follows from monotone convergence. Since $\int|x|^{\mathsf{a}}|y|^{\mathsf{b}}\d\nu_{G,i} \leq 2\norm{G}^{\mathsf{a}+\mathsf{b}}$ and $\norm{G}$ has moments of all orders, Fubini's theorem gives
\begin{equation}
\label{eq:mu-moments}
 \int_{\R^2}x^{\mathsf{a}}y^{\mathsf{b}}\d\mu_{r,i}(x,y) = \E\tau_r(G^{\mathsf{a}}D_iG^{\mathsf{b}}D_i) \quad (\mathsf{a},\mathsf{b} \in \{0,1,\ldots\}) .
\end{equation}
Finally we put
\[
 \mu_i \ov{\mathrm{def}}{=} \sum_\lambda w_{i,\lambda}\rho_\lambda ,
\]
with the weights of Lemma~\ref{lem:Lambda}. It is a positive measure of mass $2$ carried by $[-2,2]^2$.

\begin{lemma}
\label{lem:joint-limit}
Let $1 \leq i \leq k$.
\begin{enumerate}
\item Both marginals of $\mu_i$ are equal to $2\nu$, and for $0 < a \leq 1$
\[
 \mu_i\big([a,2a] \times (-\infty,0]\big) \leq 8e_i ,
 \qquad
 \mu_i\big([-2a,-a] \times [0,\infty)\big) \leq 8e_i .
\]
\item As $r \to \infty$ the measures $\mu_{r,i}$ converge weakly to $\mu_i$, that is $\int\varphi\d\mu_{r,i} \to \int\varphi\d\mu_i$ for every bounded continuous function $\varphi$ on $\R^2$. In particular, for every closed set $F \subset \R^2$ we have $\limsup_{r \to \infty}\mu_{r,i}(F) \leq \mu_i(F)$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. The marginals follow from Lemma~\ref{lem:kernel}, part 2, and $\sum_\lambda w_{i,\lambda} = 2$. The two bounds follow from Lemma~\ref{lem:kernel}, part 3, since $\rho_\lambda$ is carried by $[-2,2]^2$, and from $\sum_\lambda(1-\lambda)w_{i,\lambda} = e_i$ in \eqref{eq:weights}.

2. \emph{Convergence of moments.} By \eqref{eq:mu-moments}, Lemma~\ref{lem:moments} and Lemma~\ref{lem:chebyshev}, part 4, then \eqref{eq:weights} and Lemma~\ref{lem:kernel}, part 2, we obtain for $j,l \geq 0$
\begin{align*}
 \lim_{r \to \infty}\int p_j(x)p_l(y)\d\mu_{r,i} &= \tau_0\big(p_j(S)D_ip_l(S)D_i\big) = \delta_{jl}\Tr\big(D_i\Lambda^j(D_i)\big) \\
 &= \delta_{jl}\sum_\lambda\lambda^jw_{i,\lambda} = \int p_j(x)p_l(y)\d\mu_i .
\end{align*}
Since $p_j$ has degree $j$ and leading coefficient $1$, the products $p_j(x)p_l(y)$ span the space of polynomials in $(x,y)$. Hence $\int\varphi\d\mu_{r,i} \to \int\varphi\d\mu_i$ for every polynomial $\varphi$. In particular $\sup_r\int\varphi\d\mu_{r,i} < \infty$ for every polynomial $\varphi \geq 0$.

\emph{Weak convergence.} Let $\varphi$ be a bounded continuous function on $\R^2$ with $|\varphi| \leq M$ and let $\epsi > 0$. Put $\mathcal{K} \ov{\mathrm{def}}{=} [-3,3]^2$. For any integer $j \geq 1$, Markov's inequality, applied to the nonnegative function $x^{2j}+y^{2j}$, gives
\[
 \mu_{r,i}(\R^2 \setminus \mathcal{K}) \leq 3^{-2j}\int(x^{2j}+y^{2j})\d\mu_{r,i} \xra[r \to \infty]{} 3^{-2j}\int(x^{2j}+y^{2j})\d\mu_i \leq 4\Big(\frac{4}{9}\Big)^j ,
\]
since $\mu_i$ has marginals $2\nu$ carried by $[-2,2]$. Taking the upper limit in $r$ for fixed $j$, then letting $j \to \infty$, gives $\mu_{r,i}(\R^2 \setminus \mathcal{K}) \to 0$. By the Stone--Weierstrass theorem choose a polynomial $q$ with $|\varphi-q| \leq \epsi$ on $\mathcal{K}$. Since $\mu_i$ is carried by $\mathcal{K}$, we have
\begin{align*}
 \Big|\int\varphi\d\mu_{r,i}-\int\varphi\d\mu_i\Big|
 &\leq \int_{\mathcal{K}}|\varphi-q|\d\mu_{r,i}+M\mu_{r,i}(\R^2 \setminus \mathcal{K})+\int_{\R^2 \setminus \mathcal{K}}|q|\d\mu_{r,i}\\
 &\quad+\Big|\int q\d\mu_{r,i}-\int q\d\mu_i\Big|+\int_{\mathcal{K}}|q-\varphi|\d\mu_i .
\end{align*}
The first and last terms are at most $2\epsi$ each. By the Cauchy--Schwarz inequality, the third term is at most $(\int |q|^2\d\mu_{r,i})^{\frac{1}{2}}\mu_{r,i}(\R^2 \setminus \mathcal{K})^{\frac{1}{2}}$, which tends to zero since $\int |q|^2\d\mu_{r,i}$ is bounded. The second and fourth terms tend to zero. Thus $\limsup_r|\int\varphi\d\mu_{r,i}-\int\varphi\d\mu_i| \leq 4\epsi$, and $\int\varphi\d\mu_{r,i} \to \int\varphi\d\mu_i$.

\emph{Closed sets.} The assertion is immediate for $F = \emptyset$. For a nonempty closed set $F$ and $n \geq 1$, the function $\varphi_n(z) \ov{\mathrm{def}}{=} \max(0,1-n\mathrm{dist}(z,F))$ is bounded continuous, $\varphi_n \geq \one_F$ and $\varphi_n \downarrow \one_F$ pointwise. Hence $\limsup_r\mu_{r,i}(F) \leq \lim_r\int\varphi_n\d\mu_{r,i} = \int\varphi_n\d\mu_i$ for every $n$, and $\int\varphi_n\d\mu_i \to \mu_i(F)$ by dominated convergence.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:round}}
\label{subsec:proof-round}

\emph{Step 1: the unitary associated with a realization.} In the decomposition $\Cbb^{2d} \ot \Cbb^r = (\Cbb^d \ot \Cbb^r) \oplus (\Cbb^d \ot \Cbb^r)$ we have
\[
 G = \begin{bmatrix} 0 & Y^* \\ Y & 0 \end{bmatrix} ,
 \qquad Y \ov{\mathrm{def}}{=} \sum_{c \in \mathcal{C}}F_c \ot H_c ,
\]
since $(F_c \ot H_c)^* = F_c^* \ot H_c$. Let $Y = V|Y|$ be the polar decomposition, where $V$ is a partial isometry with initial space $(\ker Y)^\perp$ and final space $\Ran Y$. Since $Y$ is a square matrix, $\dim\ker Y = \dim(\Ran Y)^\perp$, and the restriction of $V$ to $(\ker Y)^\perp$ extends to a unitary $U_G$ of $\Cbb^d \ot \Cbb^r$ which maps $\ker Y$ onto $(\Ran Y)^\perp$. Any such extension will do. Put
\[
 J \ov{\mathrm{def}}{=} \begin{bmatrix} 0 & U_G^* \\ U_G & 0 \end{bmatrix} ,
 \qquad
 \Pi_\pm \ov{\mathrm{def}}{=} \frac{1}{2}(I \pm J) .
\]
Then $J$ is a selfadjoint unitary and $\Pi_\pm$ are complementary orthogonal projections. We claim that $J$ commutes with $G$, that $G = J|G|$, and that
\begin{equation}
\label{eq:Pi-bounds}
 \Pi_+ \leq E_G([0,\infty)) ,
 \qquad
 \Pi_- \leq E_G((-\infty,0]) .
\end{equation}
Indeed, $|G| = \diag(|Y|,|Y^*|)$ and $|Y^*| = V|Y|V^*$, since $(V|Y|V^*)^2 = V|Y|^2V^* = YY^*$ and $V|Y|V^* \geq 0$. Since $U_G = V$ on $\Ran|Y| = (\ker Y)^\perp$, we have $U_G|Y| = Y$ and $U_G^*Y = |Y|$, hence $U_G^*|Y^*| = U_G^*V|Y|V^* = |Y|V^* = Y^*$, which shows $J|G| = G$. Moreover $V^*U_G$ is the orthogonal projection onto $(\ker Y)^\perp$, so that $|Y^*|U_G = V|Y|V^*U_G = V|Y| = U_G|Y|$, which shows that $J$ commutes with $|G|$, hence with $G = J|G|$ and with all spectral projections of $G$. On the range of $E_G((0,\infty))$, which is invariant under $J$, we have $J|G| = G = |G|$ and $|G|$ is invertible, so that $J = I$ there; similarly $J = -I$ on the range of $E_G((-\infty,0))$. Since $J$ also leaves $\ker G$ invariant, $\Pi_+ = E_G((0,\infty))+\Pi_+E_G(\{0\})$ and $\Pi_- = E_G((-\infty,0))+\Pi_-E_G(\{0\})$, which proves \eqref{eq:Pi-bounds}.

\emph{Step 2: the trace norm as an off-diagonal block.} Fix $i$ and write $P \ov{\mathrm{def}}{=} P_i \ot I_r$, $Q \ov{\mathrm{def}}{=} Q_i \ot I_r$ and $D \ov{\mathrm{def}}{=} D_i \ot I_r$. We use the norm $\norm{X}_{1,\tau_r} \ov{\mathrm{def}}{=} \tau_r(|X|)$ on $\M_{2d} \ot \M_r$ and on $\M_d \ot \M_r$ (with $\Tr$ on $\M_d$). A block computation gives
\[
 [J,D^2] = \begin{bmatrix} 0 & U_G^*Q^2-P^2U_G^* \\ U_G P^2-Q^2U_G & 0 \end{bmatrix} .
\]
For $W = \left[\begin{smallmatrix}0&A\\ B&0\end{smallmatrix}\right]$ we have $W^*W = \diag(B^*B,A^*A)$ and $|W| = \diag(|B|,|A|)$. Thus the trace norm of an off-diagonal block operator is the sum of the trace norms of its two blocks. Here $U_G^*Q^2-P^2U_G^* = -(U_GP^2-Q^2U_G)^*$, since $P$ and $Q$ are selfadjoint, so that $\norm{U_G^*Q^2-P^2U_G^*}_{1,\tau_r} = \norm{U_GP^2-Q^2U_G}_{1,\tau_r}$ by the invariance of $\norm{\cdot}_{1,\tau_r}$ under adjoints: for every $X$, the positive operators $X^*X$ and $XX^*$ have the same nonzero eigenvalues with the same multiplicities, hence so do $|X|$ and $|X^*|$, and $\tau_r(|X^*|) = \tau_r(|X|)$, since $\tau_r$ is a multiple of the trace. Moreover $U_GP^2-Q^2U_G = (U_GP^2U_G^*-Q^2)U_G$, and $|XU_G| = U_G^*|X|U_G$ for every $X$, so that $\norm{U_GP^2-Q^2U_G}_{1,\tau_r} = \norm{U_GP^2U_G^*-Q^2}_{1,\tau_r}$ by unitary invariance. Hence
\[
 \norm{[J,D^2]}_{1,\tau_r} = \norm{U_G^*Q^2-P^2U_G^*}_{1,\tau_r}+\norm{U_GP^2-Q^2U_G}_{1,\tau_r} = 2\norm{U_GP^2U_G^*-Q^2}_{1,\tau_r} .
\]
On the other hand, writing $J = \Pi_+-\Pi_-$ and $I = \Pi_++\Pi_-$, we have $[J,X] = 2(\Pi_+X\Pi_--\Pi_-X\Pi_+)$ for any $X$. For selfadjoint $X$, the two operators $R_1 \ov{\mathrm{def}}{=} \Pi_+X\Pi_-$ and $R_2 \ov{\mathrm{def}}{=} \Pi_-X\Pi_+ = R_1^*$ satisfy $R_1^*R_2 = 0$ and $R_1R_2^* = 0$, hence also $R_2^*R_1 = (R_1^*R_2)^* = 0$, so that $|R_1-R_2|^2 = R_1^*R_1+R_2^*R_2$. The two positive operators $R_1^*R_1 = \Pi_-X\Pi_+X\Pi_-$ and $R_2^*R_2 = \Pi_+X\Pi_-X\Pi_+$ are supported by the orthogonal projections $\Pi_-$ and $\Pi_+$, so that $|R_1-R_2| = |R_1|+|R_2|$ and $\norm{R_1-R_2}_{1,\tau_r} = \norm{R_1}_{1,\tau_r}+\norm{R_2}_{1,\tau_r} = 2\norm{R_1}_{1,\tau_r}$, using $\norm{R_1^*}_{1,\tau_r} = \norm{R_1}_{1,\tau_r}$. Applying this to $X = D^2$, we obtain
\begin{equation}
\label{eq:offdiag}
 \norm{U_GP^2U_G^*-Q^2}_{1,\tau_r} = \frac{1}{2}\norm{[J,D^2]}_{1,\tau_r} = 2\norm{\Pi_+D^2\Pi_-}_{1,\tau_r} .
\end{equation}

\emph{Step 3: insertion of spectral bands.} Let $J_0 \geq 0$ be an integer. For $0 \leq j \leq J_0$ put $E_j \ov{\mathrm{def}}{=} E_G((2^{-j},2^{1-j}])$ and $E'_j \ov{\mathrm{def}}{=} E_G([-2^{1-j},-2^{-j}))$, and let $E_\infty \ov{\mathrm{def}}{=} I-\sum_{j=0}^{J_0}(E_j+E'_j)$, which is the spectral projection of $G$ for the set $\mathcal{S}_\infty \ov{\mathrm{def}}{=} [-2^{-J_0},2^{-J_0}] \cup (\R \setminus [-2,2])$. Put also $E_{\leq0} \ov{\mathrm{def}}{=} E_G((-\infty,0])$ and $E_{\geq0} \ov{\mathrm{def}}{=} E_G([0,\infty))$. Inserting $I = \sum_j(E_j+E'_j)+E_\infty$ between the two factors $D$, using the triangle inequality and H\"older's inequality $\norm{X_1X_2}_{1,\tau_r} \leq \norm{X_1}_{2,\tau_r}\norm{X_2}_{2,\tau_r}$, and $E_j = E_j^2$, we obtain
\begin{align*}
 \norm{\Pi_+D^2\Pi_-}_{1,\tau_r}
 &\leq \sum_{j=0}^{J_0}\Big(\norm{\Pi_+DE_j}_{2,\tau_r}\norm{E_jD\Pi_-}_{2,\tau_r}+\norm{\Pi_+DE'_j}_{2,\tau_r}\norm{E'_jD\Pi_-}_{2,\tau_r}\Big)\\
 &\quad+\norm{\Pi_+DE_\infty}_{2,\tau_r}\norm{E_\infty D\Pi_-}_{2,\tau_r} .
\end{align*}
Now $\norm{\Pi_+DE_j}_{2,\tau_r}^2 = \tau_r(E_jD\Pi_+DE_j) \leq \tau_r(E_jD^2)$ by $\Pi_+ \leq I$, and
\[
 \norm{E_jD\Pi_-}_{2,\tau_r}^2 = \tau_r(E_jD\Pi_-DE_j) \leq \tau_r(E_jDE_{\leq0}DE_j) = \tau_r(E_jDE_{\leq0}D)
\]
by \eqref{eq:Pi-bounds}. In the same way $\norm{\Pi_+DE'_j}_{2,\tau_r}^2 \leq \tau_r(E'_jDE_{\geq0}D)$ and $\norm{E'_jD\Pi_-}_{2,\tau_r}^2 \leq \tau_r(E'_jD^2)$, and both factors of the last term are at most $\tau_r(E_\infty D^2)^{\frac{1}{2}}$. With \eqref{eq:offdiag} we conclude that
\begin{equation}
\label{eq:Zi}
 \norm{U_GP^2U_G^*-Q^2}_{1,\tau_r} \leq Z_i(G) ,
\end{equation}
where
\[
 Z_i(G) \ov{\mathrm{def}}{=} 2\sum_{j=0}^{J_0}\Big(\big(\tau_r(E_jD^2)\tau_r(E_jDE_{\leq0}D)\big)^{\frac{1}{2}}+\big(\tau_r(E'_jD^2)\tau_r(E'_jDE_{\geq0}D)\big)^{\frac{1}{2}}\Big)+2\tau_r(E_\infty D^2) .
\]
The function $Z_i$ is expressed through spectral projections of $G$ only, and does not depend on the choice of the extension $U_G$. In terms of the measure $\nu_{G,i}$ it reads
\[
\begin{aligned}
 Z_i(G)
 &= 2\sum_{j=0}^{J_0}\big(\nu_{G,i}(I_j \times \R)\nu_{G,i}(I_j \times (-\infty,0])\big)^{\frac{1}{2}} \\
 &\quad +2\sum_{j=0}^{J_0}\big(\nu_{G,i}(I'_j \times \R)\nu_{G,i}(I'_j \times [0,\infty))\big)^{\frac{1}{2}}+2\nu_{G,i}(\mathcal{S}_\infty \times \R) ,
\end{aligned}
\]
with $I_j \ov{\mathrm{def}}{=} (2^{-j},2^{1-j}]$ and $I'_j \ov{\mathrm{def}}{=} [-2^{1-j},-2^{-j})$, so that it is a Borel function of $G$. Since $\nu_{G,i}(I_j \times (-\infty,0]) \leq \nu_{G,i}(I_j \times \R)$ and similarly for $I'_j$, we have $0 \leq Z_i(G) \leq 2\nu_{G,i}(\R^2) = 4$.

\emph{Step 4: expectations.} By the Cauchy--Schwarz inequality for the expectation, $\E\big[(\alpha_1\alpha_2)^{\frac{1}{2}}\big] \leq (\E\alpha_1)^{\frac{1}{2}}(\E\alpha_2)^{\frac{1}{2}}$ for nonnegative random variables, hence
\[
\begin{aligned}
 \E Z_i(G)
 &\leq 2\sum_{j=0}^{J_0}\big(\mu_{r,i}(I_j \times \R)\mu_{r,i}(I_j \times (-\infty,0])\big)^{\frac{1}{2}} \\
 &\quad +2\sum_{j=0}^{J_0}\big(\mu_{r,i}(I'_j \times \R)\mu_{r,i}(I'_j \times [0,\infty))\big)^{\frac{1}{2}}+2\mu_{r,i}(\mathcal{S}_\infty \times \R) .
\end{aligned}
\]
Each of these sets is contained in a closed set: $I_j \times \R \subset \overline{I_j} \times \R$, $I_j \times (-\infty,0] \subset \overline{I_j} \times (-\infty,0]$, and so on, and $\mathcal{S}_\infty \times \R \subset ([-2^{-J_0},2^{-J_0}] \cup (\R \setminus (-2,2))) \times \R$. By Lemma~\ref{lem:joint-limit}, part 2, the upper limit as $r \to \infty$ of the measure $\mu_{r,i}$ of each closed set is at most its measure $\mu_i$. By part 1 of the same lemma, $\mu_i(\overline{I_j} \times \R) = 2\nu([2^{-j},2^{1-j}]) \leq \tfrac{2^{1-j}}{\pi}$, $\mu_i(\overline{I_j} \times (-\infty,0]) \leq 8e_i$, the same bounds hold for $I'_j$, and $\mu_i(([-2^{-J_0},2^{-J_0}] \cup (\R \setminus (-2,2))) \times \R) = 2\nu([-2^{-J_0},2^{-J_0}]) \leq \tfrac{2^{2-J_0}}{\pi}$, since $\nu$ has no atoms at $-2$ and $2$. This last estimate uses only the marginal of the limiting measure. Eigenvalues at zero, at the band endpoints or outside $[-2,2]$ are allowed for every finite $r$. Since $J_0$ is fixed, the upper limit of the finite sum is bounded by the sum of the corresponding bounds. Therefore
\begin{equation}
\label{eq:limsup-Z}
 \limsup_{r \to \infty}\E Z_i(G) \leq 4\sum_{j=0}^{J_0}\Big(\frac{2^{1-j}}{\pi}8e_i\Big)^{\frac{1}{2}}+\frac{2^{3-J_0}}{\pi} \leq \frac{16}{\sqrt\pi}\frac{\sqrt{e_i}}{1-2^{-\frac{1}{2}}}+\frac{2^{3-J_0}}{\pi} = C_{\mathrm{r}}\sqrt{e_i}+\frac{2^{3-J_0}}{\pi} .
\end{equation}

\emph{Step 5: one unitary for all labels.} Let $\xi > 0$. Choose $J_0$ with $\tfrac{2^{3-J_0}}{\pi} \leq \tfrac{\xi}{4}$, and then, by \eqref{eq:limsup-Z} applied to the finitely many labels, an integer $r$ such that $\E Z_i(G) \leq C_{\mathrm{r}}\sqrt{e_i}+\tfrac{\xi}{2}$ for every $1 \leq i \leq k$. Let $G^{(1)},\ldots,G^{(n)}$ be independent copies of $G$, where $n > \tfrac{64k}{\xi^2}$. Since $0 \leq Z_i \leq 4$, the variance of $Z_i(G)$ is at most $16$, and Chebyshev's inequality gives
\[
 \P\Big(\frac{1}{n}\sum_{t=1}^nZ_i(G^{(t)}) > \E Z_i(G)+\frac{\xi}{2}\Big) \leq \frac{16}{n(\xi/2)^2} = \frac{64}{n\xi^2} < \frac{1}{k}
\]
for each $i$. The union of the $k$ exceptional events has probability strictly less than one. This argument uses independence across the copies, and requires no independence across labels. Hence there is a realization $(G^{(1)},\ldots,G^{(n)})$ such that $\tfrac{1}{n}\sum_tZ_i(G^{(t)}) \leq C_{\mathrm{r}}\sqrt{e_i}+\xi$ for all $1 \leq i \leq k$. Fix it, and let $U_t \ov{\mathrm{def}}{=} U_{G^{(t)}}$ be unitaries as in Step 1. Put $r_0 \ov{\mathrm{def}}{=} rn$, identify $\Cbb^{r_0}$ with $\Cbb^r \ot \Cbb^n$, and let $U$ be the block diagonal unitary of $\Cbb^d \ot \Cbb^r \ot \Cbb^n$ which acts as $U_t$ on $\Cbb^d \ot \Cbb^r \ot \epsilon_t$, where $(\epsilon_t)$ is the canonical basis of $\Cbb^n$. Since $\tfrac{I_{r_0}}{r_0} = \tfrac{I_r}{r} \ot \tfrac{I_n}{n}$, the operator $U(P_i^2 \ot \tfrac{I_{r_0}}{r_0})U^*-Q_i^2 \ot \tfrac{I_{r_0}}{r_0}$ is block diagonal with blocks $\tfrac{1}{n}(U_t(P_i^2 \ot \tfrac{I_r}{r})U_t^*-Q_i^2 \ot \tfrac{I_r}{r})$. The trace norm of a block diagonal operator is the sum of the trace norms of the blocks, since its modulus is the block diagonal operator whose blocks are the moduli of the blocks. Moreover, for every $X \in \M_d \ot \M_r = \B(\Cbb^d \ot \Cbb^r)$ we have
\[
 \Bnorm{\frac{1}{r}X}_1 = \frac{1}{r}\Tr|X| = (\Tr \ot \mathrm{tr}_r)(|X|) = \norm{X}_{1,\tau_r} ,
\]
since $\Tr \ot \mathrm{tr}_r = \tfrac{1}{r}\Tr$ on $\M_d \ot \M_r$. We apply this to the operators
\[
 X^{(t)} \ov{\mathrm{def}}{=} U_t(P_i^2 \ot I_r)U_t^*-Q_i^2 \ot I_r \quad (1 \leq t \leq n) ,
\]
which are in general not elementary tensors, since $U_t$ is in general not of the form $u \ot I_r$ with $u$ a unitary of $\Cbb^d$, and for which the $t$th block above equals $\tfrac{1}{n}\cdot\tfrac{1}{r}X^{(t)}$. By \eqref{eq:Zi}, applied to the realization $G^{(t)}$ and to the unitary $U_t = U_{G^{(t)}}$, we have $\norm{X^{(t)}}_{1,\tau_r} \leq Z_i(G^{(t)})$ for each $t$. Hence
\begin{align*}
 \Bnorm{U\Big(P_i^2 \ot \frac{I_{r_0}}{r_0}\Big)U^*-Q_i^2 \ot \frac{I_{r_0}}{r_0}}_1
 &= \frac{1}{n}\sum_{t=1}^n\norm{U_t(P_i^2 \ot I_r)U_t^*-Q_i^2 \ot I_r}_{1,\tau_r} \\
 &\ov{\eqref{eq:Zi}}{\leq} \frac{1}{n}\sum_{t=1}^nZ_i(G^{(t)}) \leq C_{\mathrm{r}}\sqrt{e_i}+\xi .
\end{align*}
Thus the return to finite dimension is complete: the Fock space enters only through the limits of Lemma~\ref{lem:moments} and Lemma~\ref{lem:joint-limit}, which concern the finite-dimensional random matrices $G \in \M_{2d} \ot \M_r$ and the measures $\mu_{r,i}$ on $\R^2$, whereas the realization $(G^{(1)},\ldots,G^{(n)})$, the unitaries $U_t$ of $\Cbb^d \ot \Cbb^r$ and the unitary $U$ of $\Cbb^d \ot \Cbb^{r_0}$, $r_0 = rn$, are finite-dimensional. In particular the catalyst $\tfrac{I_{r_0}}{r_0}$ of Theorem~\ref{thm:round} is a density of finite size, as required by Definition~\ref{defi:du}. Finally $\tfrac{16}{\sqrt\pi(1-2^{-\frac{1}{2}})} = 30.82\ldots < 31$. This completes the proof of Theorem~\ref{thm:round}. \qed

\begin{remark}
\label{rem:round}
\normalfont
1. With $\omega(Y) \ov{\mathrm{def}}{=} \la\Omega,Y\Omega\ra$, the covariance of $S$ over $\M_{2d}$ is $(\mathrm{Id} \ot \omega)(SZS) = \sum_{c,c'}T_cZT_{c'}\omega(s_cs_{c'}) = \Lambda(Z)$. More generally, expanding words with matrix coefficients and using Lemma~\ref{lem:fock} gives the operator-valued semicircular moment formula, since each inner pair enclosing a coefficient $Z$ gives $\sum_c T_cZT_c$. The associated probability measure for label $i$ is $\tfrac{1}{2}\mu_i$. Indeed, for polynomials $f,g$ we have $\int f(x)g(y)\d(\tfrac{1}{2}\mu_i)(x,y) = \tfrac{1}{2}\tau_0(f(S)D_i g(S)D_i)$ by the moment computation in the proof of Lemma~\ref{lem:joint-limit}. Here \eqref{eq:gue-moments} expresses the asymptotic freeness of the independent GUE matrices among themselves. The fixed matrix coefficients act on the other tensor factor. For related operator-valued semicircular limits of Gaussian band matrices, see Shlyakhtenko \cite[Theorem~4.1, p.~1021]{Shl96}.

2. The key point of the proof is that, away from zero, the sign of $G$ is paid for only where the two spectral variables have opposite signs. To see the loss in a cruder estimate, let $\theta > 0$ and approximate the sign function by $f_\theta(x) \ov{\mathrm{def}}{=} \max(-1,\min(1,x/\theta))$. Write $D = D_i \ot I_r$ and $E = E_G([-\theta,\theta])$. By Step~1, $J-f_\theta(G)$ is supported on $E$ and has norm at most one, even on $\ker G$. Hence
\begin{align*}
 \norm{[J,D]}_{2,\tau_r}
 &\leq \norm{[f_\theta(G),D]}_{2,\tau_r}+2\tau_r(ED^2)^{\frac{1}{2}} \\
 &\leq \theta^{-1}\norm{[G,D]}_{2,\tau_r}+2\tau_r(ED^2)^{\frac{1}{2}} .
\end{align*}
Indeed, the square of the first commutator norm on the right is $\int |f_\theta(x)-f_\theta(y)|^2\d\nu_{G,i}$, and $f_\theta$ is $\theta^{-1}$-Lipschitz. Since $\E\mathrm{tr}_r(H_cH_{c'}) = \delta_{cc'}$, we have
\[
 \E\norm{[G,D]}_{2,\tau_r}^2
 = \sum_c\norm{[T_c,D_i]}_2^2
 = 2\sum_c\norm{Q_iF_c-F_cP_i}_2^2 = 2e_i .
\]
Moreover, $\limsup_{r \to \infty}\E\tau_r(ED^2) \leq 2\nu([-\theta,\theta]) \leq 4\theta/\pi$ by Lemma~\ref{lem:joint-limit}. By \eqref{eq:offdiag}, the trace norm error is at most $\norm{D}_{2,\tau_r}\norm{[J,D]}_{2,\tau_r} = \sqrt{2}\norm{[J,D]}_{2,\tau_r}$, since $[J,D^2] = [J,D]D+D[J,D]$. Thus the upper limit of the expectation of the resulting measurable bound is at most $2\theta^{-1}\sqrt{e_i}+4\sqrt{2\theta/\pi}$ by Cauchy--Schwarz. This gives only order $e_i^{\frac{1}{6}}$ upon taking $\theta = e_i^{\frac{1}{3}}$ for $e_i > 0$. For $e_i = 0$ one can let $\theta \to 0^+$.

3. The constant $8$ of Lemma~\ref{lem:kernel}, part 3, and hence the constant $C_{\mathrm{r}}$, are not optimal. The proof of that part gives in fact, for every $\lambda \in [-1,1]$ and $0 < a \leq 1$,
\[
 \rho_\lambda\big([a,2a] \times [-2,0]\big) \leq \frac{2}{\pi}(1-\lambda)
 \quad \text{and} \quad
 \rho_\lambda\big([-2a,-a] \times [0,2]\big) \leq \frac{2}{\pi}(1-\lambda) .
\]
Indeed, for $\lambda = 1$ the left-hand sides vanish. For $\lambda < \tfrac{1}{2}$, the first left-hand side is at most $\nu([a,2a]) \leq \tfrac{a}{\pi} \leq \tfrac{1}{\pi} < \tfrac{2}{\pi}(1-\lambda)$, since the first marginal of $\rho_\lambda$ is $\nu$, whose density is at most $\tfrac{1}{\pi}$, and since $1-\lambda > \tfrac{1}{2}$. For $\tfrac{1}{2} \leq \lambda < 1$, keeping the bound $\tfrac{1}{\pi}$ for both densities of $\nu \ot \nu$ in the last step of that proof gives
\[
 \rho_\lambda\big([a,2a] \times [-2,0]\big) \leq \frac{8(1-\lambda)}{\pi^2}\int_a^{2a}\int_0^\infty\frac{\d t\d x}{(x+t)^2} = \frac{8\log 2}{\pi^2}(1-\lambda) \leq \frac{2}{\pi}(1-\lambda) ,
\]
since $\tfrac{8\log 2}{\pi^2} = 0.561\ldots < \tfrac{2}{\pi} = 0.636\ldots$. The second inequality follows from the first one by the symmetry $(x,y) \mapsto (-x,-y)$, as in that proof. Consequently, by $\sum_\lambda(1-\lambda)w_{i,\lambda} = e_i$, Lemma~\ref{lem:joint-limit}, part 1, holds with $\tfrac{2}{\pi}e_i$ in place of $8e_i$, and the computation of Step~4 of the proof of Theorem~\ref{thm:round} gives
\begin{align*}
 \limsup_{r \to \infty}\E Z_i(G)
 &\leq 4\sum_{j=0}^{J_0}\Big(\frac{2^{1-j}}{\pi}\cdot\frac{2}{\pi}e_i\Big)^{\frac{1}{2}}+\frac{2^{3-J_0}}{\pi}
 = \frac{8}{\pi}\sqrt{e_i}\sum_{j=0}^{J_0}2^{-\frac{j}{2}}+\frac{2^{3-J_0}}{\pi} \\
 &\leq \frac{8}{\pi(1-2^{-\frac{1}{2}})}\sqrt{e_i}+\frac{2^{3-J_0}}{\pi} .
\end{align*}
Step~5 is unchanged. Thus Theorem~\ref{thm:round} holds with $C_{\mathrm{r}}$ replaced by
\[
 C'_{\mathrm{r}} \ov{\mathrm{def}}{=} \frac{8}{\pi(1-2^{-\frac{1}{2}})} = \frac{C_{\mathrm{r}}}{2\sqrt{\pi}} = 8.694\ldots < 9 .
\]
Since $C_1 = C_{\mathrm{r}}C_4^{\frac{1}{2}}$ (Step~1 of the proof of Theorem~\ref{thm:master}, the constant $C_4$ being unchanged) and $C_\sharp = 4\pi\sqrt{2}C_1$ in \eqref{eq:constants-upper}, and since $\tfrac{2C_\sharp}{2\sqrt{\pi}} \approx 1.01 \cdot 10^4$ still exceeds $2(1+4\pi V_0) \approx 195.3$ (with the values of Remark~\ref{rem:main}, item 2), so that the maximum defining $C_*$ in \eqref{eq:constants-upper} is still attained at its first term, the constants $C_1$, $C_\sharp$ and $C_*$ of Section~\ref{sec:main}, the constants $C = 9C_*$ and $C' = 4C_*$ of Theorem~\ref{thm:main}, and the constant $C_\infty$ of Remark~\ref{rem:main}, item 6, may all be divided by $2\sqrt{\pi} \approx 3.545$. We keep $C_{\mathrm{r}}$ in the statements, since the numerical values of Section~\ref{sec:main} are computed with it.
\end{remark}


\section{The upper bound and the main theorem}
\label{sec:main}

\subsection{The master estimate}
\label{subsec:master}

We now combine Lemmas~\ref{lem:mellin}, \ref{lem:filter}, \ref{lem:finite} and Theorem~\ref{thm:round}. Recall the absolute constant $V_0 \geq 1$ fixed before Lemma~\ref{lem:filter}.

\begin{thm}
\label{thm:master}
There exists an absolute constant $C_1 > 0$ with the following property. Let $k \geq 1$, let $X = (A_1,\ldots,A_k)$ be a $k$-list on $H$, let $\Phi \co \B(H) \to \B(K)$ be a channel and let $\omega$ be a prior. For every $V \geq V_0$ and every $\xi > 0$ there exists a comparison $(h,U)$ of $X$ with $\Phi(X)$ such that
\begin{equation}
\label{eq:master}
 \bnorm{U(A_i \ot h)U^*-A'_i \ot h}_1 \leq C_1\Big(\frac{1}{V^2}+\frac{\e^{\pi V}}{V^{\frac{1}{2}}}\big(\delta_i^\omega(X,\Phi)\big)^{\frac{1}{2}}\Big)^{\frac{1}{2}}+\xi
 \quad (1 \leq i \leq k) .
\end{equation}
\end{thm}

The densities $A_i$ need not be faithful, and no lower bound on the entries of $\omega$ enters the constants. As in Section~\ref{sec:prelim}, each $\omega_i$ is strictly positive. This condition makes all the relative entropies finite since $\omega_i A_i \leq B_\omega$ and $\omega_i A'_i \leq B'_\omega$. In the faithful case, the comparison depends on $\omega$ only through the mean $B_\omega$. In fact the restriction to the faithful case is not needed: in all cases the prior enters the construction below only through the mean $B_\omega$. Indeed, the numbers $\delta_i^\omega(X,\Phi) = D(A_i\Vert B_\omega)-D(A'_i\Vert\Phi(B_\omega))$, the filtered family of Lemma~\ref{lem:filter} (built from $B = B_\omega$), the compressions of Step~2, the regularized list $X^{(s)}$ of Step~3 and the choice of $s$ in that step depend on $\omega$ only through $B_\omega$. Thus, for a fixed list $X$, a fixed Kraus family of $\Phi$ and fixed $V$ and $\xi$, two priors with the same mean may be given the same comparison. The comparison itself is not canonical: it also depends on $X$, $\Phi$, $V$, $\xi$ and on the choices made in Lemma~\ref{lem:finite} (mesh, number of levels) and in Theorem~\ref{thm:round} (Gaussian realizations, $r_0$).

\begin{proof}
\emph{Step 1: the faithful case.} Assume first that $B_\omega$ is faithful on $H$, that $B'_\omega = \Phi(B_\omega)$ is faithful on $K$ and that every $A_i$ is faithful. Each output is then faithful as well. Indeed, writing $\lambda_i > 0$ for the least eigenvalue of $A_i$, we have $A_i \geq \lambda_i I_H \geq \lambda_i B_\omega$, whence $A'_i \geq \lambda_i B'_\omega > 0$. We apply Section~\ref{sec:modular} with $B \ov{\mathrm{def}}{=} B_\omega$, so that every $A_i$ is admissible and $\delta_{A_i} = D(A_i\Vert B_\omega)-D(A'_i\Vert B'_\omega) = \delta_i^\omega$. Let $\xi' > 0$. Lemma~\ref{lem:finite} provides a density $h_0 \in \mathcal{D}(\Cbb^a)$, isometries $\alpha \co H \ot \Cbb^a \to \Cbb^m$, $\beta \co K \ot \Cbb^a \to \Cbb^m$ and a finite family $(F_c)$ with both marginal sums equal to the identity, such that the operators $P_i,Q_i$ of that lemma satisfy
\[
 e_i \leq \epsi_{A_i}+2(1-\kappa^{-1})+\xi' \leq 3(\kappa-1)+6d_{A_i}+\xi' ,
\]
by \eqref{eq:epsA} and $1-\kappa^{-1} \leq \kappa-1$. By \eqref{eq:kappa-bound}, \eqref{eq:dA}, $\sqrt{x+y} \leq \sqrt x+\sqrt y$, $V^{-\frac{7}{2}} \leq V_0^{-\frac{3}{2}}V^{-2}$ and $\sinh(\pi V) \leq \tfrac{1}{2}\e^{\pi V}$, we obtain
\[
 e_i \leq \frac{3C_0}{V^2}+\frac{6C_2^{\frac{1}{2}}V_0^{-\frac{3}{2}}}{V^2}+\frac{3C_3^{\frac{1}{2}}\e^{\pi V}}{V^{\frac{1}{2}}}(\delta_i^\omega)^{\frac{1}{2}}+\xi'
 \leq C_4\Big(\frac{1}{V^2}+\frac{\e^{\pi V}}{V^{\frac{1}{2}}}(\delta_i^\omega)^{\frac{1}{2}}\Big)+\xi' ,
\]
with the absolute constant $C_4 \ov{\mathrm{def}}{=} \max(3C_0+6C_2^{\frac{1}{2}}V_0^{-\frac{3}{2}},3C_3^{\frac{1}{2}})$. Theorem~\ref{thm:round}, applied with the tolerance $\xi'$, gives an integer $r_0$ and a unitary $U_0$ of $\Cbb^m \ot \Cbb^{r_0}$ with
\begin{align*}
 \Bnorm{U_0\Big(P_i^2 \ot \frac{I_{r_0}}{r_0}\Big)U_0^*-Q_i^2 \ot \frac{I_{r_0}}{r_0}}_1 &\leq C_{\mathrm{r}}\sqrt{e_i}+\xi' \\
 &\leq C_{\mathrm{r}}C_4^{\frac{1}{2}}\Big(\frac{1}{V^2}+\frac{\e^{\pi V}}{V^{\frac{1}{2}}}(\delta_i^\omega)^{\frac{1}{2}}\Big)^{\frac{1}{2}}+C_{\mathrm{r}}\sqrt{\xi'}+\xi' .
\end{align*}
Put $h \ov{\mathrm{def}}{=} h_0 \ot \tfrac{I_{r_0}}{r_0}$. Since $P_i^2 \ot \tfrac{I_{r_0}}{r_0} = (\alpha \ot I)(A_i \ot h)(\alpha \ot I)^*$ and $Q_i^2 \ot \tfrac{I_{r_0}}{r_0} = (\beta \ot I)(A'_i \ot h)(\beta \ot I)^*$, Lemma~\ref{lem:qpad}, applied to the isometries $\alpha \ot I_{r_0}$, $\beta \ot I_{r_0}$ and to $U_0$, gives a comparison of $X$ with $\Phi(X)$ whose $i$th error is the left-hand side of the last display. With $C_1 \ov{\mathrm{def}}{=} C_{\mathrm{r}}C_4^{\frac{1}{2}}$ and $\xi' = \min(\xi/2,\xi^2/(4C_{\mathrm{r}}^2))$ chosen so small that $C_{\mathrm{r}}\sqrt{\xi'}+\xi' \leq \xi$, this proves \eqref{eq:master} in the faithful case.

\emph{Step 2: compression to supports.} Assume now only that every $A_i$ is faithful on the support $p \ov{\mathrm{def}}{=} \supp B_\omega$, that is $\supp A_i = p$. Let $p' \ov{\mathrm{def}}{=} \supp B'_\omega$. By Lemma~\ref{lem:support}, the restriction $\Phi_0 \co \B(pH) \to \B(p'K)$ of $\Phi$ is a channel, and $B_\omega|_{pH}$, $\Phi_0(B_\omega|_{pH}) = B'_\omega|_{p'K}$ and the restrictions $A_i|_{pH}$ are faithful. The relative entropies, hence the numbers $\delta_i^\omega$, are the same for the compressed lists, since all the operators involved are supported in $pH$ and $p'K$ and the logarithms are computed on the supports. By Step 1 there is a comparison of the compressed lists satisfying \eqref{eq:master}. By the label-wise form of \eqref{eq:du-isometric}, applied to the inclusions $pH \subset H$ and $p'K \subset K$, there is a comparison of $X$ with $\Phi(X)$ with the same errors.

\emph{Step 3: regularization.} In general, let $0 < s < 1$ and put $A_i^{(s)} \ov{\mathrm{def}}{=} (1-s)A_i+sB_\omega$ and $X^{(s)} \ov{\mathrm{def}}{=} (A_1^{(s)},\ldots,A_k^{(s)})$. The $\omega$-mean of $X^{(s)}$ is $(1-s)B_\omega+sB_\omega = B_\omega$, and $sB_\omega \leq A_i^{(s)} \leq ((1-s)\omega_i^{-1}+s)B_\omega$, so that $\supp A_i^{(s)} = p$. By Step 2, there is a comparison $(h,U)$ of $X^{(s)}$ with $\Phi(X^{(s)})$ satisfying \eqref{eq:master} with $\delta_i^\omega(X^{(s)},\Phi)$ and $\tfrac{\xi}{3}$ in place of $\delta_i^\omega(X,\Phi)$ and $\xi$. Since $\norm{A_i-A_i^{(s)}}_1 = s\norm{A_i-B_\omega}_1 \leq 2s$ and, by contractivity, $\norm{A'_i-\Phi(A_i^{(s)})}_1 \leq 2s$, the same comparison satisfies
\[
 \bnorm{U(A_i \ot h)U^*-A'_i \ot h}_1 \leq \bnorm{U(A_i^{(s)} \ot h)U^*-\Phi(A_i^{(s)}) \ot h}_1+4s .
\]
Finally, $\delta_i^\omega(X^{(s)},\Phi) = D(A_i^{(s)}\Vert B_\omega)-D(\Phi(A_i^{(s)})\Vert B'_\omega)$ tends to $\delta_i^\omega(X,\Phi)$ as $s \to 0^+$, by the continuity of $\rho \mapsto D(\rho\Vert\sigma)$ on the densities with $\supp\rho \leq \supp\sigma$ (see Section~\ref{subsec:conventions}), applied with $\sigma = B_\omega$ and $\sigma = B'_\omega$. Since the right-hand side of \eqref{eq:master} is a continuous function of $\delta_i^\omega$, we may choose $s$ so small that $4s \leq \tfrac{\xi}{3}$ and that replacing $\delta_i^\omega(X^{(s)},\Phi)$ by $\delta_i^\omega(X,\Phi)$ changes the right-hand side by at most $\tfrac{\xi}{3}$, for each of the finitely many labels. Indeed the triangle inequality gives an additional error bounded by $\xi/3+4s+\xi/3 \leq \xi$. We choose $s$ before constructing $(h,U)$ and keep this one comparison for all labels. This proves \eqref{eq:master}.
\end{proof}

We now choose the frequency cutoff $V$. Put
\begin{equation}
\label{eq:constants-upper}
 s_0 \ov{\mathrm{def}}{=} \e^{-4\pi V_0} \in (0,1) ,
 \qquad
 C_\sharp \ov{\mathrm{def}}{=} 4\pi\sqrt{2}C_1 ,
 \qquad
 C_* \ov{\mathrm{def}}{=} \max\big(2C_\sharp,2(1+4\pi V_0)\big) .
\end{equation}

\begin{lemma}
\label{lem:choice-V}
Let $\mathfrak{C}$ be a nonempty set, let $\mathcal{E} \co \mathfrak{C} \to [0,2]$ be a function and let $\bar\varepsilon \geq 0$. Assume that for every $V \geq V_0$ and every $\xi > 0$ there exists $\gamma \in \mathfrak{C}$ with $\mathcal{E}(\gamma) \leq C_1(V^{-2}+V^{-\frac{1}{2}}\e^{\pi V}\bar\varepsilon^{\frac{1}{2}})^{\frac{1}{2}}+\xi$. Then $\inf_{\mathfrak{C}}\mathcal{E} \leq C_*b(\bar\varepsilon)$, and $\inf_{\mathfrak{C}}\mathcal{E} \leq \tfrac{C_\sharp}{|\log\bar\varepsilon|}$ if $0 < \bar\varepsilon \leq s_0$.
\end{lemma}

\begin{proof}
If $\bar\varepsilon = 0$, first taking the infimum, then letting $\xi \to 0^+$ for each fixed $V$ and finally letting $V \to \infty$ shows that the infimum vanishes, which is the assertion since $b(0) = 0$. If $0 < \bar\varepsilon \leq s_0$, put $V \ov{\mathrm{def}}{=} \tfrac{1}{4\pi}\log\tfrac{1}{\bar\varepsilon} \geq V_0$. Then $\e^{\pi V}\bar\varepsilon^{\frac{1}{2}} = \bar\varepsilon^{\frac{1}{4}} = \e^{-\pi V}$, and $\e^{\pi V} \geq \tfrac{\pi^2V^2}{2} \geq V^{\frac{3}{2}}$ for $V \geq 1$, so that $V^{-\frac{1}{2}}\e^{-\pi V} \leq V^{-2}$. Letting $\xi \to 0$, the infimum is at most $\tfrac{\sqrt{2}C_1}{V} = \tfrac{C_\sharp}{|\log\bar\varepsilon|}$. Since $\log\tfrac{1}{\bar\varepsilon} \geq 4\pi V_0 \geq 1$, this is at most $\tfrac{2C_\sharp}{1+|\log\bar\varepsilon|} \leq C_*b(\bar\varepsilon)$. If $\bar\varepsilon > s_0$, the infimum is at most $2$, while $b(\bar\varepsilon) \geq b(s_0) = \tfrac{1}{1+4\pi V_0}$, so that $2 \leq C_*b(\bar\varepsilon)$.
\end{proof}

\begin{cor}
\label{cor:upper-prior}
Let $X = (A_1,\ldots,A_k)$ be a $k$-list on $H$, $\Phi \co \B(H) \to \B(K)$ a channel and $\omega$ a prior. Then
\[
 \inf_{(h,U)}\sum_{i=1}^k\omega_i\bnorm{U(A_i \ot h)U^*-A'_i \ot h}_1 \leq C_*b\big(\delta^\omega(X,\Phi)\big) ,
\]
the infimum running over the comparisons of $X$ with $\Phi(X)$, and the left-hand side is at most $\tfrac{C_\sharp}{|\log\delta^\omega(X,\Phi)|}$ if $0 < \delta^\omega(X,\Phi) \leq s_0$.
\end{cor}

\begin{proof}
Let $\mathfrak{C}$ be the set of comparisons of $X$ with $\Phi(X)$ and $\mathcal{E}(h,U) \ov{\mathrm{def}}{=} \sum_i\omega_i\epsi_i(h,U) \in [0,2]$. Let $V \geq V_0$, $\xi > 0$, and let $(h,U)$ be the comparison of Theorem~\ref{thm:master}. Put $a = V^{-2}$ and $d = V^{-\frac{1}{2}}\e^{\pi V}$. The first application of concavity gives
\[
\sum_{i=1}^k\omega_i\sqrt{a+d\sqrt{\delta_i^\omega}}
\leq \sqrt{\sum_{i=1}^k\omega_i(a+d\sqrt{\delta_i^\omega})}
= \sqrt{a+d\sum_{i=1}^k\omega_i\sqrt{\delta_i^\omega}} .
\]
By the concavity of the square root, used twice,
\[
 \mathcal{E}(h,U) \leq C_1\Big(\frac{1}{V^2}+\frac{\e^{\pi V}}{V^{\frac{1}{2}}}\sum_i\omega_i(\delta_i^\omega)^{\frac{1}{2}}\Big)^{\frac{1}{2}}+\xi \leq C_1\Big(\frac{1}{V^2}+\frac{\e^{\pi V}}{V^{\frac{1}{2}}}(\delta^\omega)^{\frac{1}{2}}\Big)^{\frac{1}{2}}+\xi ,
\]
since $\sum_i\omega_i(\delta_i^\omega)^{\frac{1}{2}} \leq (\sum_i\omega_i\delta_i^\omega)^{\frac{1}{2}} = (\delta^\omega)^{\frac{1}{2}}$. Lemma~\ref{lem:choice-V} with $\bar\varepsilon \ov{\mathrm{def}}{=} \delta^\omega(X,\Phi)$ proves the corollary.
\end{proof}

\begin{thm}
\label{thm:upper-bound}
Let $k \geq 1$, let $X$ be a $k$-list and $\Phi$ a channel. Then
\[
 d_{\mathrm{u}}(X,\Phi(X)) \leq C_*b\Big(\max_{1 \leq i \leq k}\delta_i(X,\Phi)\Big) \leq C_*b\big(k\delta(X,\Phi)\big) .
\]
Moreover, if $0 < k\delta(X,\Phi) \leq s_0$, then $d_{\mathrm{u}}(X,\Phi(X)) \leq \tfrac{C_\sharp}{|\log(k\delta(X,\Phi))|}$. The constants $s_0$, $C_\sharp$ and $C_*$ of \eqref{eq:constants-upper} are absolute.
\end{thm}

\begin{proof}
Put $\varepsilon_{\max} \ov{\mathrm{def}}{=} \max_i\delta_i(X,\Phi)$. By Theorem~\ref{thm:master} with the uniform prior, for every $V \geq V_0$ and $\xi > 0$ there is a comparison $(h,U)$ with $\max_i\epsi_i(h,U) \leq C_1(V^{-2}+V^{-\frac{1}{2}}\e^{\pi V}\varepsilon_{\max}^{\frac{1}{2}})^{\frac{1}{2}}+\xi$, since the right-hand side of \eqref{eq:master} is nondecreasing in $\delta_i$. Lemma~\ref{lem:choice-V}, applied to the set of comparisons of $X$ with $\Phi(X)$, to $\mathcal{E}(h,U) \ov{\mathrm{def}}{=} \max_i\epsi_i(h,U)$ and to $\bar\varepsilon \ov{\mathrm{def}}{=} \varepsilon_{\max}$, gives $d_{\mathrm{u}}(X,\Phi(X)) \leq C_*b(\varepsilon_{\max})$, and $d_{\mathrm{u}}(X,\Phi(X)) \leq \tfrac{C_\sharp}{|\log\varepsilon_{\max}|}$ if $0 < \varepsilon_{\max} \leq s_0$. By \eqref{eq:delta-max}, $\varepsilon_{\max} \leq k\delta(X,\Phi)$. Since $b$ is nondecreasing, this proves the first assertion. If $0 < k\delta \leq s_0$ and $\varepsilon_{\max} > 0$, then $\tfrac{C_\sharp}{|\log\varepsilon_{\max}|} \leq \tfrac{C_\sharp}{|\log(k\delta)|}$; if $\varepsilon_{\max} = 0$, the distance vanishes. In fact the second case does not occur under the hypothesis $0 < k\delta \leq s_0$. Indeed, $k\delta = \sum_{i=1}^k\delta_i$ and every $\delta_i$ is nonnegative by Proposition~\ref{prop:recovery}, part 1, so that some $\delta_i$ is positive and $0 < \varepsilon_{\max} \leq k\delta \leq s_0 < 1$. Hence we are in the first case, and the second assertion of Lemma~\ref{lem:choice-V} gives $d_{\mathrm{u}}(X,\Phi(X)) \leq \tfrac{C_\sharp}{|\log\varepsilon_{\max}|}$, as above, and $|\log\varepsilon_{\max}| = \log\tfrac{1}{\varepsilon_{\max}} \geq \log\tfrac{1}{k\delta} = |\log(k\delta)|$ gives $\tfrac{C_\sharp}{|\log\varepsilon_{\max}|} \leq \tfrac{C_\sharp}{|\log(k\delta)|}$. This proves the second assertion.
\end{proof}

\subsection{The main theorem}
\label{subsec:main-theorem}

\begin{thm}
\label{thm:main}
There exist absolute constants $c,C,C' > 0$ such that for every integer $k \geq 2$ and every $0 < t \leq \tfrac{1}{2}$
\begin{align}
\label{eq:main}
 \frac{c}{1+\log\frac{1}{t}} &\leq W_k(t) \leq \min\Big(2,\frac{C(1+\log k)}{1+\log\frac{1}{t}}\Big) ,\\
 \frac{c}{1+\log\frac{1}{t}} &\leq \varpi_k(t) \leq \min\Big(2,\frac{C(1+\log k)}{1+\log\frac{1}{t}}\Big) , \notag
\end{align}
and, if moreover $t \leq (\e k)^{-8}$,
\begin{equation}
\label{eq:main-small}
 W_k(t) \leq \frac{C'}{1+\log\frac{1}{t}} ,
 \qquad
 \varpi_k(t) \leq \frac{C'}{1+\log\frac{1}{t}} .
\end{equation}
In particular, for each fixed $k \geq 2$, $W_k(t) \asymp \varpi_k(t) \asymp \tfrac{1}{1+|\log t|}$ as $t \to 0^+$, and for every $\gamma > 0$ we have $\tfrac{W_k(t)}{t^\gamma} \to \infty$ and $\tfrac{\varpi_k(t)}{t^\gamma} \to \infty$ as $t \to 0^+$. One can take $c = \tfrac{1}{8+12\pi}$, $C = 9C_*$ and $C' = 4C_*$, with $C_*$ as in \eqref{eq:constants-upper}. More precisely, for every $k \geq 2$ and every $0 < t \leq (\e k)^{-8}$,
\[
 c \leq \Big(1+\log\frac{1}{t}\Big)W_k(t) \leq C' ,
 \qquad
 c \leq \Big(1+\log\frac{1}{t}\Big)\varpi_k(t) \leq C' ,
\]
so that the comparison constants in the relations $W_k(t) \asymp \varpi_k(t) \asymp \tfrac{1}{1+|\log t|}$ are independent of $k$, on a range of $t$ which depends on $k$. This is an equivalence of order, not an asymptotic equivalence.
\end{thm}

\begin{proof}
\emph{Lower bounds.} They follow from the elementary construction of Theorem~\ref{thm:lower-bound}, in the form of Corollary~\ref{cor:lower-moduli}: for $0 < t \leq \tfrac{1}{2}$ we have $W_k(t) \geq \tfrac{b(kt)}{8+12\pi} \geq \tfrac{b(t)}{8+12\pi}$ and $\varpi_k(t) \geq \tfrac{b(t)}{8+12\pi}$, and $b(t) = \tfrac{1}{1+|\log t|}$.

\emph{Upper bounds.} Let $X$ be a $k$-list and $\Phi$ a channel. If $\delta(X,\Phi) \leq t$, Theorem~\ref{thm:upper-bound} and the monotonicity of $b$ give $d_{\mathrm{u}}(X,\Phi(X)) \leq C_*b(kt)$. If $r(X,\Phi) \leq t$, Proposition~\ref{prop:recovery}, part 4, gives $\delta(X,\Phi) \leq g_k(\tfrac{t}{2})$, hence $d_{\mathrm{u}}(X,\Phi(X)) \leq C_*b(kg_k(\tfrac{t}{2}))$. Put $u \ov{\mathrm{def}}{=} \log\tfrac{1}{t} \geq \log 2$. Using $(1+\tfrac{t}{2})\log(1+\tfrac{t}{2}) \leq (1+\tfrac{t}{2})\tfrac{t}{2} \leq \tfrac{5}{4}\cdot\tfrac{t}{2}$ and $-\tfrac{t}{2}\log\tfrac{t}{2} = \tfrac{t}{2}(u+\log 2)$, we obtain
\[
 g_k\Big(\frac{t}{2}\Big) \leq \frac{t}{2}\Big(\log k+\frac{5}{4}+\log 2+u\Big) \leq t(1+\log k+u) .
\]
Hence both $kt$ and $kg_k(\tfrac{t}{2})$ are at most $x_1 \ov{\mathrm{def}}{=} kt(1+\log k+u)$, and both distances are at most $C_*b(x_1)$. We claim that
\begin{equation}
\label{eq:bx1}
 b(x_1) \leq \frac{9(1+\log k)}{1+u} ,
 \quad \text{and} \quad
 b(x_1) \leq \frac{4}{1+u} \text{ if } u \geq 8(1+\log k) .
\end{equation}
We have $\log(1+\log k+u) \leq \log(1+\log k)+\log(1+u) \leq \log k+\tfrac{u}{2}+\tfrac{1}{5}$, which follows from $(1+\log k)(1+u) \geq 1+\log k+u$, $\log(1+y) \leq y$ for $y \geq 0$, and $\log(1+u)-\tfrac{u}{2} \leq \log 2-\tfrac{1}{2} \leq \tfrac{1}{5}$ for $u \geq 0$ (the maximum is attained at $u = 1$). Hence
\[
 \log\frac{1}{x_1} = u-\log k-\log(1+\log k+u) \geq \frac{u}{2}-2\log k-\frac{1}{5} .
\]
If $u \geq 8(1+\log k)$, then $2\log k \leq \tfrac{u}{4}$, so that $\log\tfrac{1}{x_1} \geq \tfrac{u}{4}-\tfrac{1}{5} > 0$ and $b(x_1) = (1+\log\tfrac{1}{x_1})^{-1} \leq (\tfrac{u}{4}+\tfrac{4}{5})^{-1} \leq \tfrac{4}{1+u}$; in this case also $\tfrac{4}{1+u} \leq \tfrac{9(1+\log k)}{1+u}$. If $u < 8(1+\log k)$, then $b(x_1) \leq 1 < \tfrac{9(1+\log k)}{1+u}$. This proves \eqref{eq:bx1}. Taking suprema, and recalling that $W_k,\varpi_k \leq 2$, we obtain the upper bounds in \eqref{eq:main} with $C = 9C_*$, and \eqref{eq:main-small} with $C' = 4C_*$, since $u \geq 8(1+\log k)$ means $t \leq (\e k)^{-8}$.

\emph{Consequences.} For fixed $k \geq 2$, the two-sided estimate follows from \eqref{eq:main} and \eqref{eq:main-small}. Finally, for $\gamma > 0$, $t^{-\gamma}(1+\log\tfrac{1}{t})^{-1} \to \infty$ as $t \to 0^+$.

For $0 < t \leq (\e k)^{-8}$, we have $t \leq \tfrac{1}{2}$, and the two-sided inequalities of the last display of the statement are the lower bounds of \eqref{eq:main} together with \eqref{eq:main-small}, multiplied by $1+\log\tfrac{1}{t}$. The range of $t$ in \eqref{eq:main-small} cannot be taken independent of $k$. Indeed, assume that there are $C'' > 0$ and $t_0 \in (0,\tfrac{1}{2}]$ with $W_k(t) \leq \tfrac{C''}{1+\log(1/t)}$ for all $k \geq 2$ and $0 < t \leq t_0$. For $0 < t \leq t_0$ choose an integer $k \geq \max(2,\tfrac{1}{t})$. Then $kt \geq 1$, so that $b(kt) = 1$, and Corollary~\ref{cor:lower-moduli}, which holds for every $t > 0$, gives $\tfrac{1}{8+12\pi} \leq W_k(t) \leq \tfrac{C''}{1+\log(1/t)}$, which fails for small $t$. More precisely, if $0 < t \leq \tfrac{1}{k}$, then $\log\tfrac{1}{kt} = \log\tfrac{1}{t}-\log k \geq 0$ and Corollary~\ref{cor:lower-moduli} gives
\[
 W_k(t) \geq \frac{b(kt)}{8+12\pi} = \frac{1}{(8+12\pi)(1+\log\frac{1}{t}-\log k)} .
\]
Hence the inequality $W_k(t) \leq \tfrac{C'}{1+\log(1/t)}$ can hold for such $t$ only if $1+\log\tfrac{1}{t} \leq (8+12\pi)C'(1+\log\tfrac{1}{t}-\log k)$, that is only if $\log k \leq (1-\gamma_0)(1+\log\tfrac{1}{t})$, with $\gamma_0 \ov{\mathrm{def}}{=} \tfrac{1}{(8+12\pi)C'}$, that is only if $\log\tfrac{1}{t} \geq \tfrac{\log k}{1-\gamma_0}-1$, or equivalently $t \leq \e k^{-\frac{1}{1-\gamma_0}}$. For $\tfrac{1}{k} < t \leq \tfrac{1}{2}$, the same corollary gives $W_k(t) \geq \tfrac{1}{8+12\pi}$, which exceeds $\tfrac{C'}{1+\log(1/t)}$ as soon as $1+\log\tfrac{1}{t} > (8+12\pi)C' = \tfrac{1}{\gamma_0}$, that is as soon as $t < \e^{1-1/\gamma_0}$. These two necessary conditions exclude something only for very large $k$: the interval $(\tfrac{1}{k},\e^{1-1/\gamma_0})$ is nonempty, and $\e k^{-\frac{1}{1-\gamma_0}} < \tfrac{1}{k}$, only when $\log k > \tfrac{1}{\gamma_0}-1$, and $\tfrac{1}{\gamma_0} = (8+12\pi)C' = 4(8+12\pi)C_* \approx 6.6 \cdot 10^6$ for $C' = 4C_*$. Thus, for $W_k$, a restriction of polynomial type in $k$ is unavoidable for large $k$, and the threshold $(\e k)^{-8}$ of \eqref{eq:main-small} is of this type, with the exponent $8$ instead of $\tfrac{1}{1-\gamma_0}$. For $\varpi_k$ the range of $t$ cannot be taken independent of $k$ either, since $\varpi_k(t) \to 2$ as $k \to \infty$ for every $t > 0$ by Theorem~\ref{thm:labels}, part 4, but the necessary restriction is then much weaker than a polynomial one. Indeed, Corollary~\ref{cor:regimes}, part 2, applied with $\theta = \tfrac{1}{2}$, for which $c_\theta = \tfrac{3}{2}+\tfrac{1}{\e}$ and $\max(\tfrac{2}{\theta},1+\tfrac{2\log c_\theta}{\theta}) = \max(4,1+4\log(\tfrac{3}{2}+\tfrac{1}{\e})) = 4$, since $4\log(\tfrac{3}{2}+\tfrac{1}{\e}) < 4\log\tfrac{15}{8} < 3$, gives $\varpi_k(t) \leq 4C_*b(t) = \tfrac{C'}{1+\log(1/t)}$ whenever $0 < t \leq \tfrac{1}{2}$ and $\log k \leq t^{-\frac{1}{2}}$, a range of the form $t \leq (\log k)^{-2}$; conversely, by part 1 of the same corollary, for $k \geq 4$ this inequality requires $(2-\sqrt{2})\min(1,\tfrac{t\log k}{8\log 2}) \leq \tfrac{C'}{1+\log(1/t)}$, a restriction of logarithmic type in $k$. The ratio $\tfrac{C'}{c} = 4(8+12\pi)C_* \approx 6.6 \cdot 10^6$ of the comparison constants is far from one.
\end{proof}

\begin{remark}
\label{rem:main}
\normalfont
1. The lower estimate is witnessed by one explicit family of lists with two distinct faithful states (and copies of their mean), of dimension $4m$ and with all eigenvalues in $[\tfrac{1}{8m},\tfrac{3}{8m}]$, see Theorem~\ref{thm:lower-bound}. Thus no estimate of the form $d_{\mathrm{u}}(X,\Phi(X)) \leq C\delta(X,\Phi)^\gamma$ or $d_{\mathrm{u}}(X,\Phi(X)) \leq Cr(X,\Phi)^\gamma$ with $\gamma > 0$ can hold, even for two labels, for faithful states and with a uniform control of the condition numbers (Corollary~\ref{cor:no-power}). On the other hand, for a given experiment the behaviour can be much better: for classical lists and stochastic channels, and more generally for classical lists whose images are classical, whatever the channel, the distance is at most $\sqrt{2k\delta}$ (Proposition~\ref{prop:classical}).

2. The order of quantifiers matters. The constants in Theorem~\ref{thm:main} do not depend on the dimensions $n,n'$ of the input and output spaces, and the infimum runs over arbitrary finite catalysts. The upper bound asserts the existence of suitable comparisons at every positive tolerance. It need not hold for each prescribed catalyst. The constants are explicit but large and are not optimized. We detail two integrals entering their evaluation. With the notation $p_n$ used after \eqref{eq:tail}, we have
\[
 p_4(0) = \frac{4^3-4\cdot 2^3}{3!} = \frac{16}{3}, \quad
 p_8''(0) = \frac{8^5-8\cdot 6^5+28\cdot 4^5-56\cdot 2^5}{5!} = -\frac{64}{3}.
\]
Indeed, $x \mapsto (x_+)^7$ is twice continuously differentiable, with second derivative $42(x_+)^5$. Since $|\widehat p(y)| \leq 2\min(1,1/|y|)$ for $y \neq 0$, the function $y \mapsto (1+y^2)|\widehat p(y)|^8$ is integrable. We may therefore differentiate twice under the inversion integral for $p_8$. Inversion for $p_4$ and this differentiated formula give
\begin{align*}
 \norm{w_\star}_1 &= 4c_\star\int_\R\Big(\frac{\sin y}{y}\Big)^4\d y
 = 4c_\star\frac{2\pi}{2^4}p_4(0) = \frac{8\pi c_\star}{3},\\
 M_2 &= 64c_\star^2\int_\R y^2\Big(\frac{\sin y}{y}\Big)^8\d y
 = -64c_\star^2\frac{2\pi}{2^8}p_8''(0)
 = 64c_\star^2\frac{\pi}{6} = \frac{840}{151}.
\end{align*}
Consequently, with the filter \eqref{eq:chi}, all the constants have closed forms. The normalization $1 = 4c_\star^2\int_\R(\tfrac{\sin y}{y})^8\d y$ of Subsection~\ref{subsec:filter} and the value $\int_\R(\tfrac{\sin y}{y})^8\d y = \tfrac{151\pi}{315}$ give $c_\star^2 = \tfrac{315}{604\pi}$, so that $c_\star \approx 0.40744$, $\norm{w_\star}_1 = \tfrac{8\pi c_\star}{3} \approx 3.4133$ and $M_2 = \tfrac{840}{151} \approx 5.5629$. Hence
\begin{align*}
 V_0 &= \Big(\frac{2^{26}c_\star^2}{7}\Big)^{\frac{1}{7}} \approx 7.6908 ,
 &
 C_0 &= 4M_2 = \frac{3360}{151} \approx 22.252 ,\\
 C_2 &= \frac{2^{29}c_\star^2}{7} = 8V_0^7 \approx 1.2732 \cdot 10^7 ,
 &
 C_3 &= \frac{2\norm{w_\star}_1^2}{\pi^2} = \frac{128c_\star^2}{9} \approx 2.3610 ,
\end{align*}
the first equality because $\tfrac{2^{26}c_\star^2}{7} \geq 1$, and the identity $C_2 = 8V_0^7$ because $2^{29} = 8 \cdot 2^{26}$. In the definition of $C_4$ the first term is the larger one: since $C_2^{\frac{1}{2}}V_0^{-\frac{3}{2}} = 2\sqrt{2}V_0^{\frac{7}{2}}V_0^{-\frac{3}{2}} = 2\sqrt{2}V_0^2$, we have $3C_0+6C_2^{\frac{1}{2}}V_0^{-\frac{3}{2}} = 3C_0+12\sqrt{2}V_0^2 \approx 66.76+1003.78 \approx 1070.54$, against $3C_3^{\frac{1}{2}} \approx 4.61$. With $C_{\mathrm{r}} \approx 30.820$ we get $C_1 = C_{\mathrm{r}}C_4^{\frac{1}{2}} \approx 1008.4 \approx 1.0 \cdot 10^3$, $s_0 = \e^{-4\pi V_0} \approx 1.065 \cdot 10^{-42} \approx 1.1 \cdot 10^{-42}$, $C_\sharp = 4\pi\sqrt{2}C_1 \approx 1.7921 \cdot 10^4$ and, since $2C_\sharp > 2(1+4\pi V_0) \approx 195.3$, $C_* = 2C_\sharp \approx 3.5842 \cdot 10^4 \approx 3.6 \cdot 10^4$. The constants of Theorem~\ref{thm:main} are thus $c = \tfrac{1}{8+12\pi} \approx 0.02188$, $C = 9C_* \approx 3.23 \cdot 10^5$ and $C' = 4C_* \approx 1.43 \cdot 10^5$. In particular the upper bound of \eqref{eq:main} is below the trivial bound $2$ only when $\tfrac{C(1+\log k)}{1+\log(1/t)} < 2$, that is when $\log\tfrac{1}{t} > \tfrac{9C_*}{2}(1+\log k)-1$, so for $\log\tfrac{1}{t}$ larger than about $1.6 \cdot 10^5(1+\log k)$. By Remark~\ref{rem:round}, item 3, the constant $C_{\mathrm{r}}$ may be replaced by $\tfrac{C_{\mathrm{r}}}{2\sqrt{\pi}}$, so that $C_1$, $C_\sharp$, $C_*$, $C$ and $C'$ may all be divided by $2\sqrt{\pi} \approx 3.545$; for $C_*$ this uses $\tfrac{2C_\sharp}{2\sqrt{\pi}} \approx 1.01 \cdot 10^4 > 2(1+4\pi V_0)$. In particular the logarithmic regime of Theorem~\ref{thm:upper-bound} with the constant $C_\sharp$ only starts at very small values of $k\delta$; the qualitative content of Theorem~\ref{thm:main} is the order $|\log t|^{-1}$. The proof gives no bound on the dimension of the catalyst, which depends on all the data and on the tolerance $\xi$ through the Riemann sums of Lemma~\ref{lem:finite} and the size of the Gaussian matrices in Theorem~\ref{thm:round}. Section~\ref{sec:univcat} shows that one may nevertheless use a fixed sequence of harmonic densities as catalysts, without control of the rate.

3. At the logarithmic scale the two defects are interchangeable. By Proposition~\ref{prop:recovery}, $r \leq 2\sqrt{k\delta}$ and $\delta \leq g_k(\tfrac{r}{2})$, so that, for fixed $k$, $\log\tfrac{1}{r}$ and $\log\tfrac{1}{\delta}$ are comparable up to a factor $2$ and lower order terms as the defects tend to zero. More explicitly, as $t \to 0^+$ with $k$ fixed,
\[
g_k(t/2) = \frac{t}{2}\Big(\log\frac{1}{t}+\log(2k)+1+O(t)\Big),
\quad
\log\frac{1}{g_k(t/2)}
= \log\frac{1}{t}-\log\log\frac{1}{t}+\log 2+o(1).
\]
Here $(1+x)\log(1+x) = x+O(x^2)$ as $x \to 0^+$. Dividing $1+\log(1/t)$ by $1+\log(1/g_k(t/2))$ gives $b(g_k(t/2))/b(t) \to 1$.

More precisely, let $0 < t \leq \tfrac{1}{2}$ and $k \geq 2$, and put $L \ov{\mathrm{def}}{=} \log\tfrac{1}{t} \geq \log 2$. Since $x \mapsto (1+x)\log(1+x)-x$ vanishes at $0$ and has the nonnegative derivative $\log(1+x)$, and since $\log(1+x) \leq x$, we have $x \leq (1+x)\log(1+x) \leq x+x^2$ for $x \geq 0$. With $-\tfrac{t}{2}\log\tfrac{t}{2} = \tfrac{t}{2}(L+\log 2)$, the definition \eqref{eq:gk} of $g_k$ gives the exact form
\[
 g_k\Big(\frac{t}{2}\Big) = \frac{t}{2}\Big(L+\log(2k)+1+\rho_t\Big) ,
 \qquad
 \rho_t \ov{\mathrm{def}}{=} \frac{2}{t}\Big(1+\frac{t}{2}\Big)\log\Big(1+\frac{t}{2}\Big)-1 \in \Big[0,\frac{t}{2}\Big] ,
\]
where the bounds for $\rho_t$ follow from the previous inequalities with $x = \tfrac{t}{2}$. In particular $g_k(\tfrac{t}{2}) \geq \tfrac{t}{2}(L+2\log 2+1) > t$, since $L \geq \log 2$ and $3\log 2+1 > 2$, so that $b(g_k(\tfrac{t}{2})) \geq b(t)$ and $b(kg_k(\tfrac{t}{2})) \geq b(t)$, since $b$ is nondecreasing. Moreover
\begin{align*}
 \log\frac{1}{g_k(t/2)} &= L+\log 2-\log\big(L+\log(2k)+1+\rho_t\big) ,\\
 \log\frac{1}{kg_k(t/2)} &= L+\log 2-\log k-\log\big(L+\log(2k)+1+\rho_t\big) .
\end{align*}
Hence, whenever $g_k(\tfrac{t}{2}) \leq 1$, respectively $kg_k(\tfrac{t}{2}) \leq 1$, the formula $b(x) = (1+\log\tfrac{1}{x})^{-1}$ for $0 < x \leq 1$ gives
\begin{align*}
 \frac{b(g_k(t/2))}{b(t)} &= \frac{1+L}{1+L+\log 2-\log(L+\log(2k)+1+\rho_t)} ,\\
 \frac{b(kg_k(t/2))}{b(t)} &= \frac{1+L}{1+L+\log 2-\log k-\log(L+\log(2k)+1+\rho_t)} .
\end{align*}
For fixed $k$, $\log(L+\log(2k)+1+\rho_t) = \log L+\log(1+\tfrac{\log(2k)+1+\rho_t}{L}) = \log L+O_k(L^{-1})$ as $t \to 0^+$, hence
\begin{align*}
 \frac{b(g_k(t/2))}{b(t)} &= 1+\frac{\log L-\log 2}{L}+O_k\Big(\frac{(\log L)^2}{L^2}\Big) ,\\
 \frac{b(kg_k(t/2))}{b(t)} &= 1+\frac{\log L+\log k-\log 2}{L}+O_k\Big(\frac{(\log L)^2}{L^2}\Big) .
\end{align*}
Both ratios tend to $1$, but only at the rate $\tfrac{\log\log(1/t)}{\log(1/t)}$. The second ratio is the one entering the proof of Theorem~\ref{thm:main}, where $\varpi_k(t) \leq C_*b(kg_k(\tfrac{t}{2}))$; it is not bounded uniformly in $k$: if $k \geq \tfrac{2}{t}$, then $kg_k(\tfrac{t}{2}) \geq \tfrac{kt}{2}(L+\log(2k)+1) \geq 1$, so that $b(kg_k(\tfrac{t}{2})) = 1$ and $b(kg_k(\tfrac{t}{2}))/b(t) = 1+\log\tfrac{1}{t}$. Thus the convergence to $1$ holds for each fixed $k$ and not uniformly in $k$, in accordance with Section~\ref{sec:labels}.

For positive $r,\delta$ the first comparison above gives $\log(1/r) \geq \tfrac{1}{2}\log(1/\delta)-\log(2\sqrt{k})$, while the second gives $\log(1/\delta) \geq \log(1/g_k(r/2))$. With the exact form above, the second comparison reads, for $0 < r \leq \tfrac{1}{2}$,
\[
 \log\frac{1}{\delta} \geq \log\frac{1}{g_k(r/2)} = \log\frac{1}{r}+\log 2-\log\Big(\log\frac{1}{r}+\log(2k)+1+\rho_r\Big) ,
\]
with $\rho_r \in [0,\tfrac{r}{2}]$ defined as above, $t$ being replaced by $r$. This is why both moduli have the same order. The square-root recovery bound alone cannot give the result: a power estimate of $d_{\mathrm{u}}$ in terms of $r$ would give a power estimate in terms of $\delta$, and Theorem~\ref{thm:main} excludes both.

4. Two features of the proof are responsible for the optimal exponent of the logarithm. First, the exact identity of Lemma~\ref{lem:mellin} is used before any filtering, so that the loss controls the integral of the squared defect over the modular frequencies $|v| \leq V$ with $V$ of the order of $\log\tfrac{1}{\delta}$, at the cost of the weight $\sinh^2(\pi v)$ only. Second, in Theorem~\ref{thm:round}, the sign of the Gaussian matrix is paid for only on the part of the joint spectral law where the two variables have opposite signs; a Lipschitz approximation of the sign function would lose a power (Remark~\ref{rem:round}). With a filter of width $\tfrac{1}{V}$, the quadratic error $e_i$ is bounded by a constant times $\tfrac{1}{V^2}$ and the final error by a constant times $\tfrac{1}{V}$ for the choice of Lemma~\ref{lem:choice-V} and tolerances $\xi' \leq V^{-2}$, provided $0 < \bar\varepsilon \leq s_0$ and $\max_{1 \leq i \leq k}\delta_i \leq \bar\varepsilon$.

5. The dependence on $k$ in Theorem~\ref{thm:upper-bound} enters only through $\max_i\delta_i \leq k\delta$. Its sharpness for $W_k$, and the behaviour of $\varpi_k$ when $k$ varies, are studied in Section~\ref{sec:labels} (Theorem~\ref{thm:labels}).

6. The leading constant given by the proof as $t \to 0^+$ is much smaller than $C_*$. For $V \geq V_0$ and $x \geq 0$ put
\[
 \mathfrak{g}(V,x) \ov{\mathrm{def}}{=} C_{\mathrm{r}}\Big(\frac{3C_0}{V^2}+\frac{6C_2^{\frac{1}{2}}}{V^{\frac{7}{2}}}+\frac{3C_3^{\frac{1}{2}}\e^{\pi V}}{V^{\frac{1}{2}}}x^{\frac{1}{2}}\Big)^{\frac{1}{2}} .
\]
For fixed $V$ the function $x \mapsto \mathfrak{g}(V,x)$ is continuous, nondecreasing and concave on $[0,\infty)$, being of the form $C_{\mathrm{r}}(\alpha+\beta x^{\frac{1}{2}})^{\frac{1}{2}}$ with $\alpha,\beta \geq 0$, that is the composition of the nondecreasing concave function $y \mapsto C_{\mathrm{r}}y^{\frac{1}{2}}$ with the concave function $x \mapsto \alpha+\beta x^{\frac{1}{2}}$. Step~1 of the proof of Theorem~\ref{thm:master} gives, before the constant $C_4$ is introduced, that is before the bound $V^{-\frac{7}{2}} \leq V_0^{-\frac{3}{2}}V^{-2}$ is used,
\[
 e_i \leq \frac{3C_0}{V^2}+\frac{6C_2^{\frac{1}{2}}}{V^{\frac{7}{2}}}+\frac{3C_3^{\frac{1}{2}}\e^{\pi V}}{V^{\frac{1}{2}}}(\delta_i^\omega)^{\frac{1}{2}}+\xi' ,
\]
by $e_i \leq 3(\kappa-1)+6d_{A_i}+\xi'$, \eqref{eq:kappa-bound}, \eqref{eq:dA}, $\sqrt{x+y} \leq \sqrt x+\sqrt y$ and $\sinh(\pi V) \leq \tfrac{1}{2}\e^{\pi V}$. Hence, by Theorem~\ref{thm:round} and $\sqrt{x+y} \leq \sqrt x+\sqrt y$, the $i$th error is at most $C_{\mathrm{r}}\sqrt{e_i}+\xi' \leq \mathfrak{g}(V,\delta_i^\omega)+C_{\mathrm{r}}\sqrt{\xi'}+\xi'$. Steps~2 and 3 of that proof use only that the bound is a continuous function of $\delta_i^\omega$. Hence, for every $k$-list $X$, every channel $\Phi$, every prior $\omega$, every $V \geq V_0$ and every $\xi > 0$, there is a comparison $(h,U)$ of $X$ with $\Phi(X)$ such that
\[
 \bnorm{U(A_i \ot h)U^*-A'_i \ot h}_1 \leq \mathfrak{g}\big(V,\delta_i^\omega(X,\Phi)\big)+\xi \quad (1 \leq i \leq k) .
\]
We claim that, for each fixed $k \geq 2$,
\begin{gather*}
 \limsup_{t \to 0^+}\Big(\log\frac{1}{t}\Big)W_k(t) \leq C_\infty ,
 \quad
 \limsup_{t \to 0^+}\Big(\log\frac{1}{t}\Big)\varpi_k(t) \leq C_\infty ,
 \quad
 \limsup_{t \to 0^+}\Big(\log\frac{1}{t}\Big)W^*_k(t) \leq C_\infty ,\\
 C_\infty \ov{\mathrm{def}}{=} 2\pi C_{\mathrm{r}}(3C_0)^{\frac{1}{2}} ,
\end{gather*}
where $W^*_k$ is the modulus of the worst Holevo loss introduced in Section~\ref{sec:labels}. Numerically $C_\infty \approx 1.58 \cdot 10^3$, whereas $C_\sharp \approx 1.79 \cdot 10^4$ and $C_* = 2C_\sharp \approx 3.58 \cdot 10^4$.

\emph{A choice of the cutoff.} The function $L \mapsto L-4\log L$ is increasing on $[4,\infty)$, since its derivative is $1-\tfrac{4}{L}$, and $66-4\log 66 > 49 > 2\pi V_0$. For $L \geq 66$ put $V_L \ov{\mathrm{def}}{=} \tfrac{L-4\log L}{2\pi}$, so that $V_L \geq V_0$. Then $\pi V_L-\tfrac{L}{2} = -2\log L$, that is $\e^{\pi V_L}\e^{-\frac{L}{2}} = L^{-2}$, and $V_L \leq \tfrac{L}{2\pi}$ gives $V_L^{\frac{3}{2}}L^{-2} \leq (2\pi)^{-\frac{3}{2}}L^{-\frac{1}{2}}$. Consequently, for $0 \leq x \leq \e^{-L}$, writing $\tfrac{3C_0}{V^2}+\tfrac{6C_2^{\frac{1}{2}}}{V^{\frac{7}{2}}} = \tfrac{1}{V^2}(3C_0+6C_2^{\frac{1}{2}}V^{-\frac{3}{2}})$ and using $\e^{\pi V_L}x^{\frac{1}{2}} \leq \e^{\pi V_L}\e^{-\frac{L}{2}} = L^{-2}$,
\begin{align*}
 L\mathfrak{g}(V_L,x) &\leq \frac{L}{V_L}C_{\mathrm{r}}\Big(3C_0+6C_2^{\frac{1}{2}}V_L^{-\frac{3}{2}}+3C_3^{\frac{1}{2}}V_L^{\frac{3}{2}}L^{-2}\Big)^{\frac{1}{2}}\\
 &\leq \mathfrak{a}(L) \ov{\mathrm{def}}{=} \frac{2\pi C_{\mathrm{r}}L}{L-4\log L}\Big(3C_0+6C_2^{\frac{1}{2}}V_L^{-\frac{3}{2}}+\frac{3C_3^{\frac{1}{2}}}{(2\pi)^{\frac{3}{2}}L^{\frac{1}{2}}}\Big)^{\frac{1}{2}} .
\end{align*}
The function $\mathfrak{a}$ depends on $L$ only, and $\mathfrak{a}(L) \to C_\infty$ as $L \to \infty$, since $V_L \to \infty$ and $\tfrac{L}{L-4\log L} \to 1$.

\emph{The modulus $W_k$.} Let $X$ be a $k$-list and $\Phi$ a channel with $\delta(X,\Phi) \leq t$, and put $\varepsilon_{\max} \ov{\mathrm{def}}{=} \max_i\delta_i(X,\Phi)$, so that $\varepsilon_{\max} \leq kt$ by \eqref{eq:delta-max}. Assume that $L_1 \ov{\mathrm{def}}{=} \log\tfrac{1}{kt} \geq 66$. The display above with the uniform prior and $V = V_{L_1}$, the monotonicity of $\mathfrak{g}$ in $x$ and $\xi \to 0^+$ give
\[
 d_{\mathrm{u}}(X,\Phi(X)) \leq \mathfrak{g}(V_{L_1},\varepsilon_{\max}) \leq \frac{\mathfrak{a}(L_1)}{L_1} ,
\]
since $\varepsilon_{\max} \leq kt = \e^{-L_1}$. Hence $W_k(t) \leq \tfrac{\mathfrak{a}(L_1)}{L_1}$ whenever $\log\tfrac{1}{kt} \geq 66$. For fixed $k$, $L_1 = \log\tfrac{1}{t}-\log k$ is equivalent to $\log\tfrac{1}{t}$ as $t \to 0^+$, so that $(\log\tfrac{1}{t})W_k(t) \leq \tfrac{\log(1/t)}{L_1}\mathfrak{a}(L_1) \to C_\infty$, and the first upper limit follows.

\emph{The modulus $W^*_k$.} Let $X$ be a $k$-list and $\Phi$ a channel with $\delta^*(X,\Phi) \leq t$, and assume that $L \ov{\mathrm{def}}{=} \log\tfrac{1}{t} \geq 66$. Let $\omega$ be a prior. Then $\delta^\omega(X,\Phi) \leq t$, and the display above with this prior and $V = V_L$ gives, for every $\xi > 0$, a comparison with $\sum_i\omega_i\epsi_i(h,U) \leq \sum_i\omega_i\mathfrak{g}(V_L,\delta_i^\omega)+\xi$. By the concavity of $\mathfrak{g}(V_L,\cdot)$ (Jensen's inequality for the weights $\omega_i$), the identity $\sum_i\omega_i\delta_i^\omega = \delta^\omega$ and the monotonicity of $\mathfrak{g}(V_L,\cdot)$,
\[
 \inf_{(h,U)}\sum_{i=1}^k\omega_i\epsi_i(h,U) \leq \sum_{i=1}^k\omega_i\mathfrak{g}(V_L,\delta_i^\omega) \leq \mathfrak{g}\big(V_L,\delta^\omega(X,\Phi)\big) \leq \mathfrak{g}(V_L,\e^{-L}) \leq \frac{\mathfrak{a}(L)}{L} .
\]
By Lemma~\ref{lem:separation}, $d_{\mathrm{u}}(X,\Phi(X)) \leq \tfrac{\mathfrak{a}(L)}{L}$. Hence $W^*_k(t) \leq \tfrac{\mathfrak{a}(\log(1/t))}{\log(1/t)}$ for $\log\tfrac{1}{t} \geq 66$, which gives the third upper limit.

\emph{The modulus $\varpi_k$.} If $r(X,\Phi) \leq t$, then $\delta^*(X,\Phi) \leq g_k(\tfrac{t}{2})$ by \eqref{eq:delta-star-bounds}, so that $\varpi_k(t) \leq W^*_k(g_k(\tfrac{t}{2}))$. Put $L_2 \ov{\mathrm{def}}{=} \log\tfrac{1}{g_k(t/2)}$. By item 3 of this remark, $L_2 = \log\tfrac{1}{t}-\log\log\tfrac{1}{t}+\log 2+o(1)$ for fixed $k$, so that $L_2 \geq 66$ for small $t$ and $\tfrac{L_2}{\log(1/t)} \to 1$. Hence $\varpi_k(t) \leq \tfrac{\mathfrak{a}(L_2)}{L_2}$ for small $t$, by the bound for $W^*_k$ applied with $g_k(\tfrac{t}{2}) = \e^{-L_2}$ in place of $t$, and the second upper limit follows.

The gain has two sources. First, the choice $V = \tfrac{1}{4\pi}\log\tfrac{1}{\bar\varepsilon}$ of Lemma~\ref{lem:choice-V} makes the frequency term $V^{-\frac{1}{2}}\e^{\pi V}\bar\varepsilon^{\frac{1}{2}} = V^{-\frac{1}{2}}\e^{-\pi V}$ exponentially small, whereas it only has to be $o(V^{-2})$; this allows $V$ close to $\tfrac{1}{2\pi}\log\tfrac{1}{\bar\varepsilon}$, which gains a factor $2$. Moreover the factor $\sqrt{2}$ produced by the bound $V^{-\frac{1}{2}}\e^{-\pi V} \leq V^{-2}$ in Lemma~\ref{lem:choice-V} becomes $1+o(1)$, the frequency term being $o(V^{-2})$. Second, the term $6C_2^{\frac{1}{2}}V^{-\frac{7}{2}}$, which dominates $C_4$ through the bound $V^{-\frac{7}{2}} \leq V_0^{-\frac{3}{2}}V^{-2}$ (numerically $6C_2^{\frac{1}{2}}V_0^{-\frac{3}{2}} = 12\sqrt{2}V_0^2 \approx 1004$ against $3C_0 \approx 66.8$), is $o(V^{-2})$ as $V \to \infty$. The quotient is
\[
 \frac{C_\infty}{C_\sharp} = \frac{2\pi C_{\mathrm{r}}(3C_0)^{\frac{1}{2}}}{4\pi\sqrt{2}C_{\mathrm{r}}C_4^{\frac{1}{2}}} = \Big(\frac{3C_0}{8C_4}\Big)^{\frac{1}{2}} \approx 0.088 .
\]
By Remark~\ref{rem:round}, item 3, $C_{\mathrm{r}}$, hence $C_\infty$, may moreover be divided by $2\sqrt{\pi}$, which gives the constant $\tfrac{C_\infty}{2\sqrt{\pi}} \approx 446$.

7. Apart from standard facts of linear algebra, of real and complex analysis and of probability theory, the proof of Theorem~\ref{thm:main} uses the following external results: the Kraus and Stinespring representations of channels, the compactness of the set of channels and the data processing inequality \cite[Corollary~2.27, Proposition~2.28 and Theorem~5.35]{Wat}, in Section~\ref{sec:prelim}; the continuity bound of Winter \cite[Lemma~2]{Win16}, through Proposition~\ref{prop:recovery}, part 4, for the modulus $\varpi_k$ only; the Gaussian pairing formula \cite[Corollary~2 and (1.8), pp.~18--19]{MS17}, in the proof of the moment formula \eqref{eq:gue-moments}, which is also \cite[Section~1.10, Lemma~9, pp.~24--25]{MS17}, and hence in Lemma~\ref{lem:moments}; and the Plancherel and Fourier inversion theorems \cite{Rud87}, in Section~\ref{sec:modular}. The universal recovery theorem \cite{JRSWW} enters only Proposition~\ref{prop:recovery}, part 2, which is not used in the proof of Theorem~\ref{thm:main}. In Step 2 of the proof of Theorem~\ref{thm:lower-bound} the return channel is identified with the Petz recovery map \cite{Pet88}, but its properties are verified there directly, and the perfect state transfer of \cite{CDEL} is reproved in Lemma~\ref{lem:chain}.
\end{remark}

For two arbitrary lists, Theorem~\ref{thm:main} and Corollary~\ref{cor:lecam} give the following quantitative comparison of the catalytic unitary distance with the Le Cam distance.

\begin{cor}
\label{cor:lecam-rate}
Let $k \geq 2$. For any two $k$-lists $X$ and $Y$ with $\Delta \ov{\mathrm{def}}{=} \Delta(X,Y) \leq \tfrac{1}{4}$ we have
\[
 \Delta \leq d_{\mathrm{u}}(X,Y) \leq \Delta+\frac{C(1+\log k)}{1+\log\frac{1}{2\Delta}} ,
\]
with the convention that the last fraction is $0$ if $\Delta = 0$, and the numerator $C(1+\log k)$ may be replaced by $C'$ if $2\Delta \leq (\e k)^{-8}$, with the constants of Theorem~\ref{thm:main}. Conversely, for every $0 < t \leq \tfrac{1}{2}$ there exist $k$-lists $X,Y$ with $0 < \Delta(X,Y) \leq t$ and $d_{\mathrm{u}}(X,Y) \geq \tfrac{c}{1+|\log t|}$.
\end{cor}

\begin{proof}
If $\Delta = 0$, then $d_{\mathrm{u}}(X,Y) = 0$ by Corollary~\ref{cor:lecam}. Otherwise the first assertion follows from Corollary~\ref{cor:lecam} and Theorem~\ref{thm:main} applied with $2\Delta \leq \tfrac{1}{2}$ in place of $t$. For the second assertion, let $y \ov{\mathrm{def}}{=} \tfrac{1}{t}$ and $m \ov{\mathrm{def}}{=} m_y$ be as in \eqref{eq:choice-m}, so that $4^{-m} \leq t$ and $8+4\pi(4m-1) \leq (8+12\pi)(1+\log\tfrac{1}{t})$. Let $X$ and $\Gamma$ be the list and the channel of Theorem~\ref{thm:lower-bound} for this $m$, and put $Y \ov{\mathrm{def}}{=} \Gamma(X)$. Then $\mathfrak{d}(X,Y) = 0$, so that $\Delta(X,Y) = \mathfrak{d}(Y,X) = r(X,\Gamma) \leq \tfrac{1}{2}4^{-m} \leq t$ by Theorem~\ref{thm:lower-bound}, part 3, and $d_{\mathrm{u}}(X,Y) \geq \tfrac{1}{8+4\pi(4m-1)} \geq \tfrac{c}{1+|\log t|}$ by part 4. Finally $\Delta(X,Y) > 0$, since otherwise $d_{\mathrm{u}}(X,Y) = 0$ by Corollary~\ref{cor:lecam}.
\end{proof}


\section{Classical lists and the number of labels}
\label{sec:labels}

In this section we complement Theorem~\ref{thm:main} in two directions. First, for classical lists, that is when the input densities commute and the output densities commute, the catalytic distance is bounded by a square root of the Holevo loss, and the exponent $\tfrac{1}{2}$ is optimal (Subsection~\ref{subsec:classical}). Thus the logarithmic modulus of Theorem~\ref{thm:main} is a noncommutative phenomenon: by Theorem~\ref{thm:lower-bound}, two noncommuting faithful densities already suffice to destroy every power rate. Second, we study how the number $k$ of labels enters the moduli (Subsection~\ref{subsec:number-labels}); for $\varpi_k$ the joint order in $k$ and $t$ is determined except in an intermediate regime (Corollary~\ref{cor:regimes} and Question~\ref{quest:joint-order}). The modulus $W_k$ of the Holevo loss of the uniform prior is of order $b(kt)$, uniformly for $k \geq 2$ and $t > 0$. If the Holevo loss is replaced by its supremum over all priors, the modulus is of order $b(t)$ with comparison constants independent of $k$ for $k \geq 2$. On the contrary, the modulus $\varpi_k$ of the recovery error, although of order $b(t)$ for each fixed $k \geq 2$, tends to the trivial value $2$ as $k \to \infty$ at every fixed $t > 0$, already for classical lists and deterministic channels. The examples showing this, built from prefixes of words, are described in Subsection~\ref{subsec:prefix}.

For a finite set $\mathcal{X}$ we denote by $(e_x)_{x \in \mathcal{X}}$ the canonical basis of $\Cbb^{\mathcal{X}}$ and by $e_{xx}$ the corresponding diagonal matrix units. A probability vector $p = (p(x))_{x \in \mathcal{X}}$ is identified with the diagonal density $\sum_{x}p(x)e_{xx}$, and for two probability vectors $p,p'$ on $\mathcal{X}$ we have $\norm{p-p'}_1 = \sum_x|p(x)-p'(x)|$ and $D(p\Vert p') = \sum_{x : p(x) > 0}p(x)\log\tfrac{p(x)}{p'(x)}$ when the support of $p$ is contained in that of $p'$. A stochastic matrix from $\mathcal{X}$ to a finite set $\mathcal{Y}$ is a family $S = (S(y|x))_{x \in \mathcal{X},y \in \mathcal{Y}}$ of nonnegative numbers with $\sum_{y}S(y|x) = 1$ for any $x$. It defines the channel
\begin{equation}
\label{eq:stochastic-channel}
 \Phi_S \co \B(\Cbb^{\mathcal{X}}) \to \B(\Cbb^{\mathcal{Y}}), \quad
 \Phi_S(z) \ov{\mathrm{def}}{=} \sum_{x \in \mathcal{X}}\sum_{y \in \mathcal{Y}}S(y|x)\la e_x,ze_x\ra e_{yy},
\end{equation}
with Kraus operators $S(y|x)^{\frac{1}{2}}e_ye_x^*$, and $\Phi_S(p) = Sp$, where $(Sp)(y) \ov{\mathrm{def}}{=} \sum_xS(y|x)p(x)$. A deterministic map $\phi \co \mathcal{X} \to \mathcal{Y}$ defines the stochastic matrix $S(y|x) \ov{\mathrm{def}}{=} \one_{y = \phi(x)}$, and we write $\Phi_\phi$ for the corresponding channel.

\subsection{Classical lists: a square root rate}
\label{subsec:classical}

We say that a $k$-list $X = (A_1,\ldots,A_k)$ on $H$ is classical if the densities $A_i$ commute pairwise. The following lemma is a fiberwise version of the embezzlement of a single density, Lemma~\ref{lem:sorting}.

\begin{lemma}
\label{lem:fiber}
Let $\mathcal{X},\mathcal{Y}$ be finite sets, let $p_1,\ldots,p_k$ be probability vectors on $\mathcal{X}$ and let $S$ be a stochastic matrix from $\mathcal{X}$ to $\mathcal{Y}$. Put $P_i(x,y) \ov{\mathrm{def}}{=} p_i(x)S(y|x)$ for $(x,y) \in \mathcal{X} \times \mathcal{Y}$. Then the $k$-lists $p \ov{\mathrm{def}}{=} (p_1,\ldots,p_k)$ on $\Cbb^{\mathcal{X}}$ and $P \ov{\mathrm{def}}{=} (P_1,\ldots,P_k)$ on $\Cbb^{\mathcal{X} \times \mathcal{Y}}$ satisfy $d_{\mathrm{u}}(p,P) = 0$.
\end{lemma}

\begin{proof}
Identify $\Cbb^{\mathcal{X} \times \mathcal{Y}}$ with $\Cbb^{\mathcal{X}} \ot \Cbb^{\mathcal{Y}}$, so that $P_i = \sum_xp_i(x)e_{xx} \ot \sigma_x$ with $\sigma_x \ov{\mathrm{def}}{=} \sum_yS(y|x)e_{yy} \in \mathcal{D}(\Cbb^{\mathcal{Y}})$. Fix $y_0 \in \mathcal{Y}$ and let $\iota \co \Cbb^{\mathcal{X}} \to \Cbb^{\mathcal{X}} \ot \Cbb^{\mathcal{Y}}$ be the isometry $e_x \mapsto e_x \ot e_{y_0}$, so that $\iota p_i\iota^* = \sum_xp_i(x)e_{xx} \ot e_{y_0y_0}$. By \eqref{eq:du-isometric} it suffices to show that $d_{\mathrm{u}}((\iota p_i\iota^*)_i,P) = 0$. Let $l \geq 1$ and put $s \ov{\mathrm{def}}{=} \card\mathcal{Y}$. By Lemma~\ref{lem:sorting}, for any $x \in \mathcal{X}$ there is a unitary $W_x$ of $\Cbb^{\mathcal{Y}} \ot \Cbb^l$ with $\norm{W_x(e_{y_0y_0} \ot h_l)W_x^*-\sigma_x \ot h_l}_1 \leq \tfrac{4(s-1)}{H_l}$. The operator $U \ov{\mathrm{def}}{=} \sum_xe_{xx} \ot W_x$ is a unitary of $\Cbb^{\mathcal{X}} \ot \Cbb^{\mathcal{Y}} \ot \Cbb^l$, and
\[
 U\big(\iota p_i\iota^* \ot h_l\big)U^*-P_i \ot h_l = \sum_{x \in \mathcal{X}}p_i(x)e_{xx} \ot\big(W_x(e_{y_0y_0} \ot h_l)W_x^*-\sigma_x \ot h_l\big) .
\]
The trace norm of this block diagonal operator is the sum of the trace norms of its blocks, hence at most $\sum_xp_i(x)\tfrac{4(s-1)}{H_l} = \tfrac{4(s-1)}{H_l}$, for every label $i$. Since $H_l \to \infty$ as $l \to \infty$, the comparisons $(h_l,U)$ show that $d_{\mathrm{u}}((\iota p_i\iota^*)_i,P) = 0$.
\end{proof}

\begin{prop}
\label{prop:classical}
Let $X = (A_1,\ldots,A_k)$ be a classical $k$-list on $H$ and let $\Phi \co \B(H) \to \B(K)$ be a channel such that the list $\Phi(X)$ is also classical. Then
\[
 d_{\mathrm{u}}\big(X,\Phi(X)\big) \leq \max_{1 \leq i \leq k}\big(2\delta_i(X,\Phi)\big)^{\frac{1}{2}} \leq \big(2k\delta(X,\Phi)\big)^{\frac{1}{2}} .
\]
\end{prop}

\begin{proof}
\emph{Step 1: reduction to probability vectors.} Since the $A_i$ commute pairwise, there is an orthonormal basis $(\xi_x)_{x \in \mathcal{X}}$ of $H$, indexed by a finite set $\mathcal{X}$, in which all the $A_i$ are diagonal: $A_i = \sum_xp_i(x)\xi_x\xi_x^*$ for probability vectors $p_i$ on $\mathcal{X}$. Similarly there is an orthonormal basis $(\zeta_y)_{y \in \mathcal{Y}}$ of $K$ with $A'_i = \sum_yq_i(y)\zeta_y\zeta_y^*$. Put
\[
 S(y|x) \ov{\mathrm{def}}{=} \la\zeta_y,\Phi(\xi_x\xi_x^*)\zeta_y\ra \quad (x \in \mathcal{X},\quad y \in \mathcal{Y}) .
\]
These numbers are nonnegative since $\Phi(\xi_x\xi_x^*) \geq 0$, and $\sum_yS(y|x) = \Tr\Phi(\xi_x\xi_x^*) = 1$. Moreover
\[
 q_i(y) = \la\zeta_y,A'_i\zeta_y\ra = \sum_xp_i(x)\la\zeta_y,\Phi(\xi_x\xi_x^*)\zeta_y\ra = (Sp_i)(y) .
\]
Let $p \ov{\mathrm{def}}{=} (p_1,\ldots,p_k)$ and $q \ov{\mathrm{def}}{=} (q_1,\ldots,q_k)$, regarded as lists of diagonal densities on $\Cbb^{\mathcal{X}}$ and $\Cbb^{\mathcal{Y}}$. The unitaries $\Cbb^{\mathcal{X}} \to H$, $e_x \mapsto \xi_x$, and $\Cbb^{\mathcal{Y}} \to K$, $e_y \mapsto \zeta_y$, carry $p$ onto $X$ and $q$ onto $\Phi(X)$, so that $d_{\mathrm{u}}(X,\Phi(X)) = d_{\mathrm{u}}(p,q)$ by \eqref{eq:du-isometric}. The relative entropy is unitarily invariant and reduces to the classical one for diagonal densities, and the means are carried onto each other. Hence $\delta_i(X,\Phi) = D(p_i\Vert\bar p)-D(q_i\Vert\bar q)$, where $\bar p \ov{\mathrm{def}}{=} \tfrac{1}{k}\sum_ip_i$ and $\bar q \ov{\mathrm{def}}{=} \tfrac{1}{k}\sum_iq_i = S\bar p$. Thus it suffices to prove the proposition for the lists $p$, $q = Sp$ and the channel $\Phi_S$.

\emph{Step 2: two lifts.} On $\mathcal{X} \times \mathcal{Y}$ define the probability vectors
\[
 P_i(x,y) \ov{\mathrm{def}}{=} p_i(x)S(y|x), \quad \bar P(x,y) \ov{\mathrm{def}}{=} \bar p(x)S(y|x) = \frac{1}{k}\sum_{i=1}^kP_i(x,y) .
\]
The marginals of $P_i$ are $p_i$ on $\mathcal{X}$ and $q_i$ on $\mathcal{Y}$. Fix a probability vector $\pi_0$ on $\mathcal{X}$ and define the posterior stochastic matrix from $\mathcal{Y}$ to $\mathcal{X}$
\[
 \pi(x|y) \ov{\mathrm{def}}{=} \frac{\bar P(x,y)}{\bar q(y)} \quad\text{if } \bar q(y) > 0, \qquad \pi(x|y) \ov{\mathrm{def}}{=} \pi_0(x) \quad\text{if } \bar q(y) = 0,
\]
which satisfies $\sum_x\pi(x|y) = 1$ since $\sum_x\bar P(x,y) = \bar q(y)$. Put
\[
 Q_i(x,y) \ov{\mathrm{def}}{=} q_i(y)\pi(x|y) .
\]
The $\mathcal{Y}$-marginal of $Q_i$ is $q_i$.

We claim that
\begin{equation}
\label{eq:lifts-zero}
 d_{\mathrm{u}}(p,P) = 0 \quad\text{and}\quad d_{\mathrm{u}}(Q,q) = 0 ,
\end{equation}
where $P \ov{\mathrm{def}}{=} (P_1,\ldots,P_k)$ and $Q \ov{\mathrm{def}}{=} (Q_1,\ldots,Q_k)$. The first equality is Lemma~\ref{lem:fiber}. For the second one, apply Lemma~\ref{lem:fiber} to the probability vectors $q_i$ on $\mathcal{Y}$ and to the stochastic matrix $\pi$ from $\mathcal{Y}$ to $\mathcal{X}$, and identify $\Cbb^{\mathcal{Y} \times \mathcal{X}}$ with $\Cbb^{\mathcal{X} \times \mathcal{Y}}$ by the unitary $e_{(y,x)} \mapsto e_{(x,y)}$; this gives $d_{\mathrm{u}}(q,Q) = 0$ by \eqref{eq:du-isometric}, and $d_{\mathrm{u}}$ is symmetric by Lemma~\ref{lem:qtriangle}.

\emph{Step 3: the chain rule.} We claim that $D(P_i\Vert Q_i) = \delta_i(X,\Phi)$ for any $i$. First, if $P_i(x,y) > 0$, then $p_i(x) > 0$ and $S(y|x) > 0$, hence $\bar p(x) \geq \tfrac{1}{k}p_i(x) > 0$, $\bar q(y) \geq \bar p(x)S(y|x) > 0$, $q_i(y) \geq p_i(x)S(y|x) > 0$ and $\pi(x|y) = \tfrac{\bar p(x)S(y|x)}{\bar q(y)} > 0$. Thus $Q_i(x,y) > 0$, the support of $P_i$ is contained in that of $Q_i$, and for such $(x,y)$
\[
 \log\frac{P_i(x,y)}{Q_i(x,y)} = \log\frac{p_i(x)S(y|x)\bar q(y)}{q_i(y)\bar p(x)S(y|x)} = \log\frac{p_i(x)}{\bar p(x)}-\log\frac{q_i(y)}{\bar q(y)} .
\]
Multiplying by $P_i(x,y)$, summing over the support of $P_i$ and using that the marginals of $P_i$ are $p_i$ and $q_i$, we obtain
\[
 D(P_i\Vert Q_i) = \sum_{x : p_i(x) > 0}p_i(x)\log\frac{p_i(x)}{\bar p(x)}-\sum_{y : q_i(y) > 0}q_i(y)\log\frac{q_i(y)}{\bar q(y)} = D(p_i\Vert\bar p)-D(q_i\Vert\bar q) = \delta_i(X,\Phi) .
\]

\emph{Step 4: conclusion.} By Pinsker's inequality \cite[Theorem~5.15 p.~263]{Wat}, stated there with the logarithm to the base two, we have $\norm{P_i-Q_i}_1 \leq (2D(P_i\Vert Q_i))^{\frac{1}{2}} = (2\delta_i(X,\Phi))^{\frac{1}{2}}$ with our natural logarithm. Indeed the base-two relative entropy is $D(P_i\Vert Q_i)/\log 2$, so multiplication by $2\log 2$ in the squared estimate gives $2D(P_i\Vert Q_i)$. The lists $P$ and $Q$ live on the same space $\Cbb^{\mathcal{X} \times \mathcal{Y}}$, so that the comparison $(1,I)$ gives $d_{\mathrm{u}}(P,Q) \leq \max_i\norm{P_i-Q_i}_1$. The triangle inequality of Lemma~\ref{lem:qtriangle} and \eqref{eq:lifts-zero} give
\[
 d_{\mathrm{u}}(p,q) \leq d_{\mathrm{u}}(p,P)+d_{\mathrm{u}}(P,Q)+d_{\mathrm{u}}(Q,q) \leq \max_{1 \leq i \leq k}\big(2\delta_i(X,\Phi)\big)^{\frac{1}{2}} .
\]
The second inequality of the proposition follows from \eqref{eq:delta-max}.
\end{proof}

\begin{remark}
\label{rem:classical}
\normalfont
1. The proof shows where commutativity is used. After the lifts, the input and the output become two lists $P$ and $Q$ on the same space which are close in trace norm label by label, and the catalyst is only needed to pass between equivalent experiments, through \eqref{eq:lifts-zero}. In the quantum case there is in general no analogous pair of lifts satisfying both \eqref{eq:lifts-zero} and the label-wise Pinsker bound of Step 4. Otherwise the very same triangle inequality would give the square root estimate for every quantum experiment, and Theorem~\ref{thm:lower-bound} shows that the square root rate fails in general, already for two noncommuting labels. Explicitly, let $X$ be the $2$-list and $\Gamma$ the pinching of Theorem~\ref{thm:lower-bound} with $k = 2$ and $m = 8$, so that $n = 32$. By part 2 of that theorem and \eqref{eq:delta-max}, $\max_{i = 1,2}\delta_i(X,\Gamma) \leq 2\delta(X,\Gamma) \leq 2\cdot\tfrac{4^{-8}}{16} = \tfrac{4^{-8}}{8}$, hence
\[
 \max_{i = 1,2}\big(2\delta_i(X,\Gamma)\big)^{\frac{1}{2}} \leq \Big(\frac{4^{-8}}{4}\Big)^{\frac{1}{2}} = \frac{2^{-8}}{2} = \frac{1}{512} ,
\]
whereas part 4 gives $d_{\mathrm{u}}(X,\Gamma(X)) \geq \tfrac{1}{8+4\pi\cdot 31} = \tfrac{1}{8+124\pi} > \tfrac{1}{398} > \tfrac{1}{512}$, since $124\pi < 389.6$. Thus for this pair no lists $P$ and $Q$ on a common space can satisfy $d_{\mathrm{u}}(X,P) = d_{\mathrm{u}}(Q,\Gamma(X)) = 0$ and $\norm{P_i-Q_i}_1 \leq (2\delta_i(X,\Gamma))^{\frac{1}{2}}$ for $i = 1,2$, since the triangle inequality of Lemma~\ref{lem:qtriangle} and the comparison $(1,I)$ would then give $d_{\mathrm{u}}(X,\Gamma(X)) \leq \tfrac{1}{512}$. The same holds for every $m \geq 8$: for general $m$ the same computation gives $\max_{i = 1,2}(2\delta_i(X,\Gamma))^{\frac{1}{2}} \leq (4 \cdot \tfrac{4^{-m}}{16})^{\frac{1}{2}} = 2^{-m-1}$, and $2^{m+1} > 8+4\pi(4m-1)$ for $m \geq 8$, because this holds for $m = 8$ ($512 > 8+124\pi$) and, when $m$ increases by one, the left-hand side increases by $2^{m+1} \geq 512$ while the right-hand side increases by $16\pi < 51$. For $1 \leq m \leq 7$ these constants give no contradiction, since then $2^{m+1} < 8+4\pi(4m-1)$, for instance $256 < 8+108\pi$ for $m = 7$.

2. The lists $p$ and $P$ in Step 2 are equivalent but have different spectra in general, so that the vanishing of $d_{\mathrm{u}}(p,P)$ can genuinely require catalysts of unbounded dimension, and the infimum need not be attained. For example take $\mathcal{X}$ to be a singleton and $S$ uniform on two points. For a finite density $h$ of rank $r \geq 1$, the two tensor products have ranks $r$ and $2r$. They cannot be unitarily conjugate even after padding. For any fixed bound on the auxiliary dimension the minimum is attained by compactness of the density matrices and the unitary groups at each of the finitely many sizes, so this minimum is positive. The proof of Proposition~\ref{prop:classical} only uses the embezzlement of single densities through Lemma~\ref{lem:fiber}, and it is independent of the upper bound of Section~\ref{sec:main}.
\end{remark}

The next example shows that the exponent $\tfrac{1}{2}$ in Proposition~\ref{prop:classical} cannot be improved, already for two labels.

\begin{prop}
\label{prop:bernoulli}
Let $0 < x < \tfrac{1}{2}$ and $k \geq 2$. Consider the classical $k$-list $X_x = (A_1,\ldots,A_k)$ on $\Cbb^2$ given by $A_1 \ov{\mathrm{def}}{=} \diag(\tfrac{1}{2}+x,\tfrac{1}{2}-x)$, $A_2 \ov{\mathrm{def}}{=} \diag(\tfrac{1}{2}-x,\tfrac{1}{2}+x)$ and $A_i \ov{\mathrm{def}}{=} \tfrac{1}{2}I_2$ for $3 \leq i \leq k$, and the replacement channel $\Phi_0 \co \M_2 \to \M_2$, $\Phi_0(z) \ov{\mathrm{def}}{=} \Tr(z)\tfrac{1}{2}I_2$. Then
\[
 d_{\mathrm{u}}\big(X_x,\Phi_0(X_x)\big) = r(X_x,\Phi_0) = 2x
\]
and
\[
 \frac{4x^2}{k} \leq \delta(X_x,\Phi_0) = \frac{2}{k}\Big(\log 2-h_2\Big(\frac{1}{2}+x\Big)\Big) \leq \frac{4x^2}{k(1-4x^2)} .
\]
Consequently $d_{\mathrm{u}}(X_x,\Phi_0(X_x)) \geq (1-4x^2)^{\frac{1}{2}}(k\delta(X_x,\Phi_0))^{\frac{1}{2}}$.
\end{prop}

\begin{proof}
The mean of the list is $\tfrac{1}{2}I_2$ and all outputs are equal to $\tfrac{1}{2}I_2$. For a probability vector $u$ on two points, $D(u\Vert(\tfrac{1}{2},\tfrac{1}{2})) = \log 2-h_2(u_1)$, and $h_2(\tfrac{1}{2}-x) = h_2(\tfrac{1}{2}+x)$. Hence $\delta_1 = \delta_2 = \log 2-h_2(\tfrac{1}{2}+x)$, $\delta_i = 0$ for $i \geq 3$, and $\delta(X_x,\Phi_0) = \tfrac{2}{k}(\log 2-h_2(\tfrac{1}{2}+x))$. Writing $\log(\tfrac{1}{2} \pm x) = \log(1 \pm 2x)-\log 2$ in the definition of $h_2$, we obtain
\[
 \log 2-h_2\Big(\frac{1}{2}+x\Big) = \frac{1}{2}\big((1+2x)\log(1+2x)+(1-2x)\log(1-2x)\big) = \sum_{l \geq 1}\frac{(2x)^{2l}}{2l(2l-1)},
\]
where the last equality follows from the expansion $(1+u)\log(1+u) = u+\sum_{j \geq 2}\tfrac{(-1)^j}{j(j-1)}u^j$, $|u| < 1$, used in the proof of Theorem~\ref{thm:lower-bound}, applied to $u = \pm2x$: the odd terms cancel. All terms are positive, the first one is $2x^2$, and $\tfrac{1}{2l(2l-1)} \leq \tfrac{1}{2}$ gives the upper bound $\tfrac{1}{2}\sum_{l \geq 1}(4x^2)^l = \tfrac{2x^2}{1-4x^2}$. Multiplying by $\tfrac{2}{k}$ gives the asserted bounds for $\delta(X_x,\Phi_0)$.

The comparison $(1,I)$ gives $d_{\mathrm{u}}(X_x,\Phi_0(X_x)) \leq \max_i\norm{A_i-\tfrac{1}{2}I_2}_1 = 2x$. Conversely, let $(h,U)$ be any comparison, with errors $\epsi_i \ov{\mathrm{def}}{=} \epsi_i(h,U)$. Since the outputs of the labels $1$ and $2$ coincide,
\[
 U\big((A_1-A_2) \ot h\big)U^* = \big(U(A_1 \ot h)U^*-\tfrac{1}{2}I_2 \ot h\big)-\big(U(A_2 \ot h)U^*-\tfrac{1}{2}I_2 \ot h\big),
\]
and the trace norm of the left-hand side is $\norm{A_1-A_2}_1 = 4x$. Hence $4x \leq \epsi_1+\epsi_2 \leq 2\max_i\epsi_i$, and $d_{\mathrm{u}}(X_x,\Phi_0(X_x)) \geq 2x$. In the same way, for any channel $\Psi \co \M_2 \to \M_2$ we have $4x = \norm{A_1-A_2}_1 \leq \norm{\Psi(\tfrac{1}{2}I_2)-A_1}_1+\norm{\Psi(\tfrac{1}{2}I_2)-A_2}_1$, so that $r(X_x,\Phi_0) \geq 2x$, and the identity channel gives $r(X_x,\Phi_0) \leq 2x$. Finally $k\delta(X_x,\Phi_0) \leq \tfrac{4x^2}{1-4x^2}$ gives the last inequality.
\end{proof}

For a classical list and a channel whose outputs commute, Proposition~\ref{prop:classical} and Proposition~\ref{prop:bernoulli} determine the modulus of the Holevo loss up to absolute constants. Let $W^{\mathrm{cl}}_k(t)$ be defined as $W_k(t)$ in Definition~\ref{defi:moduli}, the supremum running only over the classical $k$-lists $X$ and the channels $\Phi$ for which $\Phi(X)$ is classical.

\begin{cor}
\label{cor:classical-moduli}
For every integer $k \geq 2$ and every $0 \leq t \leq \tfrac{1}{3k}$ we have
\[
 \Big(\frac{3kt}{4}\Big)^{\frac{1}{2}} \leq W^{\mathrm{cl}}_k(t) \leq (2kt)^{\frac{1}{2}} .
\]
Thus, on classical data, the modulus of the Holevo loss is of order $(kt)^{\frac{1}{2}}$ with absolute constants, whereas on general data it is of order $b(kt)$ by Theorem~\ref{thm:labels} below.
\end{cor}

\begin{proof}
The upper bound is Proposition~\ref{prop:classical}, since $\delta(X,\Phi) \leq t$ gives $(2k\delta(X,\Phi))^{\frac{1}{2}} \leq (2kt)^{\frac{1}{2}}$. For the lower bound we may assume $t > 0$. Put $x \ov{\mathrm{def}}{=} (\tfrac{3kt}{16})^{\frac{1}{2}}$. Since $kt \leq \tfrac{1}{3}$, we have $0 < x \leq \tfrac{1}{4}$ and $1-4x^2 \geq \tfrac{3}{4}$. Proposition~\ref{prop:bernoulli} gives $\delta(X_x,\Phi_0) \leq \tfrac{4x^2}{k(1-4x^2)} \leq \tfrac{16x^2}{3k} = t$ and $d_{\mathrm{u}}(X_x,\Phi_0(X_x)) = 2x = (\tfrac{3kt}{4})^{\frac{1}{2}}$. The list $X_x$ is classical and so is its image, which proves the lower bound.
\end{proof}

\subsection{Prefix experiments}
\label{subsec:prefix}

We now describe classical experiments with many labels for which the recovery error is small while the catalytic distance is close to its maximal value $2$. Fix integers $q \geq 2$ and $m \geq 1$, and let $\Sigma_q \ov{\mathrm{def}}{=} \{0,1,\ldots,q-1\}$. For $0 \leq j \leq 2m$ we denote by $\Sigma_q^j$ the set of words of length $j$ over $\Sigma_q$ ($\Sigma_q^0$ contains only the empty word), by $|z|$ the length of a word $z$, and for a word $a$ of length $2m$ and $0 \leq j \leq 2m$ by $a_{\leq j}$ its prefix of length $j$. For a word $z$ of length at most $2m$ the cylinder of $z$ is
\[
 \mathcal{C}(z) \ov{\mathrm{def}}{=} \big\{a \in \Sigma_q^{2m} : a_{\leq|z|} = z\big\}, \quad \card\mathcal{C}(z) = q^{2m-|z|} .
\]
The labels are the words $a \in \Sigma_q^{2m}$, so that $k = q^{2m}$. Let
\[
 \mathcal{X} \ov{\mathrm{def}}{=} \bigsqcup_{j=1}^m\Sigma_q^{2j}, \quad \mathcal{Y} \ov{\mathrm{def}}{=} \bigsqcup_{j=1}^m\Sigma_q^{2j-1}
\]
be the finite sets of words of even length between $2$ and $2m$, and of odd length between $1$ and $2m-1$, respectively. For a label $a$ define the probability vectors
\begin{equation}
\label{eq:prefix-laws}
 p_a \ov{\mathrm{def}}{=} \frac{1}{m}\sum_{j=1}^m\one_{\{a_{\leq 2j}\}} \quad\text{on } \mathcal{X}, \qquad
 q_a \ov{\mathrm{def}}{=} \frac{1}{m}\sum_{j=1}^m\one_{\{a_{\leq 2j-1}\}} \quad\text{on } \mathcal{Y} .
\end{equation}
In words, the input reveals a prefix of $a$ of uniformly random even length, the length being observed. Let $\phi \co \mathcal{X} \to \mathcal{Y}$ be the map which deletes the last letter of a word. Then $\phi(a_{\leq 2j}) = a_{\leq 2j-1}$, so that the channel $\Phi_\phi$ of \eqref{eq:stochastic-channel} satisfies $\Phi_\phi(p_a) = q_a$. We denote by $X_{q,m} \ov{\mathrm{def}}{=} (p_a)_{a \in \Sigma_q^{2m}}$ this classical list, the labels being ordered in any fixed way.

\begin{prop}
\label{prop:prefix}
Let $q \geq 2$ and $m \geq 1$ be integers and put $k \ov{\mathrm{def}}{=} q^{2m}$. The classical $k$-list $X_{q,m}$ and the deterministic channel $\Phi_\phi$ satisfy the following.
\begin{enumerate}
\item $\delta_a(X_{q,m},\Phi_\phi) = \log q$ for every label $a$; in particular $\delta(X_{q,m},\Phi_\phi) = \log q$.
\item $r(X_{q,m},\Phi_\phi) \leq \tfrac{2}{m}$.
\item For every comparison $(h,U)$ of $X_{q,m}$ with $\Phi_\phi(X_{q,m})$ we have
\[
 \frac{1}{k}\sum_{a \in \Sigma_q^{2m}}\epsi_a(h,U) \geq 2-\frac{2}{\sqrt{q}} .
\]
In particular $d_{\mathrm{u}}(X_{q,m},\Phi_\phi(X_{q,m})) \geq 2-\tfrac{2}{\sqrt{q}}$.
\end{enumerate}
\end{prop}

\begin{proof}
1. For $1 \leq j \leq m$ and $z \in \Sigma_q^{2j}$, the mean $\bar p \ov{\mathrm{def}}{=} \tfrac{1}{k}\sum_ap_a$ satisfies $\bar p(z) = \tfrac{1}{k}\cdot\tfrac{1}{m}\card\mathcal{C}(z) = \tfrac{q^{-2j}}{m}$, since $p_a(z) = \tfrac{1}{m}$ if $a \in \mathcal{C}(z)$ and $p_a(z) = 0$ otherwise. In the same way $\bar q(y) = \tfrac{q^{-(2j-1)}}{m}$ for $y \in \Sigma_q^{2j-1}$. Hence
\[
 D(p_a\Vert\bar p) = \sum_{j=1}^m\frac{1}{m}\log\frac{1/m}{q^{-2j}/m} = \frac{\log q}{m}\sum_{j=1}^m2j,
 \quad
 D(q_a\Vert\bar q) = \frac{\log q}{m}\sum_{j=1}^m(2j-1),
\]
and $\delta_a(X_{q,m},\Phi_\phi) = D(p_a\Vert\bar p)-D(q_a\Vert\bar q) = \log q$.

2. Fix the word $x_0 \ov{\mathrm{def}}{=} 00 \in \Sigma_q^2 \subset \mathcal{X}$ and let $\psi \co \mathcal{Y} \to \mathcal{X}$ be the map which deletes the last letter of words of length at least $3$ and sends every word of length $1$ to $x_0$. For a word of length $2j-1 \geq 3$, deleting its last letter gives a word of length $2j-2 \in \{2,\ldots,2m-2\}$, so that $\psi$ takes values in $\mathcal{X}$. We have
\[
 \Phi_\psi(q_a) = \frac{1}{m}\Big(\one_{\{x_0\}}+\sum_{j=2}^m\one_{\{a_{\leq 2j-2}\}}\Big) = \frac{1}{m}\Big(\one_{\{x_0\}}+\sum_{j=1}^{m-1}\one_{\{a_{\leq 2j}\}}\Big),
\]
hence $\Phi_\psi(q_a)-p_a = \tfrac{1}{m}(\one_{\{x_0\}}-\one_{\{a_{\leq 2m}\}})$ and $\norm{\Phi_\psi(q_a)-p_a}_1 \leq \tfrac{2}{m}$ for every label $a$.

3. Let $(h,U)$ be a comparison, with $h \in \mathcal{D}(\Cbb^{a_0})$. If $V$ is a unitary of $\Cbb^{a_0}$, then $(VhV^*,(I \ot V)U(I \ot V^*))$ is a comparison with the same errors, since $(I \ot V)(z \ot h)(I \ot V^*) = z \ot VhV^*$. Hence we may assume that $h = \sum_{c=1}^{a_0}h_ce_{cc}$ is diagonal. Put $n_0 \ov{\mathrm{def}}{=} \max(\card\mathcal{X},\card\mathcal{Y}) = \card\mathcal{X}$, identify $\mathcal{X}$ and $\mathcal{Y}$ with initial segments of $\{1,\ldots,n_0\}$ as in Definition~\ref{defi:du}, and let $\mathcal{G} \ov{\mathrm{def}}{=} \{1,\ldots,n_0\} \times \{1,\ldots,a_0\}$ index the product basis $g_\zeta \ov{\mathrm{def}}{=} e_z \ot e_c$, $\zeta = (z,c)$, of $\Cbb^{n_0} \ot \Cbb^{a_0}$. In this basis $p_a \ot h$ and $q_a \ot h$ are diagonal with diagonal entries
\[
 \alpha_a(\zeta) \ov{\mathrm{def}}{=} p_a(z)h_c, \quad \beta_a(\zeta) \ov{\mathrm{def}}{=} q_a(z)h_c,
\]
with the convention $p_a(z) = 0$ if $z \notin \mathcal{X}$ and $q_a(z) = 0$ if $z \notin \mathcal{Y}$. Put $u_{\eta\zeta} \ov{\mathrm{def}}{=} |\la g_\eta,Ug_\zeta\ra|^2$ for $\zeta,\eta \in \mathcal{G}$. Since $U$ is unitary, $\sum_\eta u_{\eta\zeta} = \norm{Ug_\zeta}^2 = 1$ and $\sum_\zeta u_{\eta\zeta} = \norm{U^*g_\eta}^2 = 1$.

Fix a label $a$ and put $P_a \ov{\mathrm{def}}{=} U(p_a \ot h)U^*$ and $Q_a \ov{\mathrm{def}}{=} q_a \ot h$, two densities. Then $P_a^{\frac{1}{2}} = \sum_\zeta\alpha_a(\zeta)^{\frac{1}{2}}Ug_\zeta g_\zeta^*U^*$ and $Q_a^{\frac{1}{2}} = \sum_\eta\beta_a(\eta)^{\frac{1}{2}}g_\eta g_\eta^*$, so that
\[
 \Tr\big(P_a^{\frac{1}{2}}Q_a^{\frac{1}{2}}\big) = \sum_{\zeta,\eta \in \mathcal{G}}\alpha_a(\zeta)^{\frac{1}{2}}\beta_a(\eta)^{\frac{1}{2}}u_{\eta\zeta} .
\]
For $\zeta,\eta \in \mathcal{G}$ consider the vectors $v_\zeta \ov{\mathrm{def}}{=} (\alpha_a(\zeta)^{\frac{1}{2}})_{a}$ and $w_\eta \ov{\mathrm{def}}{=} (\beta_a(\eta)^{\frac{1}{2}})_{a}$ of $\R^{\Sigma_q^{2m}}$. Summing over the labels gives
\begin{equation}
\label{eq:prefix-overlap}
 \sum_{a}\Tr\big(P_a^{\frac{1}{2}}Q_a^{\frac{1}{2}}\big) = \sum_{\zeta,\eta}u_{\eta\zeta}\la v_\zeta,w_\eta\ra .
\end{equation}
We claim that $\la v_\zeta,w_\eta\ra \leq q^{-\frac{1}{2}}\norm{v_\zeta}\norm{w_\eta}$ for all $\zeta,\eta$. If $v_\zeta = 0$ or $w_\eta = 0$ there is nothing to prove. Otherwise $\zeta = (z,c)$ with $z \in \mathcal{X}$ and $\eta = (y,c')$ with $y \in \mathcal{Y}$, and by \eqref{eq:prefix-laws}
\[
 v_\zeta = \Big(\frac{h_c}{m}\Big)^{\frac{1}{2}}\one_{\mathcal{C}(z)}, \quad w_\eta = \Big(\frac{h_{c'}}{m}\Big)^{\frac{1}{2}}\one_{\mathcal{C}(y)} .
\]
Thus it suffices to show that $\card(\mathcal{C}(z) \cap \mathcal{C}(y)) \leq q^{-\frac{1}{2}}(\card\mathcal{C}(z)\card\mathcal{C}(y))^{\frac{1}{2}}$. If the intersection is empty there is nothing to prove. Otherwise there is a word $a$ with $a_{\leq|z|} = z$ and $a_{\leq|y|} = y$, so that the shorter of the two words $z,y$ is a prefix of the longer one. Their lengths are different, since $|z|$ is even and $|y|$ is odd. If $|z| < |y|$, then $\mathcal{C}(y) \subset \mathcal{C}(z)$ and $\card\mathcal{C}(y) = q^{2m-|y|} \leq q^{-1}\card\mathcal{C}(z)$, hence
\[
 \card\big(\mathcal{C}(z) \cap \mathcal{C}(y)\big) = \card\mathcal{C}(y) = \big(\card\mathcal{C}(y)\big)^{\frac{1}{2}}\big(\card\mathcal{C}(y)\big)^{\frac{1}{2}} \leq q^{-\frac{1}{2}}\big(\card\mathcal{C}(z)\card\mathcal{C}(y)\big)^{\frac{1}{2}} .
\]
If $|y| < |z|$, then $\mathcal{C}(z) \subset \mathcal{C}(y)$ and $\card\mathcal{C}(z)/\card\mathcal{C}(y) = q^{|y|-|z|} \leq 1/q$. Multiplying by $\card\mathcal{C}(z)\card\mathcal{C}(y)$ and taking square roots gives the same estimate. This proves the claim. By \eqref{eq:prefix-overlap}, the claim and the Cauchy--Schwarz inequality for the weights $u_{\eta\zeta} \geq 0$,
\begin{align*}
 \sum_{a}\Tr\big(P_a^{\frac{1}{2}}Q_a^{\frac{1}{2}}\big)
 &\leq q^{-\frac{1}{2}}\Big(\sum_{\zeta,\eta}u_{\eta\zeta}\norm{v_\zeta}^2\Big)^{\frac{1}{2}}\Big(\sum_{\zeta,\eta}u_{\eta\zeta}\norm{w_\eta}^2\Big)^{\frac{1}{2}}
 \\ 
 &= q^{-\frac{1}{2}}\Big(\sum_{\zeta}\norm{v_\zeta}^2\Big)^{\frac{1}{2}}\Big(\sum_{\eta}\norm{w_\eta}^2\Big)^{\frac{1}{2}},
\end{align*}
by the two identities for the sums of the $u_{\eta\zeta}$. Finally $\sum_\zeta\norm{v_\zeta}^2 = \sum_a\sum_\zeta\alpha_a(\zeta) = \sum_a\Tr(p_a \ot h) = k$ and similarly $\sum_\eta\norm{w_\eta}^2 = k$. Hence $\sum_a\Tr(P_a^{\frac{1}{2}}Q_a^{\frac{1}{2}}) \leq \tfrac{k}{\sqrt{q}}$. By \eqref{eq:affinity-bound} in Lemma~\ref{lem:powers-stormer}, $\epsi_a(h,U) = \norm{P_a-Q_a}_1 \geq 2-2\Tr(P_a^{\frac{1}{2}}Q_a^{\frac{1}{2}})$, and averaging over the $k$ labels gives the assertion. Since the maximum of the errors is at least their average, the last assertion follows.
\end{proof}

\begin{remark}
\label{rem:prefix}
\normalfont
1. In the language of statistics, each observation reveals a prefix of the label of random even length, and the channel forgets the last letter. The return channel $\Phi_\psi$ forgets one more letter, and the contributions from lengths $3,5,\ldots,2m-1$ reproduce precisely the input terms of lengths $2,4,\ldots,2m-2$. The remaining mass $1/m$ is placed at $x_0$ instead of the full word. This accounts for a deficit and a possible excess and explains the error bound $\tfrac{2}{m}$. On the other hand, under the uniform law on labels an observation of length $j$ leaves the conditional entropy $(2m-j)\log q$ on the label, that is it carries the information $j\log q$ about it, and the channel reduces this information by $\log q$ for every label. A common unitary must transform the even cylinders $\mathcal{C}(z)$, $|z|$ even, into the odd cylinders $\mathcal{C}(y)$, $|y|$ odd, simultaneously for all labels, and the two families are incompatible: the normalized overlap of an even and an odd cylinder is at most $q^{-\frac{1}{2}}$. The catalyst cannot help, since the argument only involves the doubly stochastic matrix $(u_{\eta\zeta})$ attached to the diagonalized catalyst.

2. For $m = 1$ the list $X_{q,1}$ consists of the $q^2$ point masses at the words $a \in \Sigma_q^2$, and $\Phi_\phi$ forgets the second letter. In this case part 2 is vacuous, since it only asserts $r \leq 2$, but parts 1 and 3 already show that the Holevo loss $\log q$ is compatible with a catalytic distance at least $2-\tfrac{2}{\sqrt{q}}$, close to the maximum. For $m = 1$ the overlap argument of part 3 is in fact not needed, since the recovery error itself is close to its maximal value. Indeed, let $\Psi \co \B(\Cbb^{\Sigma_q}) \to \B(\Cbb^{\Sigma_q^2})$ be a channel and put $\rho_b \ov{\mathrm{def}}{=} \Psi(e_{bb})$ for $b \in \Sigma_q$. For a density $\rho$ and a unit vector $e$, the selfadjoint operator $ee^*-\rho$ has trace zero, so that its trace norm is twice the trace of its positive part, which is at least $\la e,(ee^*-\rho)e\ra = 1-\la e,\rho e\ra$; hence $\norm{\rho-ee^*}_1 \geq 2(1-\la e,\rho e\ra)$. For the label $a = (b,c)$ we have $q_a = e_{bb}$ and $p_a = e_{aa}$, and we obtain $\norm{\Psi(q_a)-p_a}_1 = \norm{\rho_b-e_{aa}}_1 \geq 2(1-\la e_{(b,c)},\rho_be_{(b,c)}\ra)$. Since $\sum_{c \in \Sigma_q}\la e_{(b,c)},\rho_be_{(b,c)}\ra \leq \Tr\rho_b = 1$, averaging over the $q^2$ labels gives
\[
 \frac{1}{q^2}\sum_{a \in \Sigma_q^2}\norm{\Psi(q_a)-p_a}_1 \geq \frac{1}{q^2}\sum_{b \in \Sigma_q}2\Big(q-\sum_{c \in \Sigma_q}\la e_{(b,c)},\rho_be_{(b,c)}\ra\Big) \geq \frac{2q(q-1)}{q^2} = 2-\frac{2}{q} .
\]
In particular $r(X_{q,1},\Phi_\phi) \geq 2-\tfrac{2}{q}$, since the maximum of the errors is at least their average. Equality holds for the channel $\Psi = \Phi_S$ of \eqref{eq:stochastic-channel} given by the stochastic matrix $S((b,c)|b') \ov{\mathrm{def}}{=} \tfrac{1}{q}\one_{b = b'}$, for which $\Psi(e_{bb}) = \tfrac{1}{q}\sum_ce_{(b,c)(b,c)}$ and whose error is $(1-\tfrac{1}{q})+(q-1)\tfrac{1}{q} = 2-\tfrac{2}{q}$ for every label. By Proposition~\ref{prop:basic}, part 1, every comparison $(h,U)$ yields a channel $\Psi$ with $\norm{\Psi(q_a)-p_a}_1 \leq \epsi_a(h,U)$ for every label, so that the average of the errors of every comparison is at least $2-\tfrac{2}{q}$, and $d_{\mathrm{u}}(X_{q,1},\Phi_\phi(X_{q,1})) \geq 2-\tfrac{2}{q} > 2-\tfrac{2}{\sqrt{q}}$. Part 3 is needed for $m \geq 2$, where the recovery error is at most $\tfrac{2}{m}$.

3. The sets $\mathcal{X}$ and $\mathcal{Y}$ have $\sum_{j=1}^mq^{2j}$ and $\sum_{j=1}^mq^{2j-1}$ elements respectively. For $q = 2$ and $1 \leq m \leq 3$, and for $(q,m) \in \{(3,1),(3,2),(4,2)\}$, the overlap bound for cylinders, the value $\log q$ of the Holevo loss and the bound $\tfrac{2}{m}$ for the recovery error have also been checked by exhaustive enumeration.
\end{remark}

In Proposition~\ref{prop:prefix} the bound $\tfrac{2}{m}$ for the recovery error is at most $t$ only if $m \geq \tfrac{2}{t}$, which requires $k = q^{2m} \geq 4^{2/t}$ labels. To obtain examples with fewer labels, we mix the prefix experiments with a common state. Let $\star$ be a point outside $\mathcal{X}$ and $\mathcal{Y}$, put $\mathcal{X}_\star \ov{\mathrm{def}}{=} \mathcal{X} \sqcup \{\star\}$ and $\mathcal{Y}_\star \ov{\mathrm{def}}{=} \mathcal{Y} \sqcup \{\star\}$, and for $0 < \lambda \leq 1$ and a label $a$ define the probability vectors
\begin{equation}
\label{eq:mixed-prefix-laws}
 p_a^\lambda \ov{\mathrm{def}}{=} \lambda p_a+(1-\lambda)\one_{\{\star\}} \quad\text{on } \mathcal{X}_\star, \qquad
 q_a^\lambda \ov{\mathrm{def}}{=} \lambda q_a+(1-\lambda)\one_{\{\star\}} \quad\text{on } \mathcal{Y}_\star .
\end{equation}
Let $\phi_\star \co \mathcal{X}_\star \to \mathcal{Y}_\star$ extend $\phi$ by $\phi_\star(\star) \ov{\mathrm{def}}{=} \star$. Then $\Phi_{\phi_\star}(p_a^\lambda) = q_a^\lambda$. We denote by $X_{q,m}^\lambda \ov{\mathrm{def}}{=} (p_a^\lambda)_{a \in \Sigma_q^{2m}}$ this classical list.

\begin{prop}
\label{prop:mixed-prefix}
Let $q \geq 2$ and $m \geq 1$ be integers, let $0 < \lambda \leq 1$ and put $k \ov{\mathrm{def}}{=} q^{2m}$. Then $r(X_{q,m}^\lambda,\Phi_{\phi_\star}) \leq \tfrac{2\lambda}{m}$, and every comparison $(h,U)$ of $X_{q,m}^\lambda$ with $\Phi_{\phi_\star}(X_{q,m}^\lambda)$ satisfies
\[
 \frac{1}{k}\sum_{a \in \Sigma_q^{2m}}\epsi_a(h,U) \geq 2\lambda\Big(1-\frac{1}{\sqrt{q}}\Big) .
\]
In particular $d_{\mathrm{u}}(X_{q,m}^\lambda,\Phi_{\phi_\star}(X_{q,m}^\lambda)) \geq 2\lambda(1-\tfrac{1}{\sqrt{q}})$.
\end{prop}

\begin{proof}
Let $\psi_\star \co \mathcal{Y}_\star \to \mathcal{X}_\star$ extend the map $\psi$ of the proof of Proposition~\ref{prop:prefix} by $\psi_\star(\star) \ov{\mathrm{def}}{=} \star$. Since $\Phi_\psi(q_a)$ is supported in $\mathcal{X}$, we have $\Phi_{\psi_\star}(q_a^\lambda)-p_a^\lambda = \lambda(\Phi_\psi(q_a)-p_a)$, whose trace norm is at most $\tfrac{2\lambda}{m}$ by part 2 of Proposition~\ref{prop:prefix}. This proves the bound for the recovery error.

For the second assertion we follow part 3 of the proof of Proposition~\ref{prop:prefix}, whose notation we keep, with $\mathcal{X}_\star$ and $\mathcal{Y}_\star$ in place of $\mathcal{X}$ and $\mathcal{Y}$. In particular the common size of Definition~\ref{defi:du} is now computed from $\mathcal{X}_\star$ and $\mathcal{Y}_\star$: since $\card\mathcal{X}_\star = \card\mathcal{X}+1 > \card\mathcal{Y}+1 = \card\mathcal{Y}_\star$, it is
\[
 n_0 \ov{\mathrm{def}}{=} \max(\card\mathcal{X}_\star,\card\mathcal{Y}_\star) = \card\mathcal{X}+1 = 1+\sum_{j=1}^mq^{2j} .
\]
We identify $\mathcal{X}_\star$ with $\{1,\ldots,n_0\}$ and $\mathcal{Y}_\star$ with the initial segment $\{1,\ldots,\card\mathcal{Y}+1\}$ of $\{1,\ldots,n_0\}$; the remaining $n_0-\card\mathcal{Y}-1$ output coordinates are padding coordinates, at which every output density $q_a^\lambda \ot h$ vanishes, and we put $q^\lambda_a(y) \ov{\mathrm{def}}{=} 0$ at these coordinates $y$. After the reduction to a diagonal catalyst explained in the next sentence, $h = \sum_ch_ce_{cc}$ is diagonal, the coordinates of $\mathcal{X}_\star$ and of $\mathcal{Y}_\star$ are identified with initial segments of $\{1,\ldots,n_0\}$, $\alpha_a(\zeta) = p^\lambda_a(z)h_c$ and $\beta_a(\eta) = q^\lambda_a(y)h_{c'}$ for $\zeta = (z,c)$ and $\eta = (y,c')$, $u_{\eta\zeta} = |\la g_\eta,Ug_\zeta\ra|^2$, and $v_\zeta$, $w_\eta$ are the vectors of square roots indexed by the labels, so that \eqref{eq:prefix-overlap} holds. In detail, as in the proof of Proposition~\ref{prop:prefix}, conjugating with $I \ot V$ for a unitary $V$ of $\Cbb^{a_0}$ reduces the proof to a diagonal $h = \sum_{c=1}^{a_0}h_ce_{cc}$; the index set is $\mathcal{G} = \{1,\ldots,n_0\} \times \{1,\ldots,a_0\}$, with $g_\zeta = e_z \ot e_c$ for $\zeta = (z,c) \in \mathcal{G}$, so that $\sum_\eta u_{\eta\zeta} = \sum_\zeta u_{\eta\zeta} = 1$; and with $P_a \ov{\mathrm{def}}{=} U(p_a^\lambda \ot h)U^*$, $Q_a \ov{\mathrm{def}}{=} q_a^\lambda \ot h$, $v_\zeta = (\alpha_a(\zeta)^{\frac{1}{2}})_a$ and $w_\eta = (\beta_a(\eta)^{\frac{1}{2}})_a$, the computation leading to \eqref{eq:prefix-overlap} applies verbatim, since it only uses that $p_a^\lambda \ot h$ and $q_a^\lambda \ot h$ are diagonal in the basis $(g_\zeta)$ with diagonal entries $\alpha_a$ and $\beta_a$:
\[
 \sum_{a}\Tr\big(P_a^{\frac{1}{2}}Q_a^{\frac{1}{2}}\big) = \sum_{\zeta,\eta \in \mathcal{G}}u_{\eta\zeta}\la v_\zeta,w_\eta\ra .
\]
Let $\mathcal{G}^{\mathrm{in}}_\star$ be the set of the indices $\zeta = (z,c)$ for which $z$ is the coordinate of $\star \in \mathcal{X}_\star$, and $\mathcal{G}^{\mathrm{out}}_\star$ the set of the indices $\eta = (y,c')$ for which $y$ is the coordinate of $\star \in \mathcal{Y}_\star$. Thus, if $z_\star \in \{1,\ldots,n_0\}$ is the coordinate of $\star \in \mathcal{X}_\star$ and $y_\star \in \{1,\ldots,\card\mathcal{Y}+1\}$ that of $\star \in \mathcal{Y}_\star$, then $\mathcal{G}^{\mathrm{in}}_\star = \{z_\star\} \times \{1,\ldots,a_0\}$ and $\mathcal{G}^{\mathrm{out}}_\star = \{y_\star\} \times \{1,\ldots,a_0\}$. Denote by $\one$ the vector of $\R^{\Sigma_q^{2m}}$ whose entries are all equal to one, that is the indicator of the cylinder of the empty word. By \eqref{eq:mixed-prefix-laws}, for $z \in \mathcal{X}$ and $y \in \mathcal{Y}$,
\begin{align*}
 v_{(z,c)} &= \Big(\frac{\lambda h_c}{m}\Big)^{\frac{1}{2}}\one_{\mathcal{C}(z)}, & v_{(\star,c)} &= \big((1-\lambda)h_c\big)^{\frac{1}{2}}\one, \\
 w_{(y,c')} &= \Big(\frac{\lambda h_{c'}}{m}\Big)^{\frac{1}{2}}\one_{\mathcal{C}(y)}, & w_{(\star,c')} &= \big((1-\lambda)h_{c'}\big)^{\frac{1}{2}}\one,
\end{align*}
and the vectors attached to the padding coordinates vanish.

We claim that $\la v_\zeta,w_\eta\ra \leq q^{-\frac{1}{2}}\norm{v_\zeta}\norm{w_\eta}$ unless $\zeta \in \mathcal{G}^{\mathrm{in}}_\star$ and $\eta \in \mathcal{G}^{\mathrm{out}}_\star$. For $z \in \mathcal{X}$ and $y \in \mathcal{Y}$ this is the claim of the proof of Proposition~\ref{prop:prefix}. For $z \in \mathcal{X}$ and the vector $\one$ we have $\la\one_{\mathcal{C}(z)},\one\ra = \card\mathcal{C}(z) = q^{-\frac{|z|}{2}}(\card\mathcal{C}(z) \cdot k)^{\frac{1}{2}}$, since $\card\mathcal{C}(z) = q^{-|z|}k$, and $q^{-\frac{|z|}{2}} \leq q^{-1}$ since $|z| \geq 2$. In the same way $\la\one,\one_{\mathcal{C}(y)}\ra = q^{-\frac{|y|}{2}}(k\card\mathcal{C}(y))^{\frac{1}{2}}$ with $q^{-\frac{|y|}{2}} \leq q^{-\frac{1}{2}}$ since $|y| \geq 1$. This proves the claim. For the remaining pairs we use $\la v_\zeta,w_\eta\ra \leq \norm{v_\zeta}\norm{w_\eta}$.

Put
\[
 S_{\mathrm{tot}} \ov{\mathrm{def}}{=} \sum_{\zeta,\eta}u_{\eta\zeta}\norm{v_\zeta}\norm{w_\eta}, \quad
 S_\star \ov{\mathrm{def}}{=} \sum_{\zeta \in \mathcal{G}^{\mathrm{in}}_\star}\sum_{\eta \in \mathcal{G}^{\mathrm{out}}_\star}u_{\eta\zeta}\norm{v_\zeta}\norm{w_\eta} .
\]
As in the proof of Proposition~\ref{prop:prefix}, the Cauchy--Schwarz inequality and the double stochasticity of $(u_{\eta\zeta})$ give $S_{\mathrm{tot}} \leq k$. For the restricted sum, apply Cauchy--Schwarz to the two arrays with entries $\sqrt{u_{\eta\zeta}}\norm{v_\zeta}$ and $\sqrt{u_{\eta\zeta}}\norm{w_\eta}$ on $\mathcal{G}^{\mathrm{in}}_\star \times \mathcal{G}^{\mathrm{out}}_\star$. In this case the row and column sums may be strictly less than one. Thus, using $\sum_{\eta \in \mathcal{G}^{\mathrm{out}}_\star}u_{\eta\zeta} \leq 1$ and $\sum_{\zeta \in \mathcal{G}^{\mathrm{in}}_\star}u_{\eta\zeta} \leq 1$,
\[
 S_\star \leq \Big(\sum_{\zeta \in \mathcal{G}^{\mathrm{in}}_\star}\norm{v_\zeta}^2\Big)^{\frac{1}{2}}\Big(\sum_{\eta \in \mathcal{G}^{\mathrm{out}}_\star}\norm{w_\eta}^2\Big)^{\frac{1}{2}} = (1-\lambda)k,
\]
since $\sum_{\zeta \in \mathcal{G}^{\mathrm{in}}_\star}\norm{v_\zeta}^2 = \sum_c(1-\lambda)h_c\norm{\one}^2 = (1-\lambda)k$ and similarly at the output. By \eqref{eq:prefix-overlap} and the claim,
\[
 \sum_a\Tr\big(P_a^{\frac{1}{2}}Q_a^{\frac{1}{2}}\big) \leq q^{-\frac{1}{2}}(S_{\mathrm{tot}}-S_\star)+S_\star = q^{-\frac{1}{2}}S_{\mathrm{tot}}+(1-q^{-\frac{1}{2}})S_\star \leq k\Big(q^{-\frac{1}{2}}+(1-q^{-\frac{1}{2}})(1-\lambda)\Big) .
\]
By \eqref{eq:affinity-bound}, the average of the errors is at least $2-2q^{-\frac{1}{2}}-2(1-q^{-\frac{1}{2}})(1-\lambda) = 2\lambda(1-q^{-\frac{1}{2}})$.
\end{proof}

For $\lambda = 1$ the point $\star$ carries no mass, and we recover parts 2 and 3 of Proposition~\ref{prop:prefix}. For $q = 2$ and $1 \leq m \leq 3$, and for $(q,m) \in \{(3,1),(3,2),(4,2)\}$, for $\lambda \in \{10^{-3},\tfrac{2}{5},1\}$ and the diagonal catalyst $\diag(\tfrac{3}{10},0,\tfrac{7}{10})$, which has rank two and a zero eigenvalue, the bound for $\sum_a\Tr(P_a^{\frac{1}{2}}Q_a^{\frac{1}{2}})$ has also been checked numerically by maximizing the left-hand side over all doubly stochastic matrices $(u_{\eta\zeta})$. By the Birkhoff--von Neumann theorem the maximum of this linear function of $(u_{\eta\zeta})$ is attained at a permutation matrix, so that this is a linear assignment problem. These computations are floating point evaluations and are not used in the proof.


\subsection{How the number of labels enters}
\label{subsec:number-labels}

The upper bounds of Section~\ref{sec:main} are proved for an arbitrary prior. To exploit this, we introduce the worst Holevo loss over all priors. For a $k$-list $X$ on $H$ and a channel $\Phi \co \B(H) \to \B(K)$ put
\begin{equation}
\label{eq:delta-star}
 \delta^*(X,\Phi) \ov{\mathrm{def}}{=} \sup_\omega\delta^\omega(X,\Phi),
\end{equation}
the supremum running over all priors $\omega$, that is over all probability vectors with positive entries. By Proposition~\ref{prop:recovery}, part 4, and since $g_k$ is increasing, we have
\begin{equation}
\label{eq:delta-star-bounds}
 \delta(X,\Phi) \leq \delta^*(X,\Phi) \leq g_k\Big(\frac{r(X,\Phi)}{2}\Big) .
\end{equation}
By Proposition~\ref{prop:recovery}, part 3, $\delta^*(X,\Phi)$ is the supremum of the conditional mutual informations $I(L:E|K)$ between the label and the environment of a Stinespring dilation of $\Phi$, given the output, over all ways of choosing the label at random. Here a probability vector $\omega$ with zero entries is allowed, the Holevo loss being computed after discarding the labels of weight zero, as explained after Definition~\ref{defi:experiment}; this does not change the supremum. Indeed, with the notation of Proposition~\ref{prop:recovery}, part 3, the state $\Omega^\omega = \sum_i\omega_ie_{ii} \ot VA_iV^*$ depends continuously and affinely on $\omega$ in the closed simplex of probability vectors, and so do its marginals on $L \ot K$, $K \ot E$ and $K$. Since the von Neumann entropy is continuous on the densities of a fixed finite-dimensional space, $\omega \mapsto I(L:E|K)_{\Omega^\omega}$ is continuous on the closed simplex. If $\omega$ has zero entries, let $\mathcal{I}_\omega \ov{\mathrm{def}}{=} \{i : \omega_i > 0\}$; the operator $\Omega^\omega$ is supported in $(\sum_{i \in \mathcal{I}_\omega}e_{ii}) \ot I_{K \ot E}$, the entropies of $\Omega^\omega$ and of its marginals are those of the corresponding state built from the list $(A_i)_{i \in \mathcal{I}_\omega}$ and the prior $(\omega_i)_{i \in \mathcal{I}_\omega}$, and part 3 of Proposition~\ref{prop:recovery} applied to that list shows that $I(L:E|K)_{\Omega^\omega}$ is the Holevo loss of the list obtained by discarding the labels of weight zero. Hence the Holevo loss of a boundary point of the simplex is the limit of the Holevo losses of priors converging to it, and the supremum over all probability vectors equals $\delta^*(X,\Phi)$. In the same way as in Definition~\ref{defi:moduli}, we put for $t \geq 0$
\[
 W^*_k(t) \ov{\mathrm{def}}{=} \sup\big\{d_{\mathrm{u}}(X,\Phi(X)) : \delta^*(X,\Phi) \leq t\big\},
\]
the supremum running over all sizes, all $k$-lists and all channels.

The first lemma reduces a simultaneous estimate to estimates of averaged errors. It is a minimax principle, which rests on the convexity of the set of error vectors of comparisons.

\begin{lemma}
\label{lem:separation}
Let $X$ and $Y$ be $k$-lists on $H$ and $K$. Then
\[
 d_{\mathrm{u}}(X,Y) = \sup_\omega\inf_{(h,U)}\sum_{i=1}^k\omega_i\epsi_i(h,U),
\]
where the supremum runs over all priors $\omega$ and the infimum over all comparisons $(h,U)$ of $X$ with $Y$.
\end{lemma}

\begin{proof}
Denote the right-hand side by $\beta$. Since $\sum_i\omega_i\epsi_i(h,U) \leq \max_i\epsi_i(h,U)$, we have $\beta \leq d_{\mathrm{u}}(X,Y)$. We prove the converse inequality. By \eqref{eq:du-isometric} we may assume that the lists have sizes $n$ and $n'$ and that all comparisons are taken in the size $n_0 = \max(n,n')$.

\emph{Step 1: convexity.} Let $\mathcal{A} \subset [0,2]^k$ be the set of the error vectors $(\epsi_1(h,U),\ldots,\epsi_k(h,U))$ of all comparisons. We claim that $\mathcal{A}$ is convex. Let $(h_1,U_1)$ and $(h_2,U_2)$ be comparisons, with $h_j \in \mathcal{D}(\Cbb^{a_j})$ and $U_j$ a unitary of $\Cbb^{n_0} \ot \Cbb^{a_j}$, and let $0 \leq \theta \leq 1$. Identify $\Cbb^{a_1+a_2}$ with $\Cbb^{a_1} \oplus \Cbb^{a_2}$, so that $\Cbb^{n_0} \ot \Cbb^{a_1+a_2} = (\Cbb^{n_0} \ot \Cbb^{a_1}) \oplus (\Cbb^{n_0} \ot \Cbb^{a_2})$, and put $h \ov{\mathrm{def}}{=} \theta h_1 \oplus (1-\theta)h_2$, a density, and $U \ov{\mathrm{def}}{=} U_1 \oplus U_2$, a unitary. For any $i$, $z \ot h = \theta(z \ot h_1) \oplus (1-\theta)(z \ot h_2)$ for $z \in \M_{n_0}$, hence
\[
 U(X_i \ot h)U^*-Y_i \ot h = \theta\big(U_1(X_i \ot h_1)U_1^*-Y_i \ot h_1\big) \oplus (1-\theta)\big(U_2(X_i \ot h_2)U_2^*-Y_i \ot h_2\big) .
\]
The trace norm of a block diagonal operator is the sum of the trace norms of its blocks, so that $\epsi_i(h,U) = \theta\epsi_i(h_1,U_1)+(1-\theta)\epsi_i(h_2,U_2)$ for any $i$. This proves the claim. Let $\mathcal{K}$ be the closure of $\mathcal{A}$, a compact convex subset of $[0,2]^k$.

\emph{Step 2: extension to all probability vectors.} For a probability vector $\omega$, possibly with zero entries, put $\varphi(\omega) \ov{\mathrm{def}}{=} \min_{x \in \mathcal{K}}\sum_i\omega_ix_i = \inf_{x \in \mathcal{A}}\sum_i\omega_ix_i$. Since $|\sum_i\omega_ix_i-\sum_i\omega'_ix_i| \leq 2\sum_i|\omega_i-\omega'_i|$ for $x \in [0,2]^k$, the function $\varphi$ is $2$-Lipschitz for the $\ell^1$-norm on the simplex of probability vectors. Since the priors are dense in this simplex, $\varphi(\omega) \leq \beta$ for every probability vector $\omega$.

\emph{Step 3: separation.} Consider the closed convex set $\mathcal{B} \ov{\mathrm{def}}{=} \{z \in \R^k : z_i \leq \beta \text{ for } 1 \leq i \leq k\}$. Suppose that $\mathcal{K} \cap \mathcal{B} = \emptyset$. We separate them strictly by a hyperplane, by the following elementary argument. Write $\la\cdot,\cdot\ra$ and $|\cdot|$ for the Euclidean inner product and norm of $\R^k$. The function $x \mapsto \inf_{z \in \mathcal{B}}|x-z|$ is continuous, hence attains its minimum on the compact set $\mathcal{K}$ at some $x_0$, and the infimum over the closed set $\mathcal{B}$ is attained at some $z_0$. Put $y \ov{\mathrm{def}}{=} x_0-z_0 \neq 0$. For $x \in \mathcal{K}$ and $0 < \lambda \leq 1$, convexity gives $x_0+\lambda(x-x_0) \in \mathcal{K}$, hence $|x_0+\lambda(x-x_0)-z_0|^2 \geq |y|^2$, that is $2\lambda\la y,x-x_0\ra+\lambda^2|x-x_0|^2 \geq 0$, and letting $\lambda \to 0^+$ gives $\la y,x\ra \geq \la y,x_0\ra$. For $z \in \mathcal{B}$, $z_0+\lambda(z-z_0) \in \mathcal{B}$, so $|y-\lambda(z-z_0)|^2 \geq |y|^2$. After division by $\lambda$ we get $-2\la y,z-z_0\ra+\lambda|z-z_0|^2 \geq 0$, hence $\la y,z\ra \leq \la y,z_0\ra$ as $\lambda \to 0^+$. Put $\gamma_1 \ov{\mathrm{def}}{=} \la y,x_0\ra$ and $\gamma_2 \ov{\mathrm{def}}{=} \la y,z_0\ra = \gamma_1-|y|^2 < \gamma_1$. Thus $\sum_iy_ix_i \geq \gamma_1$ for $x \in \mathcal{K}$ and $\sum_iy_iz_i \leq \gamma_2$ for $z \in \mathcal{B}$. Applying the second inequality to $z = (\beta,\ldots,\beta)-se_i$ with $s \to +\infty$, where $e_i$ is the $i$-th unit vector, gives $y_i \geq 0$ for any $i$. Since $y \neq 0$, $\omega \ov{\mathrm{def}}{=} (\sum_jy_j)^{-1}y$ is a probability vector. Applying the second inequality to $z = (\beta,\ldots,\beta)$ we obtain $\beta\sum_jy_j \leq \gamma_2$, hence
\[
 \varphi(\omega) \geq \frac{\gamma_1}{\sum_jy_j} > \frac{\gamma_2}{\sum_jy_j} \geq \beta,
\]
which contradicts Step 2. Hence there is $x \in \mathcal{K}$ with $x_i \leq \beta$ for any $i$. For every $\eta > 0$ there is a comparison whose error vector is at distance at most $\eta$ from $x$ in the maximum norm, so that $d_{\mathrm{u}}(X,Y) \leq \beta+\eta$. Letting $\eta \to 0$ proves $d_{\mathrm{u}}(X,Y) \leq \beta$.
\end{proof}

The second lemma shows that repeating labels changes neither the worst-prior loss nor the maximal recovery error nor the catalytic distance.

\begin{lemma}
\label{lem:repeat}
Let $X = (A_1,\ldots,A_k)$ be a $k$-list on $H$, let $\Phi \co \B(H) \to \B(K)$ be a channel, let $\tilde k \geq k$ and let $\sigma \co \{1,\ldots,\tilde k\} \to \{1,\ldots,k\}$ be a surjection. Put $\tilde X \ov{\mathrm{def}}{=} (A_{\sigma(1)},\ldots,A_{\sigma(\tilde k)})$. Then $\delta^*(\tilde X,\Phi) = \delta^*(X,\Phi)$, $r(\tilde X,\Phi) = r(X,\Phi)$ and $d_{\mathrm{u}}(\tilde X,\Phi(\tilde X)) = d_{\mathrm{u}}(X,\Phi(X))$. Consequently $W^*_k$ and $\varpi_k$ are nondecreasing functions of $k$.
\end{lemma}

\begin{proof}
For a prior $\tilde\omega$ on $\{1,\ldots,\tilde k\}$ put $\omega_i \ov{\mathrm{def}}{=} \sum_{j \in \sigma^{-1}(i)}\tilde\omega_j$, a prior on $\{1,\ldots,k\}$ since $\sigma$ is surjective. Then $\sum_j\tilde\omega_jA_{\sigma(j)} = B_\omega$, so that the component of the Holevo loss of $\tilde X$ at the label $j$ is $\delta_{\sigma(j)}^\omega(X,\Phi)$, and
\[
 \delta^{\tilde\omega}(\tilde X,\Phi) = \sum_{j=1}^{\tilde k}\tilde\omega_j\delta^\omega_{\sigma(j)}(X,\Phi) = \sum_{i=1}^k\omega_i\delta^\omega_i(X,\Phi) = \delta^\omega(X,\Phi) .
\]
Every prior $\omega$ on $\{1,\ldots,k\}$ arises in this way, for instance from $\tilde\omega_j \ov{\mathrm{def}}{=} \omega_{\sigma(j)}/\card\sigma^{-1}(\sigma(j))$. Hence the two suprema defining $\delta^*$ coincide. The recovery errors and the errors of comparisons of $\tilde X$ are those of $X$, repeated according to $\sigma$, so that their maxima coincide. Finally, given a $k$-list and a channel, repeating the last label gives a $(k+1)$-list with the same $\delta^*$, $r$ and $d_{\mathrm{u}}$. Thus every value entering the supremum defining $W^*_k(t)$ or $\varpi_k(t)$ also enters the supremum defining $W^*_{k+1}(t)$ or $\varpi_{k+1}(t)$.
\end{proof}

Repeating selected labels can change the mean and the Holevo loss $\delta$ of the uniform prior. There is nevertheless a monotonicity argument for $W_k$, using copies of the mean instead of repeated labels. We now state the main result of this section. Let $C_*$ be the absolute constant of Corollary~\ref{cor:upper-prior} and Theorem~\ref{thm:upper-bound}.

\begin{thm}
\label{thm:labels}
Let $k \geq 2$ be an integer.
\begin{enumerate}
\item For every $t > 0$,
\[
 \frac{b(t)}{16+24\pi} \leq W^*_k(t) \leq C_*b(t) .
\]
In particular $\sup_{k \geq 2}W^*_k(t) \leq C_*b(t)$ tends to zero as $t \to 0^+$.
\item For every $t > 0$,
\[
 \frac{b(kt)}{8+12\pi} \leq W_k(t) \leq C_*b(kt) .
\]
For integers $l \geq k$ we also have
\[
W_l\Big(\frac{k}{l}t\Big) \geq W_k(t) ,
\quad \text{hence} \quad W_l(t) \geq W_k(t) .
\]
\item For every $t > 0$,
\[
 \frac{b(t)}{8+12\pi} \leq \varpi_k(t) \leq C_*b\Big(g_k\Big(\frac{t}{2}\Big)\Big) .
\]
\item For every $t > 0$ we have $\lim_{k \to \infty}W_k(t) = \lim_{k \to \infty}\varpi_k(t) = 2$, and $\varpi_k(t)$ is nondecreasing in $k$. These limits are already approached along classical lists and deterministic channels.
\item Let $(k_j)_{j \geq 1}$ be integers with $k_j \geq 2$ and $(t_j)_{j \geq 1}$ positive numbers. Then $W_{k_j}(t_j) \to 0$ if and only if $k_jt_j \to 0$. If $t_j \to 0$ and $t_j\log k_j \to 0$, then $\varpi_{k_j}(t_j) \to 0$; the hypothesis $t_j \to 0$ is implied by $t_j\log k_j \to 0$, since $t_j \leq \tfrac{t_j\log k_j}{\log 2}$ for $k_j \geq 2$, so that $t_j\log k_j \to 0$ suffices. For $k_j \ov{\mathrm{def}}{=} 4^j$ and $t_j \ov{\mathrm{def}}{=} \tfrac{2}{j}$ we have $t_j\log k_j = 4\log 2$ for every $j$, whereas $\varpi_{k_j}(t_j) \geq 2-\sqrt{2}$ for every $j$. Thus $t_j \to 0$ alone does not suffice.
\end{enumerate}
\end{thm}

\begin{proof}
1. \emph{Upper bound.} Let $X$ be a $k$-list and $\Phi$ a channel with $\delta^*(X,\Phi) \leq t$. For every prior $\omega$ we have $\delta^\omega(X,\Phi) \leq t$, and Corollary~\ref{cor:upper-prior} gives $\inf_{(h,U)}\sum_i\omega_i\epsi_i(h,U) \leq C_*b(\delta^\omega(X,\Phi)) \leq C_*b(t)$, since $b$ is nondecreasing. Lemma~\ref{lem:separation} gives $d_{\mathrm{u}}(X,\Phi(X)) \leq C_*b(t)$.

\emph{Lower bound.} Put $m \ov{\mathrm{def}}{=} \max(1,\lceil\tfrac{\log(1/t)}{\log 2}\rceil)$, so that $2^{-m} \leq t$ (if $t \geq \tfrac{1}{2}$ this holds with $m = 1$, and otherwise $2^m \geq \tfrac{1}{t}$) and $m \leq 1+\tfrac{\log_+(1/t)}{\log 2}$. Let $X_2 = (B+\Theta,B-\Theta)$ be the $2$-list of Theorem~\ref{thm:lower-bound} with $k = 2$ and this $m$, and $\Gamma$ the pinching. By \eqref{eq:delta-star-bounds} and Theorem~\ref{thm:lower-bound}, part 3, $\delta^*(X_2,\Gamma) \leq g_2(s)$ with $s \ov{\mathrm{def}}{=} 4^{-m-1} \leq \tfrac{1}{16}$. Using $(1+s)\log(1+s) \leq (1+s)s \leq \tfrac{17}{16}s$ and $\log\tfrac{1}{s} = (m+1)\log 4 \leq 2(m+1) \leq 2 \cdot 2^m$, we get
\begin{align*}
 g_2(s) &= s\log 2+(1+s)\log(1+s)+s\log\frac{1}{s} \leq s\Big(\log 2+\frac{17}{16}+2\cdot2^m\Big) \\
 &\leq s\big(2+2 \cdot 2^m\big) \leq 4 \cdot 2^ms = 2^{-m} \leq t .
\end{align*}
Let $X$ be the $k$-list obtained from $X_2$ by repeating the label $2$. By Lemma~\ref{lem:repeat}, $\delta^*(X,\Gamma) = \delta^*(X_2,\Gamma) \leq t$, and by Theorem~\ref{thm:lower-bound}, part 4, $d_{\mathrm{u}}(X,\Gamma(X)) = d_{\mathrm{u}}(X_2,\Gamma(X_2)) \geq (8+4\pi(4m-1))^{-1}$. Now $4m-1 \leq 3+\tfrac{4}{\log 2}\log_+\tfrac{1}{t}$, so that
\[
 8+4\pi(4m-1) \leq 8+12\pi+\frac{16\pi}{\log 2}\log_+\frac{1}{t} \leq (16+24\pi)\Big(1+\log_+\frac{1}{t}\Big),
\]
since $\tfrac{16\pi}{\log 2} < 73 < 16+24\pi$. This gives $W^*_k(t) \geq \tfrac{b(t)}{16+24\pi}$.

2. The lower bound is Corollary~\ref{cor:lower-moduli}. For the upper bound, if $\delta(X,\Phi) \leq t$, then $\max_i\delta_i(X,\Phi) \leq kt$ by \eqref{eq:delta-max}, and Theorem~\ref{thm:upper-bound} gives $d_{\mathrm{u}}(X,\Phi(X)) \leq C_*b(kt)$.

Let $l \geq k$ and form $X^{[l]}$ by appending $l-k$ copies of $B = k^{-1}\sum_{i=1}^k A_i$ to $X$. Its uniform mean is $(kB+(l-k)B)/l = B$ and its output mean is $\Phi(B)$. The original losses are unchanged and each added loss is zero. Consequently
\[
\delta(X^{[l]},\Phi) = \frac{1}{l}\Big(\sum_{i=1}^k\delta_i(X,\Phi)+(l-k)0\Big) = \frac{k}{l}\delta(X,\Phi).
\]
For a fixed comparison $(h,U)$ the additional errors, if any, are all equal to
\begin{align*}
\bnorm{U(B \ot h)U^*-\Phi(B)\ot h}_1
&= \Bnorm{\frac{1}{k}\sum_{i=1}^k\big(U(A_i \ot h)U^*-\Phi(A_i)\ot h\big)}_1\\
&\leq \frac{1}{k}\sum_{i=1}^k\epsi_i(h,U) \leq \max_{1 \leq i \leq k}\epsi_i(h,U).
\end{align*}
The comparison spaces are unchanged. Taking first the maximum and then the infimum gives exactly the same distance. Every admissible value for $W_k(t)$ therefore contributes to $W_l(kt/l)$. Taking the supremum and using monotonicity in the tolerance proves both inequalities.

3. The lower bound is Corollary~\ref{cor:lower-moduli}. If $r(X,\Phi) \leq t$, then \eqref{eq:delta-star-bounds} gives $\delta^*(X,\Phi) \leq g_k(\tfrac{t}{2})$, and part 1 gives $d_{\mathrm{u}}(X,\Phi(X)) \leq C_*b(g_k(\tfrac{t}{2}))$.

4. All the moduli are at most $2$. Let $t > 0$ and $q \geq 2$. Choose an integer $m \geq \tfrac{2}{t}$. By Proposition~\ref{prop:prefix}, the classical list $X_{q,m}$ with $q^{2m}$ labels and the deterministic channel $\Phi_\phi$ satisfy $r(X_{q,m},\Phi_\phi) \leq \tfrac{2}{m} \leq t$ and $d_{\mathrm{u}}(X_{q,m},\Phi_\phi(X_{q,m})) \geq 2-\tfrac{2}{\sqrt{q}}$. Hence $\varpi_{q^{2m}}(t) \geq 2-\tfrac{2}{\sqrt{q}}$. By Lemma~\ref{lem:repeat}, $\varpi_k(t)$ is nondecreasing in $k$, so that $\varpi_k(t) \geq 2-\tfrac{2}{\sqrt{q}}$ for $k \geq q^{2m}$. Since $q$ is arbitrary, $\lim_{k \to \infty}\varpi_k(t) = 2$.

For $W_k$, fix $q \geq 2$, let $k_0 \ov{\mathrm{def}}{=} q^2$, and consider the list $X_{q,1} = (p_a)_{a \in \Sigma_q^2}$ of Proposition~\ref{prop:prefix} with $m = 1$, its mean $\bar p$ and the channel $\Phi_\phi$. For $k \geq k_0$ let $\tilde X$ be the $k$-list obtained by appending $k-k_0$ copies of $\bar p$ to $X_{q,1}$. Its mean is $\tfrac{1}{k}(k_0\bar p+(k-k_0)\bar p) = \bar p$, so that the components of its Holevo loss at the original labels are those of $X_{q,1}$, equal to $\log q$, whereas the components at the appended labels are $D(\bar p\Vert\bar p)-D(\Phi_\phi(\bar p)\Vert\Phi_\phi(\bar p)) = 0$. Hence $\delta(\tilde X,\Phi_\phi) = \tfrac{k_0\log q}{k}$. Any comparison of $\tilde X$ with $\Phi_\phi(\tilde X)$ is a comparison of $X_{q,1}$ with $\Phi_\phi(X_{q,1})$, whose maximal error over the original labels is at least $2-\tfrac{2}{\sqrt{q}}$ by Proposition~\ref{prop:prefix}. (By Remark~\ref{rem:prefix}, part 2, this maximal error is even at least $2-\tfrac{2}{q}$.) Hence $d_{\mathrm{u}}(\tilde X,\Phi_\phi(\tilde X)) \geq 2-\tfrac{2}{\sqrt{q}}$, and $W_k(t) \geq 2-\tfrac{2}{\sqrt{q}}$ for every $k \geq \max(k_0,\tfrac{k_0\log q}{t})$. Since $q$ is arbitrary, $\lim_{k \to \infty}W_k(t) = 2$.

5. By part 2, $W_{k_j}(t_j) \leq C_*b(k_jt_j)$, which tends to zero if $k_jt_j \to 0$. Conversely, if $W_{k_j}(t_j) \to 0$, then $b(k_jt_j) \leq (8+12\pi)W_{k_j}(t_j) \to 0$, and since $b$ is nondecreasing with $b(x) > 0$ for $x > 0$, this forces $k_jt_j \to 0$. If $t_j \to 0$ and $t_j\log k_j \to 0$, then
\[
 g_{k_j}\Big(\frac{t_j}{2}\Big) = \frac{t_j}{2}\log k_j+\Big(1+\frac{t_j}{2}\Big)\log\Big(1+\frac{t_j}{2}\Big)+\frac{t_j}{2}\log\frac{2}{t_j} \to 0,
\]
and part 3 gives $\varpi_{k_j}(t_j) \to 0$, since $b$ is continuous at $0$ with $b(0) = 0$. Here $t_j \to 0$ also follows from $t_j\log k_j \to 0$, since $t_j \leq \tfrac{t_j\log k_j}{\log 2}$ because $k_j \geq 2$, and the three terms of the last display tend to zero: the first by hypothesis, the second since $(1+s)\log(1+s) \leq (1+s)s$ for $s \geq 0$, and the third since $s\log\tfrac{1}{s} \to 0$ as $s \to 0^+$, both applied with $s = \tfrac{t_j}{2}$. Finally, for $k_j = 4^j = 2^{2j}$ and $t_j = \tfrac{2}{j}$, the list $X_{2,j}$ of Proposition~\ref{prop:prefix} with $q = 2$ and $m = j$ has $k_j$ labels, recovery error at most $\tfrac{2}{j} = t_j$, and catalytic distance at least $2-\sqrt{2}$, while $t_j\log k_j = \tfrac{2}{j}\cdot 2j\log 2 = 4\log 2$.
\end{proof}

\begin{remark}
\label{rem:labels}
\normalfont
1. Part 1 shows that the worst Holevo loss over all priors controls the catalytic distance with a modulus independent of the number of labels, and that this modulus is of the exact order $b(t)$. On the contrary, parts 2 to 4 show that neither the Holevo loss of the uniform prior nor the recovery error admits a modulus independent of $k$. In the prefix experiments, $\delta^* \geq \delta = \log q$ is large although $r \leq \tfrac{2}{m}$ is small: the recovery error does not see the information destroyed at the longest prefix, whereas the worst Holevo loss does. In the experiments of the proof of part 4 obtained by appending copies of the mean, $\delta = \tfrac{k_0\log q}{k}$ is small, but the choice of the prior matters. If $k > k_0 = q^2$, put mass $(1-\epsilon)/k_0$ on each original label and $\epsilon/(k-k_0)$ on each copy of the mean, where $0 < \epsilon < 1$. The mean is $(1-\epsilon)\bar p+\epsilon\bar p = \bar p$. Each original component of the loss is $\log q$ and each added component is zero. Thus
\[
\delta^\omega = k_0\frac{1-\epsilon}{k_0}\log q+(k-k_0)\frac{\epsilon}{k-k_0}0 = (1-\epsilon)\log q .
\]
Letting $\epsilon \to 0^+$ proves $\delta^* \geq \log q$. If $k = k_0$, the uniform prior already gives $\log q$.

In fact the supremum equals $\log q$, and, when copies are present, it is not attained by any prior. Write $L$ for the random label and $(J_1,J_2)$ for the two letters sampled from its input distribution. The output is $J_1$. More precisely, fix a prior $\omega$ on the $k$ labels of $\tilde X = (\tilde X_1,\ldots,\tilde X_k)$, let $L$ have the law $\omega$ and put $J \ov{\mathrm{def}}{=} (J_1,J_2) \in \Sigma_q^2$, so that the joint law is $\mathbb{P}(L = i,J = z) = \omega_i\tilde X_i(z)$ for $z \in \Sigma_q^2$, where $\tilde X_i = p_a$ if $i$ is an original label $a$ and $\tilde X_i = \bar p$ if $i$ is a copy of the mean. The output distribution of the label $i$ under $\Phi_\phi$ is the law of $J_1$ given $L = i$. With $\mathbf{H}$ denoting classical entropy, that is the Shannon entropy with natural logarithms, the chain rule gives
\[
\delta^\omega = \mathbf{H}(J_2|J_1)-\mathbf{H}(J_2|J_1,L) \leq \log q .
\]
Indeed the two Holevo quantities are $\mathbf{H}(J_1,J_2)-\mathbf{H}(J_1,J_2|L)$ and $\mathbf{H}(J_1)-\mathbf{H}(J_1|L)$. For the input, the mean $B_\omega = \sum_i\omega_i\tilde X_i$ is the law of $J$, and
\begin{align*}
 \chi^\omega(\tilde X) &= \sum_{i=1}^k\omega_i\sum_{z : \tilde X_i(z) > 0}\tilde X_i(z)\log\frac{\tilde X_i(z)}{B_\omega(z)}\\
 &= -\sum_zB_\omega(z)\log B_\omega(z)+\sum_{i=1}^k\omega_i\sum_z\tilde X_i(z)\log\tilde X_i(z)
 = \mathbf{H}(J)-\mathbf{H}(J|L) ,
\end{align*}
since $B_\omega(z) \geq \omega_i\tilde X_i(z) > 0$ whenever $\tilde X_i(z) > 0$, and $\sum_i\omega_i\tilde X_i(z) = B_\omega(z)$. Likewise $\chi^\omega(\Phi_\phi(\tilde X)) = \mathbf{H}(J_1)-\mathbf{H}(J_1|L)$. By the chain rule $\mathbf{H}(J_1,J_2) = \mathbf{H}(J_1)+\mathbf{H}(J_2|J_1)$, and in the same way conditionally on $L$, so that
\begin{align*}
 \delta^\omega &= \chi^\omega(\tilde X)-\chi^\omega(\Phi_\phi(\tilde X)) = \big(\mathbf{H}(J_1,J_2)-\mathbf{H}(J_1)\big)-\big(\mathbf{H}(J_1,J_2|L)-\mathbf{H}(J_1|L)\big)\\
 &= \mathbf{H}(J_2|J_1)-\mathbf{H}(J_2|J_1,L) .
\end{align*}
Given an original label both letters are fixed, whereas given a copy of the mean they are independent uniform letters. Thus $\mathbf{H}(J_2|J_1,L = i) = 0$ for an original label $i$, and $\mathbf{H}(J_2|J_1,L = i) = \log q$ for a copy $i$. Hence $\mathbf{H}(J_2|J_1,L)$ equals the total mass of the copies times $\log q$. That is, if $\gamma_\omega \ov{\mathrm{def}}{=} \sum_{i \text{ copy}}\omega_i$ denotes the total mass of the copies,
\begin{align*}
 \mathbf{H}(J_2|J_1,L) &= \sum_{i=1}^k\omega_i\mathbf{H}(J_2|J_1,L = i) = \gamma_\omega\log q ,\\
 \delta^\omega(\tilde X,\Phi_\phi) &= \mathbf{H}(J_2|J_1)-\gamma_\omega\log q \leq (1-\gamma_\omega)\log q ,
\end{align*}
using $\mathbf{H}(J_2|J_1) \leq \log q$. This proves $\delta^* \leq \log q$, and with the first paragraph, $\delta^* = \log q$. The same formula holds for probability vectors $\omega$ with zero entries, the Holevo loss being computed after discarding the unused labels, since it involves only the joint law of $(L,J_1,J_2)$. When copies are present no strictly positive prior attains the supremum. Indeed every prior with positive entries then has $\gamma_\omega > 0$, hence $\delta^\omega \leq (1-\gamma_\omega)\log q < \log q$. The supremum $\delta^*(\tilde X,\Phi_\phi) = \log q$ is attained only at the boundary of the simplex, for instance at the probability vector which is uniform on the original labels and vanishes on the copies, for which $(J_1,J_2)$ is uniform on $\Sigma_q^2$ and $\gamma_\omega = 0$. For the prior of the first paragraph, $\gamma_\omega = \epsilon$ and the mean is $\bar p$, so that $J_2$ is uniform given $J_1$ and $\mathbf{H}(J_2|J_1) = \log q$; the formula gives again $\delta^\omega = (1-\epsilon)\log q$. If $k = k_0$, there are no copies, $\gamma_\omega = 0$, and the uniform prior attains $\log q$, so that the supremum is then a maximum.

Merely putting almost all the mass on the original labels does not suffice. More precisely, by the identity $\delta^\omega(\tilde X,\Phi_\phi) = \mathbf{H}(J_2|J_1)-\gamma_\omega\log q$ of the preceding paragraph and the bound $\mathbf{H}(J_2|J_1) \leq \log q$, along a family of probability vectors $\omega$ we have $\delta^\omega(\tilde X,\Phi_\phi) \to \log q$ if and only if $\gamma_\omega \to 0$ and $\mathbf{H}(J_2|J_1) \to \log q$. Thus putting almost all the mass on the original labels is necessary, but not sufficient: the conditional law of the second letter given the first one must also become uniform. The prior of the first paragraph satisfies both conditions. On the contrary, concentrating the mass on one original label does not suffice. For every prior,
\[
 \delta^\omega \leq \chi^\omega(\tilde X) = \mathbf{H}(L)-\mathbf{H}(L|J) \leq \mathbf{H}(L) ,
\]
since $\chi^\omega(\Phi_\phi(\tilde X)) \geq 0$ and $\chi^\omega(\tilde X) = \mathbf{H}(J)-\mathbf{H}(J|L) = \mathbf{H}(L)-\mathbf{H}(L|J)$ is a mutual information. At the boundary of the probability simplex, putting $1-\epsilon$ on one original label and $\epsilon$ on one copy gives loss at most $\mathbf{H}(L) = h_2(\epsilon) \to 0$. Here the boundary value is computed from the entropy formula, without taking any relative entropy at an unused label. In fact the identity of the preceding paragraph gives the exact value. Let $a = (a_1,a_2)$ be this original label, let $0 < \epsilon < 1$, and put $\nu_1 \ov{\mathrm{def}}{=} \mathbb{P}(J_1 = a_1) = 1-\epsilon+\tfrac{\epsilon}{q}$. For $b \neq a_1$ the event $J_1 = b$ has probability $\tfrac{\epsilon}{q}$ and, given it, $J_2$ is uniform. Given $J_1 = a_1$, the letter $J_2$ equals $a_2$ with probability $\theta_\epsilon \ov{\mathrm{def}}{=} \nu_1^{-1}(1-\epsilon+\tfrac{\epsilon}{q^2})$ and each other letter with probability $\nu_1^{-1}\tfrac{\epsilon}{q^2}$. Since $\gamma_\omega = \epsilon$, we obtain
\[
 \delta^\omega = (q-1)\frac{\epsilon}{q}\log q+\nu_1\mathbf{H}\Big(\theta_\epsilon,\frac{\epsilon}{\nu_1q^2},\ldots,\frac{\epsilon}{\nu_1q^2}\Big)-\epsilon\log q
 = \nu_1\mathbf{H}\Big(\theta_\epsilon,\frac{\epsilon}{\nu_1q^2},\ldots,\frac{\epsilon}{\nu_1q^2}\Big)-\frac{\epsilon}{q}\log q ,
\]
where the entropy has $q$ arguments. Since $1-\theta_\epsilon = \nu_1^{-1}\tfrac{(q-1)\epsilon}{q^2} \to 0$, this tends to zero as $\epsilon \to 0^+$; for $q = 2$ and $\epsilon = \tfrac{1}{10}$ it equals $0.08095$ to four significant digits, below $h_2(\tfrac{1}{10}) = 0.3251$. For a strictly positive example at fixed $k > k_0$, place $1-\epsilon-\epsilon^2$ on the first of these labels, $\epsilon$ on the second and split $\epsilon^2$ equally among the other $k-2$ labels for $0 < \epsilon < 1/2$. Again the loss is at most the initial Holevo quantity, bounded by $\mathbf{H}(L)$, which tends to zero by continuity as $\epsilon \to 0^+$. Explicitly, $1-\epsilon-\epsilon^2 > \tfrac{1}{4}$, the original labels carry a mass at least $1-\epsilon-\epsilon^2$, which tends to one, and
\[
 \delta^\omega \leq \chi^\omega(\tilde X) \leq \mathbf{H}(L) = -(1-\epsilon-\epsilon^2)\log(1-\epsilon-\epsilon^2)-\epsilon\log\epsilon+\epsilon^2\log\frac{k-2}{\epsilon^2} .
\]
Each of the three terms tends to zero as $\epsilon \to 0^+$, since $x\log x \to 0$ as $x \to 0^+$ and as $x \to 1$, and $\epsilon^2\log\tfrac{1}{\epsilon^2} \to 0$. Hence the loss tends to zero, although almost all the mass lies on the original labels.

2. By \eqref{eq:delta-star-bounds} and Proposition~\ref{prop:recovery}, part 2, we have $r \leq 2\max_i\delta_i^{\frac{1}{2}} \leq 2(k\delta)^{\frac{1}{2}}$ and $\delta \leq \delta^* \leq g_k(\tfrac{r}{2})$. Thus the three defects $\delta$, $\delta^*$ and $r$ vanish together, and they are polynomially related for each fixed $k$, up to the logarithmic factor contained in $g_k$, whereas the catalytic distance is related to each of them through the function $b$.
\end{remark}

The joint dependence of $\varpi_k(t)$ on $k$ and $t$ is not completely determined by Theorem~\ref{thm:labels}. The following corollary describes the regimes in which it is determined up to constant factors.

\begin{cor}
\label{cor:regimes}
Let $k \geq 2$ be an integer and $0 < t \leq \tfrac{1}{2}$.
\begin{enumerate}
\item If $k \geq 4$, then
\[
 \varpi_k(t) \geq (2-\sqrt{2})\min\Big(1,\frac{t\log k}{8\log 2}\Big) .
\]
If moreover $t\log k \geq 6\log 2$, a condition which, since $t \leq \tfrac{1}{2}$, can only hold for $k \geq 2^{12}$, then
\[
 \varpi_k(t) \geq \max\Big(2-\sqrt{2},\quad 2-2\sqrt{2}\e^{-\frac{t\log k}{12}}\Big) .
\]
\item Let $0 < \theta < 1$ and put $c_\theta \ov{\mathrm{def}}{=} \tfrac{3}{2}+\tfrac{1}{2\e(1-\theta)}$. If $t\log k \leq t^\theta$, then
\[
 \varpi_k(t) \leq C_*\max\Big(\frac{2}{\theta},1+\frac{2\log c_\theta}{\theta}\Big)b(t) .
\]
\end{enumerate}
Consequently, for every $c_0 > 0$, $\varpi_k(t)$ is bounded below by a positive constant depending only on $c_0$ when $t\log k \geq c_0$, and $\varpi_k(t)$ is of order $b(t)$, with constants depending only on $\theta$, when $t\log k \leq t^\theta$.
\end{cor}

\begin{proof}
1. For the first inequality, put $m \ov{\mathrm{def}}{=} \lfloor\tfrac{\log k}{2\log 2}\rfloor$, so that $m \geq 1$ and $4^m \leq k$. We have $m \geq \tfrac{\log k}{4\log 2}$: if $k < 16$ then $m = 1 > \tfrac{\log k}{4\log 2}$, and if $k \geq 16$ then $m \geq \tfrac{\log k}{2\log 2}-1 \geq \tfrac{\log k}{4\log 2}$. Put $\lambda \ov{\mathrm{def}}{=} \min(1,\tfrac{mt}{2}) \in (0,1]$. By Proposition~\ref{prop:mixed-prefix} with $q = 2$, the classical list $X_{2,m}^\lambda$ with $4^m$ labels and the deterministic channel $\Phi_{\phi_\star}$ satisfy $r \leq \tfrac{2\lambda}{m} \leq t$ and $d_{\mathrm{u}} \geq 2\lambda(1-\tfrac{1}{\sqrt{2}}) = (2-\sqrt{2})\lambda$. By Lemma~\ref{lem:repeat},
\[
 \varpi_k(t) \geq \varpi_{4^m}(t) \geq (2-\sqrt{2})\min\Big(1,\frac{mt}{2}\Big) \geq (2-\sqrt{2})\min\Big(1,\frac{t\log k}{8\log 2}\Big) .
\]
For the second inequality, put $m \ov{\mathrm{def}}{=} \lceil\tfrac{2}{t}\rceil$, so that $\tfrac{2}{m} \leq t$ and $2m \leq \tfrac{4}{t}+2 \leq \tfrac{6}{t}$, using $t \leq 1$. Put $y \ov{\mathrm{def}}{=} k^{\frac{1}{2m}} = \e^{\frac{\log k}{2m}} \geq \e^{\frac{t\log k}{6}} \geq 2$ and $q \ov{\mathrm{def}}{=} \lfloor y\rfloor \geq 2$, so that $q^{2m} \leq k$ and $q \geq \tfrac{y}{2}$. By Proposition~\ref{prop:prefix} and Lemma~\ref{lem:repeat}, $\varpi_k(t) \geq \varpi_{q^{2m}}(t) \geq 2-\tfrac{2}{\sqrt{q}}$. Finally $\tfrac{2}{\sqrt{q}} \leq \sqrt{2}$ since $q \geq 2$, and $\tfrac{2}{\sqrt{q}} \leq \tfrac{2\sqrt{2}}{\sqrt{y}} \leq 2\sqrt{2}\e^{-\frac{t\log k}{12}}$. Since $t \leq \tfrac{1}{2}$, the hypothesis $t\log k \geq 6\log 2$ of the second inequality gives $\log k \geq \tfrac{6\log 2}{t} \geq 12\log 2$, that is $k \geq 2^{12}$. Thus the second inequality is a statement about large numbers of labels. The first admissible case is $k = 2^{12}$ and $t = \tfrac{1}{2}$, for which $t\log k = 6\log 2$, $m = \lceil\tfrac{2}{t}\rceil = 4$, $y = k^{\frac{1}{2m}} = 2^{\frac{3}{2}}$ and $q = \lfloor y\rfloor = 2$, so that $q^{2m} = 2^8 \leq k$, $q \geq \tfrac{y}{2}$, and the bound reads $\varpi_{2^{12}}(\tfrac{1}{2}) \geq \max(2-\sqrt{2},2-2\sqrt{2}\cdot 2^{-\frac{1}{2}}) = 2-\sqrt{2}$, since $\e^{-\frac{6\log 2}{12}} = 2^{-\frac{1}{2}}$. For $4 \leq k < 2^{12}$, only the first inequality of part 1 is available.

2. Put $g \ov{\mathrm{def}}{=} g_k(\tfrac{t}{2})$. Using $\log(1+u) \leq u$ and $t \leq \tfrac{1}{2}$ we have $(1+\tfrac{t}{2})\log(1+\tfrac{t}{2}) \leq \tfrac{5}{8}t$, hence
\[
 g = \frac{t}{2}\log k+\Big(1+\frac{t}{2}\Big)\log\Big(1+\frac{t}{2}\Big)+\frac{t}{2}\log 2+\frac{t}{2}\log\frac{1}{t}
 \leq \frac{t^\theta}{2}+\Big(\frac{5}{8}+\frac{\log 2}{2}\Big)t+\frac{t}{2}\log\frac{1}{t} .
\]
We have $t \leq t^\theta$, $\tfrac{5}{8}+\tfrac{\log 2}{2} < 1$, and $t\log\tfrac{1}{t} = t^\theta\cdot t^{1-\theta}\log\tfrac{1}{t} \leq \tfrac{t^\theta}{\e(1-\theta)}$, since the function $u \mapsto u^{1-\theta}\log\tfrac{1}{u}$ attains its maximum on $(0,1]$ at $u = \e^{-\frac{1}{1-\theta}}$, with value $\tfrac{1}{\e(1-\theta)}$. Indeed its derivative is $u^{-\theta}((1-\theta)\log(1/u)-1)$, positive before this point and negative after it. Hence $g \leq c_\theta t^\theta$, and part 3 of Theorem~\ref{thm:labels} and monotonicity of $b$ give $\varpi_k(t) \leq C_*b(c_\theta t^\theta)$. It remains to show that $b(c_\theta t^\theta) \leq \max(\tfrac{2}{\theta},1+\tfrac{2\log c_\theta}{\theta})b(t)$, where $b(t) = (1+\log\tfrac{1}{t})^{-1}$. If $c_\theta t^\theta \geq 1$, then $b(c_\theta t^\theta) = 1$ and $\log\tfrac{1}{t} \leq \tfrac{\log c_\theta}{\theta}$, so that $\tfrac{b(c_\theta t^\theta)}{b(t)} = \tfrac{1}{b(t)} \leq 1+\tfrac{\log c_\theta}{\theta} \leq 1+\tfrac{2\log c_\theta}{\theta} \leq \max(\tfrac{2}{\theta},1+\tfrac{2\log c_\theta}{\theta})$, since $c_\theta > 1$ and hence $\log c_\theta > 0$. If $c_\theta t^\theta < 1$, then $b(c_\theta t^\theta) = (1+\theta\log\tfrac{1}{t}-\log c_\theta)^{-1}$ with $\theta\log\tfrac{1}{t}-\log c_\theta > 0$. If moreover $\theta\log\tfrac{1}{t}-\log c_\theta \geq \tfrac{\theta}{2}\log\tfrac{1}{t}$, then
\[
 \frac{b(c_\theta t^\theta)}{b(t)} \leq \frac{1+\log\frac{1}{t}}{1+\frac{\theta}{2}\log\frac{1}{t}} \leq \frac{2}{\theta},
\]
and otherwise $\log\tfrac{1}{t} < \tfrac{2\log c_\theta}{\theta}$, so that $\tfrac{b(c_\theta t^\theta)}{b(t)} \leq 1+\log\tfrac{1}{t} \leq 1+\tfrac{2\log c_\theta}{\theta}$. This proves part 2. Finally, let $c_0 > 0$ and $t\log k \geq c_0$. If $k \geq 4$, part 1 gives $\varpi_k(t) \geq (2-\sqrt{2})\min(1,\tfrac{c_0}{8\log 2})$. If $k \in \{2,3\}$, then $t \geq \tfrac{c_0}{\log 3}$, and Theorem~\ref{thm:labels}, part 3, gives $\varpi_k(t) \geq \tfrac{b(t)}{8+12\pi} \geq \tfrac{1}{8+12\pi}b(\tfrac{c_0}{\log 3})$. Together with part 2 and the lower bound of Theorem~\ref{thm:labels}, part 3, this proves the last assertion.
\end{proof}

In the intermediate regime, where $t\log k \to 0$ more slowly than every positive power of $t$, the upper bound $C_*b(g_k(\tfrac{t}{2}))$ and the lower bound $\max(\tfrac{b(t)}{8+12\pi},(2-\sqrt{2})\min(1,\tfrac{t\log k}{8\log 2}))$ have different orders. For instance, if $t\log k = (\log\tfrac{1}{t})^{-1}$, the first one is of order $(\log\log\tfrac{1}{t})^{-1}$ and the second one of order $(\log\tfrac{1}{t})^{-1}$. To see the gap in general, write $L = \log(1/t)$, $z = t\log k$ and $a = \log(1/z)$. Here $a \to \infty$ and $a/L \to 0$ as $t \to 0^+$. Since $tL/z \to 0$, we have $g_k(t/2) = z/2+O(tL) \sim z/2$. The upper estimate has order $1/a$, whereas $a\max(1/L,z) = \max(a/L,a\e^{-a}) \to 0$.


\section{Universal auxiliary densities and their size}
\label{sec:univcat}

The catalysts produced in the proof of Theorem~\ref{thm:master} depend on the experiment, on the channel and on the tolerance. In this section we show that the harmonic densities $h_N$ of \eqref{eq:harmonic}, which are the reduced densities of the embezzling states of van Dam and Hayden \cite{DH}, are universal catalysts for the distance $d_{\mathrm{u}}$, with any number of labels, and we discuss their size. Recall that $d_h(X,Y)$ denotes the infimum of $\max_i\epsi_i(h,U)$ over the unitaries $U$, for a fixed auxiliary density $h$, and that $H_N = \sum_{j=1}^N\tfrac{1}{j}$, with $H_0 \ov{\mathrm{def}}{=} 0$, the value of the empty sum. In this section $H_0$ always denotes this harmonic number, and not the operator $H_0$ of \eqref{eq:def-H0}.

\begin{prop}
\label{prop:univcat}
Let $k \geq 1$.
\begin{enumerate}
\item For all $k$-lists $X$ and $Y$ of densities, of any sizes, we have $\lim_{N \to \infty}d_{h_N}(X,Y) = d_{\mathrm{u}}(X,Y)$.
\item For every integer $n_1 \geq 1$, the convergence in part 1 is uniform on the set of pairs of $k$-lists of sizes at most $n_1$. In fact, the convergence is uniform also in the number $k \geq 1$ of labels: for every integer $n_1 \geq 1$ and every $\eta > 0$ there exists an integer $N(n_1,\eta) \geq 1$, depending only on $n_1$ and $\eta$, such that
\[
 0 \leq d_{h_N}(X,Y)-d_{\mathrm{u}}(X,Y) \leq \eta
\]
for every $N \geq N(n_1,\eta)$, every $k \geq 1$ and all $k$-lists $X$ and $Y$ of sizes at most $n_1$.
\item Let $n \geq 2$, let $\rho \in \mathcal{D}(\Cbb^n)$ be of rank one and put $X \ov{\mathrm{def}}{=} (\rho)$ and $Y \ov{\mathrm{def}}{=} (\tfrac{1}{n}I_n)$. Then $d_{\mathrm{u}}(X,Y) = 0$ and
\[
 d_h(X,Y) \geq 2\Big(1-\frac{\rank h}{n}\Big)
\]
for every density $h$. Moreover, for $N = qn+r'$ with integers $q \geq 0$ and $0 \leq r' < n$,
\begin{equation}
\label{eq:harmonic-exact}
 d_{h_N}(X,Y) = 2\bigg(1-\frac{1}{H_N}\Big(H_q+\frac{r'}{n(q+1)}\Big)\bigg) ,
\end{equation}
which is positive, and $(\log N)d_{h_N}(X,Y) \to 2\log n$ as $N \to \infty$.
\end{enumerate}
\end{prop}

\begin{proof}
1. Fix a density $h \in \mathcal{D}(\Cbb^a)$ and an integer $N \geq 2a$, and put $m \ov{\mathrm{def}}{=} \lfloor\tfrac{N}{a}\rfloor \geq 2$. Let $\lambda_1 \geq \cdots \geq \lambda_{am}$ be the eigenvalues of $h \ot h_m$, and put $\lambda_j \ov{\mathrm{def}}{=} 0$ for $am < j \leq N$. For $t > 0$, an eigenvalue $\mu$ of $h$ contributes at most $\tfrac{\mu}{tH_m}$ eigenvalues $\tfrac{\mu}{jH_m}$, $1 \leq j \leq m$, which are at least $t$. Summing over the eigenvalues of $h$, counted with multiplicity, at most $\tfrac{1}{tH_m}$ eigenvalues of $h \ot h_m$ are at least $t$. Taking $t = \lambda_j$ when $\lambda_j > 0$, we obtain $j \leq \tfrac{1}{\lambda_jH_m}$, that is
\[
 \lambda_j \leq \frac{1}{jH_m} \quad (1 \leq j \leq N) .
\]
Let $\tilde h_N \ov{\mathrm{def}}{=} \diag(\lambda_1,\ldots,\lambda_N) \in \mathcal{D}(\Cbb^N)$. Since $h_N = \diag(\tfrac{1}{jH_N})_{j=1}^N$ and both are probability vectors, $\norm{\tilde h_N-h_N}_1 = 2-2\sum_{j=1}^N\min(\lambda_j,\tfrac{1}{jH_N})$. Each minimum is at least $\tfrac{H_m}{H_N}\lambda_j$, since $\tfrac{H_m}{H_N}\lambda_j \leq \lambda_j$ and $\tfrac{H_m}{H_N}\lambda_j \leq \tfrac{1}{jH_N}$. Hence
\begin{equation}
\label{eq:hN-distance}
 \norm{\tilde h_N-h_N}_1 \leq 2\Big(1-\frac{H_m}{H_N}\Big) = \frac{2}{H_N}\sum_{j=m+1}^N\frac{1}{j} \leq \frac{2}{H_N}\log\frac{N}{m} \leq \frac{2\log(2a)}{H_N} ,
\end{equation}
where we used $\sum_{j=m+1}^N\tfrac{1}{j} \leq \int_m^N\tfrac{\d x}{x}$ and $m \geq \tfrac{N}{a}-1 \geq \tfrac{N}{2a}$.

We claim that $d_{\tilde h_N}(X,Y) \leq d_h(X,Y)$. Let $X,Y$ be extended by zero to the common size $n_0$, and let $U$ be a unitary of $\Cbb^{n_0} \ot \Cbb^a$. Let $W_0 \co \Cbb^a \ot \Cbb^m \to \Cbb^N$ be an isometry which maps an orthonormal eigenbasis of $h \ot h_m$, ordered by decreasing eigenvalues, onto the first $am$ vectors of the canonical basis, so that $W_0(h \ot h_m)W_0^* = \tilde h_N$. Let $W$ be the unitary of $\Cbb^{n_0} \ot \Cbb^N$ which equals $(I \ot W_0)(U \ot I_m)(I \ot W_0)^*$ on $\Cbb^{n_0} \ot \Ran W_0$ and the identity on its orthogonal complement. Since $\tilde h_N$ vanishes on $(\Ran W_0)^\perp$, we obtain
\[
 W(X_i \ot \tilde h_N)W^*-Y_i \ot \tilde h_N = (I \ot W_0)\big((U(X_i \ot h)U^*-Y_i \ot h) \ot h_m\big)(I \ot W_0)^* ,
\]
whose trace norm is $\norm{U(X_i \ot h)U^*-Y_i \ot h}_1$. This proves the claim. Next, for any unitary $W$ of $\Cbb^{n_0} \ot \Cbb^N$, the triangle inequality gives
\[
 \bnorm{W(X_i \ot h_N)W^*-Y_i \ot h_N}_1 \leq \bnorm{W(X_i \ot \tilde h_N)W^*-Y_i \ot \tilde h_N}_1+2\norm{\tilde h_N-h_N}_1 ,
\]
since $\norm{X_i \ot (h_N-\tilde h_N)}_1 = \norm{Y_i \ot (h_N-\tilde h_N)}_1 = \norm{h_N-\tilde h_N}_1$. Consequently, using \eqref{eq:hN-distance},
\[
 d_{\mathrm{u}}(X,Y) \leq d_{h_N}(X,Y) \leq d_{\tilde h_N}(X,Y)+2\norm{\tilde h_N-h_N}_1 \leq d_h(X,Y)+\frac{4\log(2a)}{H_N} .
\]
Here $h$ and its dimension $a$ are kept fixed while $N$ tends to infinity through all integers $N \geq 2a$. Since $H_N \to \infty$, we obtain $\limsup_Nd_{h_N}(X,Y) \leq d_h(X,Y)$, and taking the infimum over $h$ gives $\limsup_Nd_{h_N}(X,Y) \leq d_{\mathrm{u}}(X,Y) \leq \liminf_Nd_{h_N}(X,Y)$.

2. There are finitely many pairs of sizes $(n,n')$ with $n,n' \leq n_1$, so that it suffices to consider fixed sizes $n,n'$. Let $\mathcal{P}$ be the set of pairs $z = (X,Y)$ of $k$-lists of sizes $n$ and $n'$, with the metric $\varrho(z,z') \ov{\mathrm{def}}{=} \max_i\norm{X_i-X'_i}_1+\max_i\norm{Y_i-Y'_i}_1$. It is compact. Indeed, the set of densities of size $n$ is a closed and bounded subset of the finite-dimensional space $\M_n$, hence compact, and $\mathcal{P}$ is the finite product of $k$ copies of the set of densities of size $n$ and $k$ copies of the set of densities of size $n'$, on which $\varrho$ defines the product topology. The proof of Proposition~\ref{prop:basic}, part 2, shows that $d_{\mathrm{u}}$ and every $d_{h_N}$ are $1$-Lipschitz on $(\mathcal{P},\varrho)$. Indeed, let $z = (X,Y)$ and $z' = (X',Y')$ belong to $\mathcal{P}$, let $h$ be a fixed density on $\Cbb^a$ and let $U$ be a unitary of $\Cbb^{n_0} \ot \Cbb^a$, where $n_0 = \max(n,n')$ is the common size of Definition~\ref{defi:du}. As in the proof of Proposition~\ref{prop:basic}, part 2, the triangle inequality, the unitary invariance of the trace norm and $\norm{x \ot h}_1 = \norm{x}_1$ give, for every $i$,
\[
 \bnorm{U(X_i \ot h)U^*-Y_i \ot h}_1 \leq \bnorm{U(X'_i \ot h)U^*-Y'_i \ot h}_1+\norm{X_i-X'_i}_1+\norm{Y_i-Y'_i}_1 .
\]
Taking the maximum over $i$ and then the infimum over $U$ gives $d_h(z) \leq d_h(z')+\varrho(z,z')$, and by symmetry $|d_h(z)-d_h(z')| \leq \varrho(z,z')$. Taking also the infimum over $h$ gives the same inequality for $d_{\mathrm{u}}$, which is Proposition~\ref{prop:basic}, part 2. We apply this with $h = h_N$. Let $\epsi > 0$, let $z_1,\ldots,z_M$ be an $\epsi$-net of $\mathcal{P}$, and by part 1 choose $N_\epsi$ such that $|d_{h_N}(z_j)-d_{\mathrm{u}}(z_j)| \leq \epsi$ for $N \geq N_\epsi$ and $1 \leq j \leq M$. For $z \in \mathcal{P}$ and $\varrho(z,z_j) \leq \epsi$, we obtain $|d_{h_N}(z)-d_{\mathrm{u}}(z)| \leq 3\epsi$ for $N \geq N_\epsi$. Indeed the two variations between $z$ and $z_j$ cost at most $\epsi$ each and the difference at $z_j$ costs at most $\epsi$.

We now remove the dependence on $k$ from the choice of the threshold. For fixed $n,n'$ choose a finite $\epsi$-net $\mathcal{D}$ of the compact space of pairs of individual densities of sizes $n,n'$ for the distance $\norm{x-x'}_1+\norm{y-y'}_1$. Given any $k \geq 1$ and any $z = (X,Y)$, replace each pair $(X_i,Y_i)$ by one element of $\mathcal{D}$ at distance at most $\epsi$. The resulting pair of lists $\tilde z$ satisfies $\varrho(z,\tilde z) \leq 2\epsi$, since each of the two maxima in $\varrho$ is at most $\epsi$. For every fixed comparison, deleting repeated pairs and permuting the remaining pairs does not change the maximum of the errors. This holds before taking any infimum, hence also for $d_{\mathrm{u}}$ and $d_{h_N}$. There are only $2^{\card\mathcal{D}}-1$ nonempty subsets of $\mathcal{D}$. For each of these take the list of its pairs in a fixed order and use part 1 to choose a threshold beyond which the difference of the distances is at most $\epsi$. Taking the largest of these finitely many thresholds gives, simultaneously for all $k$ and $z$,
\[
 0 \leq d_{h_N}(z)-d_{\mathrm{u}}(z)
 \leq 2\epsi+\big(d_{h_N}(\tilde z)-d_{\mathrm{u}}(\tilde z)\big)+2\epsi
 \leq 5\epsi .
\]
We take one more finite maximum over $n,n' \leq n_1$. Thus for a prescribed error $\eta > 0$ we may take $\epsi = \eta/5$ and choose the threshold before $k,X,Y$. For each $N$ above that threshold the density $h_N$ is fixed. The unitary, common to all labels, may still depend on $N,X,Y$ and exists by compactness of the unitary group at fixed sizes. This proves the quantified form of part 2, with the threshold $N(n_1,\eta)$ obtained in this way.

The threshold $N(n_1,\eta)$ is obtained by finitely many applications of part 1, one for each nonempty subset of each of the nets $\mathcal{D}$, $n,n' \leq n_1$, built with $\epsi = \tfrac{\eta}{5}$. Each application of part 1 uses a competitor $h$, whose dimension $a$ is not controlled, and the threshold $N \geq 2a$ with $\tfrac{4\log(2a)}{H_N} \leq \tfrac{\epsi}{2}$, say, depends on it. Thus $N(n_1,\eta)$ depends only on $n_1$ and $\eta$, but it is not explicit. The convergence is not uniform in the sizes: for fixed $N$ and $n > N$, part 3, with $q = 0$ and $r' = N$ in \eqref{eq:harmonic-exact}, gives $d_{h_N}((\rho),(\tfrac{1}{n}I_n)) = 2(1-\tfrac{N}{nH_N})$, which tends to $2$ as $n \to \infty$, whereas $d_{\mathrm{u}}((\rho),(\tfrac{1}{n}I_n)) = 0$.

3. By Lemma~\ref{lem:sorting}, $d_{\mathrm{u}}(X,Y) = 0$. Let $h \in \mathcal{D}(\Cbb^a)$ and let $U$ be a unitary of $\Cbb^n \ot \Cbb^a$. Let $P$ be the support projection of $U(\rho \ot h)U^*$, so that $\Tr P = \rank(\rho \ot h) = \rank h$. Since $\norm{h} \leq 1$, we have $\Tr(P(\tfrac{1}{n}I_n \ot h)) \leq \Tr(P)\norm{\tfrac{1}{n}I_n \ot h} \leq \tfrac{\rank h}{n}$. The operator $2P-I$ has norm one, so that
\begin{align*}
 \Bnorm{U(\rho \ot h)U^*-\frac{1}{n}I_n \ot h}_1
 &\geq \Tr\Big((2P-I)\Big(U(\rho \ot h)U^*-\frac{1}{n}I_n \ot h\Big)\Big) \\
 &\geq 1-\Big(\frac{2\rank h}{n}-1\Big) = 2\Big(1-\frac{\rank h}{n}\Big) ,
\end{align*}
since $\Tr((2P-I)U(\rho \ot h)U^*) = \Tr(U(\rho \ot h)U^*) = 1$.
This proves the lower bound for $d_h$.

Let now $h = h_N$ and $N = qn+r'$ as in the statement, and put $\sigma \ov{\mathrm{def}}{=} \tfrac{1}{n}I_n \ot h_N$. The eigenvalues of $h_N$ are $\tfrac{1}{jH_N}$, $1 \leq j \leq N$, so that those of $\sigma$ are the numbers $\tfrac{1}{njH_N}$, each with multiplicity $n$. The eigenvalues of $\tfrac{1}{n}I_n \ot h_N$ in decreasing order are
\[
 \mu_l \ov{\mathrm{def}}{=} \frac{1}{n\lceil\frac{l}{n}\rceil H_N} ,\quad 1 \leq l \leq nN ,
\]
since $\lceil\tfrac{l}{n}\rceil = j$ exactly for $(j-1)n < l \leq jn$. In the above argument $P$ has rank $N$. More precisely, let $U$ be a unitary of $\Cbb^n \ot \Cbb^N$ and let $P$ be the support projection of $U(\rho \ot h_N)U^*$. Since $\rho$ has rank one and $h_N$ is faithful, $\Tr P = \rank(\rho \ot h_N) = N$, and the first part of the proof gives
\[
 \bnorm{U(\rho \ot h_N)U^*-\sigma}_1 \geq \Tr\big((2P-I)(U(\rho \ot h_N)U^*-\sigma)\big) = 2-2\Tr(P\sigma) .
\]
Writing $P$ in an orthonormal eigenbasis of $\tfrac{1}{n}I_n \ot h_N$, its diagonal entries belong to $[0,1]$ and sum to $N$, so that $\Tr(P(\tfrac{1}{n}I_n \ot h_N)) \leq \sum_{l=1}^N\mu_l$. Indeed, if $a_l$ are these diagonal entries, then $\sum_{l > N}a_l = \sum_{l=1}^N(1-a_l)$, so
\[
 \sum_{l=N+1}^{nN} a_l\mu_l \leq \mu_N\sum_{l=1}^N(1-a_l)
 \leq \sum_{l=1}^N(1-a_l)\mu_l .
\]
In detail, let $(g_l)_{1 \leq l \leq nN}$ be an orthonormal basis of $\Cbb^n \ot \Cbb^N$ with $\sigma g_l = \mu_lg_l$, so that $a_l = \la g_l,Pg_l\ra$. Since $0 \leq P \leq I$, we have $0 \leq a_l \leq 1$, and $\sum_{l=1}^{nN}a_l = \Tr P = N$, which gives $\sum_{l > N}a_l = \sum_{l=1}^N(1-a_l)$. Moreover $\Tr(P\sigma) = \sum_{l=1}^{nN}a_l\mu_l$. Since $(\mu_l)$ is nonincreasing, $\mu_l \leq \mu_N$ for $l > N$ and $\mu_l \geq \mu_N$ for $l \leq N$, and therefore the last display reads in full
\[
 \sum_{l=N+1}^{nN}a_l\mu_l \leq \mu_N\sum_{l=N+1}^{nN}a_l = \mu_N\sum_{l=1}^N(1-a_l) \leq \sum_{l=1}^N(1-a_l)\mu_l .
\]
Adding $\sum_{l=1}^Na_l\mu_l$ to both sides, we obtain
\[
 \Tr(P\sigma) = \sum_{l=1}^{nN}a_l\mu_l \leq \sum_{l=1}^N\mu_l .
\]
The first $qn$ terms of the sum $\sum_{l=1}^N\mu_l$ form $q$ groups of $n$ equal terms $\tfrac{1}{njH_N}$, $1 \leq j \leq q$, each group having the sum $\tfrac{1}{jH_N}$, and the remaining $r'$ terms, $qn < l \leq qn+r'$, equal $\tfrac{1}{n(q+1)H_N}$, since $\lceil\tfrac{l}{n}\rceil = q+1$ for them. Hence
\[
 \sum_{l=1}^N\mu_l = \frac{1}{H_N}\Big(H_q+\frac{r'}{n(q+1)}\Big) ,
\]
and the argument above gives the lower bound $\geq$ in \eqref{eq:harmonic-exact}: the inequality $\norm{U(\rho \ot h_N)U^*-\sigma}_1 \geq 2-2\Tr(P\sigma)$, the bound $\Tr(P\sigma) \leq \sum_{l=1}^N\mu_l$ and the last display give, for every unitary $U$,
\[
 \bnorm{U(\rho \ot h_N)U^*-\sigma}_1 \geq 2\bigg(1-\frac{1}{H_N}\Big(H_q+\frac{r'}{n(q+1)}\Big)\bigg) .
\]
Conversely, let $U$ be a unitary which maps an orthonormal eigenbasis of $\rho \ot h_N$, ordered by decreasing eigenvalues, onto an orthonormal eigenbasis of $\tfrac{1}{n}I_n \ot h_N$ ordered in the same way. The eigenvalues of $\rho \ot h_N$ are $\tfrac{1}{lH_N}$ for $1 \leq l \leq N$, followed by zeros, and $\tfrac{1}{lH_N} \geq \mu_l$ for $l \leq N$ since $l \leq n\lceil\tfrac{l}{n}\rceil$. Hence
\[
 \Bnorm{U(\rho \ot h_N)U^*-\frac{1}{n}I_n \ot h_N}_1 = \sum_{l=1}^N\Big(\frac{1}{lH_N}-\mu_l\Big)+\sum_{l=N+1}^{nN}\mu_l = 2\Big(1-\sum_{l=1}^N\mu_l\Big) ,
\]
which proves \eqref{eq:harmonic-exact}. The right-hand side is positive, since it is at least $\tfrac{1}{H_N}-\mu_1 = \tfrac{1}{H_N}(1-\tfrac{1}{n}) > 0$. In particular for $N < n$ the formula holds with $q = 0$, $H_0 = 0$ and $r' = N$. For fixed $n$ and $N \geq n$ we have $q \geq 1$ and
\[
 \log\frac{N+1}{q+1} \leq \sum_{j=q+1}^N\frac{1}{j} \leq \log\frac{N}{q}
\]
by integration on $[q+1,N+1]$ and $[q,N]$. Both bounds tend to $\log n$ since $N/q = n+r'/q$ and $0 \leq r' < n$. Finally, $H_N = \log N+O(1)$ and, for $q = \lfloor\tfrac{N}{n}\rfloor$, $H_N-H_q = \log\tfrac{N}{q}+o(1) \to \log n$ and $\tfrac{r'}{n(q+1)} \leq \tfrac{1}{q+1} \to 0$ as $N \to \infty$. Hence $(\log N)d_{h_N}(X,Y) = \tfrac{2\log N}{H_N}(H_N-H_q-\tfrac{r'}{n(q+1)}) \to 2\log n$.
\end{proof}

For integers $k,n_1 \geq 1$ and $0 < \eta < 2$, let $N_0(k,n_1,\eta)$ be the least integer $N_0 \geq 1$ such that $d_{h_N}(X,Y) \leq d_{\mathrm{u}}(X,Y)+\eta$ for all $N \geq N_0$ and all pairs of $k$-lists $X,Y$ of sizes at most $n_1$. By Proposition~\ref{prop:univcat}, part 2, this integer is finite. In fact, $\sup_{k \geq 1}N_0(k,n_1,\eta) < \infty$. Repeating the last pair of labels does not change either distance, so any threshold for $k+1$ also works for $k$. Thus $N_0(k,n_1,\eta)$ is nondecreasing in $k$, and for fixed $n_1,\eta$ it is eventually constant since it takes integer values and is bounded above.

We write out these properties, together with the monotonicity in $n_1$.

\emph{(a) The integer $N_0(k,n_1,\eta)$ is well defined.} Let $\mathcal{N}_k$ be the set of the integers $N_0 \geq 1$ such that $d_{h_N}(X,Y) \leq d_{\mathrm{u}}(X,Y)+\eta$ for all $N \geq N_0$ and all pairs of $k$-lists $X,Y$ of sizes at most $n_1$. If $N_0 \in \mathcal{N}_k$ and $N_0' \geq N_0$, then every $N \geq N_0'$ satisfies $N \geq N_0$, so that $N_0' \in \mathcal{N}_k$. By Proposition~\ref{prop:univcat}, part 2, the set $\mathcal{N}_k$ is nonempty. Hence it has a least element, which is $N_0(k,n_1,\eta)$.

\emph{(b) Monotonicity.} We have $N_0(k,n_1,\eta) \leq N_0(k+1,n_1,\eta)$ and $N_0(k,n_1,\eta) \leq N_0(k,n_1+1,\eta)$. For the first inequality, let $X = (X_1,\ldots,X_k)$ and $Y = (Y_1,\ldots,Y_k)$ be $k$-lists of sizes at most $n_1$, and put $X^+ \ov{\mathrm{def}}{=} (X_1,\ldots,X_k,X_k)$ and $Y^+ \ov{\mathrm{def}}{=} (Y_1,\ldots,Y_k,Y_k)$, two $(k+1)$-lists of the same sizes. For every comparison $(h,U)$ the errors of $(X^+,Y^+)$ are $\epsi_1(h,U),\ldots,\epsi_k(h,U),\epsi_k(h,U)$, so that their maximum is $\max_{1 \leq i \leq k}\epsi_i(h,U)$. Taking the infimum over the unitaries for a fixed $h$, and then also over $h$, we obtain $d_h(X^+,Y^+) = d_h(X,Y)$ for every density $h$ and $d_{\mathrm{u}}(X^+,Y^+) = d_{\mathrm{u}}(X,Y)$. Now let $N \geq N_0(k+1,n_1,\eta)$. Then
\[
 d_{h_N}(X,Y) = d_{h_N}(X^+,Y^+) \leq d_{\mathrm{u}}(X^+,Y^+)+\eta = d_{\mathrm{u}}(X,Y)+\eta .
\]
Thus $N_0(k+1,n_1,\eta) \in \mathcal{N}_k$, and $N_0(k,n_1,\eta) \leq N_0(k+1,n_1,\eta)$. The monotonicity in $n_1$ holds because the pairs of lists of sizes at most $n_1$ are among the pairs of lists of sizes at most $n_1+1$, so that every element of the corresponding set for $n_1+1$ belongs to $\mathcal{N}_k$.

\emph{(c) Boundedness and eventual constancy in $k$.} The quantified form of Proposition~\ref{prop:univcat}, part 2, proved in the second paragraph of the proof of that part with $\epsi = \tfrac{\eta}{5}$, gives an integer $N(n_1,\eta) \geq 1$, which depends only on $n_1$ and $\eta$, such that $0 \leq d_{h_N}(X,Y)-d_{\mathrm{u}}(X,Y) \leq \eta$ for every $N \geq N(n_1,\eta)$, every $k \geq 1$ and all $k$-lists $X,Y$ of sizes at most $n_1$. Hence $N(n_1,\eta) \in \mathcal{N}_k$ and $N_0(k,n_1,\eta) \leq N(n_1,\eta)$ for every $k \geq 1$, which proves $\sup_{k \geq 1}N_0(k,n_1,\eta) < \infty$. By (b), $(N_0(k,n_1,\eta))_{k \geq 1}$ is a nondecreasing sequence of positive integers, bounded above by $N(n_1,\eta)$. Such a sequence takes only finitely many values, so that, for fixed $n_1,\eta$, it is eventually constant, equal to its supremum.

\begin{cor}
\label{cor:size}
Let $k \geq 1$, $n_1 \geq 2$ and $0 < \eta < 2$. Then $N_0(k,n_1,\eta) \geq n_1(1-\tfrac{\eta}{2})$, and
\[
 \liminf_{\eta \to 0^+}\eta\log N_0(k,n_1,\eta) \geq 2\log n_1 .
\]
\end{cor}

\begin{proof}
Take the example of Proposition~\ref{prop:univcat}, part 3, with $n = n_1$, and repeat it $k$ times: $X \ov{\mathrm{def}}{=} (\rho,\ldots,\rho)$ and $Y \ov{\mathrm{def}}{=} (\tfrac{1}{n_1}I_{n_1},\ldots,\tfrac{1}{n_1}I_{n_1})$. Then $d_{\mathrm{u}}(X,Y) = 0$ and $d_{h_N}(X,Y)$ equals \eqref{eq:harmonic-exact}, since all the labels are equal. For $N \ov{\mathrm{def}}{=} N_0(k,n_1,\eta)$ we have $d_{h_N}(X,Y) \leq \eta$, hence $2(1-\tfrac{N}{n_1}) \leq \eta$ by part 3, since $\rank h_N = N$. This is the first assertion. Since $d_{h_N}(X,Y) > 0$ for every $N$, we have $N_0(k,n_1,\eta) \to \infty$ as $\eta \to 0^+$, since for any fixed $M \geq 1$ the minimum of the finitely many positive numbers $d_{h_N}(X,Y)$, $1 \leq N \leq M$, is positive. We obtain $\eta\log N_0 \geq (\log N_0)d_{h_{N_0}}(X,Y) \to 2\log n_1$ by part 3.
\end{proof}

\begin{remark}
\label{rem:univcat}
\normalfont
1. For one label the harmonic densities give an explicit rate: by Lemma~\ref{lem:sorting}, $d_{h_l}((\rho),(\rho')) \leq \tfrac{4(d-1)}{H_l}$ for densities of size $d$. This is the embezzlement theorem of van Dam and Hayden \cite{DH}. For the embedding of a pure state of Schmidt rank $m$ into their embezzling state of Schmidt rank $N$, whose reduced density is $h_N$, they give the trace norm estimate $\tfrac{2\log m}{\log N}$ for the reduced densities \cite[(7)]{DH}; Lemma~\ref{lem:sorting} is the corresponding estimate between two arbitrary densities of size $d$, and its constant $4(d-1)$ may be replaced by $4\min(d-1,\log(2d))$, see the paragraph following its proof. This is of the order $\tfrac{\log d}{\log l}$ of the estimate \cite[(7)]{DH}. Part 3 of Proposition~\ref{prop:univcat} shows that the order $\tfrac{1}{\log l}$ cannot be improved, already for $d = 2$.

2. For $k \geq 2$, the combination of Theorem~\ref{thm:upper-bound} and Proposition~\ref{prop:univcat} gives
\[
 \lim_{N \to \infty}d_{h_N}(X,\Phi(X)) = d_{\mathrm{u}}(X,\Phi(X)) \leq C_*b(k\delta(X,\Phi)).
\]
However, our proof gives no estimate of the rate of convergence in $N$, since part 1 of Proposition~\ref{prop:univcat} is obtained from an arbitrary competitor $h$ and the catalysts of Theorem~\ref{thm:master} are not controlled. The dependence of $N_0(k,n_1,\eta)$ on $k$ and $n_1$ is discussed in Section~\ref{sec:questions}.

3. The example of Corollary~\ref{cor:size} gives more. For $n \geq 2$ put $\theta_n \ov{\mathrm{def}}{=} 2(1-\tfrac{n-1}{nH_{n-1}})$. Let $k \geq 1$ and $n_1 \geq 2$. Then $\theta_{n_1} \geq 1$, and for $0 < \eta < \theta_{n_1}$, for instance $0 < \eta < 1$, the integer $N_0 \ov{\mathrm{def}}{=} N_0(k,n_1,\eta)$ satisfies
\[
 N_0 \geq n_1 ,
 \qquad
 \eta(1+\log N_0) \geq 2\log n_1-\frac{6n_1}{N_0} ,
 \qquad
 N_0 \geq \e^{-1-\frac{3}{\eta}}n_1^{\frac{2}{\eta}} .
\]
In particular $\eta\log N_0 \geq 2\log n_1-\eta-\tfrac{6n_1}{N_0}$, with $N_0 \to \infty$ as $\eta \to 0^+$, and, for every fixed $0 < \eta < 1$, $\liminf_{n_1 \to \infty}(\eta\log N_0(k,n_1,\eta)-2\log n_1) \geq -\eta$.

Indeed, let $n \ov{\mathrm{def}}{=} n_1$, let $X$ and $Y$ be the $k$-lists of the proof of Corollary~\ref{cor:size}, and put $d_N \ov{\mathrm{def}}{=} d_{h_N}(X,Y)$, given by \eqref{eq:harmonic-exact}. Since $d_{\mathrm{u}}(X,Y) = 0$, the definition of $N_0$ gives $d_{N_0} \leq \eta$.

\emph{The levels $N < n$.} For $1 \leq N < n$ we have $q = 0$ and $r' = N$ in \eqref{eq:harmonic-exact}, so that $d_N = 2(1-\tfrac{N}{nH_N})$. The sequence $(\tfrac{N}{H_N})_{N \geq 1}$ is nondecreasing, since
\[
 (N+1)H_N-NH_{N+1} = (N+1)H_N-NH_N-\frac{N}{N+1} = H_N-\frac{N}{N+1} \geq 0 ,
\]
because $H_N \geq 1 \geq \tfrac{N}{N+1}$. Hence $d_N \geq d_{n-1} = \theta_n$ for $1 \leq N \leq n-1$. Next, $\theta_n \geq 1$ is equivalent to $nH_{n-1} \geq 2(n-1)$. This holds with equality for $n = 2$, and
\[
 \big((n+1)H_n-2n\big)-\big(nH_{n-1}-2(n-1)\big) = H_n+n(H_n-H_{n-1})-2 = H_n-1 \geq 0 ,
\]
since $n(H_n-H_{n-1}) = 1$, so that it holds for every $n \geq 2$ by induction. Since $d_{N_0} \leq \eta < \theta_n \leq d_N$ for $N < n$, we obtain $N_0 \geq n$.

\emph{A lower bound for $d_N$, $N \geq n$.} Let $N \geq n$ and write $N = qn+r'$ with $q \geq 1$ and $0 \leq r' < n$. By integration on $[q+1,N+1]$,
\[
 H_N-H_q = \sum_{j=q+1}^N\frac{1}{j} \geq \log\frac{N+1}{q+1} \geq \log\frac{qn+1}{q+1} = \log\Big(n-\frac{n-1}{q+1}\Big) = \log n+\log(1-x) ,
\]
where $x \ov{\mathrm{def}}{=} \tfrac{n-1}{n(q+1)} < \tfrac{1}{q+1} \leq \tfrac{1}{2}$. Since $\log\tfrac{1}{1-x} = \log(1+\tfrac{x}{1-x}) \leq \tfrac{x}{1-x} \leq 2x$ for $0 \leq x \leq \tfrac{1}{2}$, we get $H_N-H_q \geq \log n-2x \geq \log n-\tfrac{2}{q+1}$. Moreover $\tfrac{r'}{n(q+1)} \leq \tfrac{n-1}{n(q+1)} < \tfrac{1}{q+1}$. Hence
\[
 H_N-H_q-\frac{r'}{n(q+1)} \geq \log n-\frac{3}{q+1} .
\]
The left-hand side equals $\tfrac{H_N}{2}d_N$ by \eqref{eq:harmonic-exact}, hence is positive. Since $0 < H_N \leq 1+\int_1^N\tfrac{\d x}{x} = 1+\log N$, we obtain
\begin{align*}
 d_N &= \frac{2}{H_N}\Big(H_N-H_q-\frac{r'}{n(q+1)}\Big) \\
 &\geq \frac{2}{1+\log N}\Big(H_N-H_q-\frac{r'}{n(q+1)}\Big) \geq \frac{2}{1+\log N}\Big(\log n-\frac{3}{q+1}\Big) .
\end{align*}
Finally $q+1 > \tfrac{N}{n}$, since $N < (q+1)n$, and $q+1 \geq 2$. Therefore, for $N \geq n$,
\[
 d_N \geq \frac{2}{1+\log N}\Big(\log n-\frac{3n}{N}\Big)
 \quad\text{and}\quad
 d_N \geq \frac{2}{1+\log N}\Big(\log n-\frac{3}{2}\Big) .
\]

\emph{Conclusion.} Since $N_0 \geq n$, the last two bounds apply to $N = N_0$. Since $d_{N_0} \leq \eta$, the first bound gives $\eta(1+\log N_0) \geq 2\log n-\tfrac{6n}{N_0}$, and the second one gives $\eta(1+\log N_0) \geq 2\log n-3$, that is $\log N_0 \geq \tfrac{2\log n-3}{\eta}-1$, which is the third inequality. As $\eta \to 0^+$ we have $N_0 \to \infty$ by the proof of Corollary~\ref{cor:size}, so that $\tfrac{6n}{N_0} \to 0$. For fixed $0 < \eta < 1$, the third inequality gives $\tfrac{n}{N_0} \leq \e^{1+\frac{3}{\eta}}n^{1-\frac{2}{\eta}} \to 0$ as $n \to \infty$, since $\tfrac{2}{\eta} > 1$, and the second inequality gives the last assertion.

4. For the single pair $((\rho),(\tfrac{1}{n}I_n))$ the constant $2\log n$ cannot be improved. Let $N^*(\eta)$ be the least integer such that $d_{h_M}((\rho),(\tfrac{1}{n}I_n)) \leq \eta$ for all $M \geq N^*(\eta)$. For $N \geq 2n$ we have $q = \lfloor\tfrac{N}{n}\rfloor \geq \tfrac{N}{n}-1 \geq \tfrac{N}{2n}$, hence $\tfrac{N}{q} \leq \tfrac{nN}{N-n} = \tfrac{n}{1-n/N}$. By \eqref{eq:harmonic-exact}, in which we drop the nonnegative term $\tfrac{r'}{n(q+1)}$, and by the bounds $\sum_{j=q+1}^N\tfrac{1}{j} \leq \log\tfrac{N}{q}$ of the proof of Proposition~\ref{prop:univcat}, part 3, $H_N \geq \log(N+1)$ and $\log\tfrac{1}{1-x} \leq 2x$ for $0 \leq x \leq \tfrac{1}{2}$, applied with $x = \tfrac{n}{N}$, we obtain
\[
 d_{h_N}\Big((\rho),\Big(\frac{1}{n}I_n\Big)\Big) \leq \frac{2(H_N-H_q)}{H_N} \leq \frac{2}{\log(N+1)}\log\frac{n}{1-\frac{n}{N}} \leq \frac{2}{\log(N+1)}\Big(\log n+\frac{2n}{N}\Big) .
\]
The right-hand side is a decreasing function of $N$. Let $0 < \epsi \leq 1$, and let $\eta > 0$ be so small that $N_\eta \ov{\mathrm{def}}{=} \lceil\e^{2(\log n+\epsi)/\eta}\rceil \geq \tfrac{2n}{\epsi}$. For $M \geq N_\eta$ we have $M \geq 2n$, $\tfrac{2n}{M} \leq \epsi$ and $\log(M+1) > \tfrac{2(\log n+\epsi)}{\eta}$, so that the last display gives $d_{h_M}((\rho),(\tfrac{1}{n}I_n)) < \eta$. Hence $N^*(\eta) \leq N_\eta \leq 2\e^{2(\log n+\epsi)/\eta}$, since $\lceil y\rceil \leq 2y$ for $y \geq 1$, so that $\eta\log N^*(\eta) \leq 2\log n+2\epsi+\eta\log 2$. Letting first $\eta \to 0^+$ and then $\epsi \to 0^+$, and using the argument of the proof of Corollary~\ref{cor:size} for the lower bound, we obtain $\eta\log N^*(\eta) \to 2\log n$ as $\eta \to 0^+$. Thus, as $\eta \to 0^+$, this example cannot give a lower bound $N_0(k,n_1,\eta) \geq n_1^{c/\eta}$ with a constant $c > 2$; such a bound would require other examples.
\end{remark}


\section{Further results}
\label{sec:further}

We first examine how commutativity changes the logarithmic rate of Theorem~\ref{thm:main}. When both lists are classical we obtain a sharp square-root rate in the recovery error. Commutativity on just one side still gives a power bound, but the square-root rate fails even for qubits. We then turn to factors with separable predual, where exact recovery need no longer imply approximate simultaneous implementation.

\subsection{Classical lists under a recovery constraint}
\label{subsec:classical-rec}

The square-root estimate of Proposition~\ref{prop:classical} is under a Holevo-loss constraint. Consider instead the recovery constraint. Let $\varpi^{\mathrm{cl}}_k(t)$ be defined as $\varpi_k(t)$ in Definition~\ref{defi:moduli}, the supremum running only over the classical $k$-lists $X$ and the channels $\Phi$ for which $\Phi(X)$ is classical. For $k \geq 2$ and $0 < t < 1$ we have
\[
 t \leq \varpi^{\mathrm{cl}}_k(t) \leq \Big(2kg_k\Big(\frac{t}{2}\Big)\Big)^{\frac{1}{2}} .
\]
Indeed, the lower bound is given by Proposition~\ref{prop:bernoulli} with $x = \tfrac{t}{2}$, for which the recovery error and the catalytic distance are both equal to $t$. For the upper bound, if $r(X,\Phi) \leq t$, then \eqref{eq:delta-max} and \eqref{eq:delta-star-bounds} give $\max_i\delta_i(X,\Phi) \leq k\delta(X,\Phi) \leq kg_k(\tfrac{t}{2})$, and Proposition~\ref{prop:classical} applies. By Theorem~\ref{thm:labels}, part 4, there is no bound tending to zero uniformly in $k$.

The following estimate removes the logarithmic factor in the upper bound and gives the matching power of $t$ in the lower bound.

\begin{thm}
\label{thm:classical-recovery}
For every integer $k \geq 2$ and every $0 < t < 1$ we have
\[
 \frac{\sqrt t}{2\pi} \leq \varpi^{\mathrm{cl}}_k(t)
 \leq \Big(\frac{k^2+2k}{2}\Big)^{\frac12}\sqrt t \leq k\sqrt t .
\]
The upper bounds hold for all $t \geq 0$. Thus for each fixed $k \geq 2$ the order as $t \to 0^+$ is $\sqrt t$.
\end{thm}

\begin{proof}
We first derive the bound $\sqrt{3}k\sqrt t$ and sharpen it in Step~4. Steps~5--7 give the lower bound. The calculation in Step~1 will also be used in Subsection~\ref{subsec:semi}.

\emph{Step 1: a square estimate.}
Let $p_1,\ldots,p_k$ be probability vectors on a finite set $\mathcal{X}$, put $b \ov{\mathrm{def}}{=} \tfrac{1}{k}\sum_{i=1}^k p_i$ and put $f_i(x) \ov{\mathrm{def}}{=} p_i(x)/b(x)$ if $b(x) > 0$ and $f_i(x) \ov{\mathrm{def}}{=} 0$ otherwise.
In this subsection and the next the letter $b$ denotes this probability vector, the mean of the list; the function $b$ of \eqref{eq:b} does not occur in these two subsections.
Then $0 \leq f_i \leq k$ and $p_i = bf_i$.
Indeed, $p_i \leq \sum_{j=1}^kp_j = kb$, so that $p_i(x) = 0$ whenever $b(x) = 0$, and $f_i(x) = p_i(x)/b(x) \leq k$ whenever $b(x) > 0$; thus $p_i(x) = b(x)f_i(x)$ for every $x \in \mathcal{X}$, both sides vanishing when $b(x) = 0$.
Suppose that $T$ is a stochastic matrix on $\mathcal{X}$ with $\|Tp_i-p_i\|_1 \leq s$ for every $i$.
Here $T(z|x) \geq 0$ for all $x,z \in \mathcal{X}$ and $\sum_zT(z|x) = 1$ for every $x \in \mathcal{X}$, and $T$ acts on vectors by $(Tp)(z) \ov{\mathrm{def}}{=} \sum_xT(z|x)p(x)$.
Averaging gives $\|Tb-b\|_1 \leq s$.
Indeed $Tb-b = \tfrac{1}{k}\sum_{i=1}^k(Tp_i-p_i)$, so that $\|Tb-b\|_1 \leq \tfrac{1}{k}\sum_{i=1}^k\|Tp_i-p_i\|_1 \leq s$. The numbers $b(x)T(z|x)$ form a probability vector on $\mathcal{X} \times \mathcal{X}$, the law of a pair $(x,z)$, and $\E$ denotes the corresponding expectation. Its first marginal is $b$ and its second marginal is $Tb$. Since $bf_i = p_i$,
\begin{gather*}
 \E f_i(x)^2 = \sum_xb(x)f_i(x)^2 ,\quad
 \E f_i(z)^2 = \sum_z(Tb)(z)f_i(z)^2 ,\\
 \E f_i(x)f_i(z) = \sum_{x,z}p_i(x)T(z|x)f_i(z) = \sum_z(Tp_i)(z)f_i(z) ,
\end{gather*}
and $\sum_xb(x)f_i(x)^2 = \sum_xp_i(x)f_i(x) = \sum_zp_i(z)f_i(z)$.
For the law $b(x)T(z|x)$ of $(x,z)$, expanding the square gives
\begin{align}
 \E (f_i(x)-f_i(z))^2
 &= \sum_x b(x)f_i(x)^2 + \sum_z (Tb)(z)f_i(z)^2
    -2\sum_z (Tp_i)(z)f_i(z) \notag\\
 &= \sum_z (Tb-b)(z)f_i(z)^2 -2\sum_z (Tp_i-p_i)(z)f_i(z) \label{eq:square-identity}\\
 &\leq k^2s+2ks \leq 3k^2s . \label{eq:square-estimate}
\end{align}
Here we used $\sum_x b(x)f_i(x)^2 = \sum_z p_i(z)f_i(z)$.
More precisely, the second line equals the first one plus $2\sum_zp_i(z)f_i(z)-2\sum_zb(z)f_i(z)^2$, which vanishes by this identity. For the last line we used $|\sum_z\mu(z)\theta(z)| \leq \|\mu\|_1\max_z|\theta(z)|$ for real vectors $\mu,\theta$ on $\mathcal{X}$, together with $0 \leq f_i^2 \leq k^2$ and $0 \leq f_i \leq k$:
\begin{gather*}
 \Big|\sum_z (Tb-b)(z)f_i(z)^2\Big| \leq \|Tb-b\|_1\max_zf_i(z)^2 \leq k^2s ,\\
 \Big|\sum_z (Tp_i-p_i)(z)f_i(z)\Big| \leq \|Tp_i-p_i\|_1\max_zf_i(z) \leq ks ,
\end{gather*}
and finally $2ks \leq 2k^2s$, since $k \geq 1$.
No invariance of $b$ under $T$ is assumed.
The points $z$ with $b(z) = 0$, which may carry mass of $Tb$, contribute nothing to the two sums of equation \eqref{eq:square-identity}, since $f_i(z) = 0$ there.

\emph{A sharper constant.} The vectors $Tb-b$ and $Tp_i-p_i$ have total mass zero, since $T$ is stochastic. If $\mu$ is a real vector on $\mathcal{X}$ with $\sum_z\mu(z) = 0$ and $\theta$ is a real function on $\mathcal{X}$ with values in an interval $[c_1,c_2]$, then
\[
 \Big|\sum_z\mu(z)\theta(z)\Big| = \Big|\sum_z\mu(z)\Big(\theta(z)-\frac{c_1+c_2}{2}\Big)\Big| \leq \frac{c_2-c_1}{2}\|\mu\|_1 .
\]
Applied in equation \eqref{eq:square-identity} to $\theta = f_i^2$, with values in $[0,k^2]$, and to $\theta = f_i$, with values in $[0,k]$, this bounds the two terms by $\tfrac{k^2s}{2}$ and $2\cdot\tfrac{ks}{2}$, so that
\[
 \E (f_i(x)-f_i(z))^2 \leq \frac{k^2+2k}{2}s \leq k^2s \qquad (k \geq 2),
\]
the last inequality because $k^2+2k \leq 2k^2$ for $k \geq 2$. We keep the constant $3k^2$ of equation \eqref{eq:square-estimate} in the main line of the argument and record the consequence at the end of Step~4.

\emph{Step 2: reduction of both channels to stochastic matrices.}
In the notation of the proof of Proposition~\ref{prop:classical}, take $b = \bar p$.
Thus $X = (A_1,\ldots,A_k)$ is a classical $k$-list on $H$, $\Phi \co \B(H) \to \B(K)$ is a channel such that $\Phi(X)$ is classical and $r(X,\Phi) \leq t$, $A_i = \sum_xp_i(x)\xi_x\xi_x^*$ and $A'_i = \sum_yq_i(y)\zeta_y\zeta_y^*$ in orthonormal bases $(\xi_x)_{x \in \mathcal{X}}$ of $H$ and $(\zeta_y)_{y \in \mathcal{Y}}$ of $K$, $S(y|x) = \la\zeta_y,\Phi(\xi_x\xi_x^*)\zeta_y\ra$, $q_i = Sp_i$, $\bar q = \tfrac{1}{k}\sum_iq_i = Sb$, and $d_{\mathrm{u}}(X,\Phi(X)) = d_{\mathrm{u}}(p,q)$ by Step~1 of that proof. The channel $\Phi$ is arbitrary: the operators $\Phi(\xi_x\xi_x^*)$ need not be diagonal in the basis $(\zeta_y)$, but only their diagonal entries enter, since the outputs $A'_i$ are diagonal. We recall the other objects of that proof which are used below. In Step~2 of that proof a probability vector $\pi_0$ on $\mathcal{X}$ is fixed and the posterior matrix $\pi$, a stochastic matrix from $\mathcal{Y}$ to $\mathcal{X}$, is defined by $\pi(x|y) = \bar p(x)S(y|x)/\bar q(y)$ if $\bar q(y) > 0$ and $\pi(x|y) = \pi_0(x)$ otherwise; the lifts are the probability vectors $P_i(x,y) = p_i(x)S(y|x)$ and $Q_i(x,y) = q_i(y)\pi(x|y)$ on $\mathcal{X} \times \mathcal{Y}$, and $\bar P(x,y) = \bar p(x)S(y|x) = \tfrac{1}{k}\sum_{i=1}^kP_i(x,y)$. The claim \eqref{eq:lifts-zero}, namely $d_{\mathrm{u}}(p,P) = 0$ and $d_{\mathrm{u}}(Q,q) = 0$, was derived there from Lemma~\ref{lem:fiber}, applied to the matrix $S$ and to the matrix $\pi$, from \eqref{eq:du-isometric} and from the symmetry in Lemma~\ref{lem:qtriangle}; it uses only that the matrices $S$ and $\pi$ are stochastic. In this subsection the letter $\pi$ denotes this posterior matrix only when it is called a matrix, carries its arguments, as in $\pi(x|y)$, or is applied to a vector, as in $\pi q_i$, and $\pi_0$ is the above probability vector; everywhere else $\pi$ is the number $\pi$.
Choose a return channel with maximum error at most $t$ and measure its outputs in the basis $(\xi_x)$.
More precisely, since the minimum defining $r(X,\Phi)$ is attained, there is a channel $\Psi \co \B(K) \to \B(H)$ with $\|\Psi(A'_i)-A_i\|_1 \leq t$ for every $i$, and we put
\[
 D(z|y) \ov{\mathrm{def}}{=} \la\xi_z,\Psi(\zeta_y\zeta_y^*)\xi_z\ra
 \quad (y \in \mathcal{Y},\quad z \in \mathcal{X}) .
\]
These numbers are nonnegative since $\Psi(\zeta_y\zeta_y^*) \geq 0$, and $\sum_zD(z|y) = \Tr\Psi(\zeta_y\zeta_y^*) = 1$.
Its action on the diagonal states in the basis $(\zeta_y)$ defines a stochastic matrix $D$ with $\|Dq_i-p_i\|_1 \leq t$ by trace norm contraction.
Indeed, by linearity $(Dq_i)(z) = \la\xi_z,\Psi(A'_i)\xi_z\ra$, while $p_i(z) = \la\xi_z,A_i\xi_z\ra$. Let $\Gamma_\xi(w) \ov{\mathrm{def}}{=} \sum_z\la\xi_z,w\xi_z\ra\xi_z\xi_z^*$ be the pinching in the basis $(\xi_z)$, that is, the measurement in this basis, a channel on $\B(H)$ with Kraus operators $\xi_z\xi_z^*$. Then $\sum_z(Dq_i-p_i)(z)\xi_z\xi_z^* = \Gamma_\xi(\Psi(A'_i)-A_i)$. The trace norm of a diagonal operator is the $\ell^1$-norm of its diagonal, and channels contract the trace norm of selfadjoint operators. Hence
\[
 \norm{Dq_i-p_i}_1 = \bnorm{\Gamma_\xi\big(\Psi(A'_i)-A_i\big)}_1 \leq \bnorm{\Psi(A'_i)-A_i}_1 \leq t
 \quad (1 \leq i \leq k).
\]
Conversely, let $D$ be any stochastic matrix from $\mathcal{Y}$ to $\mathcal{X}$. The channel
\[
 \B(K) \to \B(H), \quad w \mapsto \sum_{y,z}D(z|y)\la\zeta_y,w\zeta_y\ra\xi_z\xi_z^*
\]
maps $A'_i$ to $\sum_z(Dq_i)(z)\xi_z\xi_z^*$, so that $r(X,\Phi) \leq \max_i\norm{Dq_i-p_i}_1$. Applying the first part with $r(X,\Phi)$ in place of $t$ gives a stochastic matrix $D$ with $\max_i\norm{Dq_i-p_i}_1 \leq r(X,\Phi)$. Therefore $r(X,\Phi) = \min_D\max_i\norm{Dq_i-p_i}_1$, the minimum running over the stochastic matrices from $\mathcal{Y}$ to $\mathcal{X}$: the recovery error of a classical pair is a classical quantity.
Use $T = DS$ and the law $b(x)S(y|x)D(z|y)$ of $(x,y,z)$.
Here $T(z|x) = \sum_yD(z|y)S(y|x)$; this is a stochastic matrix from $\mathcal{X}$ to $\mathcal{X}$ with $Tp_i = DSp_i = Dq_i$, hence $\|Tp_i-p_i\|_1 \leq t$ for every $i$, and Step~1 applies with $s = t$.

\emph{Step 3: a Pythagorean decomposition.} The numbers $b(x)S(y|x)D(z|y)$ form a probability vector on $\mathcal{X} \times \mathcal{Y} \times \mathcal{X}$, and $\E$ now denotes the corresponding expectation. Summing over $y$, over $z$, or over $x$ and $z$, its marginals are $b(x)T(z|x)$ for $(x,z)$, $\bar P(x,y) = b(x)S(y|x)$ for $(x,y)$, and $(Sb)(y) = \bar q(y)$ for $y$.
Given $y$ with $\bar q(y) > 0$, the variables $x$ and $z$ are conditionally independent and the conditional mean of $f_i(x)$ is
\[
 g_i(y) \ov{\mathrm{def}}{=} \sum_x \frac{b(x)S(y|x)}{\bar q(y)} f_i(x)
 = \frac{q_i(y)}{\bar q(y)} .
\]
Indeed, the conditional law of $(x,z)$ given $y$ is the product law $\tfrac{b(x)S(y|x)}{\bar q(y)}D(z|y)$, since $\sum_xb(x)S(y|x) = \bar q(y)$ and $\sum_zD(z|y) = 1$, and the equality in the display uses $bf_i = p_i$ and $Sp_i = q_i$.
Set $g_i(y) = 0$ when $\bar q(y) = 0$.
The triples $(x,y,z)$ with $\bar q(y) = 0$ have probability zero, since then $b(x)S(y|x) \leq \bar q(y) = 0$ for every $x$. For every $y \in \mathcal{Y}$ we have
\begin{equation}
\label{eq:cond-mean}
 \sum_x b(x)S(y|x)\big(f_i(x)-g_i(y)\big) = q_i(y)-g_i(y)\bar q(y) = 0 .
\end{equation}
Indeed, if $\bar q(y) > 0$ this is the definition of $g_i(y)$, and if $\bar q(y) = 0$, then $q_i(y) \leq k\bar q(y) = 0$.
The conditional mean of $f_i(x)-g_i(y)$ given $y,z$ vanishes.
Explicitly, the conditional law of $x$ given $(y,z)$, for $(y,z)$ of positive probability, is $b(x)S(y|x)/\bar q(y)$, which does not depend on $z$, and the cross term in the expansion of $\big((f_i(x)-g_i(y))+(g_i(y)-f_i(z))\big)^2$ is
\begin{align*}
 \MoveEqLeft\sum_{x,y,z}b(x)S(y|x)D(z|y)\big(f_i(x)-g_i(y)\big)\big(g_i(y)-f_i(z)\big)\\
 &= \sum_{y,z}D(z|y)\big(g_i(y)-f_i(z)\big)\sum_xb(x)S(y|x)\big(f_i(x)-g_i(y)\big) = 0
\end{align*}
by equation \eqref{eq:cond-mean}.
Consequently
\[
 \E (f_i(x)-f_i(z))^2
 = \E (f_i(x)-g_i(y))^2 + \E (g_i(y)-f_i(z))^2 .
\]
The left-hand side depends only on the law $b(x)T(z|x)$ of $(x,z)$, so that Steps~1 and~2 give
\begin{equation}
\label{eq:cond-variance}
 \E (f_i(x)-g_i(y))^2 \leq \E (f_i(x)-f_i(z))^2 \leq 3k^2t .
\end{equation}

\emph{Step 4: the lifts and the upper bound.}
For the two lifts in that proof we have $P_i(x,y)-Q_i(x,y) = b(x)S(y|x)(f_i(x)-g_i(y))$, including at zero weights.
Indeed, $P_i(x,y) = p_i(x)S(y|x) = b(x)S(y|x)f_i(x)$, since $p_i = bf_i$. If $\bar q(y) > 0$, then $\pi(x|y) = b(x)S(y|x)/\bar q(y)$ and $Q_i(x,y) = q_i(y)\pi(x|y) = b(x)S(y|x)g_i(y)$. If $\bar q(y) = 0$, then $b(x)S(y|x) \leq \bar q(y) = 0$ for every $x$, so that the right-hand side and $P_i(x,y)$ vanish, and $Q_i(x,y) = q_i(y)\pi_0(x) = 0$, since $q_i(y) \leq k\bar q(y) = 0$.
By Cauchy--Schwarz,
\[
 \|P_i-Q_i\|_1 = \E |f_i(x)-g_i(y)|
 \leq \big(\E (f_i(x)-g_i(y))^2\big)^{\frac12} \leq \sqrt{3} k\sqrt t .
\]
Here the equality is $\|P_i-Q_i\|_1 = \sum_{x,y}b(x)S(y|x)|f_i(x)-g_i(y)|$, the Cauchy--Schwarz inequality is used for the probability vector $\bar P$, and the last inequality is equation \eqref{eq:cond-variance}.
By \eqref{eq:lifts-zero} and the triangle inequality, $d_{\mathrm{u}}(p,q) \leq \max_i\|P_i-Q_i\|_1$.
More precisely, the lists $P$ and $Q$ live on the same space $\Cbb^{\mathcal{X} \times \mathcal{Y}}$, so that the comparison $(1,I)$ gives $d_{\mathrm{u}}(P,Q) \leq \max_i\|P_i-Q_i\|_1$, and Lemma~\ref{lem:qtriangle} with \eqref{eq:lifts-zero} gives
\[
 d_{\mathrm{u}}(X,\Phi(X)) = d_{\mathrm{u}}(p,q) \leq d_{\mathrm{u}}(p,P)+d_{\mathrm{u}}(P,Q)+d_{\mathrm{u}}(Q,q) \leq 0+\max_{1 \leq i \leq k}\|P_i-Q_i\|_1+0 \leq \sqrt{3}k\sqrt t .
\]
This holds for every classical $k$-list $X$ and every channel $\Phi$ such that $\Phi(X)$ is classical and $r(X,\Phi) \leq t$; taking the supremum over all such pairs gives $\varpi^{\mathrm{cl}}_k(t) \leq \sqrt{3}k\sqrt t$. This proves the upper bound.
In fact we have shown $d_{\mathrm{u}}(X,\Phi(X)) \leq \sqrt{3}k r(X,\Phi)^{\frac{1}{2}}$ for all such data, with a constant independent of the sizes. With the sharper constant obtained after Step~1, the same argument gives $\E(f_i(x)-g_i(y))^2 \leq \tfrac{k^2+2k}{2}t$ in equation \eqref{eq:cond-variance}, hence
\[
 \varpi^{\mathrm{cl}}_k(t) \leq \Big(\frac{k^2+2k}{2}\Big)^{\frac{1}{2}}\sqrt t \leq k\sqrt t \qquad (k \geq 2,\quad t \geq 0),
\]
for instance $\varpi^{\mathrm{cl}}_2(t) \leq 2\sqrt t$.

\emph{The $\chi^2$ form of the estimate.} By \eqref{eq:cond-mean}, $\E f_i(x)g_i(y) = \sum_yg_i(y)\sum_xb(x)S(y|x)f_i(x) = \sum_yg_i(y)q_i(y) = \sum_y\bar q(y)g_i(y)^2 = \E g_i(y)^2$, since $q_i = \bar qg_i$. Hence
\[
 \E (f_i(x)-g_i(y))^2 = \E f_i(x)^2-\E g_i(y)^2
 = \sum_{x : b(x) > 0}\frac{p_i(x)^2}{b(x)}-\sum_{y : \bar q(y) > 0}\frac{q_i(y)^2}{\bar q(y)}
 = \chi^2(p_i\Vert b)-\chi^2(q_i\Vert\bar q) ,
\]
where $\chi^2(u\Vert v) \ov{\mathrm{def}}{=} \sum_{x : v(x) > 0}\tfrac{u(x)^2}{v(x)}-1$ is the $\chi^2$-divergence of two probability vectors $u,v$ on a finite set such that the support of $u$ is contained in that of $v$. This is the analogue of the chain rule of Step~3 of the proof of Proposition~\ref{prop:classical}, by which the relative entropy of $P_i$ with respect to $Q_i$ is equal to $\delta_i(X,\Phi)$. Thus Step~4 proves, for every classical $k$-list $X$ and every channel $\Phi$ with $\Phi(X)$ classical, without any recovery hypothesis,
\[
 d_{\mathrm{u}}(X,\Phi(X)) \leq \max_{1 \leq i \leq k}\big(\chi^2(p_i\Vert b)-\chi^2(q_i\Vert\bar q)\big)^{\frac{1}{2}} ,
\]
a $\chi^2$ analogue of Proposition~\ref{prop:classical}, in which the loss of $\chi^2$-divergence replaces twice the loss of relative entropy. The recovery hypothesis enters only through $\chi^2(p_i\Vert b)-\chi^2(q_i\Vert\bar q) \leq \E(f_i(x)-f_i(z))^2$, which is equation \eqref{eq:cond-variance}.

\emph{Step 5: an example.}
For the converse, fix an integer $m \geq 1$. Take the nodes $x_j \ov{\mathrm{def}}{=} j/m$ for $0 \leq j \leq m$ and the midpoints $y_l \ov{\mathrm{def}}{=} (l-\tfrac12)/m$ for $1 \leq l \leq m$.
Thus $y_l = \tfrac12(x_{l-1}+x_l)$.
Give the nodes the probability vector $b$ of mass $1/(2m)$ at each endpoint and $1/m$ at each interior node.
Its total mass is $\tfrac{2}{2m}+\tfrac{m-1}{m} = 1$ (for $m = 1$ there is no interior node), and it is the mean of the input list below, in accordance with Step~1.
Give each midpoint mass $1/m$, defining the probability vector $b'$. Put $f(x) \ov{\mathrm{def}}{=} 2x-1$ on $[0,1]$.
This affine function satisfies $|f| \leq 1$; the functions $f_i$ of Step~1 are, for this example, $1 \pm f$ and $1$, see the end of Step~6.
The first two input distributions are $p_\pm \ov{\mathrm{def}}{=} (1\pm f)b$, with all other inputs equal to $b$.
That is, $p_\pm(x_j) = (1 \pm f(x_j))b(x_j)$; there are no other inputs if $k = 2$.
They have mass one by reflection symmetry and are nonnegative since $|f| \leq 1$.
Indeed $b(x_{m-j}) = b(x_j)$ and $f(x_{m-j}) = -f(x_j)$, so that $\sum_jb(x_j)f(x_j) = 0$. The mean of the list is $b$.
Send each interior node to its two adjacent midpoints with equal probabilities and each endpoint to its unique adjacent midpoint.
That is, $S(y_1|x_0) = S(y_m|x_m) \ov{\mathrm{def}}{=} 1$ and $S(y_j|x_j) = S(y_{j+1}|x_j) \ov{\mathrm{def}}{=} \tfrac12$ for $1 \leq j \leq m-1$, all other entries being zero (for $m = 1$ both nodes are sent to $y_1$).
Each midpoint receives mass $1/(2m)$ from each adjacent node under $b$.
Indeed $S(y_l|x_{l-1})b(x_{l-1}) = S(y_l|x_l)b(x_l) = \tfrac{1}{2m}$, whether the node is an endpoint ($1\cdot\tfrac{1}{2m}$) or an interior node ($\tfrac12\cdot\tfrac1m$). Hence, for every function $\vartheta$ on the nodes,
\[
 \big(S(\vartheta b)\big)(y_l) = \frac{1}{2m}\big(\vartheta(x_{l-1})+\vartheta(x_l)\big) \quad (1 \leq l \leq m) .
\]
With $\vartheta = 1$ this gives $Sb = b'$, and with $\vartheta = 1 \pm f$ it gives $(Sp_\pm)(y_l) = \tfrac1m\big(1 \pm \tfrac12(f(x_{l-1})+f(x_l))\big)$.
Since $\tfrac12(f(x_{l-1})+f(x_l)) = f(y_l)$, the outputs are $q_\pm = (1\pm f)b'$ and copies of $b'$. Write $X,Y$ for these lists of diagonal densities.
They have sizes $m+1$ and $m$, both are classical, and $Y = \Phi_S(X)$.

Return each midpoint to its two adjacent nodes with equal probabilities.
That is, $R(x_{l-1}|y_l) = R(x_l|y_l) \ov{\mathrm{def}}{=} \tfrac12$ for $1 \leq l \leq m$. For every function $\vartheta'$ on the midpoints,
\begin{gather*}
 \big(R(\vartheta' b')\big)(x_j) = \frac{1}{2m}\big(\vartheta'(y_j)+\vartheta'(y_{j+1})\big) \quad (1 \leq j \leq m-1),\\
 \big(R(\vartheta' b')\big)(x_0) = \frac{\vartheta'(y_1)}{2m}, \quad \big(R(\vartheta' b')\big)(x_m) = \frac{\vartheta'(y_m)}{2m} .
\end{gather*}
This recovers $b$ exactly and also every interior entry of $p_\pm$, since $\tfrac12(f(y_j)+f(y_{j+1})) = f(x_j)$ for $1 \leq j < m$.
These are the cases $\vartheta' = 1$ and $\vartheta' = 1 \pm f$ of the last display. At the endpoints,
\[
 (Rq_\pm)(x_0)-p_\pm(x_0) = \pm\frac{1}{2m}\big(f(y_1)-f(x_0)\big), \qquad
 (Rq_\pm)(x_m)-p_\pm(x_m) = \pm\frac{1}{2m}\big(f(y_m)-f(x_m)\big) .
\]
At each endpoint the absolute error is $(1/(2m))(1/m) = 1/(2m^2)$, as $f$ changes by $1/m$ between an endpoint and the adjacent midpoint. The recovery error is therefore at most $1/m^2$.
Indeed, measured with the full trace norm,
\[
 r(X,\Phi_S) \leq \max\Big(\norm{Rq_+-p_+}_1,\norm{Rq_--p_-}_1,\norm{Rb'-b}_1\Big) = \frac{1}{2m^2}+\frac{1}{2m^2} = \frac{1}{m^2} .
\]
For $m = 1$ the outputs all equal the one-point density, $Rq_\pm = (\tfrac12,\tfrac12)$, and the error is $1$.

\emph{Step 6: a lower bound valid for every catalyst.}
Now fix any comparison $(h,U)$ with maximum error $\epsi$.
Here $h \in \mathcal{D}(\Cbb^a)$ is an arbitrary density, possibly singular, and $U$ is a unitary of $\Cbb^{m+1} \ot \Cbb^a$.
Identify distributions with diagonal matrices and extend the output distributions by zero to size $m+1$. Put
\[
 A \ov{\mathrm{def}}{=} U(b \ot h)U^*, \quad B \ov{\mathrm{def}}{=} b' \ot h,\quad
 F \ov{\mathrm{def}}{=} U(\diag(f(x_j))_{j=0}^m \ot I)U^* .
\]
Let $G$ be the diagonal matrix with entries $f(y_1),\ldots,f(y_m),f(y_1)$ tensored with the auxiliary identity. The last entry is free since the output there is zero. Then $F,G$ are selfadjoint contractions, $AF = FA$ and $BG = GB$.
Indeed, write $\Lambda \ov{\mathrm{def}}{=} \diag(f(x_j))_{j=0}^m$ and $\Lambda' \ov{\mathrm{def}}{=} \diag(f(y_1),\ldots,f(y_m),f(y_1))$, so that $F = U(\Lambda \ot I)U^*$ and $G = \Lambda' \ot I$, and regard $b,b'$ as diagonal matrices of size $m+1$, the last entry of $b'$ being $0$. Then $\norm{F} = \max_j|f(x_j)| = 1$ and $\norm{G} = \max_l|f(y_l)| = 1-\tfrac1m$. Since diagonal matrices commute,
\begin{gather*}
 FA = U(\Lambda \ot I)U^*U(b \ot h)U^* = U(\Lambda b \ot h)U^* = U(b\Lambda \ot h)U^* = AF ,\\
 GB = \Lambda'b' \ot h = b'\Lambda' \ot h = BG .
\end{gather*}
Since $p_\pm = b \pm \Lambda b$, we have $U(p_\pm \ot h)U^* = A \pm U(\Lambda b \ot h)U^* = A \pm AF$. Since $q_\pm = b' \pm \Lambda'b'$ on the padded space, the last entry of $\Lambda'$ multiplying a zero entry of $b'$, we have $q_\pm \ot h = B \pm BG$. Hence the errors at the labels $\pm$ are
\[
 \epsi_\pm(h,U) = \big\|(A-B) \pm (AF-BG)\big\|_1 \leq \epsi .
\]
Taking half sums and half differences gives $\|A-B\|_1 \leq \epsi$ and $\|AF-BG\|_1 \leq \epsi$, whence
\[
 \|A(F-G)\|_1 \leq \|AF-BG\|_1+\|(B-A)G\|_1 \leq 2\epsi .
\]
In detail, $A-B = \tfrac{1}{2}\big[\big((A-B)+(AF-BG)\big)+\big((A-B)-(AF-BG)\big)\big]$ and $AF-BG = \tfrac{1}{2}\big[\big((A-B)+(AF-BG)\big)-\big((A-B)-(AF-BG)\big)\big]$ give $\|A-B\|_1 \leq \tfrac{1}{2}(\epsi_++\epsi_-) \leq \epsi$ and $\|AF-BG\|_1 \leq \epsi$; then $A(F-G) = (AF-BG)+(B-A)G$ and $\|(B-A)G\|_1 \leq \|B-A\|_1\norm{G} \leq \epsi$. The labels $3,\ldots,k$, whose inputs and outputs are $b$ and $b'$, are not used.
For $v > 0$, differentiating $u \mapsto \e^{\i uF}\e^{\i(v-u)G}$ gives $\i\e^{\i uF}(F-G)\e^{\i(v-u)G}$.
Indeed, $F$ commutes with $\e^{\i uF}$ and $G$ with $\e^{\i(v-u)G}$, so that the derivative is $\i F\e^{\i uF}\e^{\i(v-u)G}-\e^{\i uF}(\i G)\e^{\i(v-u)G}$. Integrating from $0$ to $v$ gives
\[
 \e^{\i vF}-\e^{\i vG} = \i\int_0^v\e^{\i uF}(F-G)\e^{\i(v-u)G}\d u .
\]
Multiplying this identity on the left by $A$, using $AF = FA$ and taking trace norms, we obtain
\[
 \|A(\e^{\i vF}-\e^{\i vG})\|_1
 \leq \int_0^v\|\e^{\i uF}A(F-G)\e^{\i(v-u)G}\|_1\d u
 = v\|A(F-G)\|_1 .
\]
Here $AF = FA$ implies that $A$ commutes with every $\e^{\i uF} = \sum_{n \geq 0}\tfrac{(\i u)^n}{n!}F^n$, so that $A(\e^{\i vF}-\e^{\i vG}) = \i\int_0^v\e^{\i uF}A(F-G)\e^{\i(v-u)G}\d u$; we used that the trace norm of the integral of a continuous matrix valued function is at most the integral of the trace norms, and the unitary invariance of the trace norm. The right-hand side is at most $2v\epsi$.
Take $v = \pi m$. Since $mf(x_j) = 2j-m$ and $mf(y_l) = 2l-1-m$, the two exponentials equal $(-1)^m I$ and $-(-1)^m I$, respectively, also on the added coordinate.
Indeed $\e^{\i\pi mf(x_j)} = (-1)^{2j-m} = (-1)^m$ for $0 \leq j \leq m$, hence $\e^{\i\pi mF} = U(\e^{\i\pi m\Lambda} \ot I)U^* = (-1)^mI$, and $\e^{\i\pi mf(y_l)} = (-1)^{2l-1-m} = -(-1)^m$ for $1 \leq l \leq m$, also for the entry $f(y_1)$ placed on the added coordinate, hence $\e^{\i\pi mG} = \e^{\i\pi m\Lambda'} \ot I = -(-1)^mI$. Therefore $A(\e^{\i\pi mF}-\e^{\i\pi mG}) = 2(-1)^mA$, whose trace norm is $2\Tr A = 2\Tr(b \ot h) = 2$, since $A \geq 0$.
Thus $2 = 2\Tr A \leq 2\pi m\epsi$. This bound holds for every comparison, including for singular $h$, so $d_{\mathrm{u}}(X,Y) \geq 1/(\pi m)$.
For $m = 1$ the outputs coincide and the argument of Proposition~\ref{prop:bernoulli} gives the better bound $d_{\mathrm{u}}(X,Y) \geq \tfrac12\norm{p_+-p_-}_1 = 1$.

Conversely, the first part of this subsection gives a matching upper bound for this example. All nodes have positive $b$-mass and all midpoints have positive $b'$-mass, so that, in the notation of Steps~1--4, $f_\pm = p_\pm/b = 1 \pm f$ on the nodes, $g_\pm = q_\pm/b' = 1 \pm f$ on the midpoints, and $f_i = g_i = 1$ for $3 \leq i \leq k$. If $S(y_l|x_j) > 0$, the midpoint $y_l$ is adjacent to the node $x_j$, so that $|x_j-y_l| = \tfrac{1}{2m}$ and $|f(x_j)-f(y_l)| = \tfrac{1}{m}$. Hence
\[
 \|P_\pm-Q_\pm\|_1 = \sum_{j,l}b(x_j)S(y_l|x_j)|f(x_j)-f(y_l)| = \frac{1}{m} ,
 \qquad \|P_i-Q_i\|_1 = 0 \quad (3 \leq i \leq k) ,
\]
and Step~4 gives
\[
 \frac{1}{\pi m} \leq d_{\mathrm{u}}(X,Y) \leq \frac{1}{m} , \qquad r(X,\Phi_S) \leq \frac{1}{m^2} ,
\]
so that the lower bound is sharp for this example up to the factor $\pi$.

\emph{Step 7: choice of $m$.}
Choosing $m = \lceil 1/\sqrt t\rceil$ gives $1/m^2 \leq t$ and $m \leq 2/\sqrt t$, as required.
Indeed $m \geq 1/\sqrt t$ gives $r(X,\Phi_S) \leq 1/m^2 \leq t$, and since $0 < t < 1$ we have $1/\sqrt t > 1$, hence $m < 1/\sqrt t+1 < 2/\sqrt t$. The pair $(X,\Phi_S)$ is admissible in the definition of $\varpi^{\mathrm{cl}}_k(t)$, since $X$ and $Y = \Phi_S(X)$ are classical, and Step~6 gives
\[
 \varpi^{\mathrm{cl}}_k(t) \geq d_{\mathrm{u}}(X,\Phi_S(X)) \geq \frac{1}{\pi m} \geq \frac{\sqrt t}{2\pi} .
\]
\end{proof}

\emph{Comparison of the estimates.} Combining the preliminary bounds above with Step~4 and Step~7, we obtain for every integer $k \geq 2$ and $0 < t < 1$
\[
 \max\Big(t,\frac{\sqrt t}{2\pi}\Big) \leq \varpi^{\mathrm{cl}}_k(t) \leq \min\Big(2,\Big(\frac{k^2+2k}{2}\Big)^{\frac{1}{2}}\sqrt t,\Big(2kg_k\Big(\frac{t}{2}\Big)\Big)^{\frac{1}{2}}\Big) ,
\]
the bound $2$ being that of Proposition~\ref{prop:basic}, part 1. The new lower bound is the larger one exactly when $t < \tfrac{1}{4\pi^2}$. Since $s \leq (1+s)\log(1+s) \leq s+\tfrac{s^2}{2}$ for $s \geq 0$ (both differences vanish at $0$ and have the nonnegative derivatives $\log(1+s)$ and $s-\log(1+s)$), the definition \eqref{eq:gk} gives
\[
 kt\Big(1+\log\frac{2k}{t}\Big) \leq 2kg_k\Big(\frac{t}{2}\Big) \leq kt\Big(1+\frac{t}{4}+\log\frac{2k}{t}\Big) .
\]
Moreover $t \mapsto g_k(\tfrac{t}{2})/t$ is decreasing, since $sg_k'(s)-g_k(s) = -\log(1+s) < 0$ for $s > 0$. Hence the bound $\sqrt{3}k\sqrt t$ obtained before the refinement in Step~4 is at most $(2kg_k(\tfrac{t}{2}))^{\frac12}$ exactly for $t$ below a single crossing point, which lies between $2k\e^{1-3k}$ (where $3k = 1+\log\tfrac{2k}{t}$) and the solution of $3k = 1+\tfrac{t}{4}+\log\tfrac{2k}{t}$; numerically it is $0.0271\ldots$ for $k = 2$ and $5.087\ldots\cdot 10^{-12}$ for $k = 10$. In the other direction, for $\tfrac{t}{2} \leq \tfrac12$ we have $(1+\tfrac{t}{2})\log(1+\tfrac{t}{2}) \leq \tfrac{3t}{4}$, hence $2g_k(\tfrac{t}{2}) \leq t(\log k+\tfrac32+\log 2+\log\tfrac{1}{t})$, so that $(2kg_k(\tfrac{t}{2}))^{\frac12} \leq \sqrt{3}k\sqrt t$ whenever $\log k+3+\log\tfrac{1}{t} \leq 3k$. For the sharper bound, the same monotonicity shows that $\tfrac{k^2+2k}{2}t \leq 2kg_k(\tfrac{t}{2})$ for all $0 < t < 1$ as soon as it holds at $t = 1$, where $2kg_k(\tfrac12) = k(\log k+3\log\tfrac32+\log 2)$; this is the case for $2 \leq k \leq 5$, and for every $k \geq 2$ the inequality holds for $t \leq 2k\e^{-k/2}$. Thus the bounds of this subsection determine the order in $t$ for each fixed $k$, whereas the bound obtained via the Holevo loss has the better dependence on $k$ at moderate $t$.

\emph{Dependence on $k$.} Put $C^{\mathrm{cl}}_k \ov{\mathrm{def}}{=} \sup_{0 < t < 1}\varpi^{\mathrm{cl}}_k(t)/\sqrt t$, so that $C^{\mathrm{cl}}_k \leq (\tfrac{k^2+2k}{2})^{\frac12} \leq k$. The proof of Lemma~\ref{lem:repeat} shows that $\varpi^{\mathrm{cl}}_k$ is nondecreasing in $k$, since repeating labels of a classical list gives a classical list whose image is classical. Let $k \geq 64$ and $m' \ov{\mathrm{def}}{=} \lfloor\log k/\log 4\rfloor \geq 3$ (this integer is not the $m$ of Step~5). The list $X_{2,m'}$ of Proposition~\ref{prop:prefix} is classical with $4^{m'} \leq k$ labels, its image under the deterministic channel $\Phi_\phi$ is classical, $r(X_{2,m'},\Phi_\phi) \leq \tfrac{2}{m'} < 1$, and every comparison has maximal error at least the mean error, which is at least $2-\sqrt{2}$ by part 3 of that proposition. Hence $\varpi^{\mathrm{cl}}_k(\tfrac{2}{m'}) \geq \varpi^{\mathrm{cl}}_{4^{m'}}(\tfrac{2}{m'}) \geq 2-\sqrt{2}$ and
\[
 C^{\mathrm{cl}}_k \geq (2-\sqrt{2})\Big(\frac{m'}{2}\Big)^{\frac{1}{2}} = (2-\sqrt{2})\Big(\frac{1}{2}\Big\lfloor\frac{\log k}{\log 4}\Big\rfloor\Big)^{\frac{1}{2}} .
\]
The right-hand side of the last display exceeds the trivial value $1$ obtained below only when $\lfloor\tfrac{\log k}{\log 4}\rfloor \geq 6$, that is for $k \geq 4^6$; for instance it equals $(2-\sqrt{2})(\tfrac{3}{2})^{\frac12} \approx 0.717$ for $64 \leq k < 256$. For $k = 16^{j}$ with an integer $j \geq 3$, the list $X_{4,j}$, whose mean error is at least $2-\tfrac{2}{\sqrt 4} = 1$, gives in the same way $C^{\mathrm{cl}}_k \geq (\tfrac{j}{2})^{\frac12} = (\log k/(8\log 2))^{\frac12}$. Moreover $C^{\mathrm{cl}}_k \geq \sup_{0 < t < 1}\sqrt t = 1$ for every $k \geq 2$, by the lower bound $t$ from Proposition~\ref{prop:bernoulli}. Thus $C^{\mathrm{cl}}_k$ lies between a multiple of $(\log k)^{\frac{1}{2}}$ and $k$; its exact order is not determined.

\emph{Bayes inverse and Le Cam distance.} Two ingredients of the upper bound are classical. The decomposition of Step~3 is the law of total variance for the Markov chain $x \to y \to z$, and the lifts $Q_i$ are built from the Bayes inverse of $S$ with respect to $b$, the posterior matrix $\pi$, that is, from the classical Petz recovery map. In particular, since the first marginal of $P_i$ is $p_i$ and that of $Q_i$ is $\pi q_i$, and since marginals contract the $\ell^1$-norm, $\norm{\pi q_i-p_i}_1 \leq \norm{Q_i-P_i}_1 \leq \sqrt{3}k\sqrt t$ for every $i$: whenever some stochastic recovery has maximal error $t$, the Bayes inverse, which depends only on $b$ and $S$, recovers every label with error at most $\sqrt{3}k\sqrt t$. This is a worst-label, trace-norm analogue for classical lists of the near-optimality of the transpose channel of Barnum and Knill \cite[Theorem~3]{BK02}, which concerns ensembles of commuting density matrices. The result can also be read in terms of the Le Cam distance of Definition~\ref{defi:defects}. Let $X$ and $Y$ be classical $k$-lists. By \eqref{eq:du-isometric}, and since the deficiencies do not change when the channels are composed with unitary conjugations, we may assume that $X = (p_i)$ and $Y = (q_i)$ are lists of diagonal densities on $\Cbb^{\mathcal{X}}$ and $\Cbb^{\mathcal{Y}}$. The minima defining $\mathfrak{d}(X,Y)$ and $\mathfrak{d}(Y,X)$ are also attained at channels of the form $\Phi_T$ and $\Phi_D$ with stochastic matrices $T$ from $\mathcal{X}$ to $\mathcal{Y}$ and $D$ from $\mathcal{Y}$ to $\mathcal{X}$, as in Step~2: composing a minimizing channel with the measurement in the input basis does not change its values on diagonal inputs, and composing it with the pinching in the output basis does not increase the trace distance to a diagonal target. Let $T$ and $D$ be such minimizing stochastic matrices, so that $\max_i\|Tp_i-q_i\|_1 = \mathfrak{d}(X,Y) \leq \Delta(X,Y)$ and $\max_i\|Dq_i-p_i\|_1 = \mathfrak{d}(Y,X) \leq \Delta(X,Y)$. Since the stochastic matrix $D$ contracts the $\ell^1$-norm, we obtain
\[
 \max_i\|DTp_i-p_i\|_1 \leq \max_i\|D(Tp_i-q_i)\|_1+\max_i\|Dq_i-p_i\|_1 \leq 2\Delta(X,Y) ,
\]
so that $r(X,\Phi_T) \leq 2\Delta(X,Y)$ and, by the upper bound of this subsection, $d_{\mathrm{u}}(X,\Phi_T(X)) \leq \sqrt{3}k(2\Delta(X,Y))^{\frac12} = \sqrt{6}k\Delta(X,Y)^{\frac12}$. Moreover $d_{\mathrm{u}}(\Phi_T(X),Y) \leq \max_i\|Tp_i-q_i\|_1 \leq \Delta(X,Y) \leq \sqrt{2}\Delta(X,Y)^{\frac12}$, by the comparison $(1,I)$ and $\Delta \leq 2$. With Corollary~\ref{cor:lecam} and Lemma~\ref{lem:qtriangle} we obtain
\[
 \Delta(X,Y) \leq d_{\mathrm{u}}(X,Y) \leq \big(\sqrt{2}+\sqrt{6}k\big)\Delta(X,Y)^{\frac12}
\]
for all classical $k$-lists $X$ and $Y$ (with $\sqrt{2}(1+k)$ in place of $\sqrt{2}+\sqrt{6}k$ if the sharper constant of Step~4 is used). The lists of Step~5 satisfy $\Delta(X,Y) = r(X,\Phi_S) \leq \tfrac{1}{m^2}$ and $d_{\mathrm{u}}(X,Y) \geq \tfrac{1}{\pi m}$, so that the exponent $\tfrac12$ cannot be improved, in contrast with the logarithmic modulus of Corollary~\ref{cor:lecam-rate} for general lists.

\subsection{Power bounds when one list is classical}
\label{subsec:semi}

Proposition~\ref{prop:classical} requires that both the input list and the output list be classical, and the example of Theorem~\ref{thm:lower-bound} has noncommuting inputs and noncommuting outputs. We now assume that at least one of the lists is classical. Since $\delta(X,\Phi)$, $r(X,\Phi)$ and $d_{\mathrm{u}}(X,\Phi(X))$ depend on $\Phi$ only through the output list $\Phi(X)$, a channel $\Phi$ acting on a classical input list $X = (A_1,\ldots,A_k)$ with common eigenbasis $(\xi_x)_{x \in \mathcal{X}}$ may be replaced by the classical-quantum channel $\Phi \circ \Gamma_\xi$, where $\Gamma_\xi(z) \ov{\mathrm{def}}{=} \sum_{x \in \mathcal{X}}\la\xi_x,z\xi_x\ra\xi_x\xi_x^*$ is the pinching in that basis; indeed $\Gamma_\xi(A_i) = A_i$, so that $(\Phi \circ \Gamma_\xi)(X) = \Phi(X)$. In the same way, if the output list $\Phi(X)$ is classical with common eigenbasis $(\zeta_y)_{y \in \mathcal{Y}}$, the channel $\Phi$ may be replaced by the measurement $\Gamma_\zeta \circ \Phi$, where $\Gamma_\zeta$ is the pinching in the basis $(\zeta_y)$, since $\Gamma_\zeta(A'_i) = A'_i$. A classical-quantum channel may also act on a noncommuting list; this case is covered in the proof below. In this subsection the letters $B$, $\Theta$, $B'$, $\Theta'$, $J$, $G$ and $S$ are local notation, defined where they occur. Note that the mechanism of Section~\ref{sec:lower-bound} cannot be used in the orientation of the proof of Theorem~\ref{thm:lower-bound} when the input densities commute: the half difference $\Theta$ of two inputs then commutes with their mean $B$, whereas a commutator $[B,H]$ has zero diagonal in every eigenbasis of $B$, so that an identity of the form \eqref{eq:commutator-identity} cannot hold with a nonzero half difference. Indeed, if $\Theta$ commutes with $B$ and $\Theta = [B,H]$, then $\Tr(\Theta^2) = \Tr(\Theta[B,H]) = \Tr([\Theta,B]H) = 0$, by the identity $\Tr(S[Y,W]) = \Tr([S,Y]W)$ of Step~4 of the proof of Theorem~\ref{thm:lower-bound}, so that $\Theta = 0$, since $\Theta$ is selfadjoint. Even an approximate identity is excluded. Let $\Theta$ be selfadjoint with $B\Theta = \Theta B$, let $B = \sum_\lambda\lambda E_\lambda$ be the spectral decomposition of $B$, the sum running over the distinct eigenvalues $\lambda$ of $B$, and let $\Gamma_B(y) \ov{\mathrm{def}}{=} \sum_\lambda E_\lambda yE_\lambda$ be the corresponding pinching, a channel with Kraus operators $E_\lambda$. Then $\Gamma_B(\Theta) = \Theta$, since $\Theta$ commutes with every $E_\lambda$, and, since $E_\lambda B = BE_\lambda = \lambda E_\lambda$, we have $\Gamma_B([B,H]) = \sum_\lambda(E_\lambda BHE_\lambda-E_\lambda HBE_\lambda) = \sum_\lambda(\lambda E_\lambda HE_\lambda-\lambda E_\lambda HE_\lambda) = 0$ for every matrix $H$. If $H$ is antiselfadjoint, as the operator $H_0$ of \eqref{eq:def-H0}, then $[B,H]^* = H^*B-BH^* = [B,H]$, so that $\Theta-[B,H]$ is selfadjoint, and since $\Gamma_B$ contracts the trace norm of selfadjoint operators,
\[
 \norm{\Theta}_1 = \bnorm{\Gamma_B\big(\Theta-[B,H]\big)}_1 \leq \bnorm{\Theta-[B,H]}_1 .
\]
The same inequality holds for every matrix $H$, antiselfadjoint or not, since a pinching contracts the trace norm of every matrix. Indeed, let $\lambda_1,\ldots,\lambda_N$ be the distinct eigenvalues of $B$ and put $U_\varkappa \ov{\mathrm{def}}{=} \sum_{j=1}^N\varkappa_jE_{\lambda_j}$ for $\varkappa \in \{-1,1\}^N$, a selfadjoint unitary. Since $2^{-N}\sum_\varkappa\varkappa_j\varkappa_{j'}$ equals $1$ if $j = j'$ and $0$ otherwise, we have $2^{-N}\sum_{\varkappa \in \{-1,1\}^N}U_\varkappa yU_\varkappa = \Gamma_B(y)$ for every matrix $y$, so that $\norm{\Gamma_B(y)}_1 \leq \norm{y}_1$ by the triangle inequality and the unitary invariance of the trace norm. Applied to $y = \Theta-[B,H]$, this gives $\norm{\Theta}_1 \leq \norm{\Theta-[B,H]}_1$ for every matrix $H$.
In Step~4 of the proof of Theorem~\ref{thm:lower-bound}, however, the commutator identity is used at the input, and the symmetry $J$ commutes with the output mean. Since $d_{\mathrm{u}}$ is symmetric (Lemma~\ref{lem:qtriangle}), the same argument can be run with the roles of the two lists exchanged: one then needs a selfadjoint contraction $J$ commuting with the \emph{input} mean and having a large overlap $\Tr(J\Theta)$ with the input half difference, together with an identity $\Theta' = [B',G]$ for the \emph{output} mean $B'$ and the output half difference $\Theta'$. When the input densities commute, the first requirement is always met, with $J$ the sign of $\Theta$ computed in a common eigenbasis, so that $\Tr(J\Theta) = \norm{\Theta}_1$, and the second one is not excluded by the argument above, since the output densities need not commute. In the same way, when only the output densities commute, the exchanged orientation is excluded and the original one is not. The qubit examples below show that the mechanism, used in the orientation which is not excluded, does give nontrivial lower bounds for classical-quantum channels and for measurements; in particular the square root rate of Proposition~\ref{prop:classical} does not extend to these two cases.

\begin{thm}
\label{thm:semiclassical}
Let $k \geq 2$, let $X$ be a $k$-list and let $Y = \Phi(X)$ for a channel $\Phi$. Put $C_k \ov{\mathrm{def}}{=} 2+2\cdot 3^{1/4}k^{3/2}$. If $X$ or $Y$ is classical, then
\[
 d_{\mathrm{u}}(X,Y) \leq (2^{5/6}+C_k)r(X,\Phi)^{1/6}
 \leq (2^{5/6}+C_k)2^{1/6}k^{1/12}\delta(X,\Phi)^{1/12}.
\]
If $X$ is classical, one may replace $2^{5/6}+C_k$ by $C_k$. For an arbitrary $X$ and a classical-quantum channel $\Phi$, the same estimates hold with $2^{5/6}+2C_k$ in place of $2^{5/6}+C_k$.

In each of the two cases of classical inputs and classical outputs, no bound uniform over the data with a constant depending only on $k$ can have exponent greater than $\tfrac13$ for the recovery error or $\tfrac14$ for the Holevo loss, even for qubits.
\end{thm}

\begin{proof}
We first show that for a classical input list $X$, an arbitrary channel $\Phi$ and $Y = \Phi(X)$,
\[
 d_{\mathrm{u}}(X,Y) \leq C_k r(X,\Phi)^{1/6}.
\]
Write $s \ov{\mathrm{def}}{=} r(X,\Phi)$. If $s = 0$, use Proposition~\ref{prop:exact}. More precisely, the implication (iv) $\Rightarrow$ (v) of Proposition~\ref{prop:exact} gives $d_{\mathrm{u}}(X,Y) = 0$; its proof passes through the implication (i) $\Rightarrow$ (v), which rests on Theorem~\ref{thm:upper-bound}, and an elementary argument which avoids it is given at the end of the first case. Suppose $s > 0$. In a common eigenbasis $(\xi_x)_{x \in \mathcal{X}}$ of the input list write its distributions as $p_i$ and use $b,f_i$ as in the preceding subsection. Thus $X_i = A_i = \sum_{x \in \mathcal{X}}p_i(x)\xi_x\xi_x^*$ for $1 \leq i \leq k$, $b = \tfrac{1}{k}\sum_{i=1}^kp_i$, $0 \leq f_i \leq k$ and $p_i = bf_i$ on $\mathcal{X}$. Write $\sigma_x \ov{\mathrm{def}}{=} \Phi(\xi_x\xi_x^*)$, so $Y_i = \sum_x p_i(x)\sigma_x$. Fix a minimizing return channel $\Psi$ and measure its outputs in this same basis. The operators $M_z \ov{\mathrm{def}}{=} \Psi^\dagger(\xi_z\xi_z^*)$ on the output space $K$ are positive with sum $I_K$. Indeed $\sum_{z \in \mathcal{X}}M_z = \Psi^\dagger(I_H) = I_K$, since the adjoint $\Psi^\dagger \co \B(H) \to \B(K)$ of the channel $\Psi \co \B(K) \to \B(H)$ is positive and unital, and $\max_i\norm{\Psi(Y_i)-A_i}_1 = s$ by the choice of $\Psi$. The stochastic matrix $T(z|x) \ov{\mathrm{def}}{=} \Tr(M_z\sigma_x)$ satisfies $\|Tp_i-p_i\|_1 \leq s$ by trace norm contraction under measurement. In detail, $T(z|x) = \Tr(\Psi^\dagger(\xi_z\xi_z^*)\sigma_x) = \la\xi_z,\Psi(\sigma_x)\xi_z\ra \geq 0$ and $\sum_{z \in \mathcal{X}}T(z|x) = \Tr\Psi(\sigma_x) = \Tr\sigma_x = 1$, so that $T$ is a stochastic matrix from $\mathcal{X}$ to $\mathcal{X}$, because the outputs of $\Psi$ are measured in the basis $(\xi_x)$ of the input space. By linearity $(Tp_i)(z) = \sum_xT(z|x)p_i(x) = \la\xi_z,\Psi(Y_i)\xi_z\ra$, while $p_i(z) = \la\xi_z,A_i\xi_z\ra$, so that $\|Tp_i-p_i\|_1 = \|\Gamma_\xi(\Psi(Y_i)-A_i)\|_1 \leq \|\Psi(Y_i)-A_i\|_1 \leq s$, where $\Gamma_\xi$ is the pinching in the basis $(\xi_x)$, a channel, which contracts the trace norm of selfadjoint operators. Averaging over $i$ gives $\|Tb-b\|_1 \leq s$. These are the hypotheses of equation \eqref{eq:square-estimate}, namely a stochastic matrix $T$ on $\mathcal{X}$ with $\|Tp_i-p_i\|_1 \leq s$ for every $i$. Hence for the law $b(x)T(z|x)$ we have $\E|f_i(x)-f_i(z)| \leq \sqrt{3}k\sqrt s$ by the square estimate above. Indeed, by the Cauchy--Schwarz inequality for this law and equation \eqref{eq:square-estimate}, $\E|f_i(x)-f_i(z)| \leq (\E(f_i(x)-f_i(z))^2)^{1/2} \leq (3k^2s)^{1/2} = \sqrt{3}k\sqrt s$ for every label $i$.

Put $a \ov{\mathrm{def}}{=} s^{1/6}$. Until the last equality of the label-wise estimate below, we only use that $a > 0$; an arbitrary side $a > 0$ is treated after the first case. Partition the points of $\mathcal{X}$ according to the cubes of side $a$ containing the vectors $(f_i(x))_{i=1}^k$. More precisely, for $u$ uniformly distributed on $[0,a)^k$ with normalized Lebesgue measure, use the index
$ c_u(x) \ov{\mathrm{def}}{=} (\lfloor(f_i(x)+u_i)/a\rfloor)_{i=1}^k $.
For two real numbers at distance $d < a$, a uniformly shifted grid in one dimension separates them with probability $d/a$, since the set of separating shifts modulo $a$ has length $d$. Indeed, for real numbers $\alpha_1 < \alpha_2$ with $\alpha_2-\alpha_1 = d$ and $u_1$ uniform on $[0,a)$, we have $\lfloor(\alpha_1+u_1)/a\rfloor \neq \lfloor(\alpha_2+u_1)/a\rfloor$ if and only if the interval $(\alpha_1+u_1,\alpha_2+u_1]$ contains a point of $a\Z$, and the set of such $u_1 \in [0,a)$ has measure $\min(d,a)$: for $d < a$ it is the intersection of $[0,a)$ with the union over $j \in \Z$ of the intervals $[ja-\alpha_2,ja-\alpha_1)$, which have length $d$ and are translates of one another by multiples of $a$. This is the usual randomly shifted grid argument. For $d \geq a$ the probability is at most $1 \leq d/a$. Thus, by the union bound,
\[
 \E_u \sum_{x,z} b(x)T(z|x)\one_{\{c_u(x)\ne c_u(z)\}}
 \leq \frac{1}{a}\sum_{i=1}^k \E|f_i(x)-f_i(z)|
 \leq \frac{\sqrt{3}k^2\sqrt s}{a}.
\]
Here, for fixed $x,z \in \mathcal{X}$, the event $c_u(x) \neq c_u(z)$ is the union over $i$ of the events that the shift $u_i$, which is uniformly distributed on $[0,a)$, separates $f_i(x)$ and $f_i(z)$, so that its probability is at most $\sum_{i=1}^k|f_i(x)-f_i(z)|/a$; the sums being finite, the expectation in $u$ can be taken term by term. The second inequality uses the bound $\E|f_i(x)-f_i(z)| \leq \sqrt{3}k\sqrt s$ for each of the $k$ labels. Fix a shift for which the displayed sum is no larger than this bound, write $c(x)$ for the resulting index and let $\mathcal C$ be the set of attained indices. Such a shift exists, since a function of $u$ cannot exceed its mean everywhere. This is a single choice for the whole list, including any points of zero $b$-mass.

On $K \ot \Cbb^{\mathcal X}$ use the isometry $V\zeta \ov{\mathrm{def}}{=} \sum_z M_z^{1/2}\zeta \ot e_z$ from $K$, since $V^*V = \sum_z M_z = I_K$. Let $P_c \ov{\mathrm{def}}{=} I_K \ot \sum_{z : c(z) = c}e_ze_z^*$ for $c \in \mathcal C$. These nonzero orthogonal projections sum to the identity. Write $\rho_x \ov{\mathrm{def}}{=} V\sigma_xV^*$ and
\[
 e(x) \ov{\mathrm{def}}{=} 1-\Tr(P_{c(x)}\rho_x)
 = \sum_{z : c(z)\ne c(x)} T(z|x) .
\]
Indeed $V^*(I_K \ot e_ze_z^*)V = M_z$, so that $\Tr((I_K \ot e_ze_z^*)\rho_x) = \Tr(M_z^{1/2}\sigma_xM_z^{1/2}) = T(z|x)$, and $\sum_zT(z|x) = 1$. Then $\sum_x b(x)e(x) \leq \sqrt{3}k^2\sqrt s/a$. Indeed the left-hand side is $\sum_{x,z}b(x)T(z|x)\one_{\{c(x) \neq c(z)\}}$, the displayed sum for the chosen shift. Choose a density $\tau_x$ supported on $P_{c(x)}$ with $\|\rho_x-\tau_x\|_1 \leq 2\sqrt{e(x)}$. This normalized estimate is a form of the gentle measurement lemma \cite[Lemma~9]{Win99}, which bounds $\norm{\rho-\sqrt{M}\rho\sqrt{M}}_1$ for $0 \leq M \leq I$; we include the short proof. Indeed, if $e(x) = 1$, any density there works. Then $\|\rho_x-\tau_x\|_1 \leq 2 = 2\sqrt{e(x)}$. Otherwise, with $P = P_{c(x)}$ and $d = 1-e(x) > 0$, take $\tau_x = P\rho_xP/d$. (Here the letter $d$ denotes the number $1-e(x) = \Tr(P\rho_x)$, not the distance of two real numbers used in the grid argument above, and $\tau_x$ is a density supported on $P$, since $\Tr(P\rho_xP) = \Tr(P\rho_x) = d$.) To verify the estimate, the singular values of $\rho_x^{1/2}\tau_x^{1/2}$ are the square roots of the eigenvalues of
\[
 \rho_x^{1/2}\tau_x\rho_x^{1/2}
 = d^{-1}(\rho_x^{1/2}P\rho_x^{1/2})^2 .
\]
Since $\rho_x^{1/2}P\rho_x^{1/2} \geq 0$, their sum is $d^{-1/2}\Tr(P\rho_x) = \sqrt d$. In other words, the square roots of the eigenvalues of $d^{-1}(\rho_x^{1/2}P\rho_x^{1/2})^2$ are the eigenvalues of the positive operator $d^{-1/2}\rho_x^{1/2}P\rho_x^{1/2}$, whose trace is $d^{-1/2}\Tr(P\rho_x) = d^{1/2}$, that is $F(\rho_x,\tau_x) = \norm{\rho_x^{1/2}\tau_x^{1/2}}_1 = (1-e(x))^{1/2}$. Now use \eqref{eq:fvdg}. It gives $\|\rho_x-\tau_x\|_1 \leq 2(1-F(\rho_x,\tau_x)^2)^{1/2} = 2\sqrt{e(x)}$. The density $\tau_x$ depends on $x$ only, not on the label. For every label, $p_i \leq kb$ and Cauchy--Schwarz give
\begin{align*}
 \Big\|VY_iV^*-\sum_x p_i(x)\tau_x\Big\|_1
 &\leq 2\sum_x p_i(x)\sqrt{e(x)}
 \leq 2\Big(\sum_x p_i(x)e(x)\Big)^{1/2}\\
 &\leq 2\Big(\frac{\sqrt{3}k^3\sqrt s}{a}\Big)^{1/2}
 = 2\cdot 3^{1/4}k^{3/2}s^{1/6}.
\end{align*}
Here $VY_iV^* = \sum_xp_i(x)\rho_x$, so that the first inequality follows from the triangle inequality and the bound $\|\rho_x-\tau_x\|_1 \leq 2\sqrt{e(x)}$; the second one is the Cauchy--Schwarz inequality for the probability vector $p_i$; the third one uses $\sum_xp_i(x)e(x) \leq k\sum_xb(x)e(x) \leq k\sqrt{3}k^2\sqrt s/a$. For an arbitrary side $a > 0$ the expression $2(\sqrt{3}k^3\sqrt s/a)^{1/2}$ equals $2\cdot 3^{1/4}k^{3/2}s^{1/4}a^{-1/2}$, since $(\sqrt3)^{1/2} = 3^{1/4}$, $(k^3)^{1/2} = k^{3/2}$ and $(\sqrt s)^{1/2} = s^{1/4}$, and for $a = s^{1/6}$ it is $2\cdot 3^{1/4}k^{3/2}s^{1/6}$, as $\tfrac14-\tfrac{1}{12} = \tfrac16$. This is the only place where the value of $a$ is used.

For each cell $c$ put $b_c \ov{\mathrm{def}}{=} \sum_{x : c(x) = c}b(x)$ and $p_{i,c} \ov{\mathrm{def}}{=} \sum_{x : c(x) = c}p_i(x)$. For $b_c > 0$ put $\nu_c(x) \ov{\mathrm{def}}{=} b(x)\one_{\{c(x) = c\}}/b_c$. If $b_c = 0$, choose any probability vector $\nu_c$ supported on the cell, since then every $p_{i,c}$ vanishes. Put $\tilde p_i \ov{\mathrm{def}}{=} \sum_c p_{i,c}\nu_c$. On a cell of positive mass, $p_{i,c}/b_c$ is the $\nu_c$-average of $f_i$ and the oscillation of $f_i$ is at most $a$. Indeed $p_{i,c}/b_c = \sum_x\nu_c(x)f_i(x)$, since $p_i = bf_i$, and for $x$ in the cell $c$ the number $f_i(x)+u_i$ lies in the interval $[c_ia,(c_i+1)a)$, where $c_i$ is the $i$th coordinate of $c$ and $u$ the chosen shift, so that $f_i$ takes its values on the cell in an interval of length $a$, which also contains the average $p_{i,c}/b_c$. For $x$ in a cell $c$ of positive mass, $\tilde p_i(x) = p_{i,c}\nu_c(x) = b(x)p_{i,c}/b_c$, whereas $p_i(x) = b(x)f_i(x)$; on the cells of zero mass both $p_i$ and $\tilde p_i$ vanish. Hence
\[
 \|p_i-\tilde p_i\|_1 = \sum_{c : b_c > 0}\sum_{x : c(x) = c} b(x)|f_i(x)-p_{i,c}/b_c| \leq a .
\]
The last inequality holds since $\sum_{c : b_c > 0}\sum_{x : c(x) = c}b(x) = \sum_xb(x) = 1$. Let $\tilde X_i$ have diagonal $\tilde p_i$ in the basis $(\xi_x)$ and put $\tilde Y_i \ov{\mathrm{def}}{=} \sum_x\tilde p_i(x)\tau_x$. Measuring in that basis and preparing $\tau_x$ takes $\tilde X_i$ to $\tilde Y_i$. Conversely, measuring $(P_c)_c$ on $\tilde Y_i$ gives the probabilities $p_{i,c}$, and preparing the diagonal state with law $\nu_c$ recovers $\tilde X_i$. Indeed, $\Tr(P_c\tau_x) = \one_{\{c(x) = c\}}$, since $\tau_x$ is a density supported on $P_{c(x)}$ and the projections $P_c$ are pairwise orthogonal, so that $\Tr(P_c\tilde Y_i) = \sum_{x : c(x) = c}\tilde p_i(x) = p_{i,c}$, since $\nu_c$ is a probability vector supported on the cell $c$; the two maps $z \mapsto \sum_x\la\xi_x,z\xi_x\ra\tau_x$ and $w \mapsto \sum_c\Tr(P_cw)\sum_x\nu_c(x)\xi_x\xi_x^*$ are channels, since $\sum_cP_c = I$, and the second one maps $\tilde Y_i$ to $\sum_cp_{i,c}\sum_x\nu_c(x)\xi_x\xi_x^* = \sum_x\tilde p_i(x)\xi_x\xi_x^* = \tilde X_i$. These two channels work for every $i$. Thus $d_{\mathrm{u}}(\tilde X,\tilde Y) = 0$ by Corollary~\ref{cor:lecam}. (Indeed $\Delta(\tilde X,\tilde Y) = 0$. The last assertion of Corollary~\ref{cor:lecam} rests on the implication (iv) $\Rightarrow$ (v) of Proposition~\ref{prop:exact}, hence on Theorem~\ref{thm:upper-bound}; an elementary proof of $d_{\mathrm{u}}(\tilde X,\tilde Y) = 0$, as in Lemma~\ref{lem:fiber}, is the following.) For $c \in \mathcal{C}$ put
\[
 \mathcal{H}_c \ov{\mathrm{def}}{=} \mathrm{span}\{\xi_x : c(x) = c\} \subset H, \qquad
 \mathcal{K}_c \ov{\mathrm{def}}{=} P_c(K \ot \Cbb^{\mathcal{X}}) = K \ot \mathrm{span}\{e_z : c(z) = c\},
\]
so that $H = \bigoplus_{c \in \mathcal{C}}\mathcal{H}_c$ and $K \ot \Cbb^{\mathcal{X}} = \bigoplus_{c \in \mathcal{C}}\mathcal{K}_c$ orthogonally, every $\mathcal{H}_c$ and every $\mathcal{K}_c$ being nonzero, since every point of $\mathcal{X}$ has an index in $\mathcal{C}$ and every index of $\mathcal{C}$ is attained. Put
\[
 \hat\nu_c \ov{\mathrm{def}}{=} \sum_{x : c(x) = c}\nu_c(x)\xi_x\xi_x^* \in \mathcal{D}(\mathcal{H}_c), \qquad
 \bar\tau_c \ov{\mathrm{def}}{=} \sum_{x : c(x) = c}\nu_c(x)\tau_x .
\]
Every $\tau_x$ with $c(x) = c$ is a density supported on $P_c$, and $\nu_c$ is a probability vector supported on the cell $c$, so that $\bar\tau_c$ is a density on $\mathcal{K}_c$. Since $\nu_{c'}$ vanishes outside the cell $c'$, the definition of $\tilde p_i$ gives $\tilde p_i(x) = p_{i,c(x)}\nu_{c(x)}(x)$ for every $x$. Hence
\[
 \tilde X_i = \sum_{c \in \mathcal{C}}p_{i,c}\hat\nu_c, \qquad
 \tilde Y_i = \sum_x\tilde p_i(x)\tau_x = \sum_{c \in \mathcal{C}}p_{i,c}\sum_{x : c(x) = c}\nu_c(x)\tau_x = \sum_{c \in \mathcal{C}}p_{i,c}\bar\tau_c ,
\]
and $\sum_cp_{i,c} = \sum_xp_i(x) = 1$. Thus both lists are block diagonal, with blocks $p_{i,c}\hat\nu_c$ on $\mathcal{H}_c$ and $p_{i,c}\bar\tau_c$ on $\mathcal{K}_c$, and the label enters only through the weights $p_{i,c}$. Put $d_c \ov{\mathrm{def}}{=} \dim\mathcal{K}_c = \dim K\cdot\card\{z \in \mathcal{X} : c(z) = c\}$, which is at least $\dim\mathcal{H}_c = \card\{x \in \mathcal{X} : c(x) = c\}$, put $N_1 \ov{\mathrm{def}}{=} \max_cd_c$ and $G_0 \ov{\mathrm{def}}{=} \bigoplus_{c \in \mathcal{C}}\Cbb^{d_c}$. Choose an isometry $\iota_1 \co H \to G_0$ which maps each $\mathcal{H}_c$ into the summand $\Cbb^{d_c}$, which is possible since $\dim\mathcal{H}_c \leq d_c$, and a unitary $\iota_2 \co K \ot \Cbb^{\mathcal{X}} \to G_0$ which maps each $\mathcal{K}_c$ onto $\Cbb^{d_c}$; the latter exists since $\sum_cd_c = \dim(K \ot \Cbb^{\mathcal{X}})$, the cells forming a partition of $\mathcal{X}$. Then $\nu'_c \ov{\mathrm{def}}{=} \iota_1\hat\nu_c\iota_1^*$ and $\tau'_c \ov{\mathrm{def}}{=} \iota_2\bar\tau_c\iota_2^*$ are densities supported in the summand $\Cbb^{d_c}$, which we regard as densities on $\Cbb^{d_c}$, and
\[
 \iota_1\tilde X_i\iota_1^* = \bigoplus_{c \in \mathcal{C}}p_{i,c}\nu'_c, \qquad \iota_2\tilde Y_i\iota_2^* = \bigoplus_{c \in \mathcal{C}}p_{i,c}\tau'_c .
\]
Let $l \geq 1$. By Lemma~\ref{lem:sorting} there are unitaries $W_c$ of $\Cbb^{d_c} \ot \Cbb^l$ with $\norm{W_c(\nu'_c \ot h_l)W_c^*-\tau'_c \ot h_l}_1 \leq \tfrac{4(d_c-1)}{H_l}$. The operator $W \ov{\mathrm{def}}{=} \bigoplus_cW_c$ is a unitary of $G_0 \ot \Cbb^l = \bigoplus_c(\Cbb^{d_c} \ot \Cbb^l)$, and for every $i$
\[
 W\big(\iota_1\tilde X_i\iota_1^* \ot h_l\big)W^*-\iota_2\tilde Y_i\iota_2^* \ot h_l = \bigoplus_{c \in \mathcal{C}}p_{i,c}\big(W_c(\nu'_c \ot h_l)W_c^*-\tau'_c \ot h_l\big) .
\]
The trace norm of this block diagonal operator is the sum of the trace norms of its blocks, hence at most $\sum_cp_{i,c}\tfrac{4(d_c-1)}{H_l} \leq \tfrac{4(N_1-1)}{H_l}$, since $\sum_cp_{i,c} = 1$. Since $H_l \to \infty$ as $l \to \infty$, the comparisons $(h_l,W)$ show that $d_{\mathrm{u}}((\iota_1\tilde X_i\iota_1^*)_i,(\iota_2\tilde Y_i\iota_2^*)_i) = 0$, and \eqref{eq:du-isometric}, applied to $\iota_1$ and $\iota_2$, gives $d_{\mathrm{u}}(\tilde X,\tilde Y) = 0$. Moreover $\|\sum_x p_i(x)\tau_x-\tilde Y_i\|_1 \leq \sum_x|p_i(x)-\tilde p_i(x)| \leq a$. Using \eqref{eq:du-isometric} for $V$ and the triangle inequality gives
\[
 d_{\mathrm{u}}(X,Y) \leq a+0+a+2\cdot 3^{1/4}k^{3/2}s^{1/6} = C_k s^{1/6}.
\]
In detail, put
\[
 Y^\tau_i \ov{\mathrm{def}}{=} \sum_{x \in \mathcal{X}}p_i(x)\tau_x \in \mathcal{D}(K \ot \Cbb^{\mathcal{X}}), \quad
 Y^\tau \ov{\mathrm{def}}{=} (Y^\tau_1,\ldots,Y^\tau_k), \quad
 VYV^* \ov{\mathrm{def}}{=} (VY_1V^*,\ldots,VY_kV^*) .
\]
By \eqref{eq:du-isometric}, applied to the identity of $H$ and to the isometry $V \co K \to K \ot \Cbb^{\mathcal{X}}$, we have $d_{\mathrm{u}}(X,Y) = d_{\mathrm{u}}(X,VYV^*)$. Three applications of the triangle inequality of Lemma~\ref{lem:qtriangle}, which holds for lists of arbitrary sizes, give
\begin{equation}
\label{eq:semiclassical-chain}
 d_{\mathrm{u}}(X,Y) \leq d_{\mathrm{u}}(X,\tilde X)+d_{\mathrm{u}}(\tilde X,\tilde Y)+d_{\mathrm{u}}(\tilde Y,Y^\tau)+d_{\mathrm{u}}(Y^\tau,VYV^*) .
\end{equation}
We estimate the four terms of equation \eqref{eq:semiclassical-chain}.
\begin{enumerate}
\item The lists $X$ and $\tilde X$ live on $H$, and $A_i-\tilde X_i = \sum_x(p_i(x)-\tilde p_i(x))\xi_x\xi_x^*$. The comparison $(1,I)$ and the cell estimate give $d_{\mathrm{u}}(X,\tilde X) \leq \max_i\norm{A_i-\tilde X_i}_1 = \max_i\norm{p_i-\tilde p_i}_1 \leq a$.
\item $d_{\mathrm{u}}(\tilde X,\tilde Y) = 0$, as just shown.
\item The lists $\tilde Y$ and $Y^\tau$ live on $K \ot \Cbb^{\mathcal{X}}$, and $\norm{Y^\tau_i-\tilde Y_i}_1 = \|\sum_x(p_i(x)-\tilde p_i(x))\tau_x\|_1 \leq \norm{p_i-\tilde p_i}_1 \leq a$, since every $\tau_x$ is a density. The comparison $(1,I)$ gives $d_{\mathrm{u}}(\tilde Y,Y^\tau) \leq a$.
\item The lists $Y^\tau$ and $VYV^*$ live on $K \ot \Cbb^{\mathcal{X}}$. The comparison $(1,I)$ and the label-wise estimate above give $d_{\mathrm{u}}(Y^\tau,VYV^*) \leq \max_i\norm{VY_iV^*-Y^\tau_i}_1 \leq 2\cdot 3^{1/4}k^{3/2}s^{1/4}a^{-1/2} = 2\cdot 3^{1/4}k^{3/2}s^{1/6}$.
\end{enumerate}
The sum of these four bounds is the right-hand side of the preceding display, and $2s^{1/6}+2\cdot 3^{1/4}k^{3/2}s^{1/6} = C_ks^{1/6}$.

\emph{An arbitrary side length.} The hypothesis $s > 0$ and the choice $a = s^{1/6}$ enter the argument above only through the last equality of the label-wise estimate, hence through the last equality of the fourth term of equation \eqref{eq:semiclassical-chain} and of the preceding display. For every $s \geq 0$ and every $a > 0$, the shift, the cells, the densities $\tau_x$ and the lists $\tilde X$, $\tilde Y$ and $Y^\tau$ are defined in the same way, and all the estimates above hold verbatim, with the bound $2\cdot 3^{1/4}k^{3/2}s^{1/4}a^{-1/2}$ in the fourth term. Hence, by equation \eqref{eq:semiclassical-chain}, for every $a > 0$ and every $s \geq 0$,
\[
 d_{\mathrm{u}}(X,Y) \leq a+0+a+2\cdot 3^{1/4}k^{3/2}s^{1/4}a^{-1/2} .
\]
For $s > 0$ and $a = s^{1/6}$ this is the preceding bound $C_ks^{1/6}$. If $s = 0$, the bound $d_{\mathrm{u}}(X,Y) \leq 2a$ holds for every $a > 0$, so that $d_{\mathrm{u}}(X,Y) = 0$ without Proposition~\ref{prop:exact}. (For $s = 0$ we have $\E|f_i(x)-f_i(z)| = 0$, so that $\sum_xb(x)e(x) = 0$ and $\tau_x = \rho_x$ whenever $b(x) > 0$, since $\Tr(P_{c(x)}\rho_x) = 1$ forces $\rho_x = P_{c(x)}\rho_xP_{c(x)}$.) With these two elementary replacements, namely the block diagonal proof of $d_{\mathrm{u}}(\tilde X,\tilde Y) = 0$ and the limit $a \to 0^+$ for $s = 0$, the bound in terms of the recovery error uses neither Theorem~\ref{thm:upper-bound} nor Sections~\ref{sec:modular}--\ref{sec:main}: it rests on Section~\ref{sec:prelim} and on equation \eqref{eq:square-estimate}.

\emph{Remark on the constant.} For $s > 0$, the bound $2a+2\cdot3^{1/4}k^{3/2}s^{1/4}a^{-1/2}$ is minimal for $a = (3^{1/4}k^{3/2}/2)^{2/3}s^{1/6}$, where the derivative $2-3^{1/4}k^{3/2}s^{1/4}a^{-3/2}$ vanishes, so that $3^{1/4}k^{3/2}s^{1/4} = 2a^{3/2}$ and $2\cdot3^{1/4}k^{3/2}s^{1/4}a^{-1/2} = 4a$; the minimal value is $6a = 6\cdot 2^{-2/3}3^{1/6}ks^{1/6} = 3\cdot2^{1/3}\cdot3^{1/6}ks^{1/6}$, a constant of order $k$ instead of $k^{3/2}$ (it is smaller than $C_k$ for every integer $k \geq 1$: with $3\cdot2^{1/3}\cdot3^{1/6} \approx 4.5392$ and $2\cdot3^{1/4} \approx 2.6321$, the function $k \mapsto C_k-3\cdot2^{1/3}\cdot3^{1/6}k$ is convex on $[1,\infty)$, takes the values $\approx 0.093$ at $k = 1$ and $\approx 0.366$ at $k = 2$, and has the derivative $\tfrac{3}{2}\cdot2\cdot3^{1/4}\sqrt2-3\cdot2^{1/3}\cdot3^{1/6} \approx 1.04 > 0$ at $k = 2$, hence is positive at $k = 1$ and on $[2,\infty)$).

The dependence on $k$ can be improved further by summing equation \eqref{eq:square-identity} over the labels before applying the union bound. Since $f_i \geq 0$ and $\sum_if_i(z) \in \{0,k\}$, we have $\sum_if_i(z)^2 \leq (\sum_if_i(z))^2 \leq k^2$, and therefore
\begin{align*}
 \E\sum_{i=1}^k(f_i(x)-f_i(z))^2 &= \sum_z(Tb-b)(z)\sum_if_i(z)^2-2\sum_i\sum_z(Tp_i-p_i)(z)f_i(z)\\
 &\leq k^2s+2k\cdot ks = 3k^2s .
\end{align*}
Here $\sum_if_i(z) = \sum_ip_i(z)/b(z) = k$ if $b(z) > 0$ and $\sum_if_i(z) = 0$ otherwise, and the two terms are bounded by $\|Tb-b\|_1\max_z\sum_if_i(z)^2 \leq k^2s$ and by $2\sum_i\|Tp_i-p_i\|_1\max_zf_i(z) \leq 2k\cdot ks$. The Cauchy--Schwarz inequality in $\R^k$ and then for the law $b(x)T(z|x)$ gives $\E\sum_i|f_i(x)-f_i(z)| \leq \sqrt k(\E\sum_i(f_i(x)-f_i(z))^2)^{1/2} \leq \sqrt3k^{3/2}\sqrt s$, instead of $\sqrt3k^2\sqrt s$. The rest of the argument is unchanged and gives $\sum_xb(x)e(x) \leq \sqrt3k^{3/2}\sqrt s/a$, $\norm{VY_iV^*-\sum_xp_i(x)\tau_x}_1 \leq 2(k\sqrt3k^{3/2}\sqrt s/a)^{1/2} = 2\cdot3^{1/4}k^{5/4}s^{1/4}a^{-1/2}$, hence $d_{\mathrm{u}}(X,\Phi(X)) \leq (2+2\cdot3^{1/4}k^{5/4})r(X,\Phi)^{1/6}$ for classical input lists, and the optimal choice of $a$ gives the constant $3\cdot2^{1/3}\cdot3^{1/6}k^{5/6}$. We keep the constant $C_k$ below.

Suppose now that only $Y = \Phi(X)$ is classical. Take a minimizing return channel $\Psi$, so that $\max_i\|\Psi(Y_i)-X_i\|_1 = s$. Since $\Phi$ contracts the trace norm of selfadjoint matrices, $\|\Phi(\Psi(Y_i))-Y_i\|_1 \leq s$, hence $r(Y,\Psi) \leq s$. In detail, $\Psi \co \B(K) \to \B(H)$, the list $X$ on $H$ is arbitrary, and $\Phi$ is a competitor in the definition of $r(Y,\Psi) = \mathfrak{d}(\Psi(Y),Y)$, with
\[
 \norm{\Phi(\Psi(Y_i))-Y_i}_1 = \norm{\Phi\big(\Psi(Y_i)-X_i\big)}_1 \leq \norm{\Psi(Y_i)-X_i}_1 \leq s
 \quad (1 \leq i \leq k).
\]
The list $Y$ on $K$ is classical, so that the first case applies to the input list $Y$ and to the channel $\Psi$, whose output list is $\Psi(Y)$; since the function $t \mapsto t^{1/6}$ is nondecreasing on $[0,\infty)$, $d_{\mathrm{u}}(Y,\Psi(Y)) \leq C_kr(Y,\Psi)^{1/6} \leq C_ks^{1/6}$. The lists $X$ and $\Psi(Y)$ both live on $H$, and the comparison $(1,I)$ gives $d_{\mathrm{u}}(X,\Psi(Y)) \leq \max_i\norm{X_i-\Psi(Y_i)}_1 = s$. Applying the first case to $Y,\Psi$ and using symmetry we obtain
\[
 d_{\mathrm{u}}(X,Y) \leq d_{\mathrm{u}}(X,\Psi(Y))+d_{\mathrm{u}}(\Psi(Y),Y)
 \leq s+C_k s^{1/6} \leq (2^{5/6}+C_k)s^{1/6},
\]
since $s \leq 2$. Here the first inequality is the triangle inequality of Lemma~\ref{lem:qtriangle}, and $d_{\mathrm{u}}(\Psi(Y),Y) = d_{\mathrm{u}}(Y,\Psi(Y))$ by symmetry; the last one is $s = s^{5/6}s^{1/6} \leq 2^{5/6}s^{1/6}$ for $0 \leq s \leq 2$. In the first case we have the better bound $C_ks^{1/6} \leq (2^{5/6}+C_k)s^{1/6}$, so that in both cases $d_{\mathrm{u}}(X,\Phi(X)) \leq (2^{5/6}+C_k)r(X,\Phi)^{1/6}$. By Proposition~\ref{prop:recovery}, $s \leq 2\sqrt{k\delta(X,\Phi)}$. More precisely, part~2 of that proposition gives $s = r(X,\Phi) \leq 2\max_i\delta_i(X,\Phi)^{1/2} \leq 2(k\delta(X,\Phi))^{1/2}$, the last inequality by \eqref{eq:delta-max}, hence $s^{1/6} \leq 2^{1/6}(\max_i\delta_i(X,\Phi))^{1/12} \leq 2^{1/6}k^{1/12}\delta(X,\Phi)^{1/12}$. Thus on either side we have
\[
 d_{\mathrm{u}}(X,\Phi(X)) \leq (2^{5/6}+C_k)2^{1/6}k^{1/12}\delta(X,\Phi)^{1/12}.
\]

\emph{Classical-quantum channels on arbitrary lists.} Let $\Phi$ be a classical-quantum channel, so that $\Phi = \Phi \circ \Gamma_\xi$, where $\Gamma_\xi$ is the pinching in an orthonormal basis $(\xi_x)$ of $H$, applied to an arbitrary list $X$ on $H$, and let $\Psi$ be a channel with $\max_i\norm{\Psi(\Phi(X_i))-X_i}_1 = s \ov{\mathrm{def}}{=} r(X,\Phi)$. The list $\Gamma_\xi(X) \ov{\mathrm{def}}{=} (\Gamma_\xi(X_i))_i$ is classical, and $\Phi(\Gamma_\xi(X_i)) = \Phi(X_i)$ for every $i$.
\begin{enumerate}
\item The channel $\Psi\circ\Phi$ satisfies $\norm{\Psi\Phi(\Gamma_\xi(X_i))-X_i}_1 = \norm{\Psi(\Phi(X_i))-X_i}_1 \leq s$, so that $r(X,\Gamma_\xi) \leq s$. Since the output list $\Gamma_\xi(X)$ is classical, the second case gives $d_{\mathrm{u}}(X,\Gamma_\xi(X)) \leq (2^{5/6}+C_k)r(X,\Gamma_\xi)^{1/6} \leq (2^{5/6}+C_k)s^{1/6}$.
\item The channel $\Gamma_\xi\circ\Psi$ satisfies, since $\Gamma_\xi$ contracts the trace norm of selfadjoint operators,
\[
 \norm{\Gamma_\xi\Psi\big(\Phi(\Gamma_\xi(X_i))\big)-\Gamma_\xi(X_i)}_1 = \norm{\Gamma_\xi\big(\Psi(\Phi(X_i))-X_i\big)}_1 \leq s ,
\]
so that $r(\Gamma_\xi(X),\Phi) \leq s$. Since the input list $\Gamma_\xi(X)$ is classical, the first case gives $d_{\mathrm{u}}(\Gamma_\xi(X),\Phi(X)) = d_{\mathrm{u}}(\Gamma_\xi(X),\Phi(\Gamma_\xi(X))) \leq C_kr(\Gamma_\xi(X),\Phi)^{1/6} \leq C_ks^{1/6}$.
\end{enumerate}
By Lemma~\ref{lem:qtriangle}, $d_{\mathrm{u}}(X,\Phi(X)) \leq d_{\mathrm{u}}(X,\Gamma_\xi(X))+d_{\mathrm{u}}(\Gamma_\xi(X),\Phi(X))$, and by Proposition~\ref{prop:recovery}, part~2, as above,
\[
 d_{\mathrm{u}}(X,\Phi(X)) \leq \big(2^{5/6}+2C_k\big)r(X,\Phi)^{1/6} \leq \big(2^{5/6}+2C_k\big)2^{1/6}k^{1/12}\delta(X,\Phi)^{1/12}
\]
for every list $X$ and every classical-quantum channel $\Phi$.

We next bound the admissible exponents from above. In each case Proposition~\ref{prop:bernoulli} precludes an exponent greater than $\tfrac12$ even for $k = 2$. This concerns the exponent of the Holevo loss: the lists of Proposition~\ref{prop:bernoulli} are classical on both sides, hence admissible in both cases, and an estimate $2x \leq C(\tfrac{4x^2}{k(1-4x^2)})^\gamma$ for all small $x > 0$ forces $\gamma \leq \tfrac12$. For the recovery error, Proposition~\ref{prop:bernoulli} only precludes an exponent greater than $1$, since there $d_{\mathrm{u}} = r = 2x$; the lists constructed in the proof of Theorem~\ref{thm:classical-recovery}, which are also classical on both sides, have recovery error at most $\tfrac{1}{m^2}$ and catalytic distance at least $\tfrac{1}{\pi m}$, which precludes an exponent greater than $\tfrac12$. In fact neither semiclassical case admits the square root rate of Proposition~\ref{prop:classical} and of Theorem~\ref{thm:classical-recovery}: already for qubits the exponents are at most $\tfrac14$ for the Holevo loss and at most $\tfrac13$ for the recovery error, as we now show. The example uses the mechanism of Section~\ref{sec:lower-bound} with the roles of the two lists exchanged for a classical input list, and in the orientation of Theorem~\ref{thm:lower-bound} for a classical output list; we first record the exchanged form, from which the other one follows by symmetry.

\paragraph{The mechanism of Section~\ref{sec:lower-bound} with exchanged roles.}
Let $k \geq 2$, let $X = (A_1,\ldots,A_k)$ be a $k$-list on $H$ and $Y = (A'_1,\ldots,A'_k)$ a $k$-list on $K$, and put
\[
 B \ov{\mathrm{def}}{=} \frac{1}{2}(A_1+A_2), \quad \Theta \ov{\mathrm{def}}{=} \frac{1}{2}(A_1-A_2), \quad
 B' \ov{\mathrm{def}}{=} \frac{1}{2}(A'_1+A'_2), \quad \Theta' \ov{\mathrm{def}}{=} \frac{1}{2}(A'_1-A'_2) .
\]
Let $J \in \B(H)$ be selfadjoint with $\norm{J} \leq 1$ and $JB = BJ$, and let $G \in \B(K)$ satisfy $[B',G] = \Theta'$. We claim that every comparison $(h,U)$ of $X$ with $Y$ satisfies
\begin{equation}
\label{eq:exchanged-cut}
 \max_{i = 1,2}\epsi_i(h,U) \geq \frac{\Tr(J\Theta)}{1+2\norm{G}} ,
\end{equation}
so that $d_{\mathrm{u}}(X,Y) \geq \Tr(J\Theta)/(1+2\norm{G})$. By the symmetry of $d_{\mathrm{u}}$, the same lower bound, with the overlap $\Tr(J\Theta')$, holds if instead $J \in \B(K)$ is a selfadjoint contraction commuting with $B'$ and $G \in \B(H)$ satisfies $[B,G] = \Theta$; this is the orientation of Theorem~\ref{thm:lower-bound}.

Extending all operators by zero, as in Definition~\ref{defi:du}, we may assume that $H = K = \Cbb^{n_0}$: the zero extensions of $J$ and $G$ still satisfy $\norm{J} \leq 1$, $JB = BJ$ and $[B',G] = \Theta'$, the overlap $\Tr(J\Theta)$ and the norm $\norm{G}$ are unchanged, and the errors of a comparison are those of Definition~\ref{defi:du}. Let $h \in \mathcal{D}(\Cbb^a)$ and let $U$ be a unitary of $\Cbb^{n_0} \ot \Cbb^a$. Put $\Upsilon_i \ov{\mathrm{def}}{=} U(A_i \ot h)U^*-A'_i \ot h$ for $i = 1,2$ and $\epsi \ov{\mathrm{def}}{=} \max_{i = 1,2}\norm{\Upsilon_i}_1$. Taking half sums and half differences of the identities $U(A_i \ot h)U^* = A'_i \ot h+\Upsilon_i$ gives
\[
 U(B \ot h)U^* = B' \ot h+\frac{\Upsilon_1+\Upsilon_2}{2}, \quad
 U(\Theta \ot h)U^* = \Theta' \ot h+\frac{\Upsilon_1-\Upsilon_2}{2} .
\]
Put $S \ov{\mathrm{def}}{=} U(J \ot I_a)U^*$, a selfadjoint contraction. Since $J \ot I_a$ commutes with $B \ot h$, the operator $S$ commutes with $U(B \ot h)U^*$, hence, by the first identity,
\[
 [S,B' \ot h] = -\Big[S,\frac{\Upsilon_1+\Upsilon_2}{2}\Big], \quad\text{so that}\quad \norm{[S,B' \ot h]}_1 \leq 2\norm{S}\Big\|\frac{\Upsilon_1+\Upsilon_2}{2}\Big\|_1 \leq 2\epsi .
\]
Here we used $\norm{[S,Z]}_1 \leq \norm{SZ}_1+\norm{ZS}_1 \leq 2\norm{S}\norm{Z}_1$ and $\norm{\tfrac{1}{2}(\Upsilon_1+\Upsilon_2)}_1 \leq \epsi$. By the second identity, the equality $\Tr(SU(\Theta \ot h)U^*) = \Tr(U(J \ot I_a)(\Theta \ot h)U^*) = \Tr((J \ot I_a)(\Theta \ot h))$ and the cyclicity of the trace,
\[
 \Tr\big(S(\Theta' \ot h)\big) = \Tr\big((J \ot I_a)(\Theta \ot h)\big)-\Tr\Big(S\frac{\Upsilon_1-\Upsilon_2}{2}\Big) \geq \Tr(J\Theta)\Tr(h)-\epsi = \Tr(J\Theta)-\epsi ,
\]
all traces being real as traces of products of two selfadjoint matrices, and $|\Tr(SZ)| \leq \norm{S}\norm{Z}_1$. On the other hand $\Theta' \ot h = [B',G] \ot h = [B' \ot h,G \ot I_a]$, and $\Tr(S[Y_0,W_0]) = \Tr([S,Y_0]W_0)$ for square matrices $Y_0,W_0$ of the same size as $S$, so that
\[
 \Tr\big(S(\Theta' \ot h)\big) = \Tr\big([S,B' \ot h](G \ot I_a)\big) \leq \norm{[S,B' \ot h]}_1\norm{G} \leq 2\epsi\norm{G} .
\]
Hence $\Tr(J\Theta)-\epsi \leq 2\epsi\norm{G}$, which is equation \eqref{eq:exchanged-cut}. The last statement follows by applying this to the comparison $(h,U^*)$ of $Y$ with $X$, which has the same errors, with the roles of the two lists interchanged.

\paragraph{A qubit example.}
Let $k \geq 2$ and $0 < x,c \leq \tfrac{1}{4}$. Put $\alpha \ov{\mathrm{def}}{=} \tfrac{1}{2}\arccos c \in (0,\tfrac{\pi}{4})$, $w \ov{\mathrm{def}}{=} \sqrt{1-c^2}$, $\kappa \ov{\mathrm{def}}{=} \tfrac{xw}{c}$,
\[
 \psi_0 \ov{\mathrm{def}}{=} (\cos\alpha,\sin\alpha), \quad \psi_1 \ov{\mathrm{def}}{=} (\cos\alpha,-\sin\alpha), \quad \sigma_j \ov{\mathrm{def}}{=} \psi_j\psi_j^* \in \mathcal{D}(\Cbb^2) \quad (j = 0,1),
\]
so that $\la\psi_0,\psi_1\ra = \cos^2\alpha-\sin^2\alpha = \cos 2\alpha = c$, and $\zeta_\pm \ov{\mathrm{def}}{=} 2^{-\frac{1}{2}}(e_1 \pm e_2)$. We write $\varsigma_1 \ov{\mathrm{def}}{=} e_{12}+e_{21}$ and $\varsigma_3 \ov{\mathrm{def}}{=} e_{11}-e_{22}$. Let $X = (A_1,\ldots,A_k)$ be the classical list of Proposition~\ref{prop:bernoulli}, that is $A_1 = \diag(\tfrac{1}{2}+x,\tfrac{1}{2}-x)$, $A_2 = \diag(\tfrac{1}{2}-x,\tfrac{1}{2}+x)$ and $A_i = \tfrac{1}{2}I_2$ for $i \geq 3$. Consider the classical-quantum channel and the measurement
\[
 \Phi_c(z) \ov{\mathrm{def}}{=} \la e_1,ze_1\ra\sigma_0+\la e_2,ze_2\ra\sigma_1, \qquad
 \Phi_{\mathrm{m}}(z) \ov{\mathrm{def}}{=} \la \zeta_+,z\zeta_+\ra e_{11}+\la \zeta_-,z\zeta_-\ra e_{22} ,
\]
and put $Y \ov{\mathrm{def}}{=} \Phi_c(X) = (A'_1,\ldots,A'_k)$. We claim the following.
\begin{enumerate}
\item The densities $A'_1,A'_2$ do not commute. We have $r(X,\Phi_c) = 2x(1-w)$, so that $xc^2 \leq r(X,\Phi_c) \leq 2xc^2$,
\[
 \frac{58}{33}\cdot\frac{x^2c^2}{k} \leq \delta(X,\Phi_c) \leq \frac{4x^2c^2}{k(1-4x^2-c^2)}
\]
and
\[
 \frac{2xc}{c+2xw} \leq d_{\mathrm{u}}(X,Y) \leq \sqrt{c^2+4x^2(1-w)^2} \leq c\sqrt{1+4x^2c^2} .
\]
More precisely, every comparison $(h,U)$ of $X$ with $Y$ satisfies $\max_{i = 1,2}\epsi_i(h,U) \geq \tfrac{2x}{1+2\kappa}$.
\item The list $\Phi_{\mathrm{m}}(Y)$ is classical, $r(Y,\Phi_{\mathrm{m}}) \leq 2xc^2$,
\[
 \delta(Y,\Phi_{\mathrm{m}}) \leq \frac{8x^2c^2}{k(1-4x^2)}, \quad\text{and}\quad
 d_{\mathrm{u}}\big(Y,\Phi_{\mathrm{m}}(Y)\big) \geq \frac{2xw}{1+2\kappa} \geq \frac{2x(1-c^2)c}{c+2x} .
\]
\item Take $c = x$ and write $\Phi_x$ for $\Phi_c$. Then $\kappa = w \leq 1$, both recovery errors are at most $2x^3$, $\delta(X,\Phi_x) \leq \tfrac{64}{11k}x^4$, $\delta(Y,\Phi_{\mathrm{m}}) \leq \tfrac{32}{3k}x^4$, and both catalytic distances are at least $\tfrac{5}{8}x$. Consequently, in both cases,
\[
 d_{\mathrm{u}} \geq \frac{5}{8}\Big(\frac{r}{2}\Big)^{\frac{1}{3}} \quad\text{and}\quad d_{\mathrm{u}} \geq \frac{5}{8}\Big(\frac{3k\delta}{32}\Big)^{\frac{1}{4}} .
\]
In particular, for every $k \geq 2$, no estimate $d_{\mathrm{u}}(X,\Phi(X)) \leq C\delta(X,\Phi)^\gamma$ with $\gamma > \tfrac{1}{4}$, and no estimate $d_{\mathrm{u}}(X,\Phi(X)) \leq Cr(X,\Phi)^\gamma$ with $\gamma > \tfrac{1}{3}$, holds for all classical input lists, nor for all lists with classical output lists, already on $\Cbb^2$.
\end{enumerate}

\emph{Step 0: the matrices.} We have $\cos^2\alpha = \tfrac{1+c}{2}$, $\sin^2\alpha = \tfrac{1-c}{2}$ and $\sin\alpha\cos\alpha = \tfrac{1}{2}\sin 2\alpha = \tfrac{w}{2}$, since $0 < 2\alpha < \tfrac{\pi}{2}$ gives $\sin 2\alpha = (1-\cos^22\alpha)^{1/2} = w$. Hence
\[
 \sigma_0 = \frac{1}{2}\begin{pmatrix} 1+c & w \\ w & 1-c\end{pmatrix}, \quad
 \sigma_1 = \frac{1}{2}\begin{pmatrix} 1+c & -w \\ -w & 1-c\end{pmatrix},
\]
\[
 A'_{1,2} = \Big(\frac{1}{2}\pm x\Big)\sigma_0+\Big(\frac{1}{2}\mp x\Big)\sigma_1 = \frac{1}{2}\begin{pmatrix} 1+c & \pm 2xw \\ \pm 2xw & 1-c\end{pmatrix},
\]
the off-diagonal entry being $(\tfrac{1}{2}\pm x)\tfrac{w}{2}-(\tfrac{1}{2}\mp x)\tfrac{w}{2} = \pm xw$, and $A'_i = \Phi_c(\tfrac{1}{2}I_2) = \tfrac{1}{2}(\sigma_0+\sigma_1)$ for $i \geq 3$. With the notation of the preceding paragraph, $B = \tfrac{1}{2}I_2$, $\Theta = x\varsigma_3$,
\[
 B' = \diag\Big(\frac{1+c}{2},\frac{1-c}{2}\Big), \quad \Theta' = xw\varsigma_1 .
\]
Since $[\diag(\lambda_1,\lambda_2),e_{12}] = (\lambda_1-\lambda_2)e_{12}$ and $[\diag(\lambda_1,\lambda_2),e_{21}] = (\lambda_2-\lambda_1)e_{21}$, the matrix $G \ov{\mathrm{def}}{=} \kappa(e_{12}-e_{21})$ satisfies $[B',G] = \kappa c(e_{12}+e_{21}) = \Theta'$, as $\kappa c = xw$, and $\norm{G} = \kappa$, since $e_{12}-e_{21}$ is the rotation by $-\tfrac{\pi}{2}$ of $\R^2$, a unitary. Moreover $[A'_1,A'_2] = [B'+\Theta',B'-\Theta'] = -2[B',\Theta'] = -2xwc(e_{12}-e_{21}) \neq 0$. All densities in this paragraph have the form $\tfrac{1}{2}(I_2+v_1\varsigma_1+v_3\varsigma_3)$ with real $v_1,v_3$, whose eigenvalues are $\tfrac{1}{2}(1 \pm (v_1^2+v_3^2)^{1/2})$, since $(v_1\varsigma_1+v_3\varsigma_3)^2 = (v_1^2+v_3^2)I_2$ and $v_1\varsigma_1+v_3\varsigma_3$ has trace zero. Thus $A_{1,2}$ have eigenvalues $\tfrac{1}{2}(1 \pm 2x)$, $B'$ has eigenvalues $\tfrac{1}{2}(1 \pm c)$ and $A'_{1,2}$ have eigenvalues $\tfrac{1}{2}(1 \pm R)$, where
\[
 R \ov{\mathrm{def}}{=} \big(c^2+4x^2w^2\big)^{\frac{1}{2}} = \big(c^2+4x^2-4x^2c^2\big)^{\frac{1}{2}} < 1 ,
\]
the last inequality since $c^2+4x^2 \leq \tfrac{5}{16}$.

\emph{Step 1: the recovery errors.} We have $\la \zeta_+,\sigma_0\zeta_+\ra = |\la\zeta_+,\psi_0\ra|^2 = \tfrac{1}{2}(\cos\alpha+\sin\alpha)^2 = \tfrac{1}{2}(1+w)$ and $\la \zeta_+,\sigma_1\zeta_+\ra = \tfrac{1}{2}(\cos\alpha-\sin\alpha)^2 = \tfrac{1}{2}(1-w)$, and the values for $\zeta_-$ are interchanged. Put $e_{\mathrm H} \ov{\mathrm{def}}{=} \tfrac{1}{2}(1-w)$, so that $1-2e_{\mathrm H} = w$. Then, since $(\tfrac{1}{2}\pm x)\tfrac{1}{2}(1+w)+(\tfrac{1}{2}\mp x)\tfrac{1}{2}(1-w) = \tfrac{1}{2}\pm xw$,
\[
 \Phi_{\mathrm{m}}(A'_{1,2}) = \diag\Big(\frac{1}{2} \pm xw,\frac{1}{2} \mp xw\Big), \quad \Phi_{\mathrm{m}}(A'_i) = \frac{1}{2}I_2 \quad (i \geq 3) .
\]
Hence the return channel $\Phi_{\mathrm{m}}$ for $\Phi_c$ gives $\norm{\Phi_{\mathrm{m}}(A'_{1,2})-A_{1,2}}_1 = \norm{\diag(x(w-1),x(1-w))}_1 = 2x(1-w)$ and exact recovery for $i \geq 3$, so that $r(X,\Phi_c) \leq 2x(1-w)$. Conversely, let $\Psi$ be any channel on $\M_2$ and let $\Gamma$ be the pinching in the basis $(e_1,e_2)$. Since the $A_i$ are diagonal, $\norm{\Gamma\Psi(A'_i)-A_i}_1 = \norm{\Gamma(\Psi(A'_i)-A_i)}_1 \leq \norm{\Psi(A'_i)-A_i}_1$. Put $M \ov{\mathrm{def}}{=} \Psi^\dagger(e_{11})$, so that $0 \leq M \leq \Psi^\dagger(I_2) = I_2$, the adjoint $\Psi^\dagger$ being positive and unital, and $\Gamma\Psi(\rho) = \diag(\Tr(M\rho),1-\Tr(M\rho))$ for every density $\rho$, since $\la e_1,\Psi(\rho)e_1\ra = \Tr(e_{11}\Psi(\rho)) = \Tr(M\rho)$ and $\Tr\Psi(\rho) = 1$. Put $a_j \ov{\mathrm{def}}{=} \Tr(M\sigma_j)$ for $j = 0,1$. Then
\begin{gather*}
 \norm{\Gamma\Psi(A'_1)-A_1}_1 = 2\Big|\Big(\frac12+x\Big)(a_0-1)+\Big(\frac12-x\Big)a_1\Big|,\\
 \norm{\Gamma\Psi(A'_2)-A_2}_1 = 2\Big|\Big(\frac12-x\Big)(a_0-1)+\Big(\frac12+x\Big)a_1\Big| ,
\end{gather*}
and the difference of the two expressions inside the absolute values is $-2x(1-a_0+a_1)$. Hence the maximum of the two errors is at least $2x(1-a_0+a_1) = 2x(1-\Tr(M(\sigma_0-\sigma_1)))$, since $\max(2|\beta_1|,2|\beta_2|) \geq |\beta_1-\beta_2|$ for real numbers $\beta_1,\beta_2$. Since $0 \leq M \leq I_2$ and $\sigma_0-\sigma_1 = w\varsigma_1$ has trace zero and positive part of trace $\tfrac12\norm{\sigma_0-\sigma_1}_1 = w$, we have $\Tr(M(\sigma_0-\sigma_1)) \leq w$: writing $\sigma_0-\sigma_1 = Z_+-Z_-$ with $Z_\pm \geq 0$ the positive and negative parts, $\Tr(MZ_+) \leq \Tr(Z_+) = w$ and $\Tr(MZ_-) \geq 0$. Thus every return channel has error at least $2x(1-w)$ on the first two labels, and $r(X,\Phi_c) = 2x(1-w)$. For $Y$, the channel $\Phi_c$ is a return channel for $\Phi_{\mathrm{m}}$: by linearity $\Phi_c(\Phi_{\mathrm{m}}(A'_{1,2}))-A'_{1,2} = (\tfrac{1}{2}\pm xw)\sigma_0+(\tfrac{1}{2}\mp xw)\sigma_1-(\tfrac{1}{2}\pm x)\sigma_0-(\tfrac{1}{2}\mp x)\sigma_1 = \mp x(1-w)(\sigma_0-\sigma_1) = \mp 2xe_{\mathrm H}(\sigma_0-\sigma_1) = \mp 2xwe_{\mathrm H}\varsigma_1$, of trace norm $4xe_{\mathrm H}w = 2x(1-w)w$, and $\Phi_c(\tfrac{1}{2}I_2) = A'_i$ for $i \geq 3$. Thus $r(Y,\Phi_{\mathrm{m}}) \leq 2x(1-w)w \leq 2x(1-w)$. Finally $1-w = \tfrac{c^2}{1+w} \in [\tfrac{c^2}{2},c^2]$, since $0 < w \leq 1$, which gives $xc^2 \leq r(X,\Phi_c) \leq 2xc^2$ and $r(Y,\Phi_{\mathrm{m}}) \leq 2xc^2$.

\emph{Step 2: the Holevo losses.} For $0 \leq y < 1$ put $\phi(y) \ov{\mathrm{def}}{=} \log 2-h_2(\tfrac{1+y}{2})$, so that a density on $\Cbb^2$ with eigenvalues $\tfrac{1}{2}(1 \pm y)$ has entropy $\log 2-\phi(y)$. By the computation in the proof of Proposition~\ref{prop:bernoulli}, with $x$ replaced by $\tfrac{y}{2}$, and by termwise differentiation of this power series of radius $1$,
\[
 \phi(y) = \sum_{l \geq 1}\frac{y^{2l}}{2l(2l-1)}, \qquad \phi'(y) = \sum_{l \geq 1}\frac{y^{2l-1}}{2l-1} = \frac{1}{2}\log\frac{1+y}{1-y} \leq \sum_{l \geq 1}y^{2l-1} = \frac{y}{1-y^2} .
\]
For a $k$-list $Z = (Z_1,\ldots,Z_k)$ with $Z_i = \bar Z \ov{\mathrm{def}}{=} \tfrac12(Z_1+Z_2)$ for $i \geq 3$, the mean is $\tfrac{1}{k}(2\bar Z+(k-2)\bar Z) = \bar Z$, and the identity $\chi(Z) = S(\bar Z)-\tfrac{1}{k}\sum_iS(Z_i)$ observed after Definition~\ref{defi:defects} gives $\chi(Z) = \tfrac{2}{k}S(\bar Z)-\tfrac{1}{k}(S(Z_1)+S(Z_2)) = \tfrac{2}{k}\chi^{(2)}(Z)$, where $\chi^{(2)}(Z) \ov{\mathrm{def}}{=} S(\bar Z)-\tfrac{1}{2}(S(Z_1)+S(Z_2))$. The three lists $X$, $Y$ and $\Phi_{\mathrm{m}}(Y)$ have this form, channels being linear, so that $\delta(X,\Phi_c) = \tfrac{2}{k}(\chi^{(2)}(X)-\chi^{(2)}(Y))$ and $\delta(Y,\Phi_{\mathrm{m}}) = \tfrac{2}{k}(\chi^{(2)}(Y)-\chi^{(2)}(\Phi_{\mathrm{m}}(Y)))$. By Step~0, and since $S(Z_1) = S(Z_2)$ in the three lists,
\[
 \chi^{(2)}(X) = \phi(2x), \quad \chi^{(2)}(Y) = \phi(R)-\phi(c), \quad \chi^{(2)}(\Phi_{\mathrm{m}}(Y)) = \phi(2xw) .
\]
Indeed the half sums of the first two densities of $X$ and of $\Phi_{\mathrm{m}}(Y)$ are $\tfrac{1}{2}I_2$, of entropy $\log 2 = \log 2-\phi(0)$, and that of $Y$ is $B'$, of entropy $\log 2-\phi(c)$. Put $u \ov{\mathrm{def}}{=} 4x^2$ and $v \ov{\mathrm{def}}{=} c^2$ (in this step $u$ and $v$ are numbers), so that $R^2 = u+v-uv$, and $\hat\phi(t) \ov{\mathrm{def}}{=} \sum_{l \geq 1}\tfrac{t^l}{2l(2l-1)}$ for $0 \leq t < 1$, so that $\phi(y) = \hat\phi(y^2)$. Then
\[
 \frac{k}{2}\delta(X,\Phi_c) = \phi(2x)+\phi(c)-\phi(R) = \hat\phi(u)+\hat\phi(v)-\hat\phi(R^2) = \sum_{l \geq 1}\frac{u^l+v^l-(R^2)^l}{2l(2l-1)} .
\]
For $l \geq 1$, convexity of $y \mapsto y^l$ on $[0,\infty)$, through its tangent line at $u+v$ evaluated at $R^2 = (u+v)-uv \geq 0$, gives $(R^2)^l \geq (u+v)^l-l(u+v)^{l-1}uv$, and $(u+v)^l \geq u^l+v^l$ by the binomial formula. Hence $u^l+v^l-(R^2)^l \leq luv(u+v)^{l-1}$ and, since $u+v \leq \tfrac{5}{16} < 1$ and $\tfrac{1}{2l-1} \leq 1$,
\[
 \frac{k}{2}\delta(X,\Phi_c) \leq \sum_{l \geq 1}\frac{uv(u+v)^{l-1}}{2(2l-1)} \leq \frac{uv}{2(1-u-v)} = \frac{2x^2c^2}{1-4x^2-c^2} .
\]
For the lower bound, $\hat\phi$ has nonnegative coefficients, $\hat\phi(0) = 0$, $\hat\phi'(t) = \sum_{l \geq 1}\tfrac{t^{l-1}}{2(2l-1)} \geq \tfrac12$ and
\[
 \hat\phi''(t) = \sum_{l \geq 2}\frac{(l-1)t^{l-2}}{2(2l-1)} \leq \frac16+\frac14\sum_{l \geq 3}t^{l-2} = \frac16+\frac{t}{4(1-t)} ,
\]
since the term $l = 2$ is $\tfrac16$ and $\tfrac{l-1}{2(2l-1)} \leq \tfrac14$, that is $4(l-1) \leq 4l-2$; moreover $\hat\phi''$ is nondecreasing on $[0,1)$, its coefficients being nonnegative. Hence, since $\hat\phi(u+v)-\hat\phi(u)-\hat\phi(v)+\hat\phi(0)$ is the double integral of $\hat\phi''(t_1+t_2)$ over $[0,u] \times [0,v]$,
\begin{gather*}
 \hat\phi(u)+\hat\phi(v)-\hat\phi(u+v) = -\int_0^u\int_0^v\hat\phi''(t_1+t_2)\d t_2\d t_1 \geq -uv\hat\phi''(u+v),\\
 \hat\phi(u+v)-\hat\phi(R^2) = \int_{R^2}^{u+v}\hat\phi'(t)\d t \geq \frac{uv}{2} ,
\end{gather*}
and, since $u+v \leq \tfrac{5}{16}$ and $t \mapsto \tfrac{t}{4(1-t)}$ is increasing on $[0,1)$ give $\tfrac{u+v}{4(1-u-v)} \leq \tfrac{5}{44}$,
\[
 \frac{k}{2}\delta(X,\Phi_c) \geq uv\Big(\frac12-\frac16-\frac{5}{44}\Big) = \frac{29}{132}uv = \frac{29}{33}x^2c^2 .
\]
This gives the two bounds of part~1 for $\delta(X,\Phi_c)$, after multiplication by $\tfrac{2}{k}$. For the measurement, $\chi^{(2)}(Y) \leq \chi^{(2)}(X)$ by \eqref{eq:data-processing}, as in Proposition~\ref{prop:recovery}, part~1, applied to the two-label list $(A_1,A_2)$. Since $\phi'$ is nondecreasing, the mean value theorem gives
\[
 \frac{k}{2}\delta(Y,\Phi_{\mathrm{m}}) = \chi^{(2)}(Y)-\phi(2xw) \leq \phi(2x)-\phi(2xw) \leq 2x(1-w)\phi'(2x) \leq 2xc^2\cdot\frac{2x}{1-4x^2} .
\]

\emph{Step 3: the lower bounds.} For $\Phi_c$ apply equation \eqref{eq:exchanged-cut} to $X$ and $Y$ with $J \ov{\mathrm{def}}{=} \varsigma_3$, which commutes with $B = \tfrac{1}{2}I_2$ and satisfies $\Tr(J\Theta) = x\Tr(\varsigma_3^2) = 2x$, and with the matrix $G$ of Step~0. This gives $\max_{i = 1,2}\epsi_i(h,U) \geq \tfrac{2x}{1+2\kappa}$ for every comparison, and $\tfrac{2x}{1+2\kappa} = \tfrac{2xc}{c+2xw} \geq \tfrac{2xc}{c+2x}$. For $\Phi_{\mathrm{m}}$ apply the last statement of the preceding paragraph, that is the orientation of Theorem~\ref{thm:lower-bound}, with $Y$ as the first list and $\Phi_{\mathrm{m}}(Y)$ as the second one: the half sum of the first two densities of $\Phi_{\mathrm{m}}(Y)$ is $\tfrac{1}{2}I_2$, which commutes with $J = \varsigma_3$, their half difference is $xw\varsigma_3$, with overlap $\Tr(\varsigma_3(xw\varsigma_3)) = 2xw$, and $[B',G] = \Theta'$ for the half sum $B'$ and the half difference $\Theta'$ of the first two densities of $Y$. Hence $d_{\mathrm{u}}(Y,\Phi_{\mathrm{m}}(Y)) \geq \tfrac{2xw}{1+2\kappa} = \tfrac{2xwc}{c+2xw} \geq \tfrac{2xwc}{c+2x}$, and $w \geq w^2 = 1-c^2$.

\emph{Step 4: the upper bound in part 1.} Let $W$ be the unitary of $\Cbb^2$ with $We_1 = \zeta_+$ and $We_2 = \zeta_-$. Since $\zeta_\pm\zeta_\pm^* = \tfrac{1}{2}(I_2 \pm \varsigma_1)$, we have $WA_{1,2}W^* = (\tfrac{1}{2}\pm x)\zeta_+\zeta_+^*+(\tfrac{1}{2}\mp x)\zeta_-\zeta_-^* = \tfrac{1}{2}(I_2 \pm 2x\varsigma_1)$ and $WA_iW^* = \tfrac{1}{2}I_2$ for $i \geq 3$. By Step~0, $A'_{1,2} = \tfrac{1}{2}(I_2+c\varsigma_3 \pm 2xw\varsigma_1)$, so that $A'_{1,2}-WA_{1,2}W^* = \tfrac{1}{2}(c\varsigma_3 \pm 2x(w-1)\varsigma_1)$, with eigenvalues $\pm\tfrac{1}{2}(c^2+4x^2(1-w)^2)^{1/2}$, and $A'_i-WA_iW^* = \tfrac{c}{2}\varsigma_3$ for $i \geq 3$, of trace norm $c$. By \eqref{eq:du-isometric} and the comparison $(1,I)$,
\[
 d_{\mathrm{u}}(X,Y) = d_{\mathrm{u}}\big((WA_iW^*)_i,Y\big) \leq \max_i\norm{A'_i-WA_iW^*}_1 = \big(c^2+4x^2(1-w)^2\big)^{\frac{1}{2}} \leq c\big(1+4x^2c^2\big)^{\frac{1}{2}},
\]
using $1-w \leq c^2$ once more.

\emph{Step 5: the case $c = x$.} Then $\kappa = w \leq 1$, so that $\tfrac{2x}{1+2\kappa} \geq \tfrac{2x}{3} \geq \tfrac{5}{8}x$ and $\tfrac{2xw}{1+2\kappa} \geq \tfrac{2xw}{3} \geq \tfrac{2x(1-x^2)}{3} \geq \tfrac{2}{3}\cdot\tfrac{15}{16}x = \tfrac{5}{8}x$. The recovery errors are at most $2x^3$ by Step~1. By Step~2, since $1-4x^2-x^2 \geq \tfrac{11}{16}$ and $1-4x^2 \geq \tfrac{3}{4}$, we get $\delta(X,\Phi_x) \leq \tfrac{4}{k}\cdot\tfrac{16}{11}x^4$ and $\delta(Y,\Phi_{\mathrm{m}}) \leq \tfrac{8}{k}\cdot\tfrac{4}{3}x^4$. In both cases $x \geq (\tfrac{r}{2})^{1/3}$ and $x \geq (\tfrac{3k\delta}{32})^{1/4}$, since $\tfrac{3}{32} \leq \tfrac{11}{64}$, which gives the two displayed inequalities of part~3. If $d_{\mathrm{u}} \leq C\delta^\gamma$ held for all lists of one of the two kinds, then $\tfrac{5}{8}x \leq C(\tfrac{32}{3k})^\gamma x^{4\gamma}$ for all $0 < x \leq \tfrac{1}{4}$, since $\tfrac{64}{11} \leq \tfrac{32}{3}$, which is impossible as $x \to 0^+$ if $\gamma > \tfrac{1}{4}$. In the same way $\tfrac{5}{8}x \leq C(2x^3)^\gamma$ is impossible for small $x$ if $\gamma > \tfrac{1}{3}$. This proves the three claims.

Thus, for classical inputs and for classical outputs alike, the largest possible exponent, understood as the supremum of the admissible exponents, lies in $[\tfrac{1}{12},\tfrac{1}{4}]$ for the Holevo loss and in $[\tfrac{1}{6},\tfrac{1}{3}]$ for the recovery error, whereas it is $\tfrac{1}{2}$ for classical lists with classical outputs (Proposition~\ref{prop:classical}, Proposition~\ref{prop:bernoulli} and Theorem~\ref{thm:classical-recovery}). In the example with $c = x$, part~1 gives $x^3 \leq r(X,\Phi_x) \leq 2x^3$, $\tfrac{58}{33}\cdot\tfrac{x^4}{k} \leq \delta(X,\Phi_x) \leq \tfrac{64}{11}\cdot\tfrac{x^4}{k}$ and $\tfrac{2}{3}x \leq d_{\mathrm{u}}(X,\Phi_x(X)) \leq x(1+4x^4)^{1/2}$, so that the catalytic distance is of the exact order $r^{1/3}$ and $(k\delta)^{1/4}$ along this family, with absolute constants. The mean of the outputs has the spectral gap $c$, the output half difference is purely off-diagonal with respect to it, and the commutator equation $[B',G] = \Theta'$ then has a solution of norm $\tfrac{xw}{c}$; the recovery error, on the other hand, is governed by the error $e_{\mathrm H} \leq \tfrac{c^2}{2}$ of the Helstrom measurement and is only of order $xc^2$.
\end{proof}

\subsection{Failure of simultaneous implementation on a free group factor}
\label{subsec:factor}

Let $\cal{M}$ be a factor with separable predual and let $\varphi_1,\ldots,\varphi_k$ and $\psi_1,\ldots,\psi_k$ be normal states on $\cal{M}$ such that there are channels, that is preadjoints of normal unital completely positive maps, carrying each list onto the other one label by label. We study whether a single sequence of unitaries in $\cal{M} \otvn R_\infty$ can implement the passage from $(\varphi_i \ot \omega)_{i=1}^k$ to $(\psi_i \ot \omega)_{i=1}^k$ in predual norm for some normal state $\omega$ on the hyperfinite factor $R_\infty$ of type $\mathrm{III}_1$. For $k = 1$ the answer is positive whenever $\cal{M} \otvn R_\infty$ is a factor of type $\mathrm{III}_1$, by the homogeneity of the state space of such factors \cite[Theorem~4 p.~191]{CS78}, and type $\mathrm{III}_1$ factors are characterized by the property that all their normal states are embezzling \cite[Theorem~E p.~7 and Corollary~31 p.~29]{LSWW} (see the comment following Theorem~E, p.~8). For two normal states of an arbitrary von Neumann algebra, approximate unitary equivalence in norm is equivalent to approximate equivalence in order by partial isometries between the supports \cite[Theorem~A]{LLSW26}, hence also to approximate unitary equivalence in fidelity and to approximate equivalence in relative entropy by such partial isometries \cite[p.~2 and Theorem~1 p.~4]{LLSW26}. For several states, a single unitary of a factor of type $\mathrm{III}$ with separable predual can carry finitely many normal states simultaneously onto a prescribed faithful normal state on any given finite-dimensional C$^*$-subalgebra \cite[Corollary~2.2 p.~3]{KOS14}, but this exact equality on a finite-dimensional subalgebra does not give an approximate unitary equivalence of two lists. For $k \geq 2$, Corollary~\ref{cor:lecam} answers the finite-dimensional analogue, with catalysts of growing dimension in place of $\omega$.

The obstruction persists even when both the auxiliary algebra and its state may vary with the desired accuracy.

\begin{thm}
\label{thm:von-neumann}
Let $\cal{M}$ be the group von Neumann algebra of the free group on two generators. There is an involutive normal $*$-automorphism $\alpha$ of $\cal{M}$ with the following property. For each $k \in \{3,5\}$ there are faithful normal states $\varphi_1,\ldots,\varphi_k$ on $\cal{M}$ such that, writing $\psi_i = \varphi_i\circ\alpha$, we have
\[
 \max_{1 \leq i \leq k}
 \big\|(\varphi_i \ot \omega)\circ (y \mapsto U^*yU)-\psi_i \ot \omega\big\|_{(\cal{M} \otvn \cal{N})_*}
 > c_k,
 \quad c_3 = 10^{-5},\quad c_5 = 10^{-4}
\]
for every von Neumann algebra $\cal{N}$, every normal state $\omega$ on $\cal{N}$ and every unitary $U \in \cal{M} \otvn \cal{N}$. The channel induced by $\alpha$ carries each list onto the other, so both the recovery error and the Holevo loss vanish.
\end{thm}

\begin{proof}
We first construct the five states and then reduce the number of labels to three.

Let $\Gamma$ be the free group on two generators $a,b$ with identity $e$. Write $\lambda_g\delta_h = \delta_{gh}$ on $\ell^2(\Gamma)$ for $g,h \in \Gamma$ and put $\cal{M} \ov{\mathrm{def}}{=} \{\lambda_g : g \in \Gamma\}''$. We use the canonical trace $\tau(y) \ov{\mathrm{def}}{=} \la \delta_e,y\delta_e\ra$, with the scalar product linear in the second variable.
It is a trace: the trace identity holds on the group algebra and extends by separate ultraweak continuity. In detail, the linear span $\Cbb[\Gamma]$ of the operators $\lambda_g$ is a unital $*$-algebra, since $\lambda_g\lambda_h = \lambda_{gh}$ and $\lambda_g^* = \lambda_{g^{-1}}$, so that $\cal{M}$ is the ultraweak closure of $\Cbb[\Gamma]$ by the bicommutant theorem. For $g,h \in \Gamma$ we have $\tau(\lambda_g\lambda_h) = \la\delta_e,\delta_{gh}\ra$, which is $1$ if $gh = e$ and $0$ otherwise. Since $gh = e$ if and only if $hg = e$, we obtain $\tau(\lambda_g\lambda_h) = \tau(\lambda_h\lambda_g)$, hence $\tau(xy) = \tau(yx)$ for all $x,y \in \Cbb[\Gamma]$ by bilinearity. Fix $x \in \Cbb[\Gamma]$. The maps $y \mapsto \tau(xy)$ and $y \mapsto \tau(yx)$ are ultraweakly continuous on $\cal{M}$, since multiplication is separately ultraweakly continuous and $\tau$ is a vector state; they coincide on $\Cbb[\Gamma]$, hence on $\cal{M}$. Fixing now $y \in \cal{M}$ and applying the same argument to $x \mapsto \tau(xy)-\tau(yx)$, we obtain $\tau(xy) = \tau(yx)$ for all $x,y \in \cal{M}$. Thus $\tau$ is a normal tracial state.
The right translations $R_g\delta_h = \delta_{hg}$ commute with $\cal{M}$, so $\delta_e$ is separating as the vectors $R_g\delta_e$ span a dense subspace.
Indeed, for $g,h,l \in \Gamma$ we have $\lambda_gR_h\delta_l = \delta_{glh} = R_h\lambda_g\delta_l$, so that $R_h \in \cal{M}'$. If $y \in \cal{M}$ satisfies $y\delta_e = 0$, then $y\delta_h = yR_h\delta_e = R_hy\delta_e = 0$ for every $h \in \Gamma$, hence $y = 0$. Since $\tau(y^*y) = \norm{y\delta_e}^2$, the trace $\tau$ is faithful.
The predual is separable since the representation space is separable. To check factoriality, partition $\Gamma\setminus\{e\}$ into the sets $S_a,S_b$ of reduced words beginning with $a^{\pm 1}$ and $b^{\pm 1}$, respectively. For different integers $j \geq 1$ the sets $a^jS_ba^{-j}$ are disjoint, since the initial block of $a$'s has length precisely $j$ and the first letter from $b^{\pm 1}$ cannot be cancelled by the final $a^{-j}$. Interchanging $a,b$ proves that every nontrivial conjugacy class is infinite. For central $y$, the coefficients of $y\delta_e$ are constant on conjugacy classes, since $\lambda_g R_{g^{-1}}y\delta_e = y\delta_e$. Square summability and separation now give $y \in \Cbb I$.

Let $\chi \co \Gamma \to \{1,-1\}$ be the character given by $\chi(a) = -1$ and $\chi(b) = 1$. Conjugating by the diagonal unitary $\delta_h \mapsto \chi(h)\delta_h$ gives a normal trace preserving automorphism $\alpha$ with $\alpha(\lambda_g) = \chi(g)\lambda_g$ and $\alpha^2 = \mathrm{id}$. For $g \in \{a,b\}$ put
\[
 x_g \ov{\mathrm{def}}{=} \frac{\lambda_g+\lambda_g^*}{2}, \quad
 z_g \ov{\mathrm{def}}{=} \frac{\lambda_g-\lambda_g^*}{2\i}.
\]
These are selfadjoint contractions of trace zero. Take the five labels $w \in \{0,x_a,z_a,x_b,z_b\}$ and the states
\[
 \varphi_w(y) \ov{\mathrm{def}}{=} \tau(y(I+w/2)), \quad
 \psi_w(y) \ov{\mathrm{def}}{=} \tau(y(I+\alpha(w)/2)).
\]
Their densities have trace one and are bounded below by $I/2$.
Here $\tau(I+w/2) = 1+\tfrac{1}{2}\tau(w) = 1$, since $\tau(\lambda_g) = \la\delta_e,\delta_g\ra = 0$ for $g \neq e$, and $I+w/2 \geq I/2$, since $\norm{w} \leq 1$. The same holds for $I+\alpha(w)/2$, because $\alpha$ is isometric and trace preserving. Consequently $\varphi_w$ and $\psi_w$ are normal states. They are faithful: for $y \in \cal{M}$ the trace property gives
\[
 \varphi_w(y^*y) = \tau\big(y^*y(I+w/2)\big) = \tau\big(y(I+w/2)y^*\big) \geq \frac{1}{2}\tau(yy^*) = \frac{1}{2}\tau(y^*y),
\]
and the right hand side vanishes only for $y = 0$, by faithfulness of $\tau$. The same computation applies to $\psi_w$, since $\norm{\alpha(w)} \leq 1$.
We have $\psi_w = \varphi_w\circ\alpha^{-1}$ and $\varphi_w = \psi_w\circ\alpha$, simultaneously for all labels.

Let $\cal{N}$ be any von Neumann algebra, $\omega$ any normal state on it and $U$ any unitary in $\cal{M} \otvn \cal{N}$. Write $\rho \ov{\mathrm{def}}{=} \tau \ot \omega$ and let $\epsi$ be the maximum over $w$ of the predual norms of
\[
 y \mapsto (\varphi_w \ot \omega)(U^*yU)-(\psi_w \ot \omega)(y).
\]
Here $\rho$, $\varphi_w \ot \omega$ and $\psi_w \ot \omega$ are the normal product functionals on $\cal{M} \otvn \cal{N}$; they are constructed below, together with the identities
\[
 (\varphi_w \ot \omega)(Y) = \rho\big(Y((I+w/2) \ot I)\big), \quad
 (\psi_w \ot \omega)(Y) = \rho\big(Y((I+\alpha(w)/2) \ot I)\big) \qquad (Y \in \cal{M} \otvn \cal{N}),
\]
which are used in the next display.
We identify $y \in \cal{M}$ with $y \ot I \in \cal{M} \otvn \cal{N}$, that is, we suppress the identity $I$ of the second algebra $\cal{N}$. In particular $w$, $\alpha(w)$, $\lambda_g$ and $\alpha(\lambda_g)$ stand below for $w \ot I$, $\alpha(w) \ot I$, $\lambda_g \ot I$ and $\alpha(\lambda_g) \ot I$. From now on the letter $y$ denotes an element of $\cal{M} \otvn \cal{N}$.
Subtract the error functional for the zero label from that for $w$ and multiply by two. More precisely, for $\norm{y} \leq 1$ the triangle inequality gives
\[
 |\rho(U^*yUw)-\rho(y\alpha(w))| \leq 4\epsi .
\]
In detail, write $E_w(y) \ov{\mathrm{def}}{=} (\varphi_w \ot \omega)(U^*yU)-(\psi_w \ot \omega)(y)$, so that $\norm{E_w} \leq \epsi$ for each of the five labels. Since $\varphi_0 = \psi_0 = \tau$, the identities for the product functionals give, for $y \in \cal{M} \otvn \cal{N}$,
\begin{align*}
 E_w(y)-E_0(y)
 &= \rho\big(U^*yU(I+w/2)\big)-\rho\big(y(I+\alpha(w)/2)\big)-\rho(U^*yU)+\rho(y)\\
 &= \frac{1}{2}\big(\rho(U^*yUw)-\rho(y\alpha(w))\big) .
\end{align*}
Hence, for $\norm{y} \leq 1$, $|\rho(U^*yUw)-\rho(y\alpha(w))| = 2|E_w(y)-E_0(y)| \leq 2(\norm{E_w}+\norm{E_0}) \leq 4\epsi$.
Combining $w = x_g$ and $w = z_g$ and taking $y = \alpha(\lambda_g)^*$ yields
\[
 |\rho(U^*\alpha(\lambda_g)^*U\lambda_g)-1| \leq 8\epsi
 \quad (g = a,b).
\]
Indeed, $\lambda_g = x_g+\i z_g$ and $\alpha(\lambda_g) = \alpha(x_g)+\i\alpha(z_g)$ by linearity of $\alpha$. Since both expressions in the previous estimate are linear in $w$, for $\norm{y} \leq 1$ we get
\[
 |\rho(U^*yU\lambda_g)-\rho(y\alpha(\lambda_g))|
 \leq |\rho(U^*yUx_g)-\rho(y\alpha(x_g))|+|\rho(U^*yUz_g)-\rho(y\alpha(z_g))| \leq 8\epsi .
\]
Now take $y = \alpha(\lambda_g)^* = \chi(g)\lambda_g^*$, which is a unitary, so that $\norm{y} = 1$ and $\rho(y\alpha(\lambda_g)) = \rho(I) = 1$.

Represent the product state by $\xi = \delta_e \ot \xi_\omega$ on $\ell^2(\Gamma) \ot H_\omega$, where $(H_\omega,\xi_\omega)$ comes from the normal GNS representation of $\omega$.
Let us describe this representation. Let $\cal{N}$ act on the Hilbert space $H_{\cal{N}}$, so that $\cal{M} \otvn \cal{N}$ acts on $\ell^2(\Gamma) \ot H_{\cal{N}}$. Since $\omega$ is normal, it is a countable convex combination of vector states: there are a separable Hilbert space $L$ and a unit vector $\zeta \in H_{\cal{N}} \ot L$ with $\omega(n) = \la\zeta,(n \ot I_L)\zeta\ra$ for $n \in \cal{N}$. Let $H_\omega$ be the closure of $(\cal{N} \ot I_L)\zeta$ and $p$ the orthogonal projection onto it. Then $p \in (\cal{N} \ot I_L)'$, since $H_\omega$ is invariant under the selfadjoint algebra $\cal{N} \ot I_L$, and $\pi_\omega(n) \ov{\mathrm{def}}{=} (n \ot I_L)|_{H_\omega}$ is a normal cyclic representation of $\cal{N}$ with cyclic vector $\xi_\omega \ov{\mathrm{def}}{=} \zeta$ and vector state $\omega$; by uniqueness of the GNS representation we may take it as the normal GNS representation of $\omega$. For $Y \in \cal{M} \otvn \cal{N}$ put
\[
 \Pi(Y) \ov{\mathrm{def}}{=} (Y \ot I_L)|_{\ell^2(\Gamma) \ot H_\omega} .
\]
The amplification $Y \mapsto Y \ot I_L$ is a normal unital $*$-homomorphism. The projection $I_{\ell^2(\Gamma)} \ot p$ commutes with $y \ot n \ot I_L$ for $y \in \cal{M}$ and $n \in \cal{N}$, hence with the ultraweak closure $(\cal{M} \otvn \cal{N}) \ot I_L$ of their span. Therefore $\Pi$ is a normal unital $*$-homomorphism of $\cal{M} \otvn \cal{N}$ into $\B(\ell^2(\Gamma) \ot H_\omega)$, with $\Pi(y \ot n) = y \ot \pi_\omega(n)$. It need not be injective, since $\pi_\omega$ need not be, but $\Pi(U)$ is a unitary for every unitary $U$, because $\Pi$ is unital and multiplicative. Moreover, for every $r \in \cal{M}'$ the operator $r \ot I_{H_{\cal{N}}} \ot I_L$ commutes with $(\cal{M} \otvn \cal{N}) \ot I_L$, since $\cal{M} \otvn \cal{N}$ is generated by $\cal{M} \ot I$ and $I \ot \cal{N}$, both of which commute with $r \ot I$, and it commutes with $I \ot p$. Hence $r \ot I_{H_\omega}$ commutes with $\Pi(\cal{M} \otvn \cal{N})$; in particular so does $R_g \ot I_{H_\omega}$. The normal product state is $\rho(Y) = \la\xi,\Pi(Y)\xi\ra$ with $\xi = \delta_e \ot \xi_\omega$: it is normal and $\rho(y \ot n) = \tau(y)\omega(n)$, and since the algebraic tensor product of $\cal{M}$ and $\cal{N}$ is ultraweakly dense in $\cal{M} \otvn \cal{N}$, it is the unique normal functional with this property. Similarly $\varphi_w \ot \omega$ and $\psi_w \ot \omega$ denote the unique normal functionals on $\cal{M} \otvn \cal{N}$ with values $\varphi_w(y)\omega(n)$ and $\psi_w(y)\omega(n)$ at $y \ot n$. The identities for these functionals stated above hold because both sides of each identity are normal in $Y$ and agree on elementary tensors: for example $\rho((y \ot n)((I+w/2) \ot I)) = \tau(y(I+w/2))\omega(n) = \varphi_w(y)\omega(n)$. They hold whether or not $\omega$ is faithful or tracial, and no property of $\omega$ other than normality is used.
Use the image of $U$ in this representation, still denoted by $U$. It is a unitary even when the representation is not faithful. Set $\eta = U\xi$. Since $R_g$ on the first tensor factor commutes with $U$ and $R_g\xi = \lambda_g\xi$, we obtain
\begin{align*}
 \norm{\chi(g)\lambda_g R_{g^{-1}}\eta-\eta}^2
 &= \norm{\alpha(\lambda_g)\eta-R_g\eta}^2\\
 &= 2-2\Re\rho(U^*\alpha(\lambda_g)^*U\lambda_g)
 \leq 16\epsi .
\end{align*}
Let us justify the two equalities. Since $U$ is unitary and $\norm{\xi} = 1$, we have $\norm{\eta} = 1$, and $\alpha(\lambda_g)$ and $R_g$ are unitaries. The scalar product is linear in the second variable, $UR_g = R_gU$ and $R_g\xi = \lambda_g\xi$. Hence
\begin{align*}
 \la\alpha(\lambda_g)\eta,R_g\eta\ra
 &= \la\alpha(\lambda_g)U\xi,UR_g\xi\ra
 = \la\alpha(\lambda_g)U\xi,U\lambda_g\xi\ra\\
 &= \la\xi,U^*\alpha(\lambda_g)^*U\lambda_g\xi\ra
 = \rho(U^*\alpha(\lambda_g)^*U\lambda_g),
\end{align*}
which gives the second equality, and $2-2\Re\rho(U^*\alpha(\lambda_g)^*U\lambda_g) \leq 2|1-\rho(U^*\alpha(\lambda_g)^*U\lambda_g)| \leq 16\epsi$. For the first equality, note that $R_{g^{-1}}R_g\delta_h = \delta_{hgg^{-1}} = \delta_h$. Thus $R_{g^{-1}}R_g = I$, and $R_{g^{-1}}$ is a unitary commuting with $\alpha(\lambda_g) = \chi(g)\lambda_g$. Hence $R_{g^{-1}}(\alpha(\lambda_g)\eta-R_g\eta) = \chi(g)\lambda_gR_{g^{-1}}\eta-\eta$, and the two vectors have the same norm.

Put $d = 4\sqrt{\epsi}$ and write $\eta = \sum_{h \in \Gamma}\delta_h \ot \eta_h$, with convergence in Hilbert space norm. For $S \subset \Gamma$ put $\mu(S) = \sum_{h \in S}\norm{\eta_h}^2$, so $\mu(\Gamma) = 1$. The coefficient at $e$ for $g = a$ gives $2\norm{\eta_e} \leq d$ because $\chi(a) = -1$. For every integer $j \geq 1$, telescoping the $j$th power of the unitary $\chi(g)\lambda_g R_{g^{-1}}$ bounds the displacement of $\eta$ by $jd$. Projecting onto the coordinates of $g^j Sg^{-j}$ therefore gives
\[
 |\mu(g^j Sg^{-j})^{1/2}-\mu(S)^{1/2}| \leq jd,\quad
 |\mu(g^j Sg^{-j})-\mu(S)| \leq 2jd .
\]
Let us justify these steps. Put $W_g \ov{\mathrm{def}}{=} \chi(g)\lambda_gR_{g^{-1}}$, acting on the first tensor factor, so that $\norm{W_g\eta-\eta} \leq d$ for $g = a,b$ by the previous display, as $16\epsi = d^2$. Since $\lambda_g$ and $R_{g^{-1}}$ commute, $R_{g^{-1}}^j\delta_h = \delta_{hg^{-j}}$ and $\chi$ is a character, for $j \geq 1$, $h \in \Gamma$ and $v \in H_\omega$ we have
\[
 W_g^j(\delta_h \ot v) = \chi(g)^j\delta_{g^jhg^{-j}} \ot v,
 \quad\text{hence}\quad
 W_g^j\eta = \chi(g)^j\sum_{h \in \Gamma}\delta_{g^jhg^{-j}} \ot \eta_h .
\]
For $j = 1$ and $g = a$, the only $h$ with $aha^{-1} = e$ is $h = e$, so the coefficient of $W_a\eta-\eta$ at $e$ is $\chi(a)\eta_e-\eta_e = -2\eta_e$. Consequently $2\norm{\eta_e} \leq \norm{W_a\eta-\eta} \leq d$, that is $\mu(\{e\}) \leq d^2/4$. For $j \geq 1$ we have $W_g^j\eta-\eta = \sum_{i=0}^{j-1}W_g^i(W_g\eta-\eta)$ and $W_g$ is unitary, so $\norm{W_g^j\eta-\eta} \leq jd$. For $T \subset \Gamma$ let $P_T$ be the orthogonal projection onto the closed span of the subspaces $\delta_h \ot H_\omega$, $h \in T$, so that $\norm{P_T\eta}^2 = \mu(T)$. Since $h \mapsto g^jhg^{-j}$ is a bijection of $\Gamma$ and $|\chi(g)^j| = 1$, we have $\norm{P_{g^jSg^{-j}}W_g^j\eta}^2 = \sum_{h \in S}\norm{\eta_h}^2 = \mu(S)$ for $S \subset \Gamma$. Therefore
\[
 \big|\mu(g^jSg^{-j})^{1/2}-\mu(S)^{1/2}\big|
 = \big|\norm{P_{g^jSg^{-j}}\eta}-\norm{P_{g^jSg^{-j}}W_g^j\eta}\big|
 \leq \norm{\eta-W_g^j\eta} \leq jd .
\]
Since $0 \leq \mu \leq 1$, we have $|\mu(A_1)-\mu(A_2)| = |\mu(A_1)^{1/2}-\mu(A_2)^{1/2}|(\mu(A_1)^{1/2}+\mu(A_2)^{1/2}) \leq 2|\mu(A_1)^{1/2}-\mu(A_2)^{1/2}|$ for $A_1,A_2 \subset \Gamma$, which gives the second inequality.
By the disjointness proved above,
\[
 1 \geq \sum_{j=1}^3\mu(a^j S_b a^{-j})
 \geq 3\mu(S_b)-2d(1+2+3) = 3\mu(S_b)-12d.
\]
Thus $\mu(S_b) \leq 1/3+4d$ and likewise $\mu(S_a) \leq 1/3+4d$.
For the bound on $\mu(S_a)$ one uses $g = b$ and the sets $b^jS_ab^{-j}$, $1 \leq j \leq 3$, which are pairwise disjoint by the argument given for $a^jS_ba^{-j}$ with $a$ and $b$ interchanged. The value of $\chi(b)$ plays no role there, whereas $\chi(a) = -1$ is used only for the coefficient at $e$. This estimate of the masses of $S_a$ and $S_b$ through three conjugates is the argument by which Murray and von Neumann showed that $\cal{M}$ does not have property $\Gamma$ \cite{MvN43}, written here with vector valued coefficients $\eta_h \in H_\omega$; the twist by $\chi$ prevents the vector $\eta$ from concentrating at $\delta_e$.
Consequently
\[
 1 = \mu(\{e\})+\mu(S_a)+\mu(S_b) \leq \frac{d^2}{4}+\frac{2}{3}+8d .
\]
If $\epsi \leq 10^{-4}$ then $d \leq 1/25$ and the right hand side is at most $1/2500+2/3+8/25 < 1$. This contradiction proves the assertion.
Let us state precisely what has been proved. The right hand side $\tfrac{d^2}{4}+\tfrac23+8d$ is increasing in $d \geq 0$ and is less than $1$ exactly when $d < d_*$, where
\[
 d_* \ov{\mathrm{def}}{=} 2\Big(\sqrt{64+\frac{1}{3}}-8\Big) = 0.04161\ldots
\]
is the positive root of $\tfrac{d^2}{4}+8d-\tfrac13 = 0$. Hence, for every von Neumann algebra $\cal{N}$, every normal state $\omega$ on $\cal{N}$ and every unitary $U$ of $\cal{M} \otvn \cal{N}$, we have $4\sqrt{\epsi} \geq d_*$, that is
\[
 \epsi = \max_{w}\sup_{\norm{y} \leq 1}\big|(\varphi_w \ot \omega)(U^*yU)-(\psi_w \ot \omega)(y)\big| \geq \frac{d_*^2}{16} = 1.082\ldots \cdot 10^{-4} > 10^{-4} ,
\]
where the supremum is taken over the elements $y$ of the unit ball of $\cal{M} \otvn \cal{N}$. The inequality $\tfrac{d_*^2}{16} > 10^{-4}$ does not depend on the decimal value of $d_*$: the right hand side $\tfrac{d^2}{4}+\tfrac23+8d$ is increasing and is less than $1$ at $d = \tfrac{1}{25}$, as shown above, so that $d_* > \tfrac{1}{25}$.
This is a lower bound for every triple $(\cal{N},\omega,U)$, hence also for the infimum over all such triples. With $U = I$, the error is $\max_w\norm{\varphi_w-\psi_w} = \tau(|x_a|) = \tau(|z_a|) = \tfrac{2}{\pi}$, because $(\varphi_w-\psi_w)(y) = \tfrac{1}{2}\tau(y(w-\alpha(w)))$ for $y \in \cal{M}$, $\alpha(x_a) = -x_a$, $\alpha(z_a) = -z_a$, $\alpha(x_b) = x_b$, $\alpha(z_b) = z_b$, and $\lambda_a$ is a Haar unitary for $\tau$. Thus the infimum lies in $[d_*^2/16,2/\pi]$.

We spell out the consequences for simultaneous implementation. The factor $\cal{M}$ has separable predual, and the channel $\varphi \mapsto \varphi\circ\alpha$, which is the preadjoint of the normal unital completely positive map $\alpha = \alpha^{-1}$, carries $(\psi_w)_w$ onto $(\varphi_w)_w$ and $(\varphi_w)_w$ onto $(\psi_w)_w$. Take $\cal{N} = R_\infty$ and any normal state $\omega$ on $R_\infty$. For every sequence $(U_n)$ of unitaries of $\cal{M} \otvn R_\infty$ and every $n$, the error of $U_n$ exceeds $10^{-4}$ for at least one of the five labels. Therefore no single sequence of unitaries makes the lists $(\varphi_w \ot \omega)_w$ and $(\psi_w \ot \omega)_w$ approximately unitarily equivalent. Since $U$ is arbitrary, the same holds if $(\varphi_w \ot \omega)(U^*yU)$ is replaced by $(\varphi_w \ot \omega)(UyU^*)$ in the definition of $\epsi$, and the same conclusion holds if $\cal{N}$ and $\omega$ are allowed to depend on $n$. The recovery error of this channel is $0$, and the Holevo loss defined through Araki's relative entropy $S$ is also $0$, since $S(\varphi\circ\alpha\Vert\psi\circ\alpha) = S(\varphi\Vert\psi)$ for every $*$-automorphism $\alpha$ and all normal states $\varphi,\psi$. Hence no bound of the error by a function of the Holevo loss, or of the recovery error, which vanishes at $0$, can hold for all factors with separable predual.
In particular, even exact reversibility, which gives zero Holevo loss by invariance under the automorphism, cannot imply a vanishing bound of this kind for arbitrary factors.

\paragraph{Three labels suffice.}
Let $\arg \co \T \to (-\pi,\pi]$ be the principal argument and, for $g \in \{a,b\}$, put $w_g \ov{\mathrm{def}}{=} \tfrac{1}{\pi}\arg(\lambda_g)$, defined by the Borel functional calculus of the unitary $\lambda_g$. Since $\tau(\lambda_g^n) = \la\delta_e,\delta_{g^n}\ra = 0$ for $n \neq 0$, the distribution of $\lambda_g$ with respect to $\tau$ is the normalized Lebesgue measure on $\T$. Hence $w_g$ is a selfadjoint contraction with
\[
 \tau(w_g) = \frac{1}{2\pi}\int_{-\pi}^{\pi}\frac{\theta}{\pi}\d\theta = 0 ,
 \quad
 \tau(w_g^2) = \frac{1}{2\pi}\int_{-\pi}^{\pi}\frac{\theta^2}{\pi^2}\d\theta = \frac{1}{3} ,
\]
and $\e^{\i\pi w_g} = \lambda_g$, since $\e^{\i\arg z} = z$ on $\T$. As $\alpha$ is a normal $*$-automorphism, it commutes with the Borel functional calculus, so that $\alpha(w_g)$ is a selfadjoint contraction with $\alpha(w_g)^2 = \alpha(w_g^2)$, $\tau(\alpha(w_g)^2) = \tfrac13$ and $\e^{\i\pi\alpha(w_g)} = \alpha(\e^{\i\pi w_g}) = \alpha(\lambda_g)$. Take the three labels $w \in \{0,w_a,w_b\}$ and define $\varphi_w$, $\psi_w$ by the same formulas as above. Their densities $I+\tfrac{w}{2}$ and $I+\tfrac{\alpha(w)}{2}$ have trace one and are bounded below by $\tfrac{I}{2}$, so that these are faithful normal states as above, and $\psi_w = \varphi_w \circ \alpha^{-1}$ for the three labels.

Let $\cal{N}$, $\omega$, $U$, $\rho$, $\Pi$, $\xi$ and $\eta = U\xi$ be as above, now with $\epsi$ the maximum over the three labels. The zero label gives $|\rho(U^*yU)-\rho(y)| \leq \epsi$ for $\norm{y} \leq 1$, and, exactly as above, $|\rho(U^*yUw)-\rho(y\alpha(w))| \leq 4\epsi$ for $\norm{y} \leq 1$ and $w \in \{w_a,w_b\}$. Let $J$ be the antiunitary involution of $\ell^2(\Gamma)$ defined by $J(\sum_{h \in \Gamma}c_h\delta_h) \ov{\mathrm{def}}{=} \sum_{h \in \Gamma}\ovl{c_h}\delta_{h^{-1}}$ for square summable families $(c_h)_{h \in \Gamma}$ of complex numbers. Then $J\delta_h = \delta_{h^{-1}}$ and $J\lambda_gJ\delta_h = J\lambda_g\delta_{h^{-1}} = J\delta_{gh^{-1}} = \delta_{hg^{-1}}$, that is $J\lambda_gJ = R_{g^{-1}}$ for every $g \in \Gamma$. Since $y \mapsto JyJ$ is multiplicative, conjugate linear and ultraweakly continuous, $J\cal{M}J$ is contained in the von Neumann algebra generated by the right translations, hence in $\cal{M}'$. Moreover $Jy\delta_e = y^*\delta_e$ for $y \in \cal{M}$: this holds for $y = \lambda_g$, since $J\delta_g = \delta_{g^{-1}}$, hence on the group algebra by conjugate linearity, and on $\cal{M}$ by Kaplansky's density theorem, both sides being continuous for the strong$^*$ topology on bounded sets. For selfadjoint $w \in \cal{M}$ put $w^\circ \ov{\mathrm{def}}{=} JwJ \in \cal{M}'$. Then $w^\circ$ is selfadjoint and $w^\circ\delta_e = Jw\delta_e = w\delta_e$, so that $(w \ot I)\xi = (w^\circ \ot I)\xi$, and $w^\circ \ot I$ commutes with $U$, by the commutation of $\Pi(\cal{M} \otvn \cal{N})$ with $\cal{M}' \ot I_{H_\omega}$ proved above.

Fix $g \in \{a,b\}$ and put $w = w_g$. For $y \in \cal{M} \otvn \cal{N}$,
\[
 \rho(U^*yU(w \ot I))
 = \la \xi, U^*yU(w^\circ \ot I)\xi\ra
 = \la \xi, U^*y(w^\circ \ot I)U\xi\ra
 = \la \eta, y(w^\circ \ot I)\eta\ra .
\]
Taking $y = \alpha(w) \ot I$, which has norm at most one, and using $\rho(\alpha(w)^2 \ot I) = \tau(\alpha(w)^2) = \tfrac13$, we get
\[
 \Big|\la (\alpha(w) \ot I)\eta,(w^\circ \ot I)\eta\ra-\frac13\Big| \leq 4\epsi .
\]
The zero label applied to $y = \alpha(w)^2 \ot I$ gives $\norm{(\alpha(w) \ot I)\eta}^2 = \rho(U^*(\alpha(w)^2 \ot I)U) \leq \tfrac13+\epsi$, and, since $w^\circ \ot I$ commutes with the unitary $U$,
\[
 \norm{(w^\circ \ot I)\eta}^2 = \norm{U(w^\circ \ot I)\xi}^2 = \norm{(w \ot I)\xi}^2 = \tau(w^2) = \frac13 .
\]
Expanding the square, we obtain
\[
 \norm{(\alpha(w) \ot I)\eta-(w^\circ \ot I)\eta}^2
 \leq \Big(\frac13+\epsi\Big)+\frac13-2\Big(\frac13-4\epsi\Big) = 9\epsi .
\]
The bounded selfadjoint operators $X_0 \ov{\mathrm{def}}{=} \alpha(w) \ot I$ and $Y_0 \ov{\mathrm{def}}{=} w^\circ \ot I$ commute, since $\alpha(w) \in \cal{M}$ and $w^\circ \in \cal{M}'$. Let $\mathsf{E}$ be their joint spectral measure on $\R^2$ and $f(s) \ov{\mathrm{def}}{=} \e^{\i\pi s}$, so that $|f(s)-f(t)| \leq \pi|s-t|$. Then
\begin{align*}
 \norm{f(X_0)\eta-f(Y_0)\eta}^2
 &= \int_{\R^2}|f(s)-f(t)|^2\d\la\eta,\mathsf{E}(s,t)\eta\ra
 \leq \pi^2\int_{\R^2}|s-t|^2\d\la\eta,\mathsf{E}(s,t)\eta\ra\\
 &= \pi^2\norm{X_0\eta-Y_0\eta}^2 \leq 9\pi^2\epsi .
\end{align*}
Here $f(X_0) = \alpha(\lambda_g) \ot I$ and, since $J$ is antilinear with $J^2 = I$, $f(Y_0) = J\e^{-\i\pi w}J \ot I = J\lambda_g^*J \ot I = R_g \ot I$. Consequently
\[
 \norm{\alpha(\lambda_g)\eta-R_g\eta} \leq 3\pi\sqrt{\epsi} \quad (g = a,b) .
\]
This is the estimate obtained above for five labels, with $4\sqrt{\epsi}$ replaced by $3\pi\sqrt{\epsi}$, and the rest of the argument only uses this estimate. With $d \ov{\mathrm{def}}{=} 3\pi\sqrt{\epsi}$, if $\epsi \leq 10^{-5}$, then $d \leq 3\pi\cdot 10^{-5/2} < 0.0299 < \tfrac{1}{25}$ (in fact $3\pi < 10$ and $10^{5/2} = 100\sqrt{10} > 300$ give $d < \tfrac{1}{30}$) and the same contradiction $1 \leq \tfrac{d^2}{4}+\tfrac23+8d < 1$ is reached. Hence for the three faithful normal states $\varphi_0 = \tau$, $\varphi_{w_a}$, $\varphi_{w_b}$, the maximum error exceeds $10^{-5}$ for every auxiliary algebra $\cal{N}$, every normal state $\omega$ on it and every unitary $U$ of $\cal{M} \otvn \cal{N}$.
\end{proof}

\paragraph{The failure is a simultaneity phenomenon.}
Let $\cal{M}_1$ be any factor of type $\mathrm{II}_1$ with faithful normal tracial state $\tau_1$, let $\beta$ be any automorphism of $\cal{M}_1$, which preserves $\tau_1$ by uniqueness of the trace, let $h \in \cal{M}_1$ be positive with $\tau_1(h) = 1$, and consider two labels $\tau_1$ and $\varphi$, where $\varphi(y) \ov{\mathrm{def}}{=} \tau_1(yh)$ for $y \in \cal{M}_1$, with images $\tau_1$ and $\psi \ov{\mathrm{def}}{=} \varphi\circ\beta^{-1}$, so that $\psi(y) = \tau_1(\beta^{-1}(y)h) = \tau_1(\beta(\beta^{-1}(y)h)) = \tau_1(y\beta(h))$ for $y \in \cal{M}_1$. Given $\delta > 0$, choose a partition of the spectrum of $h$ into nonempty Borel sets $I_1,\ldots,I_m$ of diameter at most $\delta$ and points $s_j \in I_j$, and put $e_j \ov{\mathrm{def}}{=} \one_{I_j}(h)$ and $f_j \ov{\mathrm{def}}{=} \beta(e_j) = \one_{I_j}(\beta(h))$. Then $\tau_1(f_j) = \tau_1(e_j)$, and since projections of equal trace in a factor of type $\mathrm{II}_1$ are equivalent, there are partial isometries $v_j \in \cal{M}_1$ with $v_j^*v_j = e_j$ and $v_jv_j^* = f_j$. As the $e_j$ are pairwise orthogonal with sum $I$, and likewise the $f_j$, the element $u \ov{\mathrm{def}}{=} \sum_j v_j$ is a unitary with $ue_ju^* = f_j$. Hence, since $\norm{h-\sum_js_je_j} \leq \delta$ and $\beta$ is isometric,
\[
 \norm{uhu^*-\beta(h)}
 \leq \Big\|u\Big(h-\sum_j s_je_j\Big)u^*\Big\|+\Big\|\beta\Big(\sum_j s_je_j-h\Big)\Big\|
 \leq 2\delta .
\]
For any $(\cal{N},\omega)$ and $U \ov{\mathrm{def}}{=} u \ot I$, the trace label has zero error, and, using $\rho_1((x \ot I)Y) = \rho_1(Y(x \ot I))$ for $\rho_1 \ov{\mathrm{def}}{=} \tau_1 \ot \omega$, $x \in \cal{M}_1$ and $Y \in \cal{M}_1 \otvn \cal{N}$ (both sides are normal in $Y$ and agree on elementary tensors),
\[
 (\varphi \ot \omega)(U^*YU)-(\psi \ot \omega)(Y) = \rho_1\big(Y((uhu^*-\beta(h)) \ot I)\big) ,
\]
whose predual norm is at most $\norm{uhu^*-\beta(h)} \leq 2\delta$. The same holds for an arbitrary normal state $\varphi$ in place of the state $y \mapsto \tau_1(yh)$: the states with bounded density are norm dense in the normal state space, the predual of $\cal{M}_1$ being the noncommutative $L^1$-space of $\tau_1$, in which $\cal{M}_1$ is dense; if $\norm{\varphi-\varphi'} \leq \delta$, then $\norm{\varphi\circ\beta^{-1}-\varphi'\circ\beta^{-1}} \leq \delta$ and the norm of a normal product functional $\theta \ot \omega$ is $\norm{\theta}$, so that the error changes by at most $2\delta$. Thus, when the trace is one of the labels, two labels never give a counterexample produced by an automorphism of a factor of type $\mathrm{II}_1$.

In the example above this gives the following. Each pair $(\varphi_w,\psi_w)$ is approximately unitarily equivalent already in $\cal{M}$, that is with $\cal{N} = \Cbb$, and so is each two-label sublist $\{0,w\}$. Moreover the three-label sublist $\{0,x_a,z_a\}$ is approximately implementable simultaneously with $\cal{N} = \Cbb$. Indeed, the unitaries $\lambda_a$ and $\alpha(\lambda_a) = -\lambda_a$ both have the Haar measure of the unit circle as distribution with respect to $\tau$, since $\tau(\lambda_a^n) = \tau((-\lambda_a)^n) = 0$ for $n \neq 0$; using arcs of length $\tfrac{2\pi}{m}$ in place of the sets $I_j$, the same argument gives unitaries $u_m \in \cal{M}$ with $\norm{u_m\lambda_au_m^*+\lambda_a} \leq \tfrac{4\pi}{m}$, hence $\norm{u_mx_au_m^*-\alpha(x_a)} \leq \tfrac{4\pi}{m}$ and $\norm{u_mz_au_m^*-\alpha(z_a)} \leq \tfrac{4\pi}{m}$, while $\varphi_0 = \psi_0 = \tau$ is invariant under the inner automorphism $y \mapsto u_myu_m^*$. The sublist $\{0,x_b,z_b\}$ is implemented exactly by $U = I$, since $\psi_w = \varphi_w$ for these labels. Thus the two generators are used in an essential way: $g = a$ controls the coefficient at $e$, and $g = b$ controls the mass of $S_a$. With the trace among the labels, three labels are therefore the least number for a counterexample produced by an automorphism of a factor of type $\mathrm{II}_1$, and three suffice by the paragraph \emph{Three labels suffice} above. Whether two labels can suffice in general is not settled by these arguments.

\paragraph{Relation with full factors.}
Qualitatively, the failure is an instance of a known rigidity phenomenon. An automorphism $\theta$ of a factor is approximately inner if it is a limit of inner automorphisms for the topology of pointwise norm convergence on the predual. For a von Neumann algebra $\cal{P}$ we denote by $\mathrm{Aut}(\cal{P})$ its group of $*$-automorphisms, with the topology for which a net $(\theta_i)$ converges to $\theta$ if and only if $\norm{\varphi\circ\theta_i-\varphi\circ\theta} \to 0$ for every normal functional $\varphi$ on $\cal{P}$, by $\mathrm{Inn}(\cal{P})$ its subgroup of inner automorphisms and by $\mathrm{Out}(\cal{P}) \ov{\mathrm{def}}{=} \mathrm{Aut}(\cal{P})/\mathrm{Inn}(\cal{P})$ the quotient group, with the quotient topology. The factor $\cal{M}$ does not have property $\Gamma$ \cite{MvN43}, that is, it is full, and for a full factor the group of inner automorphisms is closed in $\mathrm{Aut}(\cal{M})$, a theorem of Connes \cite{Co74}, see \cite[Section~1]{HMV19}. The automorphism $\alpha$ is not inner: if $\alpha(y) = vyv^*$ for a unitary $v \in \cal{M}$ and all $y \in \cal{M}$, the choice $\cal{N} = \Cbb$ and $U = v$ would give $\epsi = 0$ in the argument above. Hence $\alpha$ is not approximately inner. By \cite[Theorem~A]{HMV19}, for a full factor $\cal{M}$ and any von Neumann algebra $\cal{N}$, the natural homomorphism $\mathrm{Out}(\cal{M}) \times \mathrm{Out}(\cal{N}) \to \mathrm{Out}(\cal{M} \otvn \cal{N})$ is a homeomorphism onto its range. Hence $\alpha \ot \mathrm{id}_{\cal{N}}$ is not approximately inner on $\cal{M} \otvn \cal{N}$: otherwise the class of $\alpha \ot \mathrm{id}_{\cal{N}}$ would lie in the closure of the trivial class, hence the class of $\alpha$ in the closure of the trivial class of the Hausdorff group $\mathrm{Out}(\cal{M})$, and $\alpha$ would be inner. For $\cal{N} = R_\infty$ this also follows from \cite[Theorem~F]{Mar20}, by which $\theta \ot \mathrm{id}$ is approximately inner on $\cal{M} \otvn R_\infty$ if and only if $\theta$ is weakly inner, and from \cite[Proposition~7.2]{Mar20}, by which weakly inner automorphisms of full factors are inner. These results only provide, for each $\cal{N}$, finitely many normal functionals on $\cal{M} \otvn \cal{N}$ on which no unitary implements $\alpha \ot \mathrm{id}_{\cal{N}}$ approximately; these functionals need not be of the form $\varphi_i \ot \omega$ with a common normal state $\omega$, nor independent of $\cal{N}$. The argument above gives explicit faithful normal states on $\cal{M}$, with densities in $[\tfrac12,\tfrac32]$, such that the lists $(\varphi_w \ot \omega)_w$ and $(\psi_w \ot \omega)_w$ stay at distance more than an explicit constant for every auxiliary pair $(\cal{N},\omega)$. It is insensitive to the auxiliary algebra because the Murray--von Neumann estimate is applied to the vector valued coefficients $\eta_h \in H_\omega$.

\paragraph{The role of the commutant.}
Besides unitarity, the only property of the unitaries $U$ that was used is that, in the representation $\Pi$, they commute with $\cal{M}' \ot I$, while $\alpha$ is implemented by a unitary of $\B(\ell^2(\Gamma))$, namely the diagonal unitary $D_\chi \co \delta_h \mapsto \chi(h)\delta_h$, which does not commute with the right translations, since $D_\chi R_gD_\chi^* = \chi(g)R_g$. In the finite-dimensional setting of Corollary~\ref{cor:lecam} the system algebra is $\B(H)$, whose commutant is trivial, and no such obstruction exists.

\paragraph{AI statement.} The author acknowledges having used a calculator.

\paragraph{Competing interests.}
The author declares that he has no competing interests.

\paragraph{Data availability.}
No data sets were generated or analysed during the current study. The numerical evaluations mentioned in Remarks~\ref{rem:lower-bound-comments} and \ref{rem:prefix}, after Proposition~\ref{prop:mixed-prefix}, after \eqref{eq:tail} (the values of $c_\star$ and $V_0$), in Remark~\ref{rem:main} (in particular the values of $V_0$, $s_0$, $C_1$ and $C_*$, and, in item 6, of $C_\infty$ and of the related ratios), in the comments on the range of $t$ which close the proof of Theorem~\ref{thm:main} (the value of $4(8+12\pi)C_*$), in Remark~\ref{rem:round}, item 3, in Remark~\ref{rem:labels}, part 1 (the values $0.08095$ and $h_2(\tfrac{1}{10})$), in Subsection~\ref{subsec:classical-rec} (the crossing points for $k = 2$ and $k = 10$, and the value $0.717$), in the remark on the constant in Subsection~\ref{subsec:semi} and in Subsection~\ref{subsec:factor} were performed with short scripts in Python. These are numerical checks without certified error bounds, and they are not needed for the proof of any theorem, proposition, lemma or corollary (the comments which close the proof of Theorem~\ref{thm:main} concern the range of $t$ in \eqref{eq:main-small}, not the statement of the theorem); in Subsection~\ref{subsec:factor} the decimal values only illustrate inequalities which are proved there by exact arguments. The exact values $\int_\R(\tfrac{\sin y}{y})^8\d y = \tfrac{151\pi}{315}$ and $M_2 = \tfrac{840}{151}$ are proved in Subsection~\ref{subsec:filter} and in Remark~\ref{rem:main}.

{\footnotesize

\vspace{0.2cm}

\noindent C\'edric Arhancet\\
\noindent 6 rue Didier Daurat, 81000 Albi, France\\
URL: \href{https://sites.google.com/site/cedricarhancet}{https://sites.google.com/site/cedricarhancet}\\
cedric.arhancet@protonmail.com\\
ORCID: 0000-0002-5179-6972

}


\small
\begin{thebibliography}{SGMBLN24}

\bibitem[Arh26c]{ArhA}
C. Arhancet.
\newblock The operator Hilbert space in preduals of von Neumann algebras.
\newblock Preprint, 2026.

\bibitem[Arh26d]{ArhB}
C. Arhancet.
\newblock Absolutely continuous and singular parts of free Araki--Woods factors.
\newblock Preprint, 2026.

\bibitem[Arh26f]{ArhD}
C. Arhancet.
\newblock Quantum compression, injectivity and reduction to two states.
\newblock Preprint, 2026.

\bibitem[BK02]{BK02}
H. Barnum and E. Knill.
\newblock Reversing quantum dynamics with near-optimal quantum and classical fidelity.
\newblock J. Math. Phys. 43 (2002), 2097--2106. Numbering as in the revised version \href{https://arxiv.org/abs/quant-ph/0004088v2}{arXiv:quant-ph/0004088v2} (2026), which corrects the proof of the main theorem.

\bibitem[BV21]{BV21}
G. Bunth and P. Vrana.
\newblock Asymptotic relative submajorization of multiple-state boxes.
\newblock Lett. Math. Phys. 111 (2021), 94. Preprint version \href{https://arxiv.org/abs/2007.11258v1}{arXiv:2007.11258v1}.

\bibitem[CV20]{CV}
E. A. Carlen and A. Vershynina.
\newblock Recovery map stability for the data processing inequality.
\newblock J. Phys. A 53 (2020), 035204. Numbering as in \href{https://arxiv.org/abs/1710.02409v3}{arXiv:1710.02409v3}.

\bibitem[CDEL04]{CDEL}
M. Christandl, N. Datta, A. Ekert and A. J. Landahl.
\newblock Perfect state transfer in quantum spin networks.
\newblock Phys. Rev. Lett. 92 (2004), 187902. Page and equation numbers as in \href{https://arxiv.org/abs/quant-ph/0309131v2}{arXiv:quant-ph/0309131v2}.

\bibitem[Con74]{Co74}
A. Connes.
\newblock Almost periodic states and factors of type $\mathrm{III}_1$.
\newblock J. Funct. Anal. 16 (1974), 415--445.

\bibitem[CS78]{CS78}
A. Connes and E. St\o rmer.
\newblock Homogeneity of the state space of factors of type $\mathrm{III}_1$.
\newblock J. Funct. Anal. 28 (1978), 187--196.

\bibitem[DH03]{DH}
W. van Dam and P. Hayden.
\newblock Universal entanglement transformations without communication.
\newblock Phys. Rev. A 67 (2003), 060302(R).

\bibitem[FFHT24]{FFHT24}
M. U. Farooq, T. Fritz, E. Haapasalo and M. Tomamichel.
\newblock Matrix majorization in large samples.
\newblock IEEE Trans. Inform. Theory 70 (2024), 3118--3144. Numbering as in \href{https://arxiv.org/abs/2301.07353v2}{arXiv:2301.07353v2}.

\bibitem[FR15]{FR15}
O. Fawzi and R. Renner.
\newblock Quantum conditional mutual information and approximate Markov chains.
\newblock Comm. Math. Phys. 340 (2015), 575--611.

\bibitem[HMV19]{HMV19}
C. Houdayer, A. Marrakchi and P. Verraedt.
\newblock Fullness and Connes' $\tau$ invariant of type $\mathrm{III}$ tensor product factors.
\newblock J. Math. Pures Appl. 121 (2019), 113--134. Numbering as in \href{https://arxiv.org/abs/1611.07914v3}{arXiv:1611.07914v3}.

\bibitem[ILW08]{ILW08}
B. Ibinson, N. Linden and A. Winter.
\newblock Robustness of quantum Markov chains.
\newblock Comm. Math. Phys. 277 (2008), no. 2, 289--304.

\bibitem[JP06]{JP}
A. Jen\v{c}ov\'a and D. Petz.
\newblock Sufficiency in quantum statistical inference.
\newblock Comm. Math. Phys. 263 (2006), 259--276.

\bibitem[JRSWW18]{JRSWW}
M. Junge, R. Renner, D. Sutter, M. M. Wilde and A. Winter.
\newblock Universal recovery maps and approximate sufficiency of quantum relative entropy.
\newblock Ann. Henri Poincar\'e 19 (2018), 2955--2978. Numbering as in \href{https://arxiv.org/abs/1509.07127v3}{arXiv:1509.07127v3}.

\bibitem[KOS14]{KOS14}
Y. Kawahigashi, Y. Ogata and E. St\o rmer.
\newblock Normal states of type $\mathrm{III}$ factors.
\newblock Pacific J. Math. 267 (2014), 131--139. Numbering as in \href{https://arxiv.org/abs/1301.5737v3}{arXiv:1301.5737v3}.

\bibitem[KST92]{KST92}
Y. Kawahigashi, C. E. Sutherland and M. Takesaki.
\newblock The structure of the automorphism group of an injective factor and the cocycle conjugacy of discrete abelian group actions.
\newblock Acta Math. 169 (1992), 105--130.

\bibitem[KI02]{KI}
M. Koashi and N. Imoto.
\newblock What is possible without disturbing partially known quantum states?
\newblock arXiv:quant-ph/0101144v2, 2002. Published as: Operations that do not disturb partially known quantum states, Phys. Rev. A 66 (2002), 022318.

\bibitem[Kur17]{Kur}
Y. Kuramochi.
\newblock Minimal sufficient statistical experiments on von Neumann algebras.
\newblock J. Math. Phys. 58 (2017), 062203.

\bibitem[LTW13]{LTW13}
D. Leung, B. Toner and J. Watrous.
\newblock Coherent state exchange in multi-prover quantum interactive proof systems.
\newblock Chic. J. Theoret. Comput. Sci. 2013, Article 11. Numbering as in \href{https://arxiv.org/abs/0804.4118v2}{arXiv:0804.4118v2}.

\bibitem[LW14]{LW14}
D. Leung and B. Wang.
\newblock Characteristics of universal embezzling families.
\newblock Phys. Rev. A 90 (2014), 042331. Preprint version \href{https://arxiv.org/abs/1311.6842v2}{arXiv:1311.6842v2}.

\bibitem[LWN24]{LWN24}
P. Lipka-Bartosik, H. Wilming and N. H. Y. Ng.
\newblock Catalysis in quantum information theory.
\newblock Rev. Mod. Phys. 96 (2024), 025005. Preprint version \href{https://arxiv.org/abs/2306.00798}{arXiv:2306.00798}.

\bibitem[Liu25]{Liu25}
L. Liu.
\newblock Explicit C$^*$-algebraic protocol for exact universal embezzlement of entanglement.
\newblock Preprint, \href{https://arxiv.org/abs/2506.10736v2}{arXiv:2506.10736v2}, 2025.

\bibitem[LLSW26]{LLSW26}
R. Longo, L. van Luijk, A. Stottmeister and H. Wilming.
\newblock Approximate unitary equivalence of normal states.
\newblock Preprint, \href{https://arxiv.org/abs/2612.30990v1}{arXiv:2612.30990v1}, 2026.

\bibitem[LSWW24]{LSWW}
L. van Luijk, A. Stottmeister, R. F. Werner and H. Wilming.
\newblock Embezzlement of entanglement, quantum fields, and the classification of von Neumann algebras.
\newblock Preprint, \href{https://arxiv.org/abs/2401.07299v4}{arXiv:2401.07299v4}, 2024 (version~4, 2025).

\bibitem[LuW26]{vLW26}
L. van Luijk and H. Wilming.
\newblock Sufficiency and Petz recovery for positive maps.
\newblock Preprint, \href{https://arxiv.org/abs/2604.08380v2}{arXiv:2604.08380v2}, 2026.

\bibitem[MBDRC17]{MBDRC17}
C. Majenz, M. Berta, F. Dupuis, R. Renner and M. Christandl.
\newblock Catalytic decoupling of quantum information.
\newblock Phys. Rev. Lett. 118 (2017), 080503. Preprint version \href{https://arxiv.org/abs/1605.00514v1}{arXiv:1605.00514v1}.

\bibitem[Mar20]{Mar20}
A. Marrakchi.
\newblock Full factors, bicentralizer flow and approximately inner automorphisms.
\newblock Invent. Math. 222 (2020), 375--398. Numbering as in \href{https://arxiv.org/abs/1811.10253v2}{arXiv:1811.10253v2}.

\bibitem[MS17]{MS17}
J. A. Mingo and R. Speicher.
\newblock Free probability and random matrices.
\newblock Fields Institute Monographs 35, Springer, New York, 2017. Page numbers refer to the authors' version of the book, which was consulted.

\bibitem[MvN43]{MvN43}
F. J. Murray and J. von Neumann.
\newblock On rings of operators. IV.
\newblock Ann. of Math. (2) 44 (1943), 716--808.

\bibitem[NRV14]{NRV14}
A. Naor, O. Regev and T. Vidick.
\newblock Efficient rounding for the noncommutative Grothendieck inequality.
\newblock Theory Comput. 10 (2014), 257--295. Numbering of results and figures as in \href{https://arxiv.org/abs/1210.7656v2}{arXiv:1210.7656v2}; page numbers refer to the journal version.

\bibitem[Pet86]{Pet86}
D. Petz.
\newblock Sufficient subalgebras and the relative entropy of states of a von Neumann algebra.
\newblock Comm. Math. Phys. 105 (1986), 123--131.

\bibitem[Pet88]{Pet88}
D. Petz.
\newblock Sufficiency of channels over von Neumann algebras.
\newblock Quart. J. Math. Oxford Ser. (2) 39 (1988), 97--108.

\bibitem[PS70]{PS}
R. T. Powers and E. St\o rmer.
\newblock Free states of the canonical anticommutation relations.
\newblock Comm. Math. Phys. 16 (1970), 1--33.

\bibitem[RV14]{RV14}
O. Regev and T. Vidick.
\newblock Elementary proofs of Grothendieck theorems for completely bounded norms.
\newblock J. Operator Theory 71 (2014), 491--506. Preprint version \href{https://arxiv.org/abs/1206.4025v1}{arXiv:1206.4025v1}.

\bibitem[Rud87]{Rud87}
W. Rudin.
\newblock Real and complex analysis.
\newblock Third edition. McGraw-Hill, New York, 1987.

\bibitem[Shl96]{Shl96}
D. Shlyakhtenko.
\newblock Random Gaussian band matrices and freeness with amalgamation.
\newblock Internat. Math. Res. Notices 1996, no. 20, 1013--1025.

\bibitem[SGMBLN26]{SGMBLN24}
J. Son, R. Ganardi, S. Minagawa, F. Buscemi, S. H. Lie and N. H. Y. Ng.
\newblock Catalytic channels are the only noise-robust catalytic processes.
\newblock Phys. Rev. Lett. 136 (2026), 050202. Preprint version \href{https://arxiv.org/abs/2412.06900v2}{arXiv:2412.06900v2}.

\bibitem[VTH25]{VTH25}
F. Verhagen, M. Tomamichel and E. Haapasalo.
\newblock Matrix majorization in large samples with varying support restrictions.
\newblock IEEE Trans. Inform. Theory 71 (2025), 6517--6545. Numbering as in \href{https://arxiv.org/abs/2407.16581v2}{arXiv:2407.16581v2}.

\bibitem[Wat18]{Wat}
J. Watrous.
\newblock The theory of quantum information.
\newblock Cambridge University Press, Cambridge, 2018.

\bibitem[Win99]{Win99}
A. Winter.
\newblock Coding theorem and strong converse for quantum channels.
\newblock IEEE Trans. Inform. Theory 45 (1999), 2481--2485. Preprint version \href{https://arxiv.org/abs/1409.2536v1}{arXiv:1409.2536v1}.

\bibitem[Win16]{Win16}
A. Winter.
\newblock Tight uniform continuity bounds for quantum entropies: conditional entropy, relative entropy distance and energy constraints.
\newblock Comm. Math. Phys. 347 (2016), 291--313. Numbering as in \href{https://arxiv.org/abs/1507.07775v6}{arXiv:1507.07775v6}.

\bibitem[Yan26]{Yan26}
T.-H. Yang.
\newblock Quantum data processing equality.
\newblock Preprint, \href{https://arxiv.org/abs/2609.33815v2}{arXiv:2609.33815v2}, 2026. Equation numbers as in this second version (4 October 2026). In the first version, \href{https://arxiv.org/abs/2609.33815v1}{arXiv:2609.33815v1} (27 September 2026), the boundary and surface identities of Theorem~II.1 are (II.8) and (II.9), and the Schwarz-defect form (A.2) of the defects is (II.5); the definitions (II.3) and the identities (IV.16)--(IV.19) have the same numbers in both versions.

\bibitem[ZTG24]{ZTG24}
E. Zanoni, T. Theurer and G. Gour.
\newblock Complete characterization of entanglement embezzlement.
\newblock Quantum 8 (2024), 1368. Preprint version \href{https://arxiv.org/abs/2303.17749v3}{arXiv:2303.17749v3}.

\end{thebibliography}
\end{document}